\documentclass[10pt,letterpaper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{xcolor}
\definecolor{linkteal}{RGB}{0,83,103}

\usepackage[colorlinks=true,linkcolor=linkteal,citecolor=linkteal,urlcolor=linkteal]{hyperref}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{claim}[thm]{Claim}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{notation}[thm]{Notation}

\theoremstyle{remark}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\PTIME}{\mathsf{P}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\aP}{\alpha_{\mathrm P}}

\DeclareMathOperator{\CSP}{CSP}
\DeclareMathOperator{\UC}{UC}
\DeclareMathOperator{\bitlen}{bitlen}

\title[Graph constraints and unary cuts]{Graph constraints with controlled predimension and the complexity of unary cuts}
\author{}
\subjclass[2020]{}
\date{}

\DeclareMathOperator{\dxRankCand}{Cand}
\DeclareMathOperator{\dxRankUpd}{Upd}
\DeclareMathOperator{\dxRankpos}{pos}
\DeclareMathOperator{\dxRankpoly}{poly}
\newcommand{\dxRankE}{\mathbb{E}}
\DeclareMathOperator{\dxFlowsdis}{dis}
\DeclareMathOperator{\dxFlowspoly}{poly}
\DeclareMathOperator{\dxFlowsSep}{Sep}
\DeclareMathOperator{\dxAtomsCl}{Cl}
\DeclareMathOperator{\dxAtomsPred}{Pred}
\DeclareMathOperator{\dxAtomsNeu}{Neu}
\DeclareMathOperator{\dxAtomsHi}{Hi}
\DeclareMathOperator{\dxAtomsUpd}{Upd}
\DeclareMathOperator{\dxAtomsWit}{Wit}
\DeclareMathOperator{\dxAtomsbitlen}{bitlen}
\DeclareMathOperator{\dxVisibleSep}{Sep}
\DeclareMathOperator{\dxVisibleCand}{Cand}
\DeclareMathOperator{\dxVisibleUpd}{Upd}
\DeclareMathOperator{\dxVisibleEXT}{EXT}
\DeclareMathOperator{\dxVisibleVIS}{VIS}
\DeclareMathOperator{\dxVisibletails}{tails}
\DeclareMathOperator{\dxVisiblepoly}{poly}
\DeclareMathOperator{\dxPrecl}{cl}
\DeclareMathOperator{\dxPreUpd}{Upd}
\DeclareMathOperator{\dxEndgameUpd}{Upd}
\DeclareMathOperator{\dxEndgameCand}{Cand}
\DeclareMathOperator{\dxEndgamelev}{lev}
\begin{document}

\begin{abstract}
We prove that for every admissible parameter between $5/3$ and $2$ the graph homomorphism problem belongs to NP exactly when the unary lower cut of the parameter belongs to NP. The same criterion holds for age membership and for complete and arbitrary signed constraints. A uniform algorithm detects violations of the predimension bounds from a finite table of rational approximations, and local graph constructions give the converse transfer of certificates. For Pantano's parameter, complete signed instances are decidable in polynomial time and the arbitrary signed problem is NP-complete.
\end{abstract}

\maketitle
\markboth{Graph constraints and unary cuts}{Graph constraints and unary cuts}

\tableofcontents

\section{Graph constraints and unary cuts}\label{sec:introduction}

For which parameters does the graph reduct of a structure with controlled predimension have its constraint satisfaction problem in $\NP$? How does the complexity of the signed problem for Pantano's parameter depend on whether every pair of variables is constrained? These questions arise from the construction and the concluding discussion of \cite[Theorem~8 and Conclusion]{BBHS26}. The graph problem is NP-hard for every admissible parameter greater than $1$ by \cite[Theorem~29]{BBHS26}. Membership in $\NP$ already varies on every open subinterval of $(5/3,2)$.

\medskip
\noindent\textbf{Records and predimension.}
The finite graphs in the construction are specified by a sequence of rational bounds on induced edge counts. We use the conventions of \cite[equations~(1), (2) and (10), Definition~11]{BBHS26}.

\begin{defn}[Record tables]\label{defn:records}
For an integer $j\geq 1$ put
\[
  \cF_j=\{x/y\mid x,y\in\mathbb Z,\ x\geq0,\ 1\leq y\leq j\}.
\]
For a real $\gamma>1$ let
\[
  r_\gamma(j)=\max\{t\in\cF_j\mid t<\gamma\},
  \qquad
  S_\gamma(m)=\sum_{j=1}^{m}r_\gamma(j),
  \qquad
  F_\gamma(m)=\gamma m-S_\gamma(m).
\]
The lower record table through $n$ is the list of reduced fractions
$r_\gamma(1),\ldots,r_\gamma(n)$. The complementary upper entries are
$u_\gamma(j)=\min\{t\in\cF_j\mid t\geq\gamma\}$.

For a rational $s\geq1$ the \emph{inclusive table} has entries
\[
  r_{s+}(j)=\max\{t\in\cF_j\mid t\leq s\},
  \qquad
  u_{s+}(j)=\min\{t\in\cF_j\mid t>s\}.
\]
Write $S_{s+}(m)=\sum_{j=1}^{m}r_{s+}(j)$. All cumulative sums start at zero.
\end{defn}

\begin{defn}[Admissibility and the age]\label{defn:age}
The admissible set $\cA$ consists of the irrational parameters $\alpha>1$ for which $F_\alpha$ is unbounded. This agrees with \cite[equations~(7)--(8)]{BBHS26}. For fixed $K$ the first $K$ records are locally constant at an irrational $\alpha$. Thus $F_\alpha(K)>m$ implies that $F_\gamma(K)>m$ throughout some open interval with rational endpoints containing $\alpha$. Conversely, if such a $K$ and such an interval exist for every positive integer $m$, taking $\gamma=\alpha$ gives unboundedness.

Let $G$ be a finite simple graph and let $e_G(X)$ count the edges with both ends in $X\subseteq V(G)$. For $\gamma>1$ let $\cC_\gamma$ be the class of graphs satisfying
\begin{equation}\label{eq:age}
  e_G(X)\leq S_\gamma(|X|)
  \qquad(\varnothing\ne X\subseteq V(G)).
\end{equation}
Equivalently, the predimension $\gamma|X|-e_G(X)$ is at least $F_\gamma(|X|)$. A nonempty set failing \eqref{eq:age} is a \emph{violating set}. For an inclusive table we use $\cC_{s+}$ and the same terminology with $S_{s+}$ in place of $S_\gamma$.
\end{defn}

For $\alpha\in\cA$ let $M_\alpha$ be the amalgamation-limit graph of \cite[Theorem~8, Lemma~13 and Section~3]{BBHS26}. Its age, the class of finite graphs isomorphic to induced subgraphs of $M_\alpha$, is $\cC_\alpha$. Write $E$ for adjacency in $M_\alpha$. The signed template $B_\alpha$ expands $M_\alpha$ by the relation
\[
  N(x,y)\quad\Longleftrightarrow\quad x\ne y
       \ \text{ and }\ \{x,y\}\notin E(M_\alpha).
\]

\begin{defn}[Constraint languages]\label{defn:languages}
The language $\CSP(M_\alpha)$ consists of finite graphs admitting a homomorphism to $M_\alpha$. An instance of $\CSP(B_\alpha)$ is a finite structure $X$ with binary relations $E^X,N^X$. It is accepted if a map from its variables to $M_\alpha$ sends each pair in $E^X$ to $E$ and each pair in $N^X$ to $N$.

An instance is \emph{complete} if neither relation contains a loop and, for each pair of distinct variables $x,y$, exactly one of the symbols $E,N$ occurs on $(x,y)$ or $(y,x)$. The language $\CSP_{\mathrm c}(B_\alpha)$ consists of the accepted complete instances. Incomplete instances lie outside this language. We write $\CSP_{\mathrm a}(B_\alpha)=\CSP(B_\alpha)$ when distinguishing the two problems.
\end{defn}

\begin{notation}\label{notation:codes}
We encode a graph on $n$ vertices by its symmetric zero-diagonal $n^2$-bit adjacency matrix in row order. The code of a signed instance $X$ on $n$ variables consists of the $n^2$-bit matrix of $E^X$ followed by the $n^2$-bit matrix of $N^X$, each in row order. Malformed codes are rejected. We also write $\cC_\alpha$ for the language of graph codes satisfying \eqref{eq:age}. An explicit list of the variables and the constraint pairs gives a polynomially equivalent encoding, since its length is at least the number of variables. Hardness and completeness refer to polynomial-time many-one reductions.

The \emph{unary lower cut} is the language
\[
  \UC_\alpha
    =\{1^a0\,1^b\mid a,b\in\mathbb Z,\ a\geq0,\ b\geq1,\ a/b<\alpha\}.
\]
The fraction in a cut query need not be reduced.
\end{notation}

\medskip
\noindent\textbf{The graph reduct.}
The complexity of the cut gives an exact criterion for the four graph languages on the following interval.

\begin{thm}[Graph reducts and the unary cut]\label{thm:graph}
Let $\alpha\in\cA$ with $5/3<\alpha<2$. Then
\[
\begin{aligned}
  \CSP(M_\alpha)\in\NP
    &\iff \UC_\alpha\in\NP
     \iff \cC_\alpha\in\NP\\
    &\iff \CSP_{\mathrm c}(B_\alpha)\in\NP
     \iff \CSP(B_\alpha)\in\NP .
\end{aligned}
\]
When these conditions hold, $\CSP(M_\alpha)$ and $\CSP(B_\alpha)$ are NP-complete.

Every nonempty open interval $I\subseteq(5/3,2)$ contains
\begin{enumerate}
\item[(a)] an $\alpha\in\cA\cap I$ for which $\UC_\alpha$, $\cC_\alpha$ and $\CSP_{\mathrm c}(B_\alpha)$ belong to $\PTIME$, while $\CSP(M_\alpha)$ and $\CSP(B_\alpha)$ are NP-complete,
\item[(b)] $2^{\aleph_0}$ parameters $\alpha\in\cA\cap I$ for which $\UC_\alpha$, $\CSP(M_\alpha)$ and $\CSP(B_\alpha)$ are undecidable.
\end{enumerate}
\end{thm}

In particular, both NP-completeness and undecidability of the graph problem occur densely. The upper bounds use a search algorithm valid on the larger interval $(1,2)$. Its running time is uniform in the finite table, even when the real parameter has no computable presentation.

\begin{thm}[Uniform recognition and transfer]\label{thm:transfer}
There are an absolute constant $c\geq1$ and a deterministic algorithm which, given an $n$-vertex graph $G$ with $n\geq1$ and the lower record table through $n$ of any irrational $\gamma\in(1,2)$, returns a violating set if $G\notin\cC_\gamma$ and reports none otherwise. It uses at most $(n+2)^c$ bit operations.

For every $\alpha\in\cA\cap(1,2)$ the following implications hold.
\begin{enumerate}
\item[(i)] If $\UC_\alpha\in\PTIME$, then $\cC_\alpha$ and $\CSP_{\mathrm c}(B_\alpha)$ belong to $\PTIME$.
\item[(ii)] If $\UC_\alpha\in\NP$, then $\cC_\alpha$, $\CSP_{\mathrm c}(B_\alpha)$, $\CSP(B_\alpha)$ and $\CSP(M_\alpha)$ belong to $\NP$. The last two problems are NP-complete.
\end{enumerate}
\end{thm}

\medskip
\noindent\textbf{Pantano's parameter.}
For the admissible parameter of \cite[Proposition~37]{BBHS26}, put
\begin{equation}\label{eq:pantano}
 d_1=1,\qquad d_{r+1}=d_r+10^{2d_r}+1,\qquad
 \aP=\left(\sum_{r\geq1}10^{-d_r}\right)^{-1}.
\end{equation}
Here $9<\aP<10$. Write $L_{\mathrm c}=\CSP_{\mathrm c}(B_{\aP})$ and $L_{\mathrm a}=\CSP_{\mathrm a}(B_{\aP})$.

\begin{thm}[Complete and arbitrary signed constraints]\label{thm:pantano}
There are absolute constants $C_0,c_*$ and a deterministic algorithm which decides membership in $\cC_{\aP}$ on every $n$-vertex graph in time at most $C_0+n^{c_*}$ and returns a violating set on every negative instance.

The language $L_{\mathrm c}$ belongs to $\PTIME$ and $L_{\mathrm a}$ is NP-complete. The following conditions are equivalent.
\begin{enumerate}
\item[(i)] $\PTIME=\NP$.
\item[(ii)] $L_{\mathrm a}\in\PTIME$.
\item[(iii)] $L_{\mathrm a}$ admits a polynomial-time Turing reduction to $L_{\mathrm c}$.
\item[(iv)] $L_{\mathrm a}$ admits a polynomial-time many-one reduction to $L_{\mathrm c}$.
\item[(v)] $L_{\mathrm c}$ is NP-hard under polynomial-time many-one reductions.
\end{enumerate}
\end{thm}

Thus allowing arbitrary constraints strictly increases the complexity, in the sense that $L_{\mathrm a}$ lies outside $\PTIME$ and admits no polynomial-time Turing reduction to $L_{\mathrm c}$, exactly when $\PTIME\ne\NP$.

\medskip
\noindent\textbf{Proof outline.}
The table algorithm searches inside an extremal violating set. Put $\beta=r_\gamma(n)$ and $\delta(X)=\beta|X|-e_G(X)$. Among violations choose $U$ minimizing $\delta$, breaking ties in favour of larger sets. A guess $A\subseteq U$ can be enlarged to the largest minimizer $C$ of $\delta$ over supersets of $A$. Submodularity gives $\delta(C\cup U)\leq\delta(U)$ since $\delta(C\cap U)\geq\delta(C)$. The threshold $\beta j-S_\gamma(j)$ is nondecreasing, so $C\cup U$ still violates and extremality gives $C\subseteq U$. At each scale the search chooses between two adjacent rational comparisons. A comparison $a/b$ rewrites the violation as $a|X|-be_G(X)<a|X|-bS_\gamma(|X|)$, making the cost of extending a guess accessible through integer edge counts. A charge $j$ allows $2^{O(j)}$ continuations, and a logarithmic bound on the total charge keeps the search polynomial.

The converse uses local switches of polynomial size in the unary query. Their rigidity controls identifications under homomorphisms, so certificates for the graph problems yield certificates for comparisons with $\alpha$. For the transfer from the cut to age membership, one certified lower comparison $s<\alpha$ with rational $s\geq1$ supplies a sound inclusive table through $n$. Its lower entries satisfy $r_{s+}(j)\leq r_\alpha(j)$ for $1\leq j\leq n$. For $s=r_\alpha(n)$ the entire table through $n$ is exact. The verifier never certifies maximality.

\section{Extremal sets and comparison scales}\label{base:sec:extremal}\label{sec:tech-base}

\subsection{Closure at the final slope}

\begin{notation}\label{base:notation:slope}
Let $G=(V,E)$ be a simple graph on $n\ge1$ vertices.
For the age inequalities of \cite[(10)]{BBHS26}, fix an irrational
$1<\gamma<2$, write $r(j)$ for the largest rational below $\gamma$
of denominator at most $j$, and put $S(s)=\sum_{j=1}^s r(j)$.
Write $e(X)$ for the number of edges inside $X$ and $e(X,Y)$ for
the number joining disjoint sets $X,Y$. A set $X$ \emph{passes} if
$e(X)\le S(|X|)$ and \emph{violates} otherwise. Put
\[
 \beta=r(n)=\frac{p^*}{d},\qquad
 \delta(X)=\beta|X|-e(X),\qquad h(s)=\beta s-S(s),
\]
with $p^*/d$ reduced. All logarithms are binary unless written $\ln$.
Running times count deterministic bit operations, and $\ell_r$ denotes
the total bit length of the reduced record table.
\end{notation}

The candidates defining $r(j)$ increase with $j$, and $p^*/d$ is
available from $j=d$ onwards. Thus $r(j)\le\beta$ for $j\le n$,
with equality for $d\le j\le n$. In particular, $h(0)=0$ and
$h(s)-h(s-1)=\beta-r(s)\ge0$, with $h$ constant on $[d-1,n]$.
Violation is equivalent to $\delta(X)<h(|X|)$.

\begin{defn}\label{base:defn:extremal}
Write $C(R)$ for the inclusion-largest minimizer of $\delta$ among
supersets of $R$. A set $A$ is \emph{closed} if $C(A)=A$.
Whenever a violation exists, choose a violating set $U$ minimizing
$\delta$ and, among these, maximizing size. Write $m=|U|$ and
$d_0=\delta(U)$. For a closed passing $A\subseteq U$ put
\[
 W=U\setminus A,\qquad r_A=d_0-\delta(A),\qquad
 p(A)=\delta(A)+r_A/16.
\]
For $X\subseteq V\setminus A$ write
$E_A(X)=e(X)+e(A,X)$ and $\delta_A(X)=\beta|X|-E_A(X)$.
Put $\deg_A(v)=e(A,\{v\})$ for $v\notin A$.
\end{defn}

The set $U$ serves only in the proof of correctness. A search can
guess $m,d_0$ by trying $1\le m\le n$ and
$d_0=\beta m-j$ for $0\le j\le\binom m2$.

\begin{prop}[Closure and half loss]\label{base:prop:extremal}
The map $C$ exists, is increasing and idempotent, and contains its
argument. A set is closed precisely when every proper superset has
strictly greater predimension. The extremal violation $U$ is closed,
and $C(R)\subseteq U$ whenever $R\subseteq U$. Moreover,
\begin{equation}\label{base:eq:half}
 X\subsetneq U,\quad \delta(X)<d_0
 \quad\Longrightarrow\quad |X|\le m/2-1.
\end{equation}
For a closed passing $A\subseteq U$, the set $W$ is nonempty and
$\delta_A$ is positive on nonempty sets. Its largest minimizer over
supersets of $R\subseteq V\setminus A$ is $C(A\cup R)\setminus A$.
This lies in $W$ if $R\subseteq W$. Furthermore,
\[
 \delta_A(W)=r_A>0,\qquad
 \delta_A(Y)>r_A\ \ (Y\supsetneq W),\qquad
 |X|<|W|/2\ \ (X\subsetneq W,\ \delta_A(X)<r_A).
\]
\end{prop}

\begin{proof}
Counting the edges between the two differences gives
\begin{equation}\label{base:eq:intersection}
 \delta(X\cup Y)+\delta(X\cap Y)
 =\delta(X)+\delta(Y)-e(X\setminus Y,Y\setminus X).
\end{equation}
Thus unions and intersections of minimizers containing $R$ are
minimizers, so their union defines $C(R)$. If $R\subseteq R'$,
put $X=C(R)$ and $Y=C(R')$. Since $X\cap Y$ contains $R$, its
predimension is at least $\delta(X)$. Hence $\delta(X\cup Y)\le
\delta(Y)$, and maximality gives $X\subseteq Y$. Every proper
superset of $C(R)$ has strictly greater predimension by maximality.
This proves idempotence and the characterization of closed sets.

A superset $Y$ of $U$ with $\delta(Y)\le d_0$ violates, since
$d_0<h(m)\le h(|Y|)$. The two extremal choices force $Y=U$.
For $R\subseteq U$ the intersection $C(R)\cap U$ still contains
$R$. Applying \eqref{base:eq:intersection} gives
$\delta(C(R)\cup U)\le d_0$, whence $C(R)\subseteq U$.

For \eqref{base:eq:half}, $X$ passes by minimality of $d_0$. Put
$l=m-|X|$ and $j=e(U)-e(X)$. The strict inequalities for the
edge count and predimension give
\[
 l r(|X|+1)\le S(m)-S(|X|)<j<\beta l.
\]
If $l\le |X|+1$, the fraction $j/l<\gamma$ would be a candidate
for $r(|X|+1)$. Thus $l\ge |X|+2$.

Finally $A\ne U$, and splitting off the edges incident with $A$
gives $\delta(A\cup X)=\delta(A)+\delta_A(X)$. Closedness of $A$
gives positivity. Removing $A$ preserves inclusion and shifts the
objective by a constant, proving the assertion about minimizers.
Closedness of $U$ gives the strict inequality above $W$.
Applying \eqref{base:eq:half} to $A\cup X$ gives
$|A|+|X|\le (|A|+|W|)/2-1$ for every cheaper proper subset of $W$.
\end{proof}

In particular, for $x\in U$ the set $C(\{x\})$ lies in $U$ and,
if passing, has predimension at least $h(1)$. Every closed passing
$A\subseteq U$ satisfies
\begin{equation}\label{base:eq:remaining}
 h(|A|)\le\delta(A)<d_0<h(m)\le h(d)=h(n).
\end{equation}
Thus $\delta(A)\ge h(Y)$ implies $r_A<h(n)-h(Y)$.

\subsection{Allocations and outgoing cuts}

We use the directed maximum-flow minimum-cut theorem, integrality for
integer capacities and the residual characterization of minimum cuts
\cite[Chapter~I, Theorem~5.1, Corollary~5.3 and Theorem~8.1]{FF62}.
The undirected theorem appears in \cite[\S1, Theorem~1]{FF56}.
For a maximum flow,
the capacity of a cut minus the flow value is the sum of unused
capacities leaving its source side and flows entering it. Hence the
largest minimum source side consists of the nodes from which the
sink is unreachable in the residual network. We compute flows by
shortest augmenting paths. Residual distances from the source never
decrease, since each new reverse arc goes back a level. Between two
saturations of the same oriented arc, a reverse traversal increases
the distance of its original tail by at least two. This bounds the
number of augmentations polynomially in the network size, with
polynomial bit cost for integral capacities.

\begin{lem}[Closure and allocation by a cut]\label{base:lem:allocation}
One maximum flow computes $C(R)$ in time polynomial in
$n+\operatorname{bits}(p^*)+\operatorname{bits}(d)$.
For every closed $A$ and positive integers $p,q$ with $p/q\ge\beta$,
put $\kappa(v)=p-q\deg_A(v)$ on $V\setminus A$. Then $\kappa(v)\ge1$,
and one integral maximum flow gives nonnegative integers $x_{v,e}$
satisfying
\[
 x_{u,e}+x_{v,e}=q\quad(e=uv\in E(G-A)),\qquad
 \sum_{e\ni v}x_{v,e}\le\kappa(v).
\]
\end{lem}

\begin{proof}
For a graph $H$ on $N$ with vertex capacities $\kappa(v)\ge0$,
join a source to each edge node with capacity $q$, each edge node
to its ends with capacity $q$, and each vertex to the sink with
capacity $\kappa(v)$. Force $R\subseteq N$ onto the source side by
source arcs of capacity $1+\sum_N\kappa(v)$, exceeding the cut with
all vertices and edges on that side. For fixed source-side vertices
$X\supseteq R$, minimizing over the edge nodes gives capacity
\begin{equation}\label{base:eq:allocation-cut}
 q|E(H)|+\sum_{v\in X}\kappa(v)-qe_H(X).
\end{equation}
An internal edge costs zero when included, and every other edge
costs at least $q$, attained by excluding it.

Take $H=G$, $q=d$ and $\kappa(v)=p^*$. The variable part of
\eqref{base:eq:allocation-cut} is $d\delta(X)$, so the vertex part of
the largest minimum source side is $C(R)$. For $H=G-A$ take
$R=\varnothing$ and the stated capacities. Positivity on singletons
gives $\deg_A(v)<\beta$, hence $\kappa(v)\ge1$. The variable part
is $p|X|-qE_A(X)\ge q\delta_A(X)\ge0$. The source-only cut attains
the minimum, so all source arcs are saturated. Their integral flow
splits between the two ends as required.
\end{proof}

Thus $C(\varnothing)$ minimizes $\delta$ globally and is a violation
if its value is negative. When $d=1$ we have $\beta=1$, $S(s)=s$
and $h=0$. This single test decides all the inequalities, including
when $n=1$. The scale list in this case consists only of $L_0=d=1$
and there are no comparison intervals.

\begin{defn}\label{base:defn:network}
Given an allocation, form the directed multigraph $D$ on
$(V\setminus A)\cup\{t\}$ with
$\kappa(v)-\sum_{e\ni v}x_{v,e}$ unit arcs $v\to t$ and, for each
edge $e=uv$, $x_{u,e}$ unit arcs $u\to v$ in each ordered choice
of the ends. Regard parallel arcs as distinct labels. Write
$\partial X$ for the arcs leaving $X$, $k(X)=|\partial X|$, and
$T_S$ for the vertices from which $t$ is unreachable in $D-S$.
\end{defn}

\begin{prop}[The residual network]\label{base:prop:residual}
The network has $\sum_v\kappa(v)\le pn$ arcs and
$k(X)=p|X|-qE_A(X)$. In particular, at $(p,q)=(p^*,d)$ the cut
size is $d\delta_A(X)$. For $p/q>\beta$ put
\[
 b=d,\qquad c=pd-qp^*,\qquad M=\frac bc=\frac1{p-q\beta},
 \qquad \mu(X)=\frac{|X|}{M},\qquad \psi(X)=k(X)-\mu(X).
\]
Then $\psi=q\delta_A\ge0$, and its largest minimizer over supersets
of $R$ is $C(A\cup R)\setminus A$.

For closed passing $A\subseteq U$, the set $W$ is a \emph{target}
for $\psi$. This means that every proper superset has larger cost
and every cheaper proper subset has size less than $|W|/2$.
In particular, for $Z=\partial W$,
\begin{equation}\label{base:eq:boundary}
 T_Z=W,\qquad |Z|=q r_A+|W|/M.
\end{equation}
If $\delta(A)\ge h(Y)$, then $\psi(W)<q(h(n)-h(Y))$.
\end{prop}

\begin{proof}
Each vertex has outdegree $\kappa(v)$. In summing these degrees over
$X$, the arcs to subtract are precisely the $q$ arcs of each internal
edge. This gives the cut formula. Subtracting $(p-q\beta)|X|$ gives
$\psi=q\delta_A$, so the minimizer and target assertions follow from
Proposition~\ref{base:prop:extremal} and the cost bound from
\eqref{base:eq:remaining}. For every arc set $S$, $\partial T_S\subseteq S$,
since a surviving arc leaving $T_S$ would give its tail a path to $t$.
Thus $T_Z\supseteq W$ and $k(T_Z)\le k(W)$. Since volume is increasing,
$\psi(T_Z)\le\psi(W)$, forcing equality of the sets. Evaluating $k$
on $W$ gives \eqref{base:eq:boundary}.
\end{proof}

A root added outside the current largest minimizer strictly increases
its cost. If the size gain is $g<M/2$, the increase in $k$ is a
positive integer, so the cost gain is at least $1-g/M>1/2$.
For roots in $W$ the minimizer stays in $W$ and costs at most
$\psi(W)$. In particular, a set $X\subseteq W$ of size at least $M$
gives a closed $C(A\cup X)\subseteq U$ of size at least $|A|+M$.

\begin{lem}[Slots and exact loss]\label{base:lem:slots}
For a unit-arc network on $N\cup\{t\}$ with no arcs leaving $t$,
let $b,c$ be positive integers and assume
$\psi(X)=k(X)-c|X|/b\ge0$ for all $X\subseteq N$.
In time polynomial in $|N|+|E(D)|+b+c$ one can assign to each label
$b$ slots holding vertices or a blank symbol. For every $X$ there
is a choice of good slots on $\partial X$ holding each vertex of
$X$ exactly $c$ times and no other vertex. The number of remaining
slots on $\partial X$ is exactly $b\psi(X)$.
\end{lem}

\begin{proof}
Give each arc capacity $b$ and add a source with arcs of capacity
$c$ to all vertices of $N$. The cut with source-side vertices $X$
has capacity $c|N|+b\psi(X)$. Thus an integral maximum flow saturates
the source arcs. Use integral flow decomposition
\cite[Theorem~3.5]{AMO93}, discard cycles and split the paths into
unit paths. Exactly $c$ paths start at each vertex after leaving the
source. Assign their passages along each label injectively to its
$b$ slots, recording the starting vertex in every slot used by a
path. Leave the other slots blank.

For each path starting in $X$ choose its first exit from $X$.
These passages occupy distinct slots on $\partial X$. Exactly
$c|X|$ slots are chosen, of which $c|T\cap X|$ hold vertices of
any given $T$. Subtraction from $bk(X)$ gives the asserted loss.
The decomposition uses $c|N|$ unit paths and the assignment uses
$b|E(D)|$ slots.
\end{proof}

In the sector the loss on $\partial W$ is $dq r_A$. If slots holding
vertices of $R\subseteq W$ are excluded, exactly $c|W\setminus R|$
good slots remain, of which $c|(T\cap W)\setminus R|$ hold vertices
of $T$.

\subsection{Records and the finite table}

Assume henceforth that $d\ge2$. Write $\gamma=[a_0;a_1,a_2,\ldots]$
with complete quotients $\gamma_j=[a_j;a_{j+1},\ldots]$. Use the
convergent recurrences of
\cite[Chapter~I, \S~2, Theorem~1 and the following remark]{Khi64},
starting with
$(p_{-1},q_{-1})=(1,0)$ and $(p_0,q_0)=(1,1)$, so
$(p_j,q_j)=a_j(p_{j-1},q_{j-1})+(p_{j-2},q_{j-2})$ for $j\ge1$.
In particular $q_0\le q_1$ and $q_{j+2}\ge2q_j$ for $j\ge0$.

\begin{lem}[Neighboring records]\label{base:lem:records}
Put
\[
 (N_{i,t},D_{i,t})=(p_{2i},q_{2i})+t(p_{2i+1},q_{2i+1}),
 \qquad u_i=p_{2i+1}/q_{2i+1}.
\]
For $i\ge0$ and $0\le t<a_{2i+2}$ the intervals
$[D_{i,t},D_{i,t+1})$ partition the positive integers. On each,
\begin{equation}\label{base:eq:record}
 r(j)=\frac{N_{i,t}}{D_{i,t}},\qquad
 \gamma-r(j)=
 \frac{\gamma_{2i+2}-t}
 {D_{i,t}(q_{2i+1}\gamma_{2i+2}+q_{2i})}.
\end{equation}
The right endpoint carries the next record, including
$(N_{i,a_{2i+2}},D_{i,a_{2i+2}})=(p_{2i+2},q_{2i+2})$.
The least rational above $\gamma$ of denominator at most $j$
is given by the corresponding odd-indexed intermediate convergents.
In particular it equals $u_i$ for
$q_{2i+1}\le j<q_{2i+1}+q_{2i+2}$.
\end{lem}

\begin{proof}
For either parity put $(P_t,Q_t)=(p_k,q_k)+t(p_{k+1},q_{k+1})$
and $x=\gamma_{k+2}$. Allow $k=-1$ with $t\ge1$ for the initial
upper records. Substitution of the complete quotient and the
convergent determinant \cite[Theorem~2]{Khi64} give
\begin{align}
 p_{k+1}Q_t-q_{k+1}P_t
 &=P_{t+1}Q_t-P_tQ_{t+1}=(-1)^k,\label{base:eq:neighbor}\\
 \gamma-\frac{P_t}{Q_t}
 &=\frac{(-1)^k(x-t)}{Q_t(q_k+xq_{k+1})}.\notag
\end{align}
The second identity follows by subtracting $P_t/Q_t$ from
$(p_k+xp_{k+1})/(q_k+xq_{k+1})$. Thus for $0\le t\le a_{k+2}$
and $Q_t>0$, the fraction is reduced and lies on the opposite side
of $\gamma$ from $p_{k+1}/q_{k+1}$.

Between neighbors $a/b<c/f$ of determinant $bc-af=1$, any
fraction $v/w$ strictly between them satisfies
$w=f(bv-aw)+b(cw-fv)\ge b+f$. Applied to \eqref{base:eq:neighbor},
this excludes every improvement of $P_t/Q_t$ up to denominator
$Q_t+q_{k+1}-1$. At $Q_{t+1}$ the next fraction improves it.
The recurrence identifies the final pair with $(p_{k+2},q_{k+2})$,
the initial pair of the next block of the same parity. Both lists
start at denominator one and are unbounded. This proves the two
record descriptions and \eqref{base:eq:record}.
\end{proof}

The last lower neighbor before $q_{2i+2}$ and $u_i$ have denominators
summing to $q_{2i+2}$. Hence below that denominator no rational lies
in $[\gamma,u_i)$. Using the strict bound $u_i$ in place of $\gamma$
therefore gives the same records, sums and age inequalities at all
sizes less than $q_{2i+2}$.

\begin{notation}\label{base:notation:scales}
Write $d=D_{\rho,\tau}$ with $1\le\tau\le a_{2\rho+2}$, taking a
record at a common endpoint as the end of the preceding block.
Thus $\beta=N_{\rho,\tau}/d$. Put
\[
 L_i=q_{2i},\quad B_i=q_{2i+1},\quad \lambda_i=p_{2i}/L_i,\quad
 M_i=(p_{2i+1}-B_i\beta)^{-1}\qquad(0\le i\le\rho),
 \qquad L_{\rho+1}=d.
\]
The scale list is $\ell_{2i}=L_i$, $\ell_{2i+1}=B_i$, ending at
$\ell_{2\rho+2}=d$. The comparison intervals have endpoints
$L_i,B_i$ and $B_i,L_{i+1}$, respectively. For the partition into
blocks use $[L_i,L_{i+1})$, with $r(L_{i+1})$ at the right endpoint.
Write $\theta(v)=\max\{\ell_j\mid\ell_j\le v\}$ for integers $v\ge1$.
\end{notation}

\begin{prop}[Reading the scales]\label{base:prop:table}
The record table determines the entire scale list and the convergents
through index $2\rho+1$ in polynomial time. We have
\[
 1=L_0\le B_0<L_1\le B_1<\cdots<L_{\rho+1}=d\le n,
 \qquad \ell_{j+2}\ge2\ell_j,\qquad \rho<\log n,
\]
where the list stops at $d$ and $p_{2i+1}<2n$.
\end{prop}

\begin{proof}
List $c_0=1<c_1<\cdots<c_z$ where the record changes, including
the initial entry. Lemma~\ref{base:lem:records} identifies these with
the $D_{i,t}\le n$ for $t<a_{2i+2}$, and $c_z=d$.
If $c_l=D_{i,t}$ and $l<z$, the next gap is $B_i$. The preceding
gap is also $B_i$ for $t>0$, and is $q_{2i-1}<B_i$ for $t=0$ and
$i>0$. Thus the $L_i<d$ are $c_0$ and precisely those interior
$c_l$ where the next gap increases. At such a starting entry,
including $c_0$, the next denominator difference gives $B_i$.
The numerator of $r(c_l)$ gives $p_{2i}$ and the next numerator
difference gives $p_{2i+1}$ by \eqref{base:eq:neighbor}. Both numerators
are less than $2n$. This also recovers $\tau=(d-L_\rho)/B_\rho$.

The prescription includes the case where the last record is
$D_{k,0}$, since then $\rho=k-1$ and $\tau=a_{2k}$. In all cases
$d=L_\rho+\tau B_\rho>B_\rho$. The recurrence gives the two-position
doubling up to $B_\rho$, and $d\ge2L_\rho$ gives the last instance.
Hence $2^\rho\le L_\rho<d$. All extractions use comparisons and
subtractions on the finite table.
\end{proof}

\begin{prop}[Endpoint gaps and comparison volumes]\label{base:prop:gaps}
For $0\le i\le\rho$,
\begin{equation}\label{base:eq:scales}
 \frac1{L_i(L_i+B_i)}\le\beta-\lambda_i<\frac1{L_iB_i},
 \qquad L_{i+1}\le M_i\le2L_{i+1},\qquad M_\rho=d.
\end{equation}
For a right endpoint $T=L_{i+1}$, write $r(T-1)=P/L$ reduced.
Then $T\ge2$, $L=T-B_i$, and
\begin{equation}\label{base:eq:below}
 r(T)-P/L=\frac1{LT},\qquad
 \frac1T\le L\beta-P\le\frac2T,
\end{equation}
with $L\beta-P=1/T$ for $T=d$. Moreover $P/L<\beta$ and
$P/L\ge\lambda_j$ whenever $L_j<T$. For $0\le j\le\rho$,
$L_j<T$ and $B_j<T$ are each equivalent to $j\le i$.
\end{prop}

\begin{proof}
Put $a=a_{2i+2}$ for $i<\rho$ and $a=\tau$ for $i=\rho$.
Then $T=D_{i,a}$ and $r(T)=N_{i,a}/T$ in both cases.
By \eqref{base:eq:neighbor}, $u_i-r(D_{i,t})=1/(B_iD_{i,t})$
for $0\le t\le a$. The first improvement at $L_i+B_i\le T$
has size $1/(L_i(L_i+B_i))$, while $\beta<\gamma<u_i$.
This proves the slope bounds. At $T$ the same determinant gives
$0<p_{2i+1}-B_i\beta\le1/T$, with equality on the right when $T=d$.
For $i<\rho$, subtracting \eqref{base:eq:record} at $L_i$ from
$u_i-\lambda_i$ gives
\[
 p_{2i+1}-B_i\beta>p_{2i+1}-B_i\gamma
 =\frac1{B_i\gamma_{2i+2}+L_i}>\frac1{T+B_i}\ge\frac1{2T},
\]
since $\gamma_{2i+2}<a_{2i+2}+1$. This proves the volume bounds.

The preceding record has pair $(N_{i,a-1},T-B_i)$.
Its determinant with the endpoint gives the first identity in
\eqref{base:eq:below}. Thus $L\beta-P=1/T+L(\beta-r(T))$.
The last term vanishes at $d$, and otherwise is less than
$L/(TB_{i+1})<1/T$. The ordering assertions follow from
$L_j\le B_j<L_{j+1}$ and monotonicity of $r$.
\end{proof}

\subsection{Weighted deficits and height}

\begin{prop}[Global and local budgets]\label{base:prop:budget}
The remaining heights satisfy
\begin{equation}\label{base:eq:global}
 \sum_{j=0}^{2\rho+2}\ell_j\bigl(h(n)-h(\ell_j)\bigr)
 \le8(\rho+1)+8\ln n<8(\log n+\ln n+1).
\end{equation}
For integers $1\le Y<T\le n$,
\begin{align}
 \theta(Y)(h(T)-h(Y))
 &\le\sum_{j=Y+1}^T\theta(j-1)(\beta-r(j))\notag\\
 &\le4+(2+2\ln2)\log(T/Y)
 \le8(1+\log(T/Y)).\label{base:eq:window}
\end{align}
For $B_i\le b\le z\le n$ we also have
\begin{equation}\label{base:eq:height}
 B_i(h(z)-h(b))<3+2\ln(z/b).
\end{equation}
In particular $L_i(h(B_i)-h(L_i))<1$ and
$L_i(h(z)-h(L_i))<1+8(1+\log(z/B_i))$ for $z\ge B_i$.
\end{prop}

\begin{proof}
Write $f_j=\beta-r(j)$. Only $j<d$ contribute. In the block
$D_{i,t}\le j<D_{i,t+1}$, subtraction from the upper neighbor gives
\begin{equation}\label{base:eq:block}
 0\le B_i f_j=\frac1{D_{i,t}}-\frac1{M_i}<\frac1{D_{i,t}}.
\end{equation}
For $2\le j<d$ in this block, $\theta(j-1)\le B_i$, and
$\theta(j-1)\le L_i$ if $j\le B_i$. When $t\ge1$ we have
$j<D_{i,t}+B_i\le2D_{i,t}$, so $\theta(j-1)f_j<2/j$.
On the initial interval $[L_i,L_i+B_i)$, at most $B_i$ terms
with $j\le B_i$ cost less than $1/B_i$ each. The remaining at most
$L_i-1$ terms cost less than $1/L_i$ each. Thus the initial interval
costs at most two.

To count the global deficit, exchange the two sums. The coefficient
of $f_j$ is $\sum_{\ell_k<j}\ell_k$, including repeated positions.
Summing the even and odd positions backwards by two-position
doubling bounds it by $4\theta(j-1)$. Consequently the total is at
most $4(2(\rho+1)+\sum_{j=2}^n2/j)$, proving \eqref{base:eq:global}.

In the window $(Y,T]$, let $i_0$ be the first index whose initial
interval meets the window, if any. Then $L_{i_0+1}>Y$.
Every later such index satisfies
$2^{i-i_0-1}Y<L_i\le T$. Fewer than $2+\log(T/Y)$ initial
intervals meet the window. The other contributions sum to at most
$2\ln(T/Y)$ by integration. This gives \eqref{base:eq:window}, since
$\theta(j-1)\ge\theta(Y)$ throughout.

For \eqref{base:eq:height}, all contributing blocks have index $k\ge i$.
With weight $B_i$ the terms with $t\ge1$ still cost less than $2/j$.
The initial interval of block $i$ contributes less than one since
$j>b\ge B_i$. Each later initial interval contributes at most
$B_i/L_k$ by \eqref{base:eq:block}. Their sum is at most
$2B_i/L_{i+1}\le2$. Integration gives the asserted bound.
Finally $h(B_i)-h(L_i)\le(B_i-L_i)(\beta-\lambda_i)<1/L_i$,
including the zero-length interval. Apply \eqref{base:eq:window} from
the listed scale $B_i$ for the remaining height.
\end{proof}

\begin{notation}\label{base:notation:budget}
For subsequent use put
\[
 D_i=B_i\max\{0,d_0-h(B_i)\},\qquad
 I_i=2+\lceil\log(B_i/L_i)\rceil+\lceil\log(L_{i+1}/B_i)\rceil
       +\lceil\log(L_i/L_{i-1})\rceil,
\]
omitting the last term for $i=0$. At an upper comparison write
$K=B_i r_A$.
\end{notation}

By \eqref{base:eq:remaining} and \eqref{base:eq:global},
$\sum_i D_i\le8(\rho+1)+8\ln n$. If $m\le B_i$ then $D_i=0$,
and otherwise $D_i<3+2\ln(m/B_i)$ by \eqref{base:eq:height}.
For $\delta(A)\ge h(B_i)$ we have $0<K\le D_i$.
The logarithms of consecutive ratios telescope, giving
$\sum_i I_i\le5(\rho+1)+\log d+\log L_\rho\le7\log d$.

\begin{lem}[Separation of positive increments]\label{base:lem:separation}
Let $L_i\le l<L_{i+1}$ and $E$ be integers with
$\Delta=\beta l-E>0$. For every integer $v\ge4l$,
$\theta(v)\Delta\ge1/2$ unless $l<B_i/4$ and $\lambda_i l-E\le0$.
\end{lem}

\begin{proof}
When $l<B_i/4$ and $\lambda_i l-E>0$, its numerator over $L_i$
is a positive integer, so $\theta(v)\Delta\ge1$.
For $B_i/4\le l\le L_{i+1}/2$ we have $\theta(v)\ge B_i$ and
\[
 B_i\Delta=(p_{2i+1}l-B_iE)-l/M_i.
\]
The integer in parentheses is positive and $l/M_i\le1/2$ by
\eqref{base:eq:scales}. For $l>L_{i+1}/2$ put $T=L_{i+1}$.
Then $\theta(v)\ge T$. If $E\ge0$, the fraction $E/l$ is at most
$r(T-1)<r(T)$ by \eqref{base:eq:below}. The inequality $E/l<r(T)$
also holds for $E<0$. Since $r(T)$ has denominator $T$,
$\Delta\ge lr(T)-E\ge1/T$.
\end{proof}

\subsection{Crossing a lower plateau}

\begin{lem}[Two roots]\label{base:lem:roots}
Let $1\le L\le B\le n$ and $\lambda=P/L\le r(L)$ with
$P$ a nonnegative integer and $\beta-\lambda\le1/(LB)$.
Assume $\delta(A)\ge h(L)$ for a closed passing $A\subseteq U$.
If $\delta(A)<h(B)$, some $x\in W$ gives
$A'=C(A\cup\{x\})$ with $A\subsetneq A'\subseteq U$ and
$\delta(A')>\delta(A)$, such that
\[
 \delta(A')>h(B)\qquad\text{or}\qquad |A'|\ge |A|+B/2.
\]
In all cases some $x_1,x_2\in U$ give successive closures
$A_j=C(A_{j-1}\cup\{x_j\})$, with $A_0=A$, such that
$A\subseteq A_1\subseteq A_2\subseteq U$ and either a closure
violates or $\delta(A_2)\ge h(B)$.
\end{lem}

\begin{proof}
Put $a=\max\{|A|,L\}$. Since $\delta(A)\ge h(a)$, we have
$0<r_A<h(m)-h(a)\le |W|(\beta-\lambda)$.
Thus $f(X)=\lambda|X|-E_A(X)$ satisfies $f(W)<0$.
On sets of size less than $B$ it is nonnegative. Otherwise
$Lf(X)$ is a negative integer and
$\delta_A(X)\le-1/L+(B-1)/(LB)<0$.
The identity \eqref{base:eq:intersection} holds for $f$ as well, since
$e(A,X)$ is additive in $X$.

For $x\in W$ let $X_x=C(A\cup\{x\})\setminus A$.
These sets cover $W$ and lie in $W$. Monotonicity and idempotence
give $X_z\subseteq X_x$ whenever $z\in X_x$.
Suppose every $X_x$ has size less than $B/2$ and $f(X_x)\le0$.
Then $f(X_x)=0$. Both the union and the intersection of any two
have size less than $B$. Applying \eqref{base:eq:intersection} to $f$
shows that no edge joins their two differences.

Fix $y$. Every union of sets $X_z$ with $z\in X_y$ has value zero.
Indeed the successive unions remain inside $X_y$, and at each
addition nonnegativity on the union and intersection, together with
\eqref{base:eq:intersection}, forces the union to have value zero.
For an arbitrary union $D$ of the $X_x$ we have
\[
 D\cap X_y=\bigcup_{z\in D\cap X_y}X_z
\]
by nesting. Hence $f(D\cap X_y)=0$. No edge joins
$D\setminus X_y$ to $X_y\setminus D$, since its first end would
belong to some $X_x$ contradicting the pairwise assertion.
Thus $f(D\cup X_y)=f(D)$. Adding all the sets from the empty
union gives $f(W)=0$, a contradiction.

Some $X_x$ therefore has size at least $B/2$ or $f(X_x)>0$.
In the latter case $\delta_A(X_x)\ge1/L$, whereas
$h(B)-h(L)\le(B-L)/(LB)<1/L$. Closedness gives strict gain in
either case. Apply the assertion twice while the closures pass and
remain below $h(B)$. Two size gains give size at least $B$, so a
passing second closure reaches $h(B)$. Once the height is reached,
closedness preserves it under further roots. Any unused roots can
be chosen in $U$.
\end{proof}

Trying all $n^2$ ordered pairs and testing both closures therefore
lists a violation or a closed passing subset of $U$ of predimension
at least $h(B)$. The tests and closures take polynomial time in
$n+\ell_r$, since the partial sums have polynomial bit length.

\begin{prop}[Entry and crossing]\label{base:prop:crossing}
For a closed passing $A\subseteq U$ consider the plateau condition
\begin{equation}\label{base:eq:plateau}
 h(L_i)<\delta(A)+r_A/8,\qquad h(B_i)>\delta(A)+r_A/4.
\end{equation}
It implies $B_i>L_i$, $L_i r_A<8$,
$h(L_i)-\delta(A)<1/L_i$ and $\delta(A)<h(B_i)$.
If $\delta(A)<h(L_i)$, every $x\in W$ gives a closed
$A'=C(A\cup\{x\})$ strictly extending $A$ inside $U$ which either
violates or reaches $h(L_i)$.

Given $G$, the table, $A$ and $i$, a polynomial-time procedure
$\mathrm{PX}$ lists at most $3(n+1)n^2$ sets $\mathcal S$ and
a sublist $\mathcal A$ of at most $(n+1)n^2$ closed passing
supersets of $A$ of predimension at least $h(B_i)$.
Under \eqref{base:eq:plateau}, $\mathcal S$ contains a violation or
$\mathcal A$ contains a subset of $U$.
\end{prop}

\begin{proof}
By Proposition~\ref{base:prop:extremal} and Proposition~\ref{base:prop:budget},
$0<r_A/8<h(B_i)-h(L_i)<1/L_i$. This gives all four inequalities.
For the first root, assume $A'$ passes. Size at least $L_i$ suffices.
Otherwise put $X=A'\setminus A$. Then $1\le |X|<L_i$, so $i\ge1$.
Since $\delta_A(X)>0$, we have
$E_A(X)/|X|\le r(L_i-1)<\lambda_i$ by \eqref{base:eq:below}.
Consequently $\delta_A(X)\ge\lambda_i|X|-E_A(X)\ge1/L_i$,
which covers the missing height.

Use the $n+1$ possible starts $A$ and $C(A\cup\{x\})$ for $x\in V$.
From each try all ordered pairs of roots as in Lemma~\ref{base:lem:roots}.
Include every start and both subsequent closures in $\mathcal S$.
Retain in $\mathcal A$ the passing second closures containing $A$
that reach $h(B_i)$. This gives the stated counts and time.
Under \eqref{base:eq:plateau} either $A$ itself or the first-root
assertion supplies a valid start in $U$, unless a violation has
already been listed. Apply Lemma~\ref{base:lem:roots} with
$(P,L,B)=(p_{2i},L_i,B_i)$ using \eqref{base:eq:scales}.
\end{proof}

\subsection{Terminal enumeration}

\begin{prop}[Enumeration of the boundary]\label{base:prop:enumeration}
Let $A'\subseteq U$ be closed and passing with $\delta(A')\ge h(b)$
for some $B_i\le b\le n$. The outgoing boundary $Z$ of $U\setminus A'$
in the allocation network at $p_{2i+1}/B_i$ satisfies
\begin{equation}\label{base:eq:terminal}
 |Z|<3+2\ln(m/b)+\frac{|U\setminus A'|}{M_i}.
\end{equation}
Given $A'$, $i$ and an integer bound $J\ge |Z|$, a search through
at most $(2n^2+1)^J$ arc sets recovers a violation. Each trial
takes polynomial time in $n+\ell_r$.
\end{prop}

\begin{proof}
From \eqref{base:eq:remaining}, $h(b)\le\delta(A')<d_0<h(m)$,
so $b<m$. The comparison slope exceeds $\gamma$, and
Lemma~\ref{base:lem:allocation} gives the allocation. The two parts of
the cut in \eqref{base:eq:boundary} have the exact sum
\[
 |Z|=B_i(d_0-\delta(A'))+\frac{|U\setminus A'|}{M_i}.
\]
The first term is less than $B_i(h(m)-h(b))$, giving
\eqref{base:eq:terminal} by \eqref{base:eq:height}.

For each candidate compute the capacities and allocation, skipping
negative capacities or a flow failing to saturate the source arcs.
Neither failure occurs for the stated $A'$. The network has at most
$p_{2i+1}n\le2n^2$ arcs by Proposition~\ref{base:prop:table}.
Enumerate all subsets $S$ of at most $J$ arcs, compute $T_S$ by
reverse reachability from $t$, and test $A'\cup T_S$ for violation.
There are at most $(2n^2+1)^J$ choices, by encoding a subset in
increasing order with padding. The choice $S=Z$ recovers $U$ by
\eqref{base:eq:boundary}. Only checked violations are output.
\end{proof}

\begin{cor}[A closed set of linear size]\label{base:cor:linear}
For rational $0<c\le1$ put
$K_c=3+\lceil1/c\rceil+2\lceil\log(1/c)\rceil$.
Given $G$, the record table, $A$ and $c$, a deterministic search
lists checked violations in time
\[
 (n^2+1)(2n^2+1)^{K_c}
 \operatorname{poly}(n+\ell_r+\operatorname{bits}(c)).
\]
Its output is nonempty whenever $A\subseteq U$ is closed and
passing with $|A|\ge cm$.
\end{cor}

\begin{proof}
Test $A$ and stop if it violates, is empty or is not closed.
For $a=|A|\ge d-1$ stop, since \eqref{base:eq:remaining} excludes this
case under the hypotheses. Otherwise choose $L_i\le a<L_{i+1}$.
If $a\ge B_i$ use $A$ itself. If $a<B_i$, try the two roots of
Lemma~\ref{base:lem:roots} starting at $A$, which reaches $h(L_i)$.
Output any violations found and keep passing second closures
reaching $h(B_i)$.

Unless a violation has been found, some retained $A'\subseteq U$
has $\delta(A')\ge h(b)$ for $b=\max\{a,B_i\}$. Since
$b\ge cm$ and $M_i\ge L_{i+1}>a\ge cm$, the right side of
\eqref{base:eq:terminal} is at most $3+2\ln(1/c)+1/c\le K_c$.
Run Proposition~\ref{base:prop:enumeration} on all retained candidates.
There are at most $n^2$ of them and at most $2n^2$ root closures,
giving the bound.
\end{proof}

\begin{thm}[Terminal search at a plateau]\label{base:thm:terminal}
For every integer $\mu\ge1$ put
$K_\mu=\mu+3+2\lceil\log\mu\rceil$.
There is a deterministic procedure $\mathrm{TE}_\mu$ which,
given $G$, the reduced record table, $A\subseteq V$ and
$0\le i\le\rho$, outputs a list of checked violations in time
\[
 (n+1)^3(2n^2+1)^{K_\mu}\operatorname{poly}(n+\ell_r).
\]
If $U$ is an extremal violation, $A\subseteq U$ is closed and
passing, \eqref{base:eq:plateau} holds and $m<\mu B_i$, the output
is nonempty.
\end{thm}

\begin{proof}
Run $\mathrm{PX}$ and output every violating member of $\mathcal S$.
Apply Proposition~\ref{base:prop:enumeration} with $J=K_\mu$ to each
member of $\mathcal A$. If the root tests have found no violation,
Proposition~\ref{base:prop:crossing} supplies $A'\in\mathcal A$ inside
$U$. For this candidate take $b=B_i$ in \eqref{base:eq:terminal}.
Since $M_i\ge L_{i+1}>B_i$, including on the truncated interval,
\[
 |Z|<3+2\ln(m/B_i)+\frac{|U\setminus A'|}{M_i}
      <3+2\ln\mu+\mu\le K_\mu .
\]
Thus the enumeration tests $U$. The root lists have at most
$3(n+1)n^2$ entries to test and at most $(n+1)n^2$ networks to
search. Each network contributes at most $(2n^2+1)^{K_\mu}$
trials, each with a polynomial-time verification. This gives the
claimed time and bounds the output by
$3(n+1)n^2+(n+1)n^2(2n^2+1)^{K_\mu}$ sets.
\end{proof}

\section{Combining the local searches}\label{composition:sec:combining}\label{sec:tech-composition}

The search guesses the size and predimension of an extremal violation.
The choice of a local search will depend on the greatest height reached
by the current closed set, with an allowance proportional to the
remaining predimension.

\subsection{Heights and guides}

\begin{notation}\label{composition:notation:heights}
Let $G$ be a simple graph on $V$, with $n=|V|\ge2$, and let
$\mathbf r=(r(1),\ldots,r(n))$ be the reduced record table of an
irrational $\gamma\in(1,2)$. Thus $r(j)$ is the largest rational below
$\gamma$ of denominator at most $j$ and $S(s)=\sum_{j=1}^s r(j)$.
Write $\beta=r(n)=p^*/d$ in lowest terms, $\delta(X)=\beta|X|-e(X)$
and $h(s)=\beta s-S(s)$. A nonempty set violates the age inequality
precisely when $\delta(X)<h(|X|)$. All other sets pass.
Logarithms are binary unless marked otherwise. Put $t=1+\log n$.
\end{notation}

We use the final-slope record estimates of Section~\ref{sec:tech-base} and the computation of the
record scales. The function $h$ is nondecreasing and constant from
$d-1$ to $n$. For $d\ge2$ the table determines in polynomial bit time
the nondecreasing list
$\ell_0,\ldots,\ell_{2\rho+2}$, where
$L_i=\ell_{2i}=q_{2i}$ and $B_i=\ell_{2i+1}=q_{2i+1}$ for
$0\le i\le\rho$, and $L_{\rho+1}=d$. Here $p_j/q_j$ are the
convergents up to position $2\rho+1$, also computable from the table.
We have $L_0=1$, $\ell_{k+2}\ge2\ell_k$, $\rho<\log n$ and
\begin{equation}\label{composition:eq:record-sum}
 \sum_{k=0}^{2\rho+2}\ell_k\bigl(h(n)-h(\ell_k)\bigr)
 \le 8(\rho+1)+8\ln n.
\end{equation}
The upper denominators satisfy
$L_{i+1}\le M_i=(p_{2i+1}-B_i\beta)^{-1}\le2L_{i+1}$,
with $M_\rho=d$. We call $L_0,\ldots,L_{\rho+1}$ the listed lowers.

We use the closure and half-loss results of Section~\ref{sec:tech-base} for extremal violations.
The largest minimizer $C(R)$ of $\delta$ over supersets of $R$ exists,
is closed and is computable in polynomial bit time. A set $A$ is
closed precisely when every proper superset has strictly greater
predimension. If $U$ minimizes $\delta$ among violations and has
greatest size subject to this, then $C(R)\subseteq U$ for $R\subseteq U$.
Every proper subset of $U$ of smaller predimension has size at most
$|U|/2-1$.

\begin{defn}[Search states]\label{composition:defn:states}
A guide is a map $P\colon V\to(16n)^{-1}\mathbb Z$ with
$P(x)\ge1/(16n)$ and $\sum_xP(x)=1$. Write $\mathcal P_n$ for the
set of guides. For guesses $1\le m\le n$ integral and $d_0$ rational,
a state $(A,P)$ is correct for $U$ if $U$ is an extremal violation,
$m=|U|$, $d_0=\delta(U)$, $A\subseteq U$ is nonempty, closed and
passing, and $P\in\mathcal P_n$. Put
\[
 r_A=d_0-\delta(A),\qquad
 p(A)=\delta(A)+r_A/16,\qquad
 \Phi_U(P)=\frac1m\sum_{x\in U}\log\frac1{P(x)}.
\]
At a correct state $W=U\setminus A$ is nonempty and $r_A>0$ by
closure. Locally write $r=r_A$, $u=\delta(A)+r/8$ and
$q=\delta(A)+r/4$. The plateau condition at $i$ is
$h(L_i)<u$ and $h(B_i)>q$.
\end{defn}

For $0\le i\le\rho$ put $K=B_i r$ locally and write
\[
 \begin{aligned}
 D_i&=B_i\max\{0,d_0-h(B_i)\},&
 \lambda_i^+&=\left\lceil\log\frac{L_{i+1}}{B_i}\right\rceil,\\
 I_i&=2+\left\lceil\log\frac{B_i}{L_i}\right\rceil
       +\lambda_i^+
       +\left\lceil\log\frac{L_i}{L_{i-1}}\right\rceil .
 \end{aligned}
\]
The last summand is omitted for $i=0$.

We use the plateau crossing and small-set terminal enumeration results of Section~\ref{sec:tech-base}.
On input $G,\mathbf r,A,i$, the polynomial-time crossing procedure
$\mathrm{PX}$ lists at most $3(n+1)n^2$ sets in $\mathcal S$ and
distinguishes a sublist $\mathcal A$ of at most $(n+1)n^2$ closed
passing supersets of $A$ of predimension at least $h(B_i)$. At a
correct state satisfying the plateau condition, $\mathcal S$ contains
a violation or some member of $\mathcal A$ lies in $U$. For each
integer $\mu\ge1$, the procedure $\mathrm{TE}_\mu$ on the same input
lists only checked violations. Its list is nonempty under the same
condition if $m<\mu B_i$. Its time is at most
$(n+1)^3(2n^2+1)^{K_\mu}\operatorname{poly}(n+\ell)$, where
$K_\mu=\mu+3+2\lceil\log\mu\rceil$ and $\ell$ is the bit length
of the table.

\subsection{The three local hypotheses}

The local procedures receive neither $U$ nor a test for correctness
of a state. Even on a correct input, the successful procedure may
depend on $U$.

\begin{defn}[Weak local searches]\label{composition:defn:weak}
For each of $\mathrm{HARM}$, $\mathrm{PRE}$ and $\mathrm{EXP}$ fix
integers $a\ge1$, $L_*\ge2$, $\mu_*\ge1$ and a real $c'>0$,
which may depend on the call. Use a common rational $C_0>0$ for
$\mathrm{HARM}$ and $\mathrm{EXP}$.

Each hypothesis asks for a fixed nonempty finite family of deterministic
multitape machines. Their input is
$x=(G,\mathbf r,m,d_0,A,P,i,b)$, of bit length $\ell_x$, where
$A\subseteq V$, $P\in\mathcal P_n$, $0\le i\le\rho$ and the cap
$b\ge1$ is integral. A halting machine lists sets of vertex names
for testing and triples $(Y,P',j)$ consisting of a set of names,
a rational vector indexed by $V$ and an integer price.
Call a triple an offer if $Y\subseteq V$, $P'\in\mathcal P_n$ and
$j\ge1$. An offer is a child if $j\le b$. An offer is admissible
for $U$ if $P'=P$ and $Y$ is closed and passing with
$A\subseteq Y\subseteq U$.

For every instance with $d\ge2$, every correct state, every applicable
index and every integer $b\ge at$, some member of the family must halt
within
\[
 T_a(x)=2^{ab}(n+\ell_x+2)^a
\]
bit operations, have at most $2^{aj}$ children of each price $j$,
and give one of the following outcomes or an additional outcome
specified for the call.
\begin{enumerate}
\item A tested set or the set of an offer violates.
\item A guide change $(A,P',j)$ is offered with
$\Phi_U(P')\le\Phi_U(P)-j/a$.
\item An admissible child $(Y,P,j)$ gives a jump. For some
$X\in\{L_i,B_i\}$ we have $X2^{j/c'}\ge L_{i+1}$ and $h(T)\le p(Y)$,
where $T$ is the largest listed lower at most $X2^{j/c'}$.
\end{enumerate}
All additional outcomes below are admissible offers $(Y,P,j)$.
The size conditions $L_i\ge L_*$ and $m\ge\mu_*B_i$ apply to every
plateau call, including the early harmonic call.
\begin{enumerate}
\item $\mathrm{HARM}$ applies normally when $h(B_i)\le q$ and
$h(L_{i+1})\ge u$, with no size conditions. It applies early on a
plateau when $h(L_i)\le\delta(A)$ and $K\le C_0(1+D_i)$.
Its additional outcomes are a rank decrease
\[
 r_Y\le(1-1/a)r,\qquad j\le a(1+K),
\]
or a volume increase or height crossing
\[
 |Y|\ge |A|+L_{i+1}/a\quad\text{or}\quad h(L_{i+1})<p(Y),
 \qquad j\le a(1+K+\lambda_i^+).
\]
\item $\mathrm{PRE}$ applies on a plateau when $\delta(A)<h(L_i)$.
Its additional outcome has $\delta(Y)\ge h(L_i)$ and
$j\le a(I_i+D_i)$.
\item $\mathrm{EXP}$ applies on a plateau when $h(L_i)\le\delta(A)$
and $K>C_0(1+D_i)$. Its additional outcome has
$\delta(Y)\ge h(B_i)$ or $B_i r_Y\le C_0(1+D_i)$, with
$j\le a(I_i+D_i)$.
\end{enumerate}
There is no requirement on other inputs or on the other members of
the family. In particular, they need not halt.
\end{defn}

\subsection{Conditional recognition}

\begin{thm}[Recognition from the record table]\label{composition:thm:conditional-recognition}
Assume the final-slope record, closure, crossing and terminal enumeration
results stated above. Assume the three weak local hypotheses of
Definition~\ref{composition:defn:weak} for some fixed parameters and families.
There are a constant $c^*$ and a single deterministic algorithm with
the following properties.
\begin{enumerate}
\item On a finite simple graph $G$ with $n\ge1$ vertices and a list
$\varrho$ of $n$ reduced fractions of total bit length $\ell$, it
halts within $(n+\ell+2)^{c^*}$ bit operations.
\item It returns either a nonempty $X\subseteq V$ with
$e(X)>\sum_{j=1}^{|X|}\varrho(j)$ or the answer ``none''.
\item For every irrational $\gamma\in(1,2)$, on its record table it
returns such a set if and only if $G\notin\mathcal C_\gamma$,
where $\mathcal C_\gamma$ is the class defined by the age inequalities.
\end{enumerate}
The constant depends only on the local parameters and machines.
\end{thm}

\begin{proof}
We first describe the choices along a successful branch. We bound
the price of every prefix of such a branch before imposing a common
clock on the search.

\paragraph{The table and the guesses.}
For $n=1$ return ``none''. Otherwise put $s=\varrho(n)$ and reject
the table with answer ``none'' unless $1\le s<2$ and
\[
 \varrho(j)=\max_{1\le y\le j}\frac{\lfloor sy\rfloor}{y}
 \qquad(1\le j\le n).
\]
On a true table every fraction below $\gamma$ of denominator at most
$n$ is at most $s$, so the test passes. Conversely, choose an irrational
strictly between $s$ and the minimum of $2$ and the numbers
$(\lfloor sy\rfloor+1)/y$ for $1\le y\le n$. Its record table is the
one just tested. Thus we may use $\mathbf r=\varrho$ without computing
an irrational parameter.

If $\delta(C(\varnothing))<0$, return $C(\varnothing)$. Otherwise
the minimum predimension is nonnegative. For $d=1$ the table is
constant with value $1$, so $h=0$ and we return ``none''.
For $d\ge2$ compute the record scales and try all $1\le m\le n$
and all $d_0<h(m)$ in
\[
 \Delta=\left\{\frac{p^*k-de}{d}\ \middle|\ 
  0\le k\le n,\ 0\le e\le\binom n2,\quad k,e\in\mathbb Z\right\}.
\]
Try $C(\varnothing)$ and all $C(\{x\})$, $x\in V$, as roots.
Test each root for violation and start a branch at every nonempty
passing root $A$ with $\delta(A)<d_0$, using the uniform guide
$P_u(x)=1/n$.

If a violation exists, fix an extremal one $U$. The guesses
$m=|U|$ and $d_0=\delta(U)$ occur. The closure of the empty set
lies in $U$ and, if empty, can be replaced by $C(\{x\})$ for any
$x\in U$. Thus we find a violation at a root or have a correct
initial state.

\paragraph{Choice of the call.}
Take $L_{\min}$ and $\mu_T$ to be the respective maxima of the three
size thresholds. Increasing either threshold restricts the plateau
inputs and leaves normal inputs unchanged. The early inequality uses
an upper bound on $K$, whereas the expensive call uses a strict lower
bound. We retain their common $C_0$. Decreasing the early threshold
would restrict its inputs, while increasing the expensive threshold
would both restrict its inputs and relax its conclusion.

At a state take the largest position $k$ with $h(\ell_k)\le q$.
Discard the branch if there is no such position or if it is terminal.
At a correct state
\[
 h(1)\le h(|A|)\le\delta(A)<p(A)<u<q<d_0<h(m)\le h(d).
\]
Thus $k$ exists and is nonterminal. If $k=2i+1$, call
$\mathrm{HARM}$ normally at $i$, since $h(L_{i+1})>q$.
If $k=2i$ and $h(L_i)\ge u$, call $\mathrm{HARM}$ normally at
$i-1$, since $h(B_{i-1})\le h(L_i)\le q$. Discard the branch
if this would require $i=0$, which the inequality $h(1)<u$ excludes.

In the remaining case $k=2i$ and $h(L_i)<u$. Maximality gives
$h(B_i)>q$, precisely the other plateau inequality. For
$L_i<L_{\min}$ use $\mathrm{PX}$, test $\mathcal S$ and take
the members of $\mathcal A$ with unchanged guide at price
$j_{\rm poly}=\lceil3\log(n+1)\rceil$. Otherwise, if $m<\mu_T B_i$,
use $\mathrm{TE}_{\mu_T}$ and test its output, with no children.
For the remaining plateaux use $\mathrm{PRE}$ if $\delta(A)<h(L_i)$.
Once $\delta(A)\ge h(L_i)$, use $\mathrm{HARM}$ early if
$K\le C_0(1+D_i)$ and $\mathrm{EXP}$ otherwise.

Every call at index $i$ therefore satisfies
\begin{equation}\label{composition:eq:height-exclusion}
 h(L_{i+1})>p(A),\qquad |A|<L_{i+1}.
\end{equation}
For a normal call the first inequality follows from
$h(L_{i+1})\ge u$, and for a plateau call from $h(B_i)>q$.
The second follows from passing and monotonicity of $h$.

\paragraph{Prices and the common constants.}
Write $a_H,a_P,a_E$ for the three time exponents. Take an integer
$c$ at least
$\max\{\lceil(21+15C_0)a_H\rceil,19a_P,19a_E\}$, to be enlarged
for the simulation cost below. Put
$\eta=\min\{1/c'_H,1/c'_P,1/c'_E\}$ and $c_J=1/\eta$.
We keep the original exponent in each jump test. Replacing it by a
common exponent could change the last lower reached.

Since $d_0<h(m)\le h(n)$, \eqref{composition:eq:record-sum} gives
$\sum_i D_i\le8(\rho+1)+8\ln n<14t$.
The ceilings in $I_i$ cost less than three in addition to the
logarithms. The first two logarithms combine to
$\log(L_{i+1}/L_i)$, and the third telescopes separately. Hence
\begin{equation}\label{composition:eq:block-sums}
 \sum_i I_i\le5(\rho+1)+\log d+\log L_\rho\le7t,\qquad
 \sum_i\lambda_i^+\le\rho+1+\log d\le2t .
\end{equation}
Individually $2\le I_i<5t$ and $0\le\lambda_i^+<t$.
For a normal call $d_0-h(B_i)\ge3r/4$, so
$K\le4D_i/3<19t$. For an early call $K<15C_0t$.
Also $0\le\Phi_U(P)\le4+\log n\le4t$ for every guide.

Consequently, at cap $b\ge ct$ every successful guide offer costs
at most $4at$, both special plateau offers cost less than $19at$,
and the rank and volume offers cost less than $(21+15C_0)at$.
They are all children. A jump already requires a child.
A violation among the offers can be tested regardless of price.
For the other outcomes we may weaken $a$ to $c$ in the price bounds,
the guide decrease, the rank factor and the volume increment.
This also explains why guarantees with these bounds on every input
and with children alone suffice as weak hypotheses, using a singleton
family.

\paragraph{Accounting along a branch.}
Follow any sequence of successful outcomes from a correct root,
choosing one type for each child and stopping at a violation.
For $\mathrm{PX}$ choose a member of $\mathcal A$ inside $U$ if no
violation occurs. Every chosen child is correct. Its set contains
$A$, and closure makes $\delta(A)$ nondecreasing along the branch.
Thus $r$ is nonincreasing, while $p(A),u,q$ and the greatest affordable
position are nondecreasing. In particular, once $p(A)$ reaches
$h(L_{i+1})$, \eqref{composition:eq:height-exclusion} excludes index $i$.
Reaching $\delta(A)\ge h(B_i)$ excludes all plateau calls there.

Only guide changes alter $\Phi_U$. Their total price is at most
$c\Phi_U(P_u)=c\log n$, since their decreases accumulate and the
final value is nonnegative.

For a jump at $i$ write $T=L_v$ for its last lower. Then $v\ge i+1$
and $h(L_v)\le p(Y)<d_0<h(d)$. Hence $v\le\rho$ and the next lower
exists even for the last jump of the branch. Maximality gives
\[
 \eta j\le j/c'<\log L_{v+1}-\log X .
\]
Charge the interval $[\log X,\log L_{v+1}]$. At any later jump at
$i'$ the starting set $A'$ satisfies
$h(L_{i'+1})>p(A')\ge p(Y)\ge h(L_v)$.
Thus $i'\ge v$, its starting scale is at least $L_v$ and its last
lower has index at least $v+1$. The third of any three successive
jumps therefore starts at or beyond the right endpoint of the first
interval. The intervals have interior multiplicity at most two in
$[0,\log n]$, so the jump prices sum to at most $2c_J\log n$.

A crossing by $\mathrm{PX}$ reaches $\delta\ge h(B_i)$ and occurs
at most once at each eligible index. Since $L_i\ge2^i$, there are
at most $\lceil\log L_{\min}\rceil$ such indices, each costing at
most $4t$. A special $\mathrm{PRE}$ outcome reaches $h(L_i)$ in
predimension and excludes another such call at $i$. A special
$\mathrm{EXP}$ outcome either reaches $h(B_i)$ or makes
$B_i r\le C_0(1+D_i)$ permanent, since $D_i$ is fixed.
Thus the two special outcomes together cost at most
$2c\sum_i(I_i+D_i)\le42ct$.

It remains to charge rank and volume outcomes. At every harmonic
call at $i$ we have $K\le K_i=(C_0+2)(1+D_i)$ by the normal and early
bounds. At successive rank decreases at this index the starting
values of $K$ decrease by a factor at most $1-1/c$, including any
intervening steps. Their sum is at most $cK_i$.

For $K<1/2$ the additive part of the rank price requires a separate
bound. Put $X=Y\setminus A$ and $E=e(Y)-e(A)$. A rank decrease is
strict, so $X\ne\varnothing$ and
$0<\delta(Y)-\delta(A)\le r<1/(2B_i)$. The upper denominator gives
\[
 B_i\bigl(\delta(Y)-\delta(A)\bigr)+\frac{|X|}{M_i}
   =p_{2i+1}|X|-B_iE\in\mathbb Z_{>0}.
\]
It follows that $|X|>M_i/2\ge L_{i+1}/2$. Two such increases already
exclude a third by \eqref{composition:eq:height-exclusion}. For $K\ge1/2$ we
have $1+K\le3K$, so the entire rank price at $i$ is at most
$3c^2K_i+3c$.

A volume outcome with $p(Y)>h(L_{i+1})$ excludes the index thereafter.
There are at most $c$ outcomes increasing the size by at least
$L_{i+1}/c$, since even the last starts with $|A|<L_{i+1}$.
Including a possible final height crossing, the volume price is at
most $c(c+1)(1+K_i+\lambda_i^+)$. Together the two types cost at
most $5c^2(1+K_i+\lambda_i^+)$ at $i$. Summing by
\eqref{composition:eq:block-sums} and $\sum_i D_i<14t$ bounds their total by
$90c^2(C_0+2)t$.

These estimates hold for every finite prefix. In particular, its
total price is at most $C_{\rm acc}t$, where we take
\begin{equation}\label{composition:eq:budget}
 \begin{aligned}
 C_{\rm acc}&=100c^2\lceil C_0+2\rceil+49c
       +2\lceil c_J\rceil+4\lceil\log L_{\min}\rceil,\\
 N&=(C_{\rm acc}+c)(1+\lceil\log n\rceil).
 \end{aligned}
\end{equation}

\paragraph{The bounded search.}
At accumulated price $s'$ use cap $b=N-s'$ and stop the branch if
$b<1$. For the chosen local call run each of its machines for at
most $T_a(x)$ steps. Ignore runs that time out. From every completed
run test all listed sets contained in $V$ and every set $Y\subseteq V$
appearing in a triple, even if the triple fails the child conditions.
For each machine separately retain in output order the first $2^{aj}$
children of each price $j$. Thus a machine satisfying both weak
bounds loses none of its children or candidate violations.

This truncation has a uniform bit cost. Write $T=T_a(x)$.
Computing the fixed power in $T$ and appending $ab$ binary zeros
costs $O(T^2)$ operations. Carrying the machine tapes and decrementing
a binary clock after each transition costs $O_F(T(1+\log T))$ for
machine $F$. Its completed output has length at most $T$.
For each item compare the names with $V$, check the price range,
and test whether the $16nP'(v)$ are positive integers summing to
$16n$. Binary arithmetic on $O(T)$ bits costs $O(T^2)$ per operation
by multiplication and division with remainder. Scanning the names,
checking the vector and looking up the price in a table of at most
$T$ counters together cost $O(T^3)$ per item. The price cutoff can
be checked by comparing the bit length of the count with $aj$,
treating zero separately.

For a family of $k$ machines the cost is therefore at most
$k\kappa T^4$ for a fixed $\kappa\ge1$, and the count at price $j$
is at most $k2^{aj}$. Choose $c$ once for all three families also
at least $4a+\lceil\log(k\kappa)\rceil$ for each. Since $b,j\ge1$,
these bounds are at most $2^{cb}(n+\ell_x+2)^c$ and $2^{cj}$,
respectively. All estimates leading to \eqref{composition:eq:budget} hold for
this choice. Only fixed integer bounds on the real constants are
needed by the algorithm.

Explore all retained children of price at most $b$, including those
of $\mathrm{PX}$, subject to the computable conditions
$A\subseteq Y$, $Y\ne\varnothing$, $C(Y)=Y$, passing,
$\delta(Y)<d_0$ and $P'\in\mathcal P_n$. Return any checked violation
immediately. If the search is exhausted, return ``none''.

At every prefix of a successful branch,
$b\ge N-C_{\rm acc}t\ge ct$. Thus some machine has the promised
outcome whenever a local call is made. Every successful child
survives truncation and the filters, since a closed passing subset
of $U$ is proper and has predimension below $d_0$. The crossing
guarantee gives the same alternative for a small lower, and terminal
enumeration gives a violation for a small $m$. If no violation were
found, the correct root could therefore be extended indefinitely
through successful children. This contradicts the prefix bound,
since every price is a positive integer.

\paragraph{Bit time on all inputs.}
At price $j$ there are at most $2^{cj}$ children even on a wrong
guess. For $\mathrm{PX}$ this follows from
$(n+1)n^2\le2^{j_{\rm poly}}$, and terminal enumeration has no
children. Give an edge of price $j$ weight $2^{-(c+1)j}$.
At remaining budget $b$ the sum of outgoing weights is at most
$\sum_{j=1}^b2^{-j}=1-2^{-b}$. Consequently a subtree has at most
$2^{(c+1)b}$ nodes, by induction from $b=0$. The unused weight
$2^{-b}$ covers the root of the subtree, whose normalized cost is
$2^{-(c+1)b}$.

The table test uses integer division and rational comparison.
Partial sums have polynomial bit length, since a common denominator
can be taken to be the product of the input denominators.
The guesses lie in $\Delta$, and guides can be stored by their
integer numerators over $16n$. Thus $\ell_x$ is polynomial in
$n+\ell$ on every branch. The logarithmic ceilings of rational
ratios are computed by comparisons with powers of two. Testing
each listed set and filtering each child costs polynomial time
after the bounded simulation and normalization of the guides.

There are at most $n(n+1)^2(n^2+1)$ choices of guesses and root.
Including the terminal searches, the total bit cost is bounded by
\[
 \operatorname{poly}(n+\ell)\,
 2^{(2c+1)N}(2n^2+1)^{K_{\mu_T}} .
\]
By \eqref{composition:eq:budget} the exponential factor is at most
$(4n)^{(2c+1)(C_{\rm acc}+c)}$. This gives the asserted uniform
polynomial bound. Every returned set is checked against the input
table, and a one-vertex graph passes every true table. Together with
the successful-branch argument this proves all three assertions.
\end{proof}

\section{Selection and recovery on weighted rows}\label{rank:sec:weighted-rows}\label{sec:tech-rank}

\subsection{The cost of changing a guide}

\begin{notation}\label{rank:notation:guides}
All sets are finite and logarithms are binary unless marked otherwise.
A guide on a set $\Omega$ of $n\ge1$ sources is a positive rational
probability $P$. We call it a grid guide if its values are multiples
of $1/(16n)$. Write $J_0$ for the uniform guide and fix $x_0\in\Omega$.
For a hidden set $U\subseteq\Omega$ of size $m\ge1$ put
\[
 \Phi_U(P)=\frac1m\sum_{x\in U}\log\frac1{P(x)}.
\]
The algorithms use only the explicit data, never the hidden sets or
witnesses. Time means deterministic bit complexity, and $N_{\rm in}$
denotes the input length. We normalize integer weights by their sum.
Conversely, clearing denominators gives integer weights for any
explicit rational law.
\end{notation}

\begin{defn}[Guide update]\label{rank:defn:update}
For a rational probability $Q$ put $R=(P+J_0+Q)/3$. Round each
coordinate of $R$ down to the grid and add the entire deficit to
$x_0$. Denote the result by $\mathcal M_P(Q)$. For a rational
$q\colon\Omega\to[0,1]$ with $Z=\sum_xP(x)q(x)>0$ write
$\dxRankUpd(P,q)=\mathcal M_P(Pq/Z)$, where the product is coordinatewise.
\end{defn}

Since $R(x)\ge1/(3n)$, rounding loses less than
$1/(16n)\le3R(x)/16$. The deficit is a nonnegative integral number
of grid units. Thus $P^+=\mathcal M_P(Q)$ is a grid guide and
$P^+\ge13R/16\ge R/2\ge\max(P,Q)/6$ coordinatewise. In particular
$\dxRankUpd(P,q)(x)\ge P(x)q(x)/(6Z)$. All updates have the same cost.
If $P^+(x)\ge2^{t_x}P(x)$ on $Y\subseteq U$, then
\begin{equation}\label{rank:eq:cost}
 \Phi_U(P)-\Phi_U(P^+)
 =\frac1m\sum_{x\in U}\log\frac{P^+(x)}{P(x)}
 \ge\frac1m\sum_{x\in Y}t_x
       -\left(1-\frac{|Y|}{m}\right)\log6 .
\end{equation}
These differences telescope for fixed $U$. The initial loss at $J_0$
is $\log n$, and every grid guide has loss between $0$ and
$\log(16n)$. The update uses rational sums, products and integer
division, in polynomial time in the explicit data.

\subsection{Fractional covers}

\begin{defn}\label{rank:defn:cover}
Let $E_1,\ldots,E_M$ be sets of size at most $K$, with $M\ge1$
and $K\ge0$ integers. Repetitions are allowed. For $0<\eta\le1$,
a set $S$ is \emph{$\eta$-covered} if a probability vector $\lambda$
on the indices satisfies $\sum_{j:s\in E_j}\lambda_j\ge\eta$ for
every $s\in S$. Write $\mathcal C_\eta$ for these sets and
$\mathcal C_\eta^{\le K}$ for those of size at most $K$.
\end{defn}

\begin{lem}[Counting and enumerating covered sets]\label{rank:lem:cover}
The family $\mathcal C_\eta$ contains $\varnothing$, is closed under
subsets and consists of subsets of $\bigcup_j E_j$ of size at most
$K/\eta$. For every nonempty $\mathcal D\subseteq\mathcal C_\eta$,
\[
 \log|\mathcal D|\le\frac{\log M+K}{\eta}
      +\frac{\log e}{|\mathcal D|}\sum_{S\in\mathcal D}|S|.
\]
Consequently
\[
 |\mathcal C_\eta^{\le K}|\le e^K2^{K/\eta}M^{1/\eta},
 \qquad |\mathcal C_\eta|\le(2e)^{K/\eta}M^{1/\eta}.
\]
Both bounds are at most $2^{3K/\eta}M^{1/\eta}$. For rational
$\eta$, either family $\mathcal C$ can be enumerated without
repetitions in time $(|\mathcal C|+1)\dxRankpoly(N_{\rm in})$, with $K$
and the numerator and denominator of $\eta$ in binary.
\end{lem}

\begin{proof}
Any witness works for all subsets, and any probability vector works
for $\varnothing$. A random index $J$ drawn from a witness for $S$
gives $\eta|S|\le\dxRankE|S\cap E_J|\le K$. Elements outside the union
have inclusion probability zero.

Choose $X$ uniformly in $\mathcal D$ and, conditionally on $X$, draw
$J$ from a fixed witness for $X$. Put $Y=X\cap E_J$. We use the
entropy chain rule and support bound
\cite[Theorems~2.2.1 and~2.6.4]{CT06}. Since $Y$ has at most
$M2^K$ values,
\[
 \log|\mathcal D|=H(X)\le H(X,Y)=H(Y)+H(X\mid Y)
 \le\log M+K+H(X\mid Y).
\]
Order the union and read $X,Y$ as bit vectors. Given the preceding
bits of $X$, let $p_i$ be the conditional probability of a one at
$i$, taking $p_i=1/2$ on null histories. Write $L_i$ for minus the
logarithm of the conditional probability of the bit actually read.
These probabilities are positive on the support of $X$. Their
product is the probability of $X$, so $H(X)=A+B$, where $A,B$ are
the expected sums of $L_i$ over ones and zeros respectively.
Conditionally on a history the zero contribution is
$-(1-p_i)\log(1-p_i)\le p_i\log e$, by
$\ln(1+p/(1-p))\le p/(1-p)$ and continuity at $1$. Thus
$B\le(\log e)\dxRankE|X|$.

For fixed $y$ define a law $Q_y$ by forcing a one wherever $y_i=1$
and using the original conditional probabilities elsewhere. At each
history the two transition probabilities sum to one, so summing
backwards gives a probability law. On the joint support $y\subseteq x$
and $-\log Q_y(x)=\sum_{i:y_i=0}L_i(x)$. For the conditional law
$P_y$ of $X$ given $Y=y$, the inequality $\ln t\le t-1$ gives
$\sum_{P_y(x)>0}P_y(x)\ln(Q_y(x)/P_y(x))
 \le\sum_{P_y(x)>0}(Q_y(x)-P_y(x))\le0$.
Hence $H(X\mid Y)\le\dxRankE\sum_{i:Y_i=0}L_i$. Given $X$, each one is
omitted with probability at most $1-\eta$, and every zero is
omitted. We obtain $H(X\mid Y)\le(1-\eta)A+B$, whence
$\eta H(X)\le\log M+K+\eta B$. Using the two size cutoffs for the
mean and $2e<8$ gives the asserted counts.

For $\eta=a/b$ test membership of $T$ by the linear inequalities
$\lambda_j\ge0$, $\sum_j\lambda_j=1$ and
$b\sum_{j:s\in E_j}\lambda_j\ge a$ for $s\in T$.
We use polynomial-time feasibility of rational linear systems
\cite{Kha79}, \cite[\S~2.1, p.~15, and Theorem~13.4, p.~170]{Sch86}.
Clearing positive denominators separately in each row and replacing
each equality by two inequalities gives the integer-coefficient
formulation of \cite[p.~1093, equations~(1)--(2)]{Kha79} with
polynomial growth in binary input length. There are $M$ variables
and at most $M+2+|T|$ inequalities, with coefficients of input bit
length. Order the distinct binary names in the union. Starting at
$\varnothing$, output each visited set and try adjoining each name
larger than its last one, descending precisely when the size cutoff,
if imposed, and the feasibility test pass. Deleting the largest
name gives the unique parent of every nonempty member, which belongs
to the family by heredity. Thus every member is visited once.
There are at most $N_{\rm in}$ trials per visit, each of polynomial
cost, including comparison of names and writing the system. This
proves the time bound, also with either displayed count substituted
for the output size.
\end{proof}

\subsection{Dictionary coverage}

Let $P$ be a grid guide. Each $x$ supplies a family $\mathcal F_x$
of at most $N_F$ subsets of a binary-encoded alphabet $\Sigma$,
each of size at most $q$, where $N_F,q\ge1$ are integers. Empty
families are allowed.

\begin{defn}\label{rank:defn:dictionary}
The dictionary $\mathcal S$ consists of all subsets of members of
the families. Put
\[
 I_S=\{x\mid S\subseteq J\text{ for some }J\in\mathcal F_x\},
 \qquad w(S)=P(I_S),\qquad
 \mathcal S_j=\{S\in\mathcal S\mid w(S)\ge2^{-j}\}.
\]
For rational $0<a\le1$ and integer $j\ge0$, let $\dxRankCand_j^a$ consist
of the sets of size at most $q$ which are $(a/4)$-covered by
$\mathcal S_j$. If $\mathcal S_j$ is empty, the list is empty.
For $|\Xi|\le q$ put
\[
 P_\Xi=\dxRankUpd(P,\Xi)=
 \mathcal M_P\left(2^{-|\Xi|}\sum_{S\subseteq\Xi}Q_S\right),
 \qquad
 Q_S=\begin{cases}
 P(\,\cdot\mid I_S),&S\in\mathcal S,\\
 J_0,&S\notin\mathcal S.
 \end{cases}
\]
\end{defn}

\begin{thm}[Dictionary coverage]\label{rank:thm:dictionary}
The dictionary and candidate lists satisfy
\[
 \sum_{S\in\mathcal S}w(S)\le N_F2^q,\qquad
 |\mathcal S_j|\le N_F2^{q+j},\qquad
 |\dxRankCand_j^a|\le e^q2^{4q/a}(N_F2^{q+j})^{4/a}.
\]
The dictionary, incidences, weights and lists at $j$ are computable
in time $(|\dxRankCand_j^a|+1)\dxRankpoly(2^qN_{\rm in})$. Each $P_\Xi$ is
computable in time $\dxRankpoly(2^qN_{\rm in})$ and satisfies
$P_\Xi(x)\ge P(x)/(6\cdot2^{|\Xi|}w(S))$ whenever
$S\in\mathcal S$, $S\subseteq\Xi$ and $x\in I_S$.

Assume that $X\subseteq U$, $|X|\ge m/4$, and that a hidden
$Z\subseteq\Sigma$ of size at most $q$ contains a member
$J_x\in\mathcal F_x$ of size at least $aq$ for every $x\in X$.
Put $\eta=a/2$ and let $\Gamma$ consist of the names in $Z$
occurring in at least $\eta|X|$ of these $J_x$. Write
$S_x=J_x\cap\Gamma$, $h_x=\log(1/w(S_x))$ and
$h=|X|^{-1}\sum_{x\in X}h_x$. Then $S_x\in\mathcal S$ and
$0\le h_x\le j_{\max}=\lceil\log(16n)\rceil$. For
$j_*=\min(\lceil2h/\eta\rceil,j_{\max})$ we have
\[
 aq/2\le|\Gamma|\le q,\qquad \Gamma\in\dxRankCand_{j_*}^a,\qquad
 \Phi_U(P)-\Phi_U(P_\Gamma)\ge\eta(j_*-1)/8-q-\log6 .
\]
\end{thm}

\begin{proof}
Each $x$ belongs to at most $N_F2^q$ incidence sets. Summing this
bound against $P$ gives the mass bound and dividing by $2^{-j}$
bounds $|\mathcal S_j|$. Apply Lemma~\ref{rank:lem:cover} with $K=q$
and threshold $a/4$ whenever the list is nonempty. Enumerate the
subsets of each input member and sort to remove duplicates. Scanning
the families gives the incidences and exact grid weights. Comparisons
may cap $j$ at $j_{\max}$ since every positive weight is at least
$1/(16n)$. The resulting enumeration input has length
$\dxRankpoly(2^qN_{\rm in})$. The same bound suffices to form the average
of the $2^{|\Xi|}$ probability laws in Definition~\ref{rank:defn:dictionary},
using a product of their denominators as a common denominator.
The term $Q_S$ alone gives the stated coordinate bound by
Definition~\ref{rank:defn:update}. All these computations are independent
of $U,X,Z$ and the choices $J_x$.

Since $x\in I_{S_x}$, we have $1\ge w(S_x)\ge P(x)\ge1/(16n)$.
Counting incidences gives
$aq|X|\le\sum_x{}'|J_x|\le(|\Gamma|+\eta q)|X|$,
where the sum is over $X$. This proves the size bounds.
Retain the $x$ with $h_x\le j_*$ in $X'$. If the cap is attained
or $h=0$, all survive. Otherwise
$|X\setminus X'|\le h|X|/j_*\le\eta|X|/2$.
The law of $S_x$ for uniform $x\in X'$ is supported on
$\mathcal S_{j_*}$ and covers every name of $\Gamma$ with probability
at least $(\eta|X|-\eta|X|/2)/|X'|\ge a/4$.

On $X$ the ratio $P_\Gamma(x)/P(x)$ is at least $2^{h_x-q}/6$.
Thus \eqref{rank:eq:cost} gives a gain of at least
$|X|(h-q)/m-\log6\ge h/4-q-\log6$, using $h\ge0$ and
$1/4\le|X|/m\le1$. Finally $j_*-1\le2h/\eta$.
\end{proof}

\subsection{Committees and list stops}

A list is a sequence of distinct names, possibly empty. Write
$p_{\le e}$ for its prefix through an entry $e$ and $\dxRankpos_p(C)$
for the first position occupied by a member of $C$, or $|p|+1$
if there is none. An entry $e$ beats $C$ if it precedes this
position, equivalently if $p_{\le e}\cap C=\varnothing$.

\begin{lem}[Truncating ranked lists]\label{rank:lem:committee}
Given lists on a nonempty alphabet $E$ with nonnegative rational
weights of sum one and an integer $k\ge1$, one can choose
$D\subseteq E$ of size at most $258k$ such that for every $e$
the weight of lists on which $e$ beats $D$ is less than $1/k$.
The computation is polynomial in the number and total length of
the lists, $|E|$ and the input bit length.
\end{lem}

\begin{proof}
Take $D=E$ if $k\ge|E|$ and discard zero weights otherwise.
We adapt the lottery and iterated rounding argument of
\cite[arXiv v3, Theorem~2, Lemma~1 and Algorithm~1]{JMW20}, using
the least median on each list.
On a residual family with normalized weights $u_p$, let $b_e(C)$
be the weight on which $e$ beats $C$.

For a rational law $\nu$ on $E$ and an integer $l\ge1$, draw
$l+1$ independent names with law $\nu$. The first draw beats the
set of the other $l$ on a given list only when it is the unique
earliest entry among the draws. These events for the different
draws are disjoint and equiprobable. Thus the expected
$\sum_e\nu(e)b_e(C)$ for the last $l$ draws is at most $1/(l+1)$.
After fixing $i$ of them with set $A$, the conditional expectation is
\[
 \sum_p u_p\sum_{\substack{e\in p\\p_{\le e}\cap A=\varnothing}}
       \nu(e)(1-\nu(p_{\le e}))^{l-i}.
\]
The remaining draws must all avoid the indicated prefix. Averaging
over the next draw gives the current value, so minimizing over the
next name successively gives a set of size at most $l$ with the
same bound.

Start with $\omega_e=1$. In each of
$T=2l(1+\lceil\log|E|\rceil)$ rounds use the preceding choice
$C_t$ for $\nu=\omega/\sum_e\omega_e$, then multiply $\omega_e$
by $1+b_e(C_t)$. The total weight increases by a factor at most
$1+1/(l+1)$ per round. Since $\ln(1+s)\ge s\ln2\ge s/2$ for
$0\le s\le1$, we obtain
\[
 \exp\left(\tfrac12\sum_t b_e(C_t)\right)
 \le\omega_e\le |E|\exp(T/(l+1)),\qquad
 \frac1T\sum_t b_e(C_t)\le\frac{2\ln|E|}{T}+\frac2{l+1}<\frac3l .
\]
Give the $T$ committees equal probability, keeping repetitions.
For each $p$ take the least median $\mu_p$ of $\dxRankpos_p(C)$.
The probabilities of positions at most and at least $\mu_p$ are
respectively at least and strictly greater than $1/2$. Choose a
committee $C^*$ maximizing the weight of lists with
$\dxRankpos_p(C^*)\le\mu_p$. Averaging gives weight at least $1/2$.
On any such list where $e$ beats $C^*$, it beats every committee
of position at least $\mu_p$. Thus the weight of these lists for
each $e$ is at most $2\dxRankE b_e(C)<6/l$.

Starting at $j=0$ with residual weight $R_0=1$, while
$R_j>1/(2k)$ use $l_j=\lceil64k\,2^{-\lfloor j/2\rfloor}\rceil$
and normalize by $R_j$. Add $C_j^*$ to $D$ and retire the lists
of position at most their median. Then $R_j\le2^{-j}$, so the
number of rounds is at most $\lceil\log(2k)\rceil\le1+k$.
The size is at most $64k\sum_{j\ge0}2^{-\lfloor j/2\rfloor}
 +1+k\le258k$. Beating $D$ implies beating each $C_j^*$.
The retired weight on which $e$ beats $D$ in round $j$ is less
than $6R_j/l_j\le6\cdot2^{-\lceil j/2\rceil}/(64k)$.
The series of these powers sums to $3$, so the total including
the residue is less than $18/(64k)+1/(2k)<1/k$.

Here $k<|E|$, $l_j\le64k+1$ and $T$ is polynomial. The normalized
weights have a common denominator $Q$ of polynomial bit length
by clearing the original denominators before normalization.
Every $b_e$ is a multiple of $1/Q$. Products of $T$ factors and
their normalization therefore use $O(T\log(2Q)+\log|E|)$ bits.
The powers in the conditional expectation increase this bound by
a factor at most $l+1$. The sums, median comparisons and choices
all take polynomial time.
\end{proof}

Let each $x$ have an explicit rational law $\Pr_x$ on lists on a
nonempty alphabet $V$. Here $P$ may be any guide. Put
$H=\max(1,\lceil\log|V|\rceil)$.

\begin{defn}[Multiple stops]\label{rank:defn:stops}
At each level $1\le h\le H$ start anew with $E_1=V$. Put
$\ell_h=2^h$ and $k_h=\ell_h^9$. In round $i\le\ell_h$, if
$|E_i|\le k_h$, take $D^{(i)}=E_i$ and stop. Otherwise delete
names outside $E_i$ from every list, keeping the order, and apply
Lemma~\ref{rank:lem:committee} with resolution $k_h$ and weights
$P(x)\Pr_x(p)$. Take its output $D^{(i)}$ and put
$E_{i+1}=E_i\setminus D^{(i)}$. Write $D_h=\bigcup_iD^{(i)}$
and $h(y)=\min\{h\mid y\in D_h\}$. For $y\notin D_h$ let
$q_{h,y}(x)$ be the probability that $y$ occurs with fewer than
$\ell_h$ members of $D_h$ before it. For $h=h(y)\ge2$ write
$P_y=\dxRankUpd(P,y)=\dxRankUpd(P,q_{h-1,y})$ whenever the normalizing mass
$Z_y=\sum_xP(x)q_{h-1,y}(x)$ is positive.
\end{defn}

\begin{prop}[Stops and first exits]\label{rank:prop:exits}
The sets, probabilities and defined updates in
Definition~\ref{rank:defn:stops} are computable in polynomial time, and
\begin{equation}\label{rank:eq:rare}
 |D_h|\le258\,2^{10h},\qquad D_H=V,\qquad
 \sum_xP(x)q_{h,y}(x)<2^{-8h}\quad(y\notin D_h).
\end{equation}
Let $W\subseteq V$, let $w$ be a nonnegative rational weight on
$W$ of sum at most one, and let $B\subseteq U$ have size at least
$m/4$. Assume $C\ge1$ and that for each $x\in B$ there are
nonnegative rational $b_x(y)$ on $W$ of sum at least $3/4$ with
\[
 b_x(y)\le Cw(y),\qquad
 b_x(y)\le\Pr_x(y\text{ occurs and all preceding names lie in }W).
\]
Put $\theta_h=2^{-2h}/(16C)$ and
\[
 h_0=1+\left\lceil
 \frac{7(8+\log(384C))+64C\log6}{34}\right\rceil .
\]
At least one of the following holds.
\begin{enumerate}
\item Some $y\in W$ has $h(y)\le h_0$ and
$w(y)\ge\theta_{h(y)}\ge\theta_{h_0}$.
\item Some $y\in W$ has $h=h(y)>h_0$, $Z_y>0$ and
$\Phi_U(P)-\Phi_U(P_y)\ge h/(8C)$. For at least $7|B|/(16C)$
sources in $B$ we have $P_y(x)>P(x)2^{6h-8}/(384C)$.
\item Some $h$ has $|D_h\cap W|\ge2^h$.
\end{enumerate}
There are at most $258\,2^{10h}$ candidates for an update at $h$.
\end{prop}

\begin{proof}
The round weights sum to one. The committees at a level are disjoint
and each has size at most $258k_h$, including the stopping round.
At $H$ the first round takes all names. For $y\notin D_h$ all
$\ell_h$ rounds ran. On a list counted by $q_{h,y}$ some committee
has no member before $y$, by disjointness. In that round's restricted
list $y$ beats the committee. Summing the survival bounds gives
$\ell_h/k_h=2^{-8h}$ as a strict upper bound. There are at most
$\sum_h\ell_h\le4|V|$ calls. The remaining probabilities are sums
of explicit rationals, and Definition~\ref{rank:defn:update} gives the
time and grid bounds.

Suppose the third alternative fails. For $h=h(y)\ge2$ a prefix in
$W$ contains fewer than $2^{h-1}$ members of $D_{h-1}$, so
$q_{h-1,y}(x)\ge b_x(y)$. Discard names with $w(y)<\theta_{h(y)}$.
Their $b_x$-mass is at most
$C\sum_{h\ge1}2^h\theta_h=1/16$, since names of level $h$ in
$W$ lie in $D_h\cap W$.

We record the averaging calculation for both prefix arguments.
Write $\bar b(y)=|B|^{-1}\sum_{x\in B}b_x(y)$ on the retained
names. If $\sum_y\bar b(y)\ge a>0$, some $y$ has
$\bar b(y)\ge aw(y)>0$, since $\sum_yw(y)\le1$ and
$b_x(y)\le Cw(y)$. For $0<t<a$ put
$Y=\{x\in B\mid b_x(y)\ge tw(y)\}$. Then
\begin{equation}\label{rank:eq:average}
 a\le\bar b(y)/w(y)\le C|Y|/|B|+t,\qquad
 |Y|\ge(a-t)|B|/C .
\end{equation}
Here $a=11/16$ and $t=1/4$ give $|Y|\ge7|B|/(16C)$.
The selected name gives the first alternative if $h\le h_0$.
Otherwise on $Y$ we have $q_{h-1,y}\ge2^{-2h}/(64C)$.
By \eqref{rank:eq:rare}, $0<Z_y<2^{-8(h-1)}$, so the update ratio
exceeds $2^{6h-8}/(384C)$. The cutoff gives
$34h\ge7(8+\log(384C))+64C\log6$, hence
$6h-8-\log(384C)>0$. By \eqref{rank:eq:cost} the gain is at least
\[
 \frac7{64C}(6h-8-\log(384C))-\log6
 \ge\frac{(42-34)h}{64C}=\frac h{8C}.
\]
All level-$h$ candidates belong to $D_h$.
\end{proof}

\subsection{Successor names in a hidden prefix}

Keep the lists, $W,B,C$ and the weight bound of
Proposition~\ref{rank:prop:exits}. We allow false names before a witness
and impose the following hypotheses in place of those on $b_x$.
Let $T_0\subseteq T\subseteq W$, with $|T_0|\le K'$ for a real
$K'\ge0$, and let $w$ be supported on $T$. Choose integers
$J\ge512C$ and $G\ge96$ with
\[
 2^{G-1}\ge256C,\qquad 2^G\ge4(K'+1),\qquad
 4G\ge8+\log(3072C)+64C\log6 .
\]
Put $G'=\min(G,H)$, $D_{\le G}=\bigcup_{h\le G'}D_h$ and
\[
 \psi_x(v)=J^{-1}\Pr_x(v\text{ is among the first }J
                 \text{ members of }D_{\le G}\text{ in the list}).
\]

For each $x\in B$ assume a finite probability space with law $\mu_x$
carrying a list $\lambda$ of law $\Pr_x$, a prefix length
$0\le s\le|\lambda|$ and a witness $Y\in T\cup\{\bot\}$.
Whenever $Y\ne\bot$ it occurs in the prefix. Write
$F=|\{j\le s\mid\lambda_j\notin W\}|$ and assume
\[
 \mu_x(Y\ne\bot)\ge3/16,\qquad
 \mu_x(Y=z)\le Cw(z)\quad(z\in T),\qquad \dxRankE_{\mu_x}F\le C .
\]
Let $M_g$ be the event that the prefix contains at least $2^{g-1}$
members of $D_g\cap W$.

\begin{thm}[Successor names]\label{rank:thm:prefix}
The measures $\psi_x$ are computable in polynomial time. They have
mass at most one, are supported on $D_{\le G}$ of size at most
$516\,2^{10G'}$, and satisfy
$\psi_x(v)\le\Pr_x(v\text{ occurs})/J$.
At least one of the following holds.
\begin{enumerate}
\item[\textup{(S)}] At least $|B|/128$ sources in $B$ satisfy
$\psi_x(W)\ge3/(512J)$.
\item[\textup{(J1)}] For some $G\le g\le H$ and $x\in B$,
$\mu_x(M_g)\ge2^{-g/8}$.
\item[\textup{(J2)}] For some $G<h\le H$,
$|D_h\cap(T\setminus T_0)|\ge2^{h-1}$.
\item[\textup{(U)}] Some $z\in T$ has $G<h=h(z)\le H$,
$w(z)\ge2^{-2h}/(32C)$ and $Z_z>0$. Its update satisfies
$\Phi_U(P)-\Phi_U(P_z)\ge h/(32C)$ and
$P_z(x)>P(x)2^{6h-8}/(3072C)$ for at least $|B|/(16C)$
sources in $B$. At level $h$ there are at most $258\,2^{10h}$
candidates.
\end{enumerate}
\end{thm}

\begin{proof}
Scan each list up to its $J$th member of $D_{\le G}$ or its end.
At most $J$ names contribute, each only when present. By
\eqref{rank:eq:rare}, $|D_{\le G}|\le258\,2^{10G'}(1024/1023)$.

Let $u_x$ be the probability of a prefix hit in $D_{\le G}\cap W$.
If its mean over $B$ is at least $1/64$, at least $|B|/128$
sources have $u_x\ge1/128$, since the sum is at most
$|B|/128+|\{x\in B\mid u_x\ge1/128\}|$. Before the first such
hit all members of $D_{\le G}$ are false, so its rank there is at
most $F+1$. Markov's inequality gives $\mu_x(F\ge J)\le C/J\le1/512$.
Thus the expected number of true names among the first $J$ is at
least $1/128-1/512=3/512$ on these sources, proving (S).

Assume the mean is smaller and both (J1) and (J2) fail. Retain
outcomes with no prefix hit in $D_{\le G}\cap W$, no $M_g$ for
$G\le g\le H$, $F<2^{G-1}$ and a witness $z\ne\bot$ of weight at
least $\tau_{h(z)}=2^{-2h(z)}/(32C)$. Let $b_x(z)$ be their
probability with witness $z$. Such a witness has $h=h(z)>G$,
since it is true and $D_H=V$. Before it there are fewer than
$2^{h-2}$ true members of $D_{h-1}$ by failure of $M_{h-1}$,
and fewer than $2^{G-1}\le2^{h-2}$ false ones. Hence
$q_{h-1,z}(x)\ge b_x(z)$ whenever $b_x(z)>0$.

The probability lost to the events $M_g$ is at most
$8\sum_{i\ge0}2^{-(G+8i)/8}=16\,2^{-G/8}\le1/256$.
The tail of $F$ costs at most $C/2^{G-1}\le1/256$.
With no prefix hit, a light witness must have level above $G$.
There are fewer than $2^{h-1}+K'$ possible witnesses at level
$h>G$ by failure of (J2). Their light part costs at most
\[
 C\sum_{h>G}(2^{h-1}+K')\tau_h
 =\frac{2^{-G-1}+K'4^{-G}/3}{32}
 \le\frac{2^{-97}+1/48}{32}<\frac1{256},
\]
using $K'4^{-G}\le K'/(16(K'+1)^2)\le1/16$.
Consequently $\sum_z b_x(z)\ge3/16-u_x-3/256$.
The mean total exceeds $3/16-1/64-3/256=41/256>1/8$.

Apply \eqref{rank:eq:average} with $a=1/8$ and $t=1/16$.
For the resulting $z$, at least $|B|/(16C)$ sources satisfy
$q_{h-1,z}(x)\ge w(z)/16\ge2^{-2h}/(512C)$.
Thus $0<Z_z<2^{-8(h-1)}$ by \eqref{rank:eq:rare}, proving the ratio
bound. Since $6h-8-\log(3072C)\ge2h+64C\log6>0$, the gain in
\eqref{rank:eq:cost} is at least
$(2h+64C\log6)/(64C)-\log6=h/(32C)$.
The candidate count follows from \eqref{rank:eq:rare}.
\end{proof}

\subsection{Tests for symmetric difference}

We construct the finite family of tests used to find a centre.
Write $d$ for symmetric difference size on subsets of $[N]$ and
for Hamming distance on bit strings.

\begin{lem}[Signatures along a walk]\label{rank:lem:walk}
Let $N,k\ge1$ and $G\ge25$ be integers. Put $D_0=10^7k$,
$\ell=100G$, and let $Q$ be the least power of two at least
$\max(1000N,10^7k)$. There is an explicitly enumerable family of
$Q^4\,16^{100(\ell-1)}$ indexed maps from subsets of $[N]$ to
$\{0,1\}^\ell$, with polynomial time in $N+Q+G$ per index and
evaluation. For a uniform index $\omega$ write $d_\omega$ for the
distance of the two signatures. Then
\[
 \begin{aligned}
 d(S,S')\le2k&\ \Longrightarrow\
       \Pr(d_\omega(S,S')>\ell/25)\le1/40,\\
 d(S,S')>D_0&\ \Longrightarrow\
       \Pr(d_\omega(S,S')\le\ell/25)<2^{-\ell/2}.
 \end{aligned}
\]
\end{lem}

\begin{proof}
Write $Q=2^s$. The roots of $X^{2^s}-X$ in a splitting field over
$\mathbb F_2$ are distinct by the derivative and form a field
under addition, multiplication and inversion of nonzero elements.
An element of degree $d<s$ generates a subfield of order $2^d$,
so $d\mid s$ by the tower law and it satisfies $X^{2^d}=X$.
There are at most $\sum_{d=1}^{\lfloor s/2\rfloor}2^d<2^s$
such elements. An element of degree $s$ therefore supplies an
irreducible polynomial of that degree. Find one by trying all
monic binary polynomials of degree $s$ and testing divisibility
by the monic ones of degrees $1$ through $\lfloor s/2\rfloor$.
Every reducible candidate has such a factor. This takes time
$\dxRankpoly(Q)$ and gives a polynomial basis for the field $\mathbb F$
of order $Q$.

Let $L$ extract the constant coefficient, so $L$ is binary linear
and $L(1)=1$. Choose distinct $t_i\in\mathbb F$ for $i\in[N]$
and a fixed $A\subseteq\mathbb F$ of size $\lfloor Q/(2000k)\rfloor$.
For $\tau=(a,b,u,v)\in\mathbb F^4$ use the bit
\[
 \phi_\tau(S)=L\left(u\sum_{\substack{i\in S\\at_i+b\in A}}v^i\right).
\]
Under uniform $\tau$ the selections $at_i+b\in A$ are pairwise
independent since two distinct evaluation points determine $a,b$.
Their probability $p$ satisfies
$1/(4000k)\le1/(2000k)-1/Q\le p\le1/(2000k)$.
In characteristic two the difference of the bits is the test on
$\Delta=S\triangle S'$. For $|\Delta|\le2k$ the chance of any
selection in $\Delta$ is at most $2kp\le1/1000$.

For $|\Delta|>D_0$ the number of selections has mean at least
$2500$ and variance at most its mean, so the probability of none
is at most $1/2500$ by Chebyshev's inequality. Otherwise the
selected monomials form a nonzero polynomial of degree at most $N$.
It vanishes at uniform $v$ with probability at most $N/Q\le1/1000$.
For a nonzero value multiplication by uniform $u$ gives a uniform
field element, whose image under $L$ is a fair bit. Thus the
agreement probability is at most $1/2500+1/1000+1/2<0.502$.

We use the Gabber--Galil eigenvalue bound
\cite[Construction~8.1 and Theorem~8.2]{HLW06}. Identify the tests
by a fixed enumeration with $(\mathbb Z/Q^2\mathbb Z)^2$.
The adjacency matrix $A_0$ given by
$(x,y)\mapsto(x+2y+\epsilon,y)$ and
$(x,y)\mapsto(x,y+2x+\epsilon)$ for $\epsilon=0,1$, together with
their inverses, has nonconstant eigenvalues of absolute value at
most $5\sqrt2$. The lazy matrix $P_0=(8I+A_0)/16$ uses sixteen
equally likely labels, eight of them stays. It is symmetric and
doubly stochastic with nonconstant spectrum in
$[(8-5\sqrt2)/16,(8+5\sqrt2)/16]\subseteq[0,19/20]$.
For $P_w=P_0^{100}$ and the projection $\Pi$ onto constants,
$\|P_w^j-\Pi\|\le(19/20)^{100j}\le e^{-5}<1/100$ for $j\ge1$,
using $-\ln(1-1/20)\ge1/20$.

Enumerate a start and $100(\ell-1)$ lazy labels. Read the bits at
times $0,100,\ldots,100(\ell-1)$ to form the signature. For a
uniform index these positions form a stationary chain with transition
$P_w$. For a close pair the expected number of differences is at
most $\ell/1000$, giving the first bound by Markov's inequality.

For a far pair let $D$ project onto the agreement set of density
$\mu<0.502$, with indicator vector $b$. Then
$\|DP_w^jD\|\le\|D\Pi D\|+1/100=\mu+1/100$, since
$D\Pi D=bb^{\mathsf T}/Q^4$. At any $r\ge1$ specified positions
with successive gaps $e_i\ge1$ the probability of agreement throughout
is
\[
 Q^{-4}b^{\mathsf T}\left(\prod_{i=1}^{r-1}DP_w^{e_i}D\right)b
 \le\mu(\mu+1/100)^{r-1}\le0.53^r .
\]
At most $\ell/25$ differences imply agreement on some $24\ell/25$
positions. Their union bound is
$\binom{\ell}{\ell/25}0.53^{24\ell/25}
 \le(25e)^{\ell/25}0.53^{24\ell/25}<2^{-\ell/2}$.
The binomial bound follows by taking the term of degree $\ell/25$
in $(1+1/25)^\ell\le e^{\ell/25}$. For the last inequality use
$25e<2^7$ and $0.53^6<2^{-5}$.
Enumeration and evaluation use the indicated field operations and
$100(\ell-1)$ modular steps per walk.
\end{proof}

\subsection{Weighted centres}

\begin{notation}\label{rank:notation:rows}
For the remaining results let $P$ be a grid guide. Each $x$ has a
disjoint finite set $R_x$ of rows with explicit positive rational
law $a(\cdot\mid x)$. Write $\mathcal R=\bigcup_xR_x$,
$x_\rho$ for the source of $\rho$, $a_\rho=a(\rho\mid x_\rho)$
and $\pi(\rho)=P(x_\rho)a_\rho$. The hidden good rows form a set
$\mathcal G\subseteq\bigcup_{x\in U}R_x$ with
$g_0=\sum_{\rho\in\mathcal G}a_\rho\ge m/4$.
\end{notation}

\begin{thm}[A centre or a guide gain]\label{rank:thm:centre}
Use the parameters of Lemma~\ref{rank:lem:walk}. Give each row a known
set $\sigma(\rho)\subseteq[N]$ and measure distances using these
sets. Put
\[
 k_0=2D_0+k,\qquad L_w=Q^4\,16^{100(\ell-1)}2^\ell,
 \qquad \log L_w\le4\log Q+40100G .
\]
In time $L_w\dxRankpoly(n+|\mathcal R|+N+Q+G+N_{\rm in})$ one can list
at most $2^{2G}$ centre rows and at most $L_w$ updates $\dxRankUpd(P,q)$
with $0<Z\le2^{1-2G}$. Assume $d(\rho,T)\le k$ for every good row
and a hidden $T\subseteq[N]$. Then either some listed centre $c$
has $d(c,T)\le k_0$, or a listed guide $P^+$ satisfies
\[
 \Phi_U(P)-\Phi_U(P^+)\ge G/8-3,\qquad
 P^+(x)\ge P(x)2^{2G}/192
 \quad\text{on at least }m/16\text{ sources in }U .
\]

For items $y$ of positive integer multiplicities $b_y$ summing to
$N$, represent an item set by the union of its disjoint blocks of
$b_y$ letters. For rows representing $S_\rho$ the distance is
$\sum_{y\in S_\rho\triangle S_{\rho'}}b_y$. Let $B>0$,
$\kappa_y\in\mathbb Q$, $\kappa_y\ge1/(2B)$ and
$b_y=\lceil B\kappa_y\rceil$. If $T$ represents $T'$ and the good
rows satisfy $\sum_{y\in S_\rho\triangle T'}\kappa_y\le24(1+d)/B$
for a real $d\ge0$, take $k=\lceil72(1+d)\rceil$.
Every centre within $k_0$ then satisfies
\[
 \sum_{y\in S_c\triangle T'}\kappa_y\le k_0/B,\qquad
 |S_c\setminus T'|\le|S_c\triangle T'|\le k_0 .
\]
\end{thm}

\begin{proof}
Mark rows whose closed $D_0$-ball of rows has $\pi$-mass at least
$2^{-2G}$. In fixed order select a marked row if its ball is
disjoint from all previously selected balls. Disjointness bounds
the number selected by $2^{2G}$. Every marked ball meets a selected
one. If a good row is marked, a row in the intersection and the
triangle inequality put a selected centre within $2D_0+k$ of $T$.

For every walk $\omega$ of Lemma~\ref{rank:lem:walk} and every
$s\in\{0,1\}^\ell$, form the set $E$ of rows whose signature is
within $\ell/25$ of $s$. Put $q(x)=\sum_{\rho\in E\cap R_x}a_\rho$.
List the update precisely when $0<Z=\pi(E)\le2^{1-2G}$.
There are $L_w$ pairs and $\log L_w=4\log Q+400(\ell-1)+\ell$.
Computing the balls uses polynomial time. Each pair requires
polynomially many bit operations in the stated parameters by
Lemma~\ref{rank:lem:walk} and the rational update formula.

Suppose no good row is marked. Fix $\rho_*\in\mathcal G$ and for
each walk take $s$ to be its signature. Any two good rows are within
$2k$. Hence the expected omitted good mass in the weights $a_\rho$
is at most $g_0/40$. Outside the $D_0$-ball of $\rho_*$ the expected
$\pi$-mass captured is at most $2^{-\ell/2}=2^{-50G}$.
By Markov's inequality the probabilities of omitting at least
$g_0/2$ and capturing at least $2^{-2G}$ outside the ball are at
most $1/20$ and $2^{-48G}$ respectively. Their sum is less than
one. Thus some walk captures good mass at least $g_0/2\ge m/8$
and has $Z<2^{1-2G}$ since $\rho_*$ is unmarked. Also
$Z\ge\pi(\rho_*)>0$.

For this pair $\sum_{x\in U}q(x)\ge m/8$. As $q\le1$, the set
$Y=\{x\in U\mid q(x)\ge1/16\}$ satisfies $m/8\le|Y|+m/16$.
The update ratio on $Y$ is at least
$1/(96Z)\ge2^{2G}/192$. Since $2G-\log192>0$, \eqref{rank:eq:cost}
gives a gain of at least
$(2G-\log192)/16-(15/16)\log6=G/8-5/16-\log6>G/8-3$.

Finally symmetric difference commutes with the disjoint block
representation. Since $B\kappa_y\ge1/2$, we have
$B\kappa_y\le b_y\le B\kappa_y+1\le3B\kappa_y$.
The assumed good-row bound therefore gives distance at most
$72(1+d)$. Conversely $b_y\ge B\kappa_y$ and $b_y\ge1$ give
the two bounds for a centre.
\end{proof}

\subsection{Exact recovery}

Keep Notation~\ref{rank:notation:rows}. Each row supplies a family
$\mathcal E(\rho)$ of at most $N_E\ge1$ distinct subsets of an
alphabet $\Sigma$, each of size at most an integer $K\ge0$.

\begin{defn}\label{rank:defn:recovery}
Put $q_E(x)=\sum_{\rho\in R_x:E\in\mathcal E(\rho)}a_\rho$ and
$w_E=\sum_xP(x)q_E(x)$. Here $\mathcal S=\{E\mid w_E>0\}$ and
$\mathcal S_j=\{E\in\mathcal S\mid w_E\ge2^{-j}\}$ for integers
$j\ge0$. Let $\dxRankCand_j$ consist of $\varnothing$ and the sets of
size at most $K$ quarter-covered by $\mathcal S_j$, with only
$\varnothing$ if $\mathcal S_j$ is empty. For $F'\subseteq\Sigma$
and $j\ge1$ put
\[
 q_{F',j}(x)=\min\left(1,
   \sum_{\substack{E\in\mathcal S,\ E\subseteq F'\\w_E<2^{1-j}}}
          q_E(x)\right),\qquad
 Z_{F',j}=\sum_xP(x)q_{F',j}(x).
\]
\end{defn}

\begin{thm}[Exact recovery]\label{rank:thm:recovery}
The dictionary and lists satisfy
\[
 \sum_Ew_E\le N_E,\qquad |\mathcal S_j|\le N_E2^j,\qquad
 |\dxRankCand_j|\le1+e^K2^{4K}(N_E2^j)^4 .
\]
They and the weights are computable in time
$(|\dxRankCand_j|+1)\dxRankpoly(N_{\rm in}+2^j)$. Each $q_{F',j}$ and its
update when defined cost $\dxRankpoly(N_{\rm in}+j)$.

Assume a hidden $F\subseteq\Sigma$ of size at most $K$ and choices
$E^*(\rho)\in\mathcal E(\rho)$ contained in $F$ on the good rows.
Give those rows probability $\mu(\rho)=a_\rho/g_0$ and assume
$\mu\{y\in E^*\}\ge1/2$ for every $y\in F$. Let $j_*$ be the least
integer $j\ge0$ with $\mu\{w_{E^*}<2^{-j}\}\le1/4$. Then
\[
 j_*\le K+\lceil\log(256n)\rceil,\qquad F\in\dxRankCand_{j_*}.
\]
If $j_*\ge K+9$, then $0<Z_{F,j_*}<2^{K+1-j_*}$ and
$P^+=\dxRankUpd(P,q_{F,j_*})$ satisfies
\[
 \Phi_U(P)-\Phi_U(P^+)
 \ge\frac{j_*-K-1-\log192}{32}-\frac{31}{32}\log6 .
\]
Moreover $P^+(x)\ge P(x)2^{j_*-K-1}/192$ on at least $m/32$
sources in $U$, and $P^+(x)\ge P(x)/6$ everywhere.
\end{thm}

\begin{proof}
Positivity identifies $\mathcal S$ with the union of the input
families. Exchanging sums gives
$\sum_Ew_E=\sum_\rho\pi(\rho)|\mathcal E(\rho)|\le N_E$.
Division by $2^{-j}$ and Lemma~\ref{rank:lem:cover} with threshold
$1/4$ give the list bounds, including the empty dictionary case.
Scanning the families computes the weights by rational addition.
The enumeration input has length $\dxRankpoly(N_{\rm in}+2^j)$.
For a specified $F'$ scan the dictionary for the subset and weight
tests, then use Definition~\ref{rank:defn:update}. These operations use
polynomial time in $N_{\rm in}+j$ and no hidden data.

Every chosen $E^*$ has positive weight. Since each occurrence
contributes to the corresponding $q_E$ and $P(x)\ge1/(16n)$,
\[
 \mu\{E^*=E\}\le\frac{\sum_xq_E(x)}{g_0}
 \le\frac{16n}{g_0}w_E\le64n w_E .
\]
There are at most $2^K$ subsets of $F$. Thus the tail at $j$ has
mass at most $2^K64n\,2^{-j}$, which is at most $1/4$ at the
asserted upper cutoff. Condition on $w_{E^*}\ge2^{-j_*}$.
The surviving mass is at least $3/4$, and the conditional law of
$E^*$ is supported on $\mathcal S_{j_*}$. For each $y\in F$ the
surviving mass containing it is at least $1/2-1/4=1/4$ before
renormalization. This gives the required fractional cover, including
the vacuous case $F=\varnothing$.

Let $j=j_*\ge K+9$. Minimality gives
$\mu\{w_{E^*}<2^{1-j}\}>1/4$. At each $x$ the sum defining
$q_{F,j}(x)$ counts every good row in this tail at least once.
Rows with the same choice contribute separately to $q_E(x)$.
Their total mass at $x$ is at most one, so clipping preserves this
lower bound. Hence
$\sum_{x\in U}q_{F,j}(x)>g_0/4\ge m/16$.
Positivity of $P$ gives $Z_{F,j}>0$. Dropping the clipping bounds
$Z_{F,j}$ by the sum of at most $2^K$ weights each strictly below
$2^{1-j}$, and therefore by a quantity strictly below $2^{K+1-j}$.

For $Y=\{x\in U\mid q_{F,j}(x)\ge1/32\}$ we obtain
$m/16<|Y|+m/32$. The update ratio on $Y$ exceeds
$1/(192\cdot2^{K+1-j})=2^{j-K-1}/192$.
Everywhere else it is at least $1/6$. Since
$j-K-1-\log192>0$, substituting $|Y|/m\ge1/32$ in
\eqref{rank:eq:cost} proves the gain.
\end{proof}

\section{Sparse flow and repeated observations}\label{flows:sec:observation}\label{sec:tech-flows}

\subsection{Detectable sparse switching}

\begin{lem}[Sparse switching]\label{flows:lem:switch}
Let $\rho_1,\rho_2$ be the out-cut functions of two networks on a finite set $V$ with common sink $t\notin V$, nonnegative rational capacities and no arcs out of $t$. Write $C_i(R)$ for the largest minimizer of $\rho_i$ over supersets of $R\subseteq V$, and call $F$ an $i$-flat if $C_i(F)=F$. These closures exist, are extensive, monotone and idempotent, and take one maximum flow each.

Let $P$ be a nonnegative rational measure on $V$ with $P(V)\le1$. Let $a,b,\lambda_1,\lambda_2>0$ and $0<\epsilon\le1$ be rational, with $2b\lambda_2\ge a\lambda_1$. In deterministic polynomial time one can find one of the following.
\begin{enumerate}
\item A $2$-flat $F$ with $\rho_2(F)\le2/b$ and $X\supsetneq F$ with $\rho_2(X)<\rho_2(F)+\lambda_2$.
\item Such a $2$-flat $F$ and $Y\supsetneq F$ with $\rho_1(Y)<\rho_1(F)+\lambda_1$.
\item Such a $2$-flat $F$ with $P(F)>\epsilon/2$.
\item A set $S$ of size at most $8/(a\lambda_1)$ and a nonnegative rational measure $Q$ supported on $S$, with $Q(V)\le P(V)$ and
\begin{equation}\label{flows:eq:switch}
 P(X)-\epsilon/2-2a\rho_1(X)\le Q(X)\le2b\rho_2(X)
 \qquad(X\subseteq V).
\end{equation}
\end{enumerate}
Thus the two gap inequalities and $P(F)\le\epsilon/2$ on all the indicated flats suffice for the fourth outcome. The mass condition follows, for example, from $P\le C\rho_2$ on sets and $b\ge4C/\epsilon$.

In the fourth outcome, for every $W\subseteq V$ the at most $2^{|S|}$ sets $C_2(T)$, $T\subseteq S$, include a subset of $C_2(W)$ of cost at least
\[
 \frac{Q(W)}{2b}\ge
 \frac{P(W)-\epsilon/2-2a\rho_1(W)}{2b}.
\]
\end{lem}

\begin{proof}
We use maximum flow, integrality and the residual characterization of minimum cuts \cite[Chapter~I, Theorem~5.1, Corollary~5.3 and Theorem~8.1]{FF62}, with polynomial-time rational maximum flow \cite{EK72}. All time bounds are for bit operations. An arc contributes at least as much to the sum of the cuts of $X,Y$ as to that of $X\cup Y,X\cap Y$. Thus each cut function is submodular. Minimizing supersets are closed under union, giving the largest minimizer. Force $R$ to the source side by arcs from a new source of capacity one more than the total capacity. The vertices of $V$ from which $t$ is unreachable in the final residual network form the largest minimum source side in $V$, since a minimum cut has no residual exit. This computes $C_i(R)$. Minimizing again above this set gives the same set. For $R\subseteq R'$ and respective minimizers $D,D'$, the intersection costs at least $\rho_i(D)$, so the union costs at most $\rho_i(D')$. Maximality of $D'$ gives $D\subseteq D'$.

Put $\tau=a\lambda_1/4$. Make two copies of $V$, with the first and second networks scaled by $a,b$ respectively and with their sinks identified. Supply arcs $s\to v_1$ have capacity $P(v)$. At sites $v\in S$ allow a switch $v_1\to v_2$ of capacity $2+\tau$. Starting with $S=\varnothing$, add any new site that raises the maximum flow by at least $\tau/2$, until none exists. The value is at most one, so $|S|\le2/\tau$.

Fix a maximum flow $f$ at termination. Write $u(v)$ for the supply used and $z(v)$ for the switch flow, extended by zero off $S$. Then $u\le P$ and $z(V)\le u(V)\le1$. In the residual networks of the layer arcs alone let $L_i(X)$ be the residual capacity leaving the copy of $X$ in layer $i$. Subtracting net outflow from capacity gives
\begin{equation}\label{flows:eq:residual}
 L_1(X)=a\rho_1(X)-u(X)+z(X),\qquad
 L_2(X)=b\rho_2(X)-z(X).
\end{equation}
In particular $z(X)\le b\rho_2(X)$.

Call $v$ bad if the second residual layer admits less than $\tau$ flow from $v_2$ to $t$. For every other $v$ there is a cut of capacity less than $\tau$ from $s$ to $v_1$ in the full residual network. Otherwise take a residual flow of value $\tau$ to $v_1$ and one of value $\tau$ from $v_2$ to $t$ in the second layer. Use half of each and send $\tau/2$ through the switch at $v$, adding it if necessary. The first flow may be taken to end on first reaching $v_1$, so neither flow uses this forward switch. Its remaining capacity is at least $2+\tau-1$. Even on shared arcs the two half-flows respect capacity. This augmentation contradicts maximality at an old site or the stopping test at a new one.

Starting with $F=C_2(\varnothing)$, take a bad vertex outside $F$ and a second-layer cut $X$ containing it with $L_2(X)<\tau$. Put $F'=C_2(F\cup X)$ and $\Delta=\rho_2(F')-\rho_2(F)$. Return outcome 1 if $\Delta<\lambda_2$. Otherwise submodularity and \eqref{flows:eq:residual} give
\[
 2\tau\le b\Delta
 \le b\bigl(\rho_2(X)-\rho_2(F\cap X)\bigr)
 < z(X\setminus F)+\tau .
\]
Thus $b\Delta<2z(X\setminus F)$. Replace $F$ by $F'$ and repeat. The charged differences are disjoint, and the initial cost is zero. Every tested flat therefore satisfies $b\rho_2(F)\le2z(F)\le2$. Each replacement adds a vertex. At termination $F$ contains every bad vertex. Return outcome 3 if $P(F)>\epsilon/2$. For each $v\notin F$ test $C_1(F\cup\{v\})$ for outcome 2. If no test succeeds, every proper superset of $F$ has first cost at least $\rho_1(F)+\lambda_1$.

We show that the unused supply on any $R\subseteq V$ is controlled by its first cut and switch flow. Put $H=R\cap F$. For each $v\in R\setminus F$ intersect the side away from $s$ of its residual cut with $(R\setminus F)_1$, and forget the copy index. Choose a minimal subcover $U_1,\ldots,U_l$ of $R\setminus F$ from these sets. Each private part $D_i=U_i\setminus\bigcup_{j\ne i}U_j$ is nonempty. The cut for $U_i$ counts both the unused supply $(P-u)(U_i)$ and the first-layer residual arcs entering $U_i$ from $(R\setminus F)\setminus U_i$. Their combined capacity is less than $\tau$.

The gap above $F$ and submodularity give $\rho_1(H\cup D_i)-\rho_1(H)\ge\lambda_1$. By \eqref{flows:eq:residual}, $a\lambda_1$ is at most $u(D_i)$ plus the first-layer residual capacity from $D_i$ to the complement of $H\cup D_i$. In the sum over $i$, exits from $R$ cost at most $L_1(R)$. Every remaining head belongs to some $U_j$ with $j\ne i$, whereas the private tail does not. Charge the arc to that entering cut, choosing just one such $j$. The private tails are disjoint, so the total internal charge is at most $l\tau$. Hence
\[
 4l\tau\le L_1(R)+u(R)+l\tau
 =a\rho_1(R)+z(R)+l\tau .
\]
Covering the unused supply and using $u(R)\le a\rho_1(R)+z(R)$ now gives
\begin{equation}\label{flows:eq:supply}
 P(R)\le\epsilon/2+l\tau+u(R)
 \le\epsilon/2+\tfrac43\bigl(a\rho_1(R)+z(R)\bigr)
 \le\epsilon/2+2a\rho_1(R)+2z(R).
\end{equation}
This includes the empty cover when $R\subseteq F$.

Double both layer capacities, keeping the sites, switches and supply arcs. A cut with source sides $R_1,R'_2$ either cuts a switch of capacity greater than one or satisfies $S\cap R\subseteq R'$. In the latter case $z(R)\le z(R')\le b\rho_2(R')$. Its capacity is at least $P(V\setminus R)+2a\rho_1(R)+2b\rho_2(R')$, hence at least $P(V)-\epsilon/2$ by \eqref{flows:eq:supply}. Take the switch flows of a new maximum flow as $Q$. Conservation in the second layer bounds $Q(X)$ by $2b\rho_2(X)$. At least $P(X)-\epsilon/2$ enters $X_1$ from the source, and at most $2a\rho_1(X)$ can leave along first-layer arcs. This proves \eqref{flows:eq:switch}, with $Q(V)\le P(V)$. All searches use polynomially many maximum flows on rational data of polynomial bit length.

Finally $T=S\cap W$ gives $C_2(T)\subseteq C_2(W)$ and $Q(W)=Q(T)\le2b\rho_2(C_2(T))$. For the stated sufficient mass condition use $P(F)\le2C/b$.
\end{proof}

\subsection{Normalized capacities and height tests}

We use the extremal closure and allocation properties of Section~\ref{sec:tech-base} at the final slope. In the standing notation, $\delta(X)=\beta|X|-e(X)$, $h(s)=\beta s-S(s)$ and $\beta=r(n)=p^*/d$. A nonempty set violates precisely when $\delta(X)<h(|X|)$. The function $h$ is nondecreasing, with increments $\beta-r(j)$, and is constant from $d-1$ onwards. The largest minimizing closure $C$ is monotone, idempotent and computable by one flow. Closed sets have strictly larger cost on every proper superset. For an extremal violation $U$ of size $m$ and cost $d_0$, $C(U)=U$ and $C(R)\subseteq U$ for $R\subseteq U$.

Write $V_A=V\setminus A$ and $c(X)=\delta_A(X)=\beta|X|-E_A(X)=\delta(A\cup X)-\delta(A)$ on $V_A$, where $E_A(X)=e(X)+e(A,X)$. For closed $A$, $c$ is positive on nonempty sets. We use the integral allocation at $p/q\ge\beta$, with capacities $\kappa(v)=p-q\deg_A(v)$ and $q$ units assigned between the ends of each edge of $G-A$. The residual network has at most $pn$ unit arcs and out-cut $p|X|-qE_A(X)$. Allocation is tested by saturating the edge supplies in the bipartite flow to the vertices with capacities $\kappa(v)$. At a closed passing $A\subseteq U$ these capacities are positive and saturation holds. At the final slope the same allocation is available for any closed $A$, since $\sum_{v\in X}\kappa(v)-d e(X)=dc(X)\ge0$ is the supply cut condition.

For $A\subseteq U$ closed and passing put $W=U\setminus A$, $r=r_A=d_0-\delta(A)>0$ and $\nu=c/r$. Then $c(W)=r<h(n)-\delta(A)$. The residual closure of $R$ is $C(A\cup R)\setminus A$, by the additive formula for $\delta$. It lies in $W$ for $R\subseteq W$, and $W$ is a flat. We use the same notation $r_A$ for a guessed $d_0$. Neither $U$ nor its membership test is an input to a search.

\begin{prop}[Normalized switching]\label{flows:prop:normalized}
At a closed anchor $A$ with $V_A\ne\varnothing$ and rational $r>0$, divide the final-slope arc multiplicities by $dr$. The resulting cut is $\nu=c/r$ and its flats are exactly the $F$ with $C(A\cup F)=A\cup F$. Restriction to any nonempty subset of $V_A$ preserves the cut there if arcs to discarded vertices are redirected to the sink.

Use this network in both layers of Lemma~\ref{flows:lem:switch}, with $\lambda_1=\lambda_2=\lambda$, $2b\ge a$, $b\ge2/\eta$ and $b\ge4C_P/\epsilon$. Assume that whenever $A\cup X$ passes,
\[
 P(X)\le C_P\nu(X),\qquad
 c(X)-c(F)\ge\lambda r
 \quad\text{for every flat }F\subsetneq X\text{ with }c(F)\le\eta r.
\]
Each of the first three outcomes gives a violation by adjoining to $A$ the returned larger set or, in outcome 3, the returned flat. In outcome 4 put $e_0=\epsilon/2+2a$. At a correct anchor with $r=r_A$, the set $A'=C(A\cup(S\cap W))$ satisfies
\begin{equation}\label{flows:eq:progress}
\begin{gathered}
 Q(W)\ge P(W)-e_0,\qquad
 Q(V_A\setminus W)\le P(V_A\setminus W)+e_0,\\
 A\subseteq A'\subseteq U,\qquad
 \delta(A')-\delta(A)\ge rQ(W)/(2b).
\end{gathered}
\end{equation}
\end{prop}

\begin{proof}
The cut identity follows by division, and redirection preserves every exit of a retained set. Positive scaling preserves the minimizers. In either gap failure $c(F)\le2r/b\le\eta r$, so the larger set cannot pass over $A$. In the mass failure $P(F)>\epsilon/2\ge2C_P/b\ge C_P\nu(F)$. For the remaining outcome apply \eqref{flows:eq:switch} to $W$, use $Q(V_A)\le P(V_A)$ for the complement, and apply the last assertion of Lemma~\ref{flows:lem:switch} to the flat $W$.
\end{proof}

We use the continued-fraction scales of Section~\ref{sec:tech-base} for $1<\gamma<2$ irrational, $n\ge2$ and $d\ge2$. The alternating list $\ell_{2i}=L_i=q_{2i}$, $\ell_{2i+1}=B_i=q_{2i+1}$, $0\le i\le\rho$, ends with $L_{\rho+1}=d$. It is nondecreasing, $B_i<L_{i+1}$ and $\ell_{j+2}\ge2\ell_j$. Write $\lambda_i=p_{2i}/L_i$. The upper numerator $p_{2i+1}\le2n$ satisfies $p_{2i+1}/B_i>\gamma$ and
\[
 L_{i+1}\le M_i=(p_{2i+1}-B_i\beta)^{-1}\le2L_{i+1}.
\]
The lower record at $L_i$ is $\lambda_i$, and its next mediant with the upper is a lower record at $L_i+B_i\le L_{i+1}$. These data are computable in polynomial time from the table of reduced fractions $r(1),\ldots,r(n)$. All logarithms are binary unless marked otherwise.

\begin{lem}[The plateau floor]\label{flows:lem:floor}
Let $2\le L\le B\le n$, $P_0\ge0$, $P_1\ge1$ be integers with
\[
 P_1L-P_0B=1,\qquad (P_0+P_1)/(L+B)\le\beta,\qquad \gamma<P_1/B.
\]
Every fraction below $P_1/B$ of denominator less than $L+B$ is at most $P_0/L$. Thus $r(j)=P_0/L$ for $L\le j<L+B$ and $\beta-P_0/L\ge1/(L(L+B))$.
If $A$ is closed, $\delta(A)<h(B)$ and all $C(A\cup\{v\})$, $v\in V_A$, pass, then $c(X)\ge1/(4B)$ for every nonempty $X\subseteq V_A$. The tests take polynomial time. The hypotheses on the fractions hold at every listed pair $L_i,B_i$ with $L_i\ge2$.
\end{lem}

\begin{proof}
For a fraction $u/v$ strictly between the two neighbors, adding $B(uL-P_0v)$ and $L(P_1v-uB)$ gives $v\ge B+L$. The mediant exceeds the lower neighbor by $1/(L(L+B))$, proving the record assertions. For the listed pairs use the convergent determinant \cite[\S~2]{Khi64} and the mediant record above.

Put $X_v=C(A\cup\{v\})\setminus A$. Any set containing $v$ costs at least $c(X_v)$. Write $x=|X_v|$ and $E=E_A(X_v)$. If $x<L+B$, positivity gives $E/x<\beta$, hence $E/x\le P_0/L$. Strict inequality costs at least $1/L$ by integrality. Equality forces $L\mid x$ by the determinant, so costs at least $1/(L+B)$. If $x\ge L+B$, passing gives
\[
 c(X_v)>h(L+B)-h(B)\ge (L-1)(\beta-P_0/L)\ge1/(4B).
\]
Here the first $L-1$ increments after $B$ are on the plateau. The test consists of at most $n$ closures and comparisons with the table.
\end{proof}

\begin{lem}[Height, gaps and principal closures]\label{flows:lem:gaps}
Let $h(Z)\ge\delta(A)+\phi r$ with $1\le Z\le n$, $0<\phi\le1$, $r>0$. For every nonempty $X\subseteq V_A$ of positive cost with $A\cup X$ passing,
\begin{equation}\label{flows:eq:height}
 c(X)\ge \frac{\phi r}{2}\min(1,|X|/Z),\qquad
 c(X)\ge\phi r\quad\text{if }|X|\ge Z.
\end{equation}
Consequently a subprobability $P$ with $P(X)\le\kappa |X|/Z$, $\kappa\ge1$, satisfies the density test of Proposition~\ref{flows:prop:normalized} with $C_P=2\kappa/\phi$ at a closed $A$.

Assume $A$ closed and $0<\eta\le\phi/8$. For a residual flat $F\subsetneq X$ with $c(F)\le\eta r$ and $A\cup X$ passing, the following bounds hold.
\begin{enumerate}
\item For integers $p'>B\beta$, $B>0$, put $M=(p'-B\beta)^{-1}$. If $Z\le M$, then $c(X)-c(F)\ge\min(\eta r,1/(2B))$. Every nonempty set of size at most $M/2$ costs at least $1/(2B)$, irrespective of passing.
\item At a listed pair $L=L_i,B=B_i$, if $Z\le B$, then $c(X)-c(F)\ge\min(\eta r,1/(L+B))$.
\end{enumerate}
For $v\in V_A$ put $J_v=\{u\in V_A:X_u=X_v\}$. At a listed pair, $|X_v|\le B-1$ and $c(X_v)<1/L$ imply that $|J_v|$ is a positive multiple of $L$.
\end{lem}

\begin{proof}
Write $l=|X|$. Passing gives $h(l)\le\delta(A)+c(X)$, proving the large-set bound. If $c(X)<\phi r/2$, then $l<Z$. Since $E_A(X)/l<\beta<\gamma$, this fraction is at most $r(l)$. Hence
\[
 \phi r/2<h(Z)-h(l)\le(Z-l)(\beta-r(l))
 \le (Z-l)c(X)/l .
\]
This proves \eqref{flows:eq:height}, including the general height test with $\phi r=2\zeta$ for any $\zeta>0$. The density assertion follows by taking the minimum with unit total mass.

For the upper comparison the integer
\begin{equation}\label{flows:eq:integer}
 k(X)=p'|X|-BE_A(X)=Bc(X)+|X|/M
\end{equation}
is positive on nonempty sets, giving the small-set bound. For either gap, $c(X)\ge2\eta r$ suffices. Otherwise \eqref{flows:eq:height} gives $|X|<Z/2$. Closedness gives $c(X)>c(F)$, so $k(X)-k(F)$ is a positive integer. Subtracting $(|X|-|F|)/M<1/2$ proves the first gap.

For the second put $g=\beta-\lambda_i$ and $f(Y)=\lambda_i|Y|-E_A(Y)$. The determinant and mediant give
\[
 1/(L(L+B))\le g<1/(LB),\qquad Lf(Y)\in\mathbb Z .
\]
With $l=|X|-|F|<B$, the positive difference $c(X)-c(F)$ equals $j/L+gl$ for an integer $j$. A negative $j$ would give a negative difference. A positive $j$ pays at least $1/L$, and $j=0$ forces $L\mid l$, giving at least $gL\ge1/(L+B)$.

For the last assertion put $D=X_v$. On every subset $Y\subseteq D$, $f(Y)\ge0$, since a value at most $-1/L$ would give $c(Y)<0$. If $u\in D$, monotonicity and idempotence give $X_u\subseteq D$, and minimization gives $c(X_u)\le c(D)$. Thus $0\le f(X_u)<1/L$ forces $f(X_u)=0$, including $f(D)=0$. The union $D'$ of all proper $X_u$ inside $D$ also has $f(D')=0$. In fact,
\[
 f(Y)+f(Y')=f(Y\cup Y')+f(Y\cap Y')
              +e(Y\setminus Y',Y'\setminus Y),
\]
so successive unions of zero sets inside $D$ have value zero. Both $|D|$ and $|D'|$ are divisible by $L$. A vertex of $D'$ has principal closure inside a proper $X_u$, whereas every vertex of $D$ with smaller closure belongs to $D'$. Hence $J_v=D\setminus D'$ contains $v$ and has the required size.
\end{proof}

\begin{prop}[The quarter-height test]\label{flows:prop:quarter}
Fix an upper $B=B_i$, $M=M_i$, a closed $A$ with $V_A\ne\varnothing$, and a positive rational $s$ with $h(Z)\ge\delta(A)+s/4$ at some integer $1\le Z\le\min(n,M)$. Given a rational subprobability $P$ on $V_A$, $0<\epsilon\le1/4$ and $C'\ge1$ rational, put
\[
 a=\epsilon/4,\qquad b=\max(128,32C'/\epsilon),\qquad
 \lambda=\min(1/64,1/(2Bs)).
\]
There is a polynomial-time procedure returning a checked violation, a failure report, or sites $S$ and a nonnegative measure $Q$ supported there with
\begin{equation}\label{flows:eq:quarter}
\begin{gathered}
 |S|\le32\max(64,2Bs)/\epsilon,\qquad Q(V_A)\le P(V_A),\\
 P(X)-\epsilon/2-\epsilon c(X)/(2s)\le Q(X)\le2bc(X)/s
 \qquad(X\subseteq V_A).
\end{gathered}
\end{equation}
Failure is excluded if $P(X)\le C'\min(1,|X|/M)$ on all sets. In the last outcome the closures $C(A\cup T')$, $T'\subseteq S$, can be listed in $2^{|S|}\dxFlowspoly(n+\text{input length})$ time. At a correct anchor with $s=r_A$ they include a closed $A'$ between $A$ and $U$ with gain at least $s(P(W)-\epsilon)/(2b)$, hence at least $s/(4b)$ if $P(W)\ge3/4$.
\end{prop}

\begin{proof}
Use Proposition~\ref{flows:prop:normalized} with normalization $s$, $\phi=1/4$ and $\eta=1/64$. By \eqref{flows:eq:height}, a passing extension costs at least $(s/8)\min(1,|X|/Z)$, hence at least $(s/8)\min(1,|X|/M)$, and at least $s/4$ above size $Z$. In a gap failure $c(X)<s/32$, so passing would give $|X|<M/4$. The positive integer difference in \eqref{flows:eq:integer} would then give $B(c(X)-c(F))>3/4$, contradicting the failed gap. For a mass failure on a passing flat, $\min(1,|F|/M)\le16/b$, whence $P(F)\le16C'/b\le\epsilon/2$ under the density promise.

Test the indicated set in each failure case, reporting failure only if it passes. The fourth outcome of Lemma~\ref{flows:lem:switch} gives \eqref{flows:eq:quarter}. Each listed set takes one closure, and \eqref{flows:eq:progress} gives the gain.
\end{proof}

\subsection{Boundary labels and clean observations}

We use the upper residual network of Section~\ref{sec:tech-base} at $p/q>\beta$, with $b_D=d$, $c_D=pd-qp^*>0$ and $M=b_D/c_D$. Its labels are its individual unit arcs. For $X\subseteq V_A$ put $\mu(X)=|X|/M$ and $\psi(X)=|\partial X|-\mu(X)=q c(X)$, where $\partial X$ consists of the exits of $X$. At a correct anchor $W$ is a target, meaning that every proper superset has larger $\psi$ and every cheaper proper subset has size less than $|W|/2$. The slot lists have $b_D$ entries per label, each a vertex or $\bot$. For every $X$ there are good slots, all on $\partial X$, holding each vertex of $X$ exactly $c_D$ times and no other vertex. The lists are computed independently of $X$.

\begin{prop}[Cuts and slots of a target]\label{flows:prop:boundary}
Let $D$ be a loopless unit-arc network on $V\cup\{t\}$ with $m_D$ labels, no arcs out of $t$, and $\psi(X)=|\partial X|-c_D|X|/b_D\ge0$ for all $X\subseteq V$, where $b_D,c_D$ are positive integers. Write $M=b_D/c_D$. The largest minimizing closure for $\psi$ is computable in polynomial time in $|V|+m_D$ and the bit lengths of $b_D,c_D$. Forcing a vertex outside the closure increases its cost strictly, by more than $1/2$ if the size gain is less than $M/2$.

Let $W$ be a target, $Z=\partial W$, $P_x$ the reach set of $x\in W$ in $D-Z$, and $J_x=\partial P_x$. Write $T_S$ for the vertices unable to reach $t$ in $D-S$. Then $T_Z=W$, $P_x\subseteq W$, $J_x\subseteq Z$, and for $S\subseteq Z$,
\[
 T_S=\{x\in W:J_x\subseteq S\},\qquad
 \partial T_S=\bigcup_{x\in T_S}J_x\subseteq S .
\]
If $x$ reaches $t$ in $D$, $J_x$ belongs to the family $\dxFlowsSep_D(x,l)$ of important separating cuts of size at most $l$ whenever $l\ge|J_x|$. Otherwise $J_x=\varnothing$. Each $e\in Z$ belongs to $J_x$ for a set of $x$ of volume at least $\min(1,\mu(W)/2)$.

Given roots $R$ and an integer $H\ge1$, one can list at most $2^{3H+5}$ sets or pairs $(W',\partial W')$ with their $T_{\partial W'}$, in $2^{3H+5}$ times polynomial time in the network and binary input lengths. If $R\subseteq W$ and $\psi(W)<H$, the list contains a subset of $W$ of volume at least one, or a pair with
\[
 \mu(W')<1,\quad R\subseteq W'\subseteq T_S\subseteq W,\quad
 S=\partial W'=\partial T_S\subseteq Z,\quad |S|<\psi(W)+1.
\]
The slot lists above exist in this generality and take $\dxFlowspoly(|V|+m_D+b_D+c_D)$ time.
\end{prop}

\begin{proof}
Subtracting modular volume preserves submodularity. In the closure computation give the labels capacity $b_D$, supply every nonroot with $c_D$ and force roots by supply $b_Dm_D+1$. A source side containing the roots costs $b_D\psi(X)+c_D|V|$, and omitting a root costs more than the cut at $V$. The largest minimum cut argument of Lemma~\ref{flows:lem:switch} gives the closure and its monotonicity and idempotence. Adding an outside vertex increases cost by maximality, and the cut size increases by a positive integer. This proves the claimed half-unit bound. For roots inside $W$ the closure lies inside $W$ by submodularity with $W$ and the strict superset condition, and costs at most $\psi(W)$.

For any deleted set $S$, $\partial T_S\subseteq S$, since an undeleted exit would give a path to $t$. Thus $T_Z\supseteq W$ costs at most $\psi(W)$, proving equality. Reachability gives $P_x\subseteq W$ and $J_x\subseteq Z$. Every exit of $P_x$ has its tail reachable without $Z$ and its head outside $W$, hence able to reach $t$ without $Z$. This proves the formula for $T_S$. For $x\in T_S$, $P_x\subseteq T_S$, so every arc of $J_x$ exits $T_S$. Conversely an exit with tail $u$ belongs to $J_u$.

The reach set after deleting $J_x$ is $P_x$. Suppose a separating cut $I$ of size at most $|J_x|$ has reach set $Q\supsetneq P_x$. Delete $(Z\setminus J_x)\cup I$. No vertex of $W$ can escape, since the first surviving exit of $W$ would start in $P_x\subseteq Q$ and yield a path from $x$ avoiding $I$. Nor can any vertex of $Q$ escape. A path in $Q$ leaving $P_x$ crosses $J_x$, so $Q$ meets the complement of $W$. This gives a proper superset of $W$ with no more exits, a contradiction. Each arc of $J_x$ is necessary by reachability of its tail and the path from its head outside $W$. This proves importance and hence membership in the separating family \cite[\S~8.5, Definition~8.34, Proposition~8.35 and Theorem~8.36, p.~272]{CFKLMPPS15}. If $t$ is unreachable there can be no such exit. For $e\in Z$, removing from $W$ the vertices seeing $e$ leaves $T_{Z\setminus\{e\}}$ and saves at least one exit. If the removed volume is less than one, this decreases $\psi$, so the removed volume exceeds $\mu(W)/2$.

For the list, close the current roots to $W'$, initially with no marked arcs. Output $W'$ if its volume reaches one. Otherwise choose the first unmarked exit with head different from $t$, and branch on marking it or forcing its head as a root. If none exists output the pair and its unreachable set. Truncate unresolved branches at depth $3H+3$. Along the branch forcing precisely the heads in $W$, closures grow inside $W$ and marked arcs remain distinct exits. At an unresolved node there are at most $H$ marks since $|\partial W'|<H+1$. At most one force gained $M/2$ vertices, and fewer than $2H$ other forces occurred by the half-unit bound and nonnegativity. Thus this branch cannot be truncated. At a pair leaf all exits belong to $Z$, so $W'\subseteq T_S\subseteq W$ and every exit of $W'$ still exits $T_S$. The boundary formula gives equality and $|S|=\psi(W')+\mu(W')<\psi(W)+1$. Counting the binary tree gives the asserted bounds.

For slots, reverse every label with capacity $b_D$, supply from $t$ and put demand arcs of capacity $c_D$ from every vertex to a new sink. A cut with vertex set $X$ on the sink side costs $c_D|V|+b_D\psi(X)$. An integral maximum flow saturates the demands. Discard cycles and split the path decomposition \cite[Theorem~3.5]{AMO93} into unit paths. Assign each passage along a reversed label a distinct slot of that label holding the path's last vertex before the sink. Fill unused slots with $\bot$. For paths ending in $X$, take the last entrance into $X$. These passages give the promised good slots, exactly $c_D|X|$ in total, of which $c_D|X\cap Y|$ hold vertices of any $Y$. The path and slot counts give the time bound.
\end{proof}

\begin{prop}[Clean labels]\label{flows:prop:clean}
At a correct anchor take $p=p_{2i+1}$, $q=B_i=B$, $M=M_i$ and $K=Br_A$. If $s_e(v)$ counts the slots of label $e$ holding $v$, put
\[
 P_e(v)=\frac{\min(s_e(v),c_D)}{b_D}.
\]
Then $P_e(X)\le\min(1,|X|/M)$. Let $g_e$ be the fraction of slots of $e$ good for $W$. We have $P_e(W)\ge g_e$, $g_e=0$ off $\partial W$ and
\[
 \sum_{e\in\partial W}(1-g_e)=K.
\]
Fewer than $4K$ boundary labels have $g_e<3/4$. If $g_e\ge3/4$ and $h(Z)\ge\delta(A)+r_A/4$ for some $1\le Z\le\min(n,M)$, the quarter-height test gives a violation or at most $2^{128\max(64,2K)}$ closures including one inside $U$ of gain at least $r_A/512$.
\end{prop}

\begin{proof}
Each label holds at most $b_D$ vertices with multiplicities. Capping at $c_D$ retains all its good occurrences of each vertex and bounds the point mass by $1/M$. The good fractions sum to $|W|/M$ by Proposition~\ref{flows:prop:boundary}. Subtract from $|\partial W|=K+|W|/M$ and count the deficits exceeding $1/4$. Apply Proposition~\ref{flows:prop:quarter} with $\epsilon=1/4$, $C'=1$ and $b=128$.
\end{proof}

\subsection{Persistent observation at one upper scale}

The same observation can be used after the anchor changes. At each new anchor we restrict the original measure to $V_A$. In particular, mass outside $U$ never increases. The calculation \eqref{flows:eq:progress} controls both the gain and the mass on false sites.

\begin{thm}[Persistent clean-slot search]\label{flows:thm:psearch}
The procedure $\mathrm{PSEARCH}$ takes the graph, table, a rational guess $d_0$, an anchor $A_0$, a binary index $i$, rational weights $\pi$ on $V_{A_0}$ and an integer budget $Q_P\ge0$. Put $K_A=B_i r_A$ and
\[
 c_P(A)=\max(16384,\lceil128K_A\rceil)+1 .
\]
It lists violating and stopped leaves with their charges. For all inputs its tree has at most $2^{2Q_P+3}$ nodes and the time is at most
$2^{3Q_P+3}(n+b_{\rm in}+Q_P)^{c_1}$ for an absolute $c_1$, where $b_{\rm in}$ counts the bits of the table, $d_0,\pi,i$.

Assume $d_0=\delta(U)$, $A_0\subsetneq U$ is closed and passing, $0\le i\le\rho$, and
\[
 0\le\pi(v)\le1/M_i,\qquad \pi(V_{A_0})\le1,\qquad
 \pi(U\setminus A_0)\ge3/4,\qquad Q_P\ge2^{28}(1+K_{A_0}).
\]
Then the list contains a violation or a closed passing $A_0\subseteq A\subsetneq U$ of charge at most $2^{28}(1+K_{A_0})$ satisfying
\begin{equation}\label{flows:eq:pstop}
 |A\setminus A_0|\ge M_i/100
 \quad\text{or}\quad h(L_{i+1})<\delta(A)+r_A/16 .
\end{equation}
In the latter case the path consists of strictly increasing closed passing anchors in $U$. Each step costs $c_P(A)$ and replaces $r_A$ by less than $(1-1/4800)r_A$. Every step except possibly the last starts with $K_A\ge1/2$.
\end{thm}

\begin{proof}
Reject negative weights, total mass above one and indices outside the computed range by returning the empty list. Start at $(A_0,0)$. At $(A,c_0)$ first record a violating $A$ as a leaf. Otherwise discard the node if $A$ is not closed, $V_A$ is empty, $r_A\le0$ or $A_0\not\subseteq A$. Record a stopped leaf if \eqref{flows:eq:pstop} holds. At every remaining node use Proposition~\ref{flows:prop:quarter} with
\[
 Z=L_{i+1},\qquad s=r_A/4,\qquad
 \epsilon=1/8,\qquad C'=1,\qquad P=\pi|_{V_A}.
\]
The unsuccessful stopping test supplies the required height. A checked violation gives a single child with charge $c_0+1$, and failure gives no child. For sites $S$, create all children $C(A\cup T')$, $T'\subseteq S$, with charge $c_0+c_P(A)$ if this is at most $Q_P$. Otherwise discard this branch.

Here $b=256$ and $|S|\le\max(16384,128K_A)\le c_P(A)-1$. A charge increment $j$ gives at most $2^{j-1}$ choices. Only a violating child can exceed the budget, by at most one. Counting the $2^{l-1}$ compositions of each positive total $l$ gives at most $1+\sum_{l=1}^{Q_P+1}2^{l-1}2^l\le2^{2Q_P+3}$ nodes. Each node costs polynomial time plus at most $2^{Q_P}$ closure computations. The table supplies the scale comparisons in polynomial time, including the range check on the binary index. This proves the unconditional time bound.

On a correct active path the pointwise bound excludes failure. At such a node $\pi(W)\ge3/4-|A\setminus A_0|/M_i>37/50$. With the indicated normalization, \eqref{flows:eq:quarter} gives
\[
 Q(W)>37/50-1/16-1/4=171/400,\qquad
 Q(X)\le2048c(X)/r_A .
\]
Thus the child using $S\cap W$ gains more than $r_A/4800$ by the support calculation in \eqref{flows:eq:progress}. It is closed inside $U$ and either violates or is a proper passing subset. In the latter case the increment $X$ costs less than $r_A$, by closedness of the child. If $K_A<1/2$, \eqref{flows:eq:integer} forces $|X|>M_i/2$, so the child stops.

Follow these children provisionally ignoring the budget. The increasing anchors give a finite path, with $K_A$ decreasing geometrically. At $K_A\ge1/2$ the price is at most $16386+128K_A\le32900K_A$. Their total is at most $32900\cdot4800K_{A_0}=157920000K_{A_0}$. The possible last smaller step costs at most $16385$. These prices fit $2^{28}(1+K_{A_0})$, so all required children are explored. A direct violation is always recorded through its single child. This proves the assertion, in particular for each clean label of Proposition~\ref{flows:prop:clean} fixed at $A_0$.
\end{proof}

\subsection{Observation across successive scales}

We use the windowed deficit estimate of Section~\ref{sec:tech-base}. With $\theta(v)$ the largest listed scale at most $v$, for integers $1\le Y<T\le n$ it reads
\begin{equation}\label{flows:eq:deficit}
 \sum_{j=Y+1}^{T}\theta(j-1)(\beta-r(j))
 \le8(1+\log(T/Y)).
\end{equation}

\begin{thm}[Persistent observation]\label{flows:thm:obs}
Let $Y=B_{i_0}$ be a listed upper, $Y<T\le n$ an integer endpoint and $0<\sigma\le1/2$ rational. Given the graph, table, scale data, $A_0$, a rational guess $d_0$ and a rational subprobability $\pi$ on $V_{A_0}$, put
\[
 p_\sigma(A)=\delta(A)+\sigma r_A,\qquad
 K=\max(0,Yr_{A_0}),\qquad
 N=2^{26}\lceil1/\sigma\rceil^2
       \bigl(2+\lceil K\rceil+\lceil\log(T/Y)\rceil\bigr).
\]
There is a deterministic procedure $\mathrm{OBS}$ leaving $\pi$ unchanged that lists at most $4^N$ sets in time $(n+1)4^N$ times a polynomial in $n$ and the total input length.

Assume $d_0=\delta(U)$, $A_0\subseteq U$ is closed and passing, and
\[
 \pi(U\setminus A_0)\ge1-\epsilon_0,\qquad
 \epsilon_0\le Y/(200T),\qquad
 \pi(X)\le2|X|/T\quad(X\subseteq V_{A_0}).
\]
The list contains a violation or a closed passing $A_0\subseteq A\subseteq U$ with
\begin{equation}\label{flows:eq:obsstop}
 p_\sigma(A)\ge h(T)\quad\text{or}\quad |A\setminus A_0|\ge T/100 .
\end{equation}
For fixed $\sigma$ the list size is $2^{O(1+K+\log(T/Y))}$. The choices $\sigma=1/16$ and $\sigma=1/2$ give respectively $p(A)=\delta(A)+r_A/16$ and $\delta(A)+r_A/2$.
\end{thm}

\begin{proof}
Put $\phi=\sigma/4$, $\eta=\sigma/32$ and $q_\sigma(A)=\delta(A)+2\phi r_A$. Explore the root $A_0$ with remaining budget $N$. Output a violating node immediately. Otherwise return if $r_A\le0$, and output $A$ if \eqref{flows:eq:obsstop} holds. At a continuing node require closedness and a successful final-slope allocation. Use $r=r_A$ and $P=\pi|_{V_A}$.

\paragraph{Choice of comparison}
Use the first applicable rule below. When $q_\sigma(A)\ge h(Y)$ let $j$ be the largest index with $h(\ell_j)\le q_\sigma(A)$.
\begin{enumerate}
\item[(H0)] If $q_\sigma(A)<h(Y)$ use upper $B=Y$.
\item[(H1)] If $j=2i+1$ use upper $B=B_i$.
\item[(H2)] If $j=2i+2$ and $h(L_{i+1})\ge\delta(A)+\phi r$, use upper $B=B_i$.
\item[(L)] If $j=2i$, $0\le i\le\rho$, use $L=L_i$, $B=B_i$, $Z=\min(B,T)$ and $R=Z/L$, requiring $Z>L$.
\end{enumerate}
Discard the call if no rule applies. In the three upper cases write $L'=L_{i+1}$ for the lower following $B$ and $M=M_i$. Use the following parameters in the normalized switching procedure.
\[
\begin{array}{c|cccc}
 &\lambda&\epsilon&a&b\\ \hline
 \text{upper}&\min(\eta,1/(2Br))&1/8&1/16&128/\sigma\\
 \text{lower}&\min(\eta,1/((L+B)r))&w/4&w/32&64/(\sigma w)
\end{array}
\qquad w=\frac1{10(1+R)}
\]
Here $w$ is needed only in the lower case. At a gap or mass failure output the indicated union with $A$ and return. Its violation status can be checked directly. On success write $S,Q$ for the sites and measure. In an upper case take as children all $C(A\cup T')$ with $\varnothing\ne T'\subseteq S$, at price $\max(1,|S|)$.

\paragraph{Branching at a lower scale}
Partition $\{v\in S:Q(v)>0\}$ by equality of $X_v$. Use the first vertex of each class as representative. A class is heavy if its $Q$-mass exceeds $w$. It is high if its representative $v$ satisfies $|X_v|\ge Z/2$ or $c(X_v)\ge1/L$. If any classes are heavy, take just the closure over $A$ of all heavy representatives, at price zero.

Otherwise take each high representative separately as a root. Order the remaining classes $D_1,\ldots,D_k$, and put $x_0=0$, $x_j=x_{j-1}+Q(D_j)$. For $0\le u<w$ take the classes whose half-open intervals $[x_{j-1},x_j)$ meet $u+w\mathbb Z$. Use their representatives together as roots whenever this selection is nonempty. It suffices to try
\[
 u\in\{0\}\cup\{x_j-w\lfloor x_j/w\rfloor:0\le j\le k\},
\]
since the selection is constant from each endpoint up to the next, including the left endpoint. With $l>0$ children the price is $\max(1,\lceil\log l\rceil)$.

Return if there are no children or if the price exceeds the remaining budget. Otherwise explore every child with that price subtracted. All choices of orders can be fixed in advance. Even on wrong guesses each child strictly extends $A$ and has been closed. A zero-price call has one child, and a positive price $j$ permits at most $2^j$ children. Induction on subtree height bounds the number of leaves at remaining budget $N'$ by $4^{N'}$, since $2^j4^{N'-j}\le4^{N'}$. There are at most $(n+1)4^N$ calls. Each costs polynomial work plus polynomial work per child, with the upper price checked before enumeration. The grid uses at most $k+2$ rational evaluations. This proves the unconditional bounds. No promise about containment in $U$ is used in generating the lists.

\paragraph{Progress at a correct call}
Assume the hypotheses of the theorem and $A_0\subseteq A\subseteq U$ closed and passing. If the call continues then $r>0$, $h(T)>p_\sigma(A)$ and
\[
 P(V_A\setminus W)\le\epsilon_0,\qquad
 P(W)\ge1-\epsilon_0-2|A\setminus A_0|/T>0.975 .
\]
Lemma~\ref{flows:lem:gaps} at $T$ gives $C_P=4/\sigma$. In (H0) and (H1), $h(L')>q_\sigma(A)$, and in (H2) the required height at $L'$ is explicit. Thus $L'\le M$ gives the upper gap. Outside (H0) the index $j$ is at least $2i_0+1$ and cannot be terminal because $h(d)=h(n)>q_\sigma(A)$. If both upper rules fail, $j=2i$ with $i\ge i_0+1$, and failure of (H2) for the preceding upper gives $h(L)<\delta(A)+\phi r$. Consequently
\begin{equation}\label{flows:eq:lowerwindow}
 \phi r<h(Z)-h(L)\le(Z-L)(\beta-\lambda_i)<Z/(LB)\le1/L .
\end{equation}
Here $h(Z)>q_\sigma(A)$ follows from the maximality of $j$ and the stopping test. Hence $Y<L<Z\le T$, $1<R<T/Y$, $r<4/(\sigma L)$ and $(L+B)r<8R/\sigma$. The lower gap follows from Lemma~\ref{flows:lem:gaps}.

Both parameter rows satisfy $2b\ge a$, $b\ge2/\eta$ and $b\ge4C_P/\epsilon$. Thus all three exceptional outcomes are violations by Proposition~\ref{flows:prop:normalized}. In an upper success \eqref{flows:eq:progress} gives a child inside $U$ with gain at least
\[
 r(0.975-3/16)\sigma/256>\sigma r/400.
\]
The strict gain ensures a nonempty root set. If $Br\le1/2$ and this child passes, its increment costs less than $r$ by closedness, so its size exceeds $M/2$ by \eqref{flows:eq:integer}. The price is at most $128\max(32/\sigma,2Br)$.

In the lower case $w>Y/(20T)$, so $\epsilon_0<w/10$. Now \eqref{flows:eq:progress} gives $Q(V_A\setminus W)\le\epsilon_0+3w/16<w/2$ and $Q(W)>0.975-3w/16>3/4$. Each class is entirely in $W$ or entirely outside, since $v\in W$ exactly when $X_v\subseteq W$. Call the former classes true. All heavy classes are true, so the zero-price child lies inside $U$. If there are no heavy classes and a high class is true, choose its single-root child.

In the remaining case $x_k>3/4$. Each interval has length at most $w$ and contains at most one point of the shifted grid. The first $\lfloor x_k/w\rfloor$ nonnegative grid points lie in distinct intervals, so every selection has size at least $7.5(1+R)-1>R$. Reduction modulo $w$ maps each interval injectively onto a set of measure its length. Thus shifts selecting any false class have measure less than $w/2$. Some tested endpoint selects only true classes. Each chosen representative has $|X_v|<Z/2\le B/2$ and $c(X_v)<1/L$, so its atom $J_v$ has at least $L$ vertices by Lemma~\ref{flows:lem:gaps}. Distinct atoms are disjoint and the child contains them all. Its gain in size exceeds $RL=Z$.

By \eqref{flows:eq:lowerwindow} the lower support has size at most
\[
 (256/w)\max(32/\sigma,(L+B)r)\le81920(1+R)^2/\sigma .
\]
There are at most $|S|+k+2\le2^{18}(1+R)^2/\sigma$ children. Thus a positive lower price is at most $19+2\log(1+R)+\log(1/\sigma)$.

\paragraph{Amortizing the upper prices}
Follow the indicated correct children provisionally without a budget until a violation or a stopping test. Anchors strictly increase, so this path is finite. At its continuing nodes $\delta$ increases and $r$ decreases. Both $q_\sigma=d_0-(1-\sigma/2)r$ and $p_\sigma=d_0-(1-\sigma)r$ increase, as does the largest eligible scale index whenever defined. Put $D=\log(T/Y)$.

Every upper used lies in $[Y,T)$, since in (H1) and (H2) $h(B)\le q_\sigma<h(T)$. Doubling leaves at most $1+D$ such uppers. At most two calls with $Br\le1/2$ can occur at the same upper. If a third followed, the first two passing children would each have gained more than $M/2$ vertices. Passing at the third would give $\delta(A)\ge h(L')$, excluding all three upper rules for this $B$. Each such cheap call costs at most $4096/\sigma$. All other upper calls cost at most $8192Br/\sigma$.

The geometric decrease of $r$ at upper calls bounds the sum of $Yr$ over (H0) by $400K/\sigma$. For the other two rules put $\omega(x)=\theta(j-1)$ on $[h(j-1),h(j))$, $Y<j\le T$. Its integral over $[h(Y),h(T))$ is at most $8(1+D)$ by \eqref{flows:eq:deficit}. Each interval
\[
 I_A=[q_\sigma(A),p_\sigma(A))
 \subseteq[\max(h(Y),h(B)),h(T))
\]
has length $\sigma r/2$ and $\omega\ge B$ there, since $h(j)>h(B)$ implies $j-1\ge B$. For fixed $x\in I_A$ put $y=d_0-x>0$. Membership requires
\[
 y/(1-\sigma/2)\le r_A<y/(1-\sigma).
\]
If two such calls are separated by $g$ upper steps, counting the first, then $(1-\sigma/400)^g>(1-\sigma)/(1-\sigma/2)$. Taking natural logarithms gives $g<400$, since $\ln((1-\sigma/2)/(1-\sigma))\le\sigma/(2(1-\sigma))\le\sigma$. Thus the intervals overlap at most $400$ times. Integrating gives $\sum Br\le6400(1+D)/\sigma$ over (H1) and (H2). The entire upper price is at most
\begin{align*}
 \Pi_H
 &\le \frac{8192(1+D)}{\sigma}
   +\frac{8192}{\sigma^2}\bigl(400K+6400(1+D)\bigr)\\
 &\le \frac{52432896(1+D)+3276800K}{\sigma^2}.
\end{align*}

\paragraph{Amortizing the lower prices}
Fix $L=L_i$ and its $Z$. Once a passing anchor has size at least $Z$, no later continuing call can use this lower. For $Z=B$, passing raises $\delta$ to at least $h(B)$, and for $Z=T$ it forces a stop. Hence there is at most one chosen grid step and at most two chosen high steps of cost increment below $1/L$, since each of the latter gains at least $Z/2$ vertices. If $k'$ chosen high steps have cost increment at least $1/L$, the first $k'-1$ decrease $r$ by at least $1/L$ each. By \eqref{flows:eq:lowerwindow} and positivity at the last, $k'<1+4/\sigma$. There are at most $4/\sigma+4$ positive-price steps at this lower.

The possible lowers satisfy $i\ge i_0+1$ and $L_i<T$. There are at most $1+D$ by doubling, and the intervals $(L_i,\min(B_i,T)]$ are disjoint inside $(Y,T]$. Thus $\sum_i\log R_i\le D$. Using $\log(1+R)\le1+\log R$ gives
\[
 \Pi_L\le(4/\sigma+4)(23+\log(1/\sigma))(1+D)
       \le75(1+D)/\sigma^2 .
\]
The last bound uses $\sigma\le1/2$ and $\sigma\log(1/\sigma)\le1$. Forced heavy steps cost zero. Therefore $\Pi_H+\Pi_L\le2^{26}\sigma^{-2}(1+K+D)\le N$. Every chosen step fits its remaining budget. The path ends either in a checked violation or at a correct anchor satisfying \eqref{flows:eq:obsstop}.
\end{proof}

\subsection{Routing packets on fractional arcs}

The upper comparison also gives a way to spread a source measure without losing control of its mass on the target.

\begin{prop}[Forest routing]\label{flows:prop:packets}
In the general unit-arc setting of Proposition~\ref{flows:prop:boundary}, put $n'=|V|$, $w_v=1/M$ for $v\in V$ and $w_t=\lceil n'/M\rceil-n'/M$. One can compute a flow $f$ on $D$ of divergence $1/M$ at each vertex of $V$, with $0\le f_a\le1$, whose fractional arcs form an undirected forest. For $c_a=\min(f_a,1-f_a)$,
\[
 \sum_{a\in\partial X\cup\partial^-X}c_a\le\psi(X)
 \qquad(X\subseteq V),
\]
where $\partial^-X$ consists of entrances to $X$.

One can also compute at most $2\lceil n'/M\rceil\le2(n'/M+1)$ packets with centers $z_j\in V\cup\{t\}$, masses $1/2\le h_j\le1$, and nonnegative rational transfers $\tau(o,j)$ satisfying
\[
 \sum_j\tau(o,j)=w_o,\qquad \sum_o\tau(o,j)=h_j .
\]
For every $X\subseteq V$ simultaneously, writing $\omega(X)=\sum_{z_j\in X}h_j$, we have
\begin{equation}\label{flows:eq:disagreement}
 |\omega(X)-\mu(X)|\le
 \dxFlowsdis(X):=\sum_{\substack{o,j\\|\{o,z_j\}\cap X|=1\\o\ne z_j}}
 \tau(o,j)\le3\psi(X).
\end{equation}
Both constructions take deterministic time $\dxFlowspoly(n'+m_D+b_D+c_D)$. In the upper residual network the disagreement bound is $3q\delta_A(X)$.
\end{prop}

\begin{proof}
Supply $1/M$ from a new source to each vertex. A cut with vertex part $X$ costs $n'/M+\psi(X)$, so all supplies can be sent to $t$. Scale by $b_D$ for an integral flow and divide back. Conservation gives the slack identity
\begin{equation}\label{flows:eq:slack}
 \sum_{a\in\partial X}(1-f_a)+\sum_{a\in\partial^-X}f_a
 =|\partial X|-|X|/M=\psi(X).
\end{equation}
On any undirected cycle of fractional arcs, including a pair of parallel or antiparallel arcs, increase the forward flows and decrease the backward flows along a traversal by the largest common amount allowed. Divergences are preserved and at least one fractional arc becomes integral. No integral arc changes. After at most $m_D$ cancellations the fractional arcs form a forest, with all values still multiples of $1/b_D$. Each crossing fractional arc contributes at least $c_a$ to \eqref{flows:eq:slack}.

Root each component of the forest, including isolated vertices. The divergence at every $o$ is congruent to $w_o$ modulo one, also at $t$ where it is $-n'/M$. A component has integral total supply since all its crossing arcs are integral. For a subtree $T_v$ let $r_v$ be the fractional part of its supply and put $c_v=\min(r_v,1-r_v)$. At a root both vanish. Else the unique fractional arc $a_v$ across the subtree boundary gives $r_v\equiv\pm f_{a_v}\pmod1$, hence $c_v=c_{a_v}$.

We route signed transfers from children to parents, leaving at each vertex a mass either zero or at least $1/2$. The balance is initial supply plus child transfers minus export to the parent. We prove from the leaves upwards that each subtree admits one of two choices. A passive subtree has $r_v\le3/4$ and can export $r_v$. An active subtree can export any $x\in[-c_v,c_v]$. In either case the absolute export is at most $3c_v$, since $r_v\le3(1-r_v)$ for $1/2<r_v\le3/4$.

At $v$ take the prescribed passive exports and initially take from every active child the representative of its residue of least absolute value, choosing the positive one in a tie. These exports are allowed. Their sum with $w_v$, denoted by $S$, lies in $r_v+\mathbb Z$. If $S\ge r_v+1$, every permitted active export $x$ leaves $S-x\ge1/2$. If $S=r_v>3/4$, it leaves at least $2r_v-1>1/2$. If $S=r_v\le3/4$, export $r_v$ and leave zero.

It remains that $S\le r_v-1\le-c_v$. Varying the active child exports gives an interval of possible sums centered at $w_v$ plus the passive exports, a nonnegative number. Since it contains $S$, reflection about its midpoint shows that it contains $[-c_v,c_v]$. For any requested $x$ in this interval raise the active exports successively from their left endpoints until the sum is $x$. Leave zero at $v$. This makes the subtree active and completes the induction, including leaves. Request zero at each root and resolve the choices downwards. All resolved transfers are multiples of $1/b_D$, and each forest edge carries at most $3c_a$ in absolute value.

Orient nonzero transfers in their actual directions. Adjoin supply and demand arcs for the initial and retained masses. The path decomposition \cite[Theorem~3.5]{AMO93} gives masses $\lambda(o,z)$ transported from $o$ to $z$, allowing local retention. The oriented forest has no cycles, and the paths through each edge carry exactly its absolute transfer. Split every positive retained mass $h(z)$ into $\lceil h(z)\rceil$ packets of equal size, dividing each incoming $\lambda(o,z)$ equally among them to define $\tau$. The sizes lie in $[1/2,1]$, since for $h(z)>1$ the ratio $h(z)/\lceil h(z)\rceil$ exceeds $(\lceil h(z)\rceil-1)/\lceil h(z)\rceil$. Total mass is $\lceil n'/M\rceil$, giving the packet count.

A pair counted in $\dxFlowsdis(X)$ has every transporting path crossing the forest boundary of $X$. Summing the absolute transfers there costs at most $3\psi(X)$ by \eqref{flows:eq:slack}. The two marginals agree on pairs with both endpoints in $X$, so their difference is bounded by the same disagreement. The construction is independent of $X$. Cycle cancellations, tree choices, path decomposition and splitting have polynomial size in the stated parameters.
\end{proof}

\subsection{Trials from source measures}

\begin{thm}[Observation trials]\label{flows:thm:trials}
Let $\mathcal E=(E_1,\ldots,E_l)$ be any list of nonnegative rational measures on $V$, given by their vertex values. Given the graph, table, $A$, positive integers $p,q$ and $\mathcal E$, the procedure $\mathrm{TRIALS}$ below outputs at most $l$ rational subprobabilities on $V_A$. With $b_T,b_{\mathcal E}$ the bit lengths of the table and measure list, it takes at most
\[
 (n+p+\operatorname{bitlen}(q)+b_T+b_{\mathcal E})^{c_2}
\]
bit operations for an absolute $c_2$, with polynomial output bit lengths. For $p/q>\beta$ and $M=(p-q\beta)^{-1}$ every output satisfies $\pi_k(X)\le2|X|/M$.

Assume $A\subseteq U$ is closed and passing, $p/q>\beta$, and some subfamily $\mathcal S\subseteq\{1,\ldots,l\}$ has sum $E=\sum_{k\in\mathcal S}E_k$ with $E(v)\le1$ on $V_A$ and $E(W)>0$. Some output with $k\in\mathcal S$ satisfies
\begin{equation}\label{flows:eq:trial}
 \pi_k(W)\ge1-\frac{E(V_A\setminus W)+3qMr_A}{E(V_A)}
 \ge1-\frac{E(V_A\setminus W)+3qMr_A}{E(W)} .
\end{equation}
For $T=L_j$, $1\le j\le\rho+1$, take $(p,q)=(p_{2j-1},q_{2j-1})$. The time is then at most $(n+b_T+b_{\mathcal E})^{c_3}$ for an absolute $c_3$, every output has density at most $2|X|/T$, and $3qMr_A\le6T^2r_A$. In particular, if
\[
 \frac{E(V_A\setminus W)+6T^2r_A}{E(W)}\le\epsilon_0 ,
\]
some trial has mass at least $1-\epsilon_0$ on $U\setminus A$ and this density bound.
\end{thm}

\begin{proof}
Compute $\beta=p^*/d$ and $C(A)$. Return the empty list if $A$ is not closed, $V_A$ is empty or $c_D=pd-qp^*\le0$. Test that every $\kappa(v)$ is nonnegative and that the integral allocation at $(p,q)$ saturates all edge supplies, of total $q|E(G-A)|$. Return the empty list on either failure. Use the resulting upper residual network with $b_D=d$. The cut formula gives $\psi(X)=qc(X)\ge0$ by closedness, so Proposition~\ref{flows:prop:packets} applies. At a correct anchor with $p/q>\beta$ all these tests succeed.

For each $k$ with $E_k(V_A)>0$, draw an origin according to the normalized restriction of $E_k$, choose packet $j$ with probability $M\tau(o,j)$, and draw a fresh origin from that packet. Compute the resulting measure on $V_A$ exactly, dropping any draw of $t$. Explicitly,
\begin{equation}\label{flows:eq:redraw}
 \pi_k(v)=\sum_{o\in V_A}\frac{E_k(o)}{E_k(V_A)}
                 \sum_j M\tau(o,j)\frac{\tau(v,j)}{h_j}.
\end{equation}
The packet probabilities sum to one by the origin marginal. Writing their mixture as $a_j$ and $\tau(X,j)=\sum_{v\in X}\tau(v,j)$, we get $\pi_k(V_A)\le\sum_j a_j=1$. Since $a_j\le1$ and $h_j\ge1/2$,
\[
 \pi_k(X)=\sum_j a_j\tau(X,j)/h_j
 \le2\sum_j\tau(X,j)=2|X|/M .
\]

For accuracy, use \eqref{flows:eq:redraw} with the unknown sum $E$. By linearity before normalization, $\pi_E$ is the mixture of the available $\pi_k$, $k\in\mathcal S$, with weights $E_k(V_A)/E(V_A)$. It suffices to bound its loss. Put $\widehat W=(V_A\setminus W)\cup\{t\}$. Origins outside $W$ contribute at most $E(V_A\setminus W)$ to $E(V_A)(1-\pi_E(W))$. For origins in $W$ and centers outside $W$, bound the probability of a fresh origin in $\widehat W$ by one and use $E(o)\le1$. For centers inside $W$, use $\sum_{o\in W}E(o)\tau(o,j)\le h_j$ before multiplying by $\tau(\widehat W,j)/h_j$. Thus
\begin{align*}
 E(V_A)(1-\pi_E(W))
 &\le E(V_A\setminus W)
   +M\sum_{z_j\notin W}\tau(W,j)
   +M\sum_{z_j\in W}\tau(\widehat W,j)\\
 &=E(V_A\setminus W)+M\dxFlowsdis(W)\\
 &\le E(V_A\setminus W)+3qMr_A .
\end{align*}
The two sums charge the two disjoint directions of disagreement in \eqref{flows:eq:disagreement}, including leakage to $t$. Some component of the mixture has loss no greater than the average. Since $E(V_A)\ge E(W)>0$, this proves \eqref{flows:eq:trial}.

On every input reaching the allocation, $p>q\beta\ge q$. The allocation has $O(n^2)$ nodes and arcs with capacities at most $p$. The residual network has at most $pn$ arcs, $d\le n$ and $c_D\le pd\le pn$. There are at most $2np+2$ packets. The polynomial-time flow and routing computations and the rational sums in \eqref{flows:eq:redraw} therefore have the stated bit bounds, including the initial comparison for an arbitrary binary $q$.

Finally the upper preceding $T=L_j$ is computable from the table, with $p\le2n$, $p/q>\beta$ and $q\le T\le M_{j-1}\le2T$. Substitution gives the polynomial bound with exponent $c_3$, density $2|X|/T$ and loss term at most $6T^2r_A$. Thus under the stated subfamily hypothesis and error bound, among at most $l$ trials there is an observation of mass at least $1-\epsilon_0$ on $U\setminus A$. For $\epsilon_0\le Y/(200T)$ and a listed upper $Y<T$, it meets both input promises of Theorem~\ref{flows:thm:obs} with $A_0=A$.
\end{proof}

\section{Residual atoms and jumps from diffuse mass}\label{sec:tech-atoms}
\label{atoms:sec:residual}

\subsection{Residual closures and allocation}

We first express the cost of a union of principal closures as a cut
capacity. The choice of which atoms impose closure conditions will
distinguish the two networks used below.

\begin{notation}\label{atoms:notation:residual}
Let $G$ be a simple graph on $V$, with $|V|=n\ge2$, and let
$1<\gamma<2$ be irrational. Write $r(j)$ for the largest rational
below $\gamma$ of denominator at most $j$, $S(s)=\sum_{j=1}^s r(j)$,
$\beta=r(n)=p^*/d$ in lowest terms, and assume $d\ge2$. Put
\[
 \delta(X)=\beta|X|-e(X),\qquad h(s)=\beta s-S(s).
\]
Here $e(X)$ counts internal edges and $e(X,Y)$ counts edges between
disjoint sets. A set passes if $e(X)\le S(|X|)$, equivalently
$\delta(X)\ge h(|X|)$. The function $h$ is nondecreasing since its
successive differences are $\beta-r(j)$.

Let $C(R)$ be the largest minimizer of $\delta$ over supersets of $R$.
A set $A$ is closed if $C(A)=A$. For a closed $A$ with
$V'=V\setminus A\ne\varnothing$, write
\[
 E_A(X)=e(X)+e(A,X),\qquad
 c(X)=\delta_A(X)=\beta|X|-E_A(X),\qquad
 \dxAtomsCl(v)=C(A\cup\{v\})\setminus A .
\]
An extremal violation $U$ minimizes $\delta$ among violating sets and
has largest size subject to this minimum. Write $m=|U|$, $d_0=\delta(U)$,
$W=U\setminus A$ when $A\subseteq U$, and
$r_A=d_0-\delta(A)$. For a guessed $d_0$ put
$p_\sigma(A)=\delta(A)+\sigma r_A$ and $p(A)=p_{1/16}(A)$.
Only $m,d_0$ may be guessed. The searches do not receive $U$.
All logarithms are binary unless indicated otherwise.
\end{notation}

We use the closure and half-loss properties of Section~\ref{sec:tech-base}. The map $C$
is extensive, monotone and idempotent, and is computable by one
polynomial-time maximum flow. Closedness of $A$ is equivalent to
$\delta(Y)>\delta(A)$ for every proper superset $Y$. For an extremal
violation $U$, $C(R)\subseteq U$ whenever $R\subseteq U$, and
$X\subsetneq U$ with $\delta(X)<d_0$ implies $|X|\le m/2-1$.

We use the final-slope scale arithmetic of Section~\ref{sec:tech-base} in the following form. For
convergents $p_k/q_k$ of $\gamma$, the listed scales are
$L_i=q_{2i}$, $B_i=q_{2i+1}$ for $0\le i\le\rho$, followed by
$L_{\rho+1}=d$. They satisfy
$L_i\le B_i<L_{i+1}\le d\le n$, $\rho<\log n$ and
\[
 \lambda_i=\frac{p_{2i}}{L_i}=r(L_i),\qquad
 0\le\beta-\lambda_i<\frac1{L_iB_i},\qquad
 L_{i+1}\le M_i=\frac1{p_{2i+1}-B_i\beta}\le2L_{i+1}.
\]
The lower records of denominator $L_i+tB_i$ have numerator
$p_{2i}+tp_{2i+1}$, with constant record up to the next denominator,
for $0\le t<a_{2i+2}$, truncated at $d=L_\rho+\tau B_\rho$ with
$1\le\tau\le a_{2\rho+2}$. The scale data through $p_{2\rho+1},q_{2\rho+1}$
are computable in polynomial time from the table of reduced fractions
$r(1),\ldots,r(n)$. We use the convergent recurrence and
$p_kq_{k-1}-p_{k-1}q_k=(-1)^{k-1}$ from \cite{Khi64}.

\begin{defn}[Atoms and principals]\label{atoms:defn:atoms}
Fix a rational $0<r<1/2$, usually $r=r_A$. On
$R_0=\{v\in V'\mid c(\dxAtomsCl(v))\le r\}$ identify vertices with equal
closures. Call the classes \emph{atoms}, write $\mathcal A$ for their
set and $P_J=\dxAtomsCl(v)$ for the \emph{principal} of the atom containing
$v$. Order atoms by inclusion of their principals. Write $\dxAtomsPred(J)$
for the union of the strict predecessors of $J$ and put
\[
 \iota(J)=e(J)+e(J,A\cup\dxAtomsPred(J)),\qquad
 \kappa_J=\beta|J|-\iota(J).
\]
An \emph{ideal} is a union of atoms containing $P_J$ whenever it
contains $J$. For $\mathcal X\subseteq\mathcal A$ write
$\bigcup\mathcal X$ for its vertex union.
\end{defn}

\begin{defn}[Allocation and implications]\label{atoms:defn:allocation}
An allocation consists of nonnegative rationals $f_{yz}$ for positive
atoms $y$ and negative atoms $z$ with $y<z$, where signs refer to
$\kappa$. Set all other entries to zero. Require
\[
 \sum_y f_{yz}=-\kappa_z\quad(\kappa_z<0),\qquad
 \sum_z f_{yz}\le\kappa_y\quad(\kappa_y>0).
\]
Choose a family $\mathcal H$ containing every atom with $\kappa_J\le0$
and a rational $H>1+r+2\sum_J|\kappa_J|$. The network on
$\mathcal A\cup\{t\}$ has arcs $y\to t$ of capacity
$\kappa_y-\sum_z f_{yz}$ for positive $y$, arcs $y\to z$ of capacity
$f_{yz}$, and implication arcs $J\to J'$ of capacity $H$ for
$J\in\mathcal H$ and $J'<J$. Merge parallel arcs by adding capacities.
Write $g(\mathcal X)$ for the outgoing cut capacity. A family obeys
implications if it contains all strict predecessors of each of its
members in $\mathcal H$.
\end{defn}

\begin{prop}[Allocation and principal cuts]\label{atoms:prop:cuts}
Every principal is an ideal $P_J=J\sqcup\dxAtomsPred(J)$. Distinct atoms joined
by an edge are comparable. For every ideal $I$,
\[
 c(I)=\sum_{J\subseteq I}\kappa_J,\qquad
 \kappa_J=c(P_J)-c(\dxAtomsPred(J))\le r.
\]
If $A\subseteq U$ and $c(W)\le r$, then $W\subseteq R_0$ is an ideal.

An allocation exists. For any allocation, a family $\mathcal X$
obeying implications has
\begin{equation}\label{atoms:eq:cut}
 g(\mathcal X)=\sum_{J\in\mathcal X}\kappa_J
              =c(I)+\sum_{J\in\mathcal E}\kappa_J,
 \qquad I=\bigcup_{J\in\mathcal X\cap\mathcal H}P_J,
 \quad \mathcal E=\{J\in\mathcal X\mid J\not\subseteq I\}.
\end{equation}
Here $I\subseteq\bigcup\mathcal X$ is an ideal and
$\mathcal E\cap\mathcal H=\varnothing$. An ideal has cut capacity
equal to its cost. A family disobeying implications has capacity at
least $H$ and at least $H+\sum_{J\in\mathcal X}\kappa_J>
1+r+\sum_J|\kappa_J|$.

For $z\in\mathcal H$ the maximum flow from $z$ to $t$ has value
$\phi_z=c(P_z)\in(0,r]$. Individually for each $z$ it can be given by
at most as many positively weighted simple paths as there are arcs,
respecting every capacity. The atoms, allocation, network and individual
flows are computable in deterministic polynomial time.
\end{prop}

\begin{proof}
Expanding the edge counts gives $\delta(A\cup X)=\delta(A)+c(X)$.
Thus $c$ is positive on nonempty sets and $\dxAtomsCl(v)$ is its largest
minimizer among sets containing $v$. Monotonicity and idempotence give
$\dxAtomsCl(u)\subseteq\dxAtomsCl(v)$ for $u\in\dxAtomsCl(v)$, and minimality gives
$c(\dxAtomsCl(u))\le c(\dxAtomsCl(v))$. Hence $R_0$ contains the closures of its
vertices, and $P_J$ consists precisely of $J$ and its predecessors.
The strict predecessors themselves form an ideal. For $v\in W$,
$\dxAtomsCl(v)\subseteq W$ and $c(\dxAtomsCl(v))\le c(W)$, proving the assertion
about $W$.

Counting the edges lost on taking the intersection gives
\begin{equation}\label{atoms:eq:defect}
 c(X\cup Y)+c(X\cap Y)
 =c(X)+c(Y)-e(X\setminus Y,Y\setminus X).
\end{equation}
For two principals the last edge count is at most $2r<1$, hence zero.
Incomparable atoms lie in the two exclusive parts. On an ideal, count
each edge between distinct atoms at the larger atom. This gives the
cost formula, and subtraction for $P_J$ and $\dxAtomsPred(J)$ gives the
coefficient bound. The principal extension $A\cup P_J$ is closed.
For representatives of any family of atoms, adjoining them and closing
gives the closure of $A$ together with the union of their principals,
by monotonicity and idempotence.

To allocate, send $-\kappa_z$ from a new source to each negative $z$,
allow $z$ to send to each positive strict predecessor $y$ with capacity
$1+\sum_J|\kappa_J|$, and give $y$ sink capacity $\kappa_y$.
For any family $\mathcal Z$ of negative atoms, all positive atoms of
$\bigcup_{z\in\mathcal Z}P_z$ are such predecessors. Nonnegativity of
the cost of this ideal shows that their capacities cover
$\sum_{z\in\mathcal Z}|\kappa_z|$. Thus every cut covers the demand,
and max-flow min-cut \cite{FF62} gives the required $f_{yz}$ as the
flow from $z$ to $y$.

Let $a$ count implication arcs leaving $\mathcal X$. The sink arcs
and outgoing allocation arcs contribute the positive coefficients in
$\mathcal X$ less the allocations internal to $\mathcal X$. Subtracting
the entire demand of each negative member and adding back the incoming
allocations gives
\[
 g(\mathcal X)=\sum_{J\in\mathcal X}\kappa_J+
                 \sum_{\substack{z\in\mathcal X\\y\notin\mathcal X}}f_{yz}
                 +Ha .
\]
If $a=0$, a positive allocation to a member forces its predecessor to
belong to $\mathcal X$. The middle sum vanishes. Taking the principals
of the members in $\mathcal H$ gives \eqref{atoms:eq:cut}, since the remaining
atoms have positive coefficient. Otherwise the displayed formula and
the capacity of a single implication give both lower bounds.
All capacities are nonnegative. An atom outside $\mathcal H$ has only
sink and allocation arcs leaving it, of total capacity $\kappa_y$.
Every allocation head is negative, so no arc joins two atoms outside
$\mathcal H$.

A cut containing $z\in\mathcal H$ either pays $H$ or has
$g(\mathcal X)\ge c(I)\ge c(P_z)$, since $I$ contains a representative
of $z$. The principal itself attains equality. Apply max-flow min-cut
and polynomial-time rational maximum flow \cite{FF62,EK72}, then
discard cycles in the flow decomposition \cite[Theorem~3.5]{AMO93}.
The path and cycle count is at most the arc count. The construction
uses at most $n$ singleton closures, inclusion tests and polynomially
many rational flow computations on networks of polynomial size.
All capacities have polynomial bit length, including the encoding of
any supplied allocation and $H$.
\end{proof}

\subsection{Size thresholds and principal costs}

\begin{defn}[Light and heavy atoms]\label{atoms:defn:threshold}
For rational $0<\theta\le d$ with $\theta r\le1/2$, call $J$ light
if $\kappa_J>0$ and $|J|<\theta$, and heavy otherwise. Taking the heavy
atoms for $\mathcal H$ gives $N^\theta$. At an upper scale $B=B_i$
we use $K=Br$ and $t_0=B/(8K+8)$, and write $N_g=N^{t_0}$.
\end{defn}

\begin{lem}[Small coefficients]\label{atoms:lem:coefficients}
No atom of size less than $d$ has zero coefficient. At the upper
threshold every light atom satisfies
\[
 B\kappa_J\ge7/8,\qquad
 \kappa_J>7r|J|/B\ge7r|J|/M_i .
\]
At a lower scale $L=L_i$, $1\le i\le\rho$, put $Y=B_{i-1}$,
$L_-=L_{i-1}$ and $B=B_i$. For $|J|<L$ a positive coefficient is
at least $1/L$, and a negative coefficient is less than
$-(B-|J|)/(LB)$. If $0<\kappa_J<2/L$ and $|J|<L$, then
$|J|=L-Y\ge L_-$.

Consequently $r<2/L$ forces every positive atom to have size at least
$L_-$, and $r<1/L$ forces size at least $L$. For $\theta\le L$ every
light atom costs at least $1/L$.
\end{lem}

\begin{proof}
A zero coefficient would give $d\mid |J|$ since $\beta$ is reduced.
At the upper scale
$B\kappa_J=p_{2i+1}|J|-B\iota(J)-|J|/M_i$.
For a light atom the integer part in this expression is at least one
and $|J|/M_i<1/8$. Also
$7r|J|/B<7r/(8Br+8)<7/(8B)$.

At the lower scale write $P_0=p_{2i}$ and $\xi=\beta-P_0/L$.
The reduced denominators differ, so $0<\xi<1/(LB)$.
For $|J|<L$, the integer $a=P_0|J|-L\iota(J)$ is nonzero and
$\kappa_J=a/L+\xi|J|$, with $0<\xi|J|<1/L$. Its two signs give the
bounds. A positive coefficient below $2/L$ requires $a=1$.
Since $P_0Y\equiv-1\pmod L$, this gives $|J|\equiv L-Y\pmod L$.
Both sizes lie between $1$ and $L-1$, and the recurrence gives
$L-Y=(a_{2i}-1)Y+L_-$. The remaining assertions follow from
$\kappa_J\le r$ in Proposition~\ref{atoms:prop:cuts}.
\end{proof}

\begin{prop}[Routing at an upper scale]\label{atoms:prop:routing}
Use $N_g$ and put $T=L_{i+1}$, $M=M_i$. Assume $h(T)\ge p(A)$
with $r=r_A$, or more generally $h(T)\ge\delta(A)+r/16$.
For a family obeying implications, if $I$ in \eqref{atoms:eq:cut} is empty
or $A\cup I$ passes, then
\begin{equation}\label{atoms:eq:packet-floor}
 g(\mathcal X)\ge \frac r{16}
                 \min\{1,|\bigcup\mathcal X|/M\}.
\end{equation}
In particular the bound holds for the cost of every passing principal
extension, with its principal in place of $\bigcup\mathcal X$.

For any nonnegative rational supply $\sigma$ on the atoms one can
route all of $\sigma$ to $t$ or exhibit a family obeying implications
with $g(\mathcal X)<\sigma(\mathcal X)$ and its ideal $I$, in polynomial
time. If $\sigma$ is bounded on every family by the right side of
\eqref{atoms:eq:packet-floor}, failure gives a nonempty $I$ with $A\cup I$
violating.
\end{prop}

\begin{proof}
Put $l=|I|$. Only $l>0$ and $c(I)<r/16$ need consideration for the
ideal contribution. Passing gives $h(l)\le\delta(A)+c(I)<h(T)$,
so $l<T$. Since $E_A(I)/l<\beta<\gamma$, we have
$\beta-r(l)\le c(I)/l$. Thus
\[
 r/16-c(I)\le h(T)-h(l)\le(T-l)c(I)/l,
\]
giving $c(I)\ge rl/(16T)$. The remaining light atoms contribute at
least $7r|\bigcup\mathcal E|/M$ by Lemma~\ref{atoms:lem:coefficients}.
Use $T\le M$ and subadditivity of $\min\{1,x\}$ in \eqref{atoms:eq:cut}.

Add a source with arcs of capacities $\sigma(J)$ to the atoms.
A deficient minimum cut has capacity
$\sigma(\mathcal A\setminus\mathcal X)+g(\mathcal X)<\sigma(\mathcal A)$.
The cut taking all atoms costs at most $\sum_J|\kappa_J|$, so
Proposition~\ref{atoms:prop:cuts} excludes a broken implication. Recover the
cut from the residual network \cite{FF62,EK72}. Under the supply bound,
\eqref{atoms:eq:packet-floor} excludes both an empty $I$ and a passing
extension.
\end{proof}

\subsection{Projection on a lower plateau}

We distinguish the small neutral closures used to project the vertex
set from the larger class of neutral atoms that may be left free in a
cut.

\begin{defn}[Plateau data]\label{atoms:defn:plateau}
Let $P_0\ge0$, $B\ge L\ge2$ be integers with $\gcd(P_0,L)=1$ and
\[
 \frac1{L(L+B)}\le\xi=\beta-P_0/L\le\frac1{LB},
 \qquad r(L+B-1)\le P_0/L.
\]
Put $f_0(X)=c(X)-\xi|X|$ and
$\Omega_0=\{v\in V'\mid c(\dxAtomsCl(v))<1/2\}$.
Let $\dxAtomsNeu$ consist of the vertices of $\Omega_0$ with
$|\dxAtomsCl(v)|<B/4$ and $f_0(\dxAtomsCl(v))=0$, and put
$\dxAtomsHi=\Omega_0\setminus\dxAtomsNeu$. For $X\subseteq\dxAtomsHi$ put
$\dxAtomsNeu(X)=\dxAtomsNeu\cap\bigcup_{v\in X}\dxAtomsCl(v)$.
A set is $\dxAtomsCl$-closed if it contains the closure of each of its vertices.

In $R_0$ call an atom $J$ \emph{neutral} if $|P_J|<B$ and
$f_0(P_J)=0$, and \emph{high} otherwise. The plateau network
$N_{\rm pl}$ takes the high atoms for $\mathcal H$.
\end{defn}

\begin{prop}[Plateau projection]\label{atoms:prop:projection}
The plateau data hold for $(P_0,L,B)=(p_{2i},L_i,B_i)$ whenever
$L_i\ge2$. In general $L+B\le n$, the record is $P_0/L$ on
$[L,L+B-1]$, and $h(B)-h(L)<1/L$.

If $\delta(A)<h(B)$ and $C(A\cup\{v\})$ passes, every $X\ni v$ in
$V'$ satisfies $c(X)\ge c(\dxAtomsCl(v))\ge1/(4B)$. No edge joins the
exclusive parts of two closures in $\Omega_0$, and adjacent roots
there have comparable closures.

Every $\dxAtomsCl$-closed subset of $\dxAtomsNeu$ has zero $f_0$. For $X\subseteq\dxAtomsHi$,
$\dxAtomsNeu(X)$ is such a subset, contains every neutral neighbour of $X$,
and
\begin{equation}\label{atoms:eq:projection}
 c(X\cup\dxAtomsNeu(X))=c(X)-e(X,\dxAtomsNeu)+\xi|\dxAtomsNeu(X)|\ge0 .
\end{equation}
If $\delta(A)\ge h(L)$, adjoining and closing any $v\in\dxAtomsHi$ gains
at least $B/4$ vertices or increases $\delta$ by at least $1/L$ to
a value greater than $h(B)$.

Every predecessor of a neutral atom is neutral. For such an atom
$\kappa_J=\xi|J|$, $L\mid |J|$ and
$\kappa_J\ge1/(L+B)\ge1/(2B)$. In particular $N_{\rm pl}$ satisfies
Definition~\ref{atoms:defn:allocation}.
\end{prop}

\begin{proof}
For the listed scales, $L_i+B_i\le L_{i+1}\le d$, including the
truncated last lower scale. The record at $L_i+B_i$ is
$(p_{2i}+p_{2i+1})/(L_i+B_i)$, also when this is the next convergent.
Its difference from $\lambda_i$ is $1/(L_i(L_i+B_i))$ by the
determinant identity. This gives the lower bound on $\xi$, and the
remaining conditions follow from the scale arithmetic. For general
plateau data, $r(L+B-1)<r(n)$ forces $L+B\le n$, and admissibility
of $P_0/L$ forces equality of the records throughout the stated
interval. Thus $h(B)-h(L)=(B-L)\xi<1/L$.

The function $f_0$ takes values in $L^{-1}\mathbb Z$. For
$0<|X|\le L+B-1$, positivity of $c(X)$ gives
$E_A(X)/|X|\le r(|X|)\le P_0/L$, so $f_0(X)\ge0$.
If it is positive, $c(X)\ge1/L$. If it vanishes, $L\mid |X|$,
giving $c(X)\ge\xi L\ge1/(2B)$. For $X=\dxAtomsCl(v)$ of size at least
$L+B$, passing and $\delta(A)<h(B)$ give
\[
 c(X)>h(L+B)-h(B)\ge(L-1)\xi\ge1/(4B).
\]
Minimality proves the assertion for all sets containing $v$.

Equation~\eqref{atoms:eq:defect} bounds the edge count between the exclusive
parts of two closures in $\Omega_0$ by a number strictly below one.
An edge between their roots therefore puts one root in the other's
closure. For the neutral calculation we may take the atoms on all of
$\Omega_0$, using its maximum principal cost as $r$ if it is nonempty.
Restricting to $R_0$ preserves every retained principal and all its
predecessors.

Consider either cutoff $b=B/4$ or $b=B$. If $|P_J|<b$ and
$f_0(P_J)=0$, a predecessor $J'$ satisfies
\[
 0\le f_0(P_{J'})\le\xi(|P_J|-|P_{J'}|)<1/L
\]
by principal minimality. Thus it too has zero excess. Induction in
the order of the atoms, subtracting the cost of $\dxAtomsPred(J)$ from that
of $P_J$, gives $\kappa_J=\xi|J|$. Since
$\iota(J)=P_0|J|/L$ is integral, $L\mid |J|$, giving the capacity
floor. Summing the coefficients on ideals proves the zero-excess
assertion for $\dxAtomsCl$-closed neutral sets, including unions of arbitrary
size.

For the smaller cutoff, $\dxAtomsNeu(X)$ is $\dxAtomsCl$-closed by nesting.
Comparability along edges puts each neutral neighbour in $\dxAtomsNeu(X)$,
since a neutral closure contains only neutral vertices. Expanding the
cost of the disjoint union gives \eqref{atoms:eq:projection}. A high vertex
with closure smaller than $B/4$ has positive excess, hence excess at
least $1/L$. The plateau increment is smaller than this. All the
classifications use the singleton closures and rational comparisons
of polynomial bit length in $G,p^*,d,A,P_0,L,B$.
\end{proof}

\begin{cor}[True roots on the plateau]\label{atoms:cor:roots}
Let $A\subseteq U$ be closed and passing, and put $\theta_W=c(W)<1/2$.
Then $W\subseteq\Omega_0$ is $\dxAtomsCl$-closed,
$\dxAtomsNeu(W\cap\dxAtomsHi)\subseteq W\cap\dxAtomsNeu$, and
\[
 c(W\cap\dxAtomsNeu)=\xi|W\cap\dxAtomsNeu|,\qquad
 \theta_W=c(W\cap\dxAtomsHi)+\xi|W\cap\dxAtomsNeu|-e(W\cap\dxAtomsHi,\dxAtomsNeu).
\]
If $\delta(A)\ge h(L)$, then $\theta_W<\xi|W|$ and $W\cap\dxAtomsHi$ is
nonempty. If $\delta(A)<h(B)$ and no true singleton extension violates,
then $\theta_W\ge1/(4B)$.
\end{cor}

\begin{proof}
Each true closure lies in $W$ and costs at most $\theta_W$.
Apply Proposition~\ref{atoms:prop:projection} to the neutral intersection
and to the neighbours of $W\cap\dxAtomsHi$. If $\delta(A)\ge h(L)$, put
$a=\max\{|A|,L\}$. Passing and violation give
$0<\theta_W<h(m)-h(a)\le(m-a)\xi\le|W|\xi$, excluding an entirely
neutral $W$. The last assertion follows by taking any root in $W$.
\end{proof}

\begin{cor}[A root below the lower endpoint]\label{atoms:cor:below}
Let $L=L_i\ge2$. If $A_0\subseteq U$ is closed and passing and
$h(L)\le\delta(A_0)+1/L$, then for every $v\in U\setminus A_0$,
$A_v=C(A_0\cup\{v\})$ is a closed proper extension inside $U$ which
violates or has $\delta(A_v)\ge h(L)$. Every nonempty residual set
of size less than $L$ costs at least $1/L$.
\end{cor}

\begin{proof}
For such a set $X$, $E_{A_0}(X)/|X|\le r(L-1)<p_{2i}/L$, since
the latter record has reduced denominator $L$. Hence
$p_{2i}|X|-LE_{A_0}(X)\ge1$. This gives the cost bound and proves the
claim if $|A_v|<L$. Otherwise passing alone gives the required height.
All $n$ possible closures and tests take polynomial time.
\end{proof}

\subsection{Free neutral capacity and first exits}

\begin{prop}[Plateau sources and exit deficit]\label{atoms:prop:exits}
In $N_{\rm pl}$ a high atom $z$ with passing principal extension has
\[
 \phi_z\ge\min\{1/L,h(B)-\delta(A)\}.
\]
If $h(L)\le\delta(A)$ the second quantity is a lower bound.

Assign to each vertex $x$ a law $\pi_x$ on $\mathcal H\cup\{\varnothing\}$.
A vertex of a high atom chooses that atom. A vertex of a neutral atom
$y$ chooses $z$ with probability $f_{yz}/\kappa_y$, placing the
remainder at $\varnothing$. All other vertices choose $\varnothing$.

Assume $A\subseteq U$ and $c(W)=r$. Let $\mathcal W$ be the atoms of
$W$ and $s_y$ the capacity from $y\in\mathcal W$ to the complement of
$\mathcal W$, including $t$. Then $\sum_y s_y=r$, and for neutral
$y\in\mathcal W$ and $x\in y$,
\[
 s_y=\kappa_y-\sum_{z\in\mathcal W}f_{yz},\qquad
 \pi_x(\mathcal W\cap\mathcal H)=1-s_y/\kappa_y.
\]
Moreover $|W|\ge m/2+1$ and
$\sum_{x\in U}\pi_x(\mathcal W\cap\mathcal H)\ge |W|-r/\xi$.

For a high $z\in\mathcal W$ let $b_z(y)$ be the weight of the paths
of its individual flow first leaving $\mathcal W$ at tail $y$. Then
\begin{equation}\label{atoms:eq:exit}
 0\le b_z(y)\le s_y,\qquad
 \sum_y b_z(y)=\phi_z,\qquad
 \sum_y(s_y-b_z(y))=r-\phi_z.
\end{equation}
If $h(L)\le\delta(A)$ and $A\cup P_z$ passes, this deficit is at most
$\max\{0,d_0-h(B)\}$. For every ideal $I\subseteq W$,
$c(I)\ge\sum_{y\subseteq I}s_y$.
\end{prop}

\begin{proof}
For $|P_z|\ge B$ passing gives $\delta(A\cup P_z)\ge h(B)$.
For $|P_z|<B$ the excess is positive and at least $1/L$. Apply
Proposition~\ref{atoms:prop:projection} to compare the two bounds.
The individual flows exist by Proposition~\ref{atoms:prop:cuts}.

A neutral atom has no outgoing implication. Its sink capacity and its
allocations to negative, hence high, successors sum to $\kappa_y$.
Subtracting the allocations internal to $\mathcal W$ gives both
formulas for $y$. The ideal cut has capacity $r$. Since
$\delta(A)<d_0$, half loss gives $|W|\ge m/2+1$. The loss in the
vertex assignment over $W$ equals
$\sum_{y\in\mathcal W\setminus\mathcal H}|y|s_y/\kappa_y
=\sum_{y\in\mathcal W\setminus\mathcal H}s_y/\xi\le r/\xi$.

Each path starts inside $\mathcal W$ and reaches $t$. Up to and
including its first exit tail all its atoms belong to $\mathcal W$.
Charging that exit once and using the arc capacities gives
\eqref{atoms:eq:exit}. The principal floor gives
$r-\phi_z\le d_0-h(B)$ under the additional assumptions. Finally,
every arc counted by $s_y$ for $y\subseteq I$ also leaves $I$.
\end{proof}

For the listed plateau the last deficit bound is $D_i/B_i$, where
$D_i=B_i\max\{0,d_0-h(B_i)\}$. The allocation, source laws and individual
flows are computed without knowing the exit tails of the hidden ideal.

\subsection{Source measures of bounded overlap}

The obstruction to assigning mass directly to a heavy atom is a small
atom with negative coefficient. Its allocated demand supplies the
missing mass on its predecessors.

\begin{defn}[Source measures and routes]\label{atoms:defn:measures}
Use $N^\theta$ with a fixed allocation. If there are negative atoms,
let $l_+$ be the least size of a positive atom. With $\mathbf1_y$
denoting the indicator of $y$, put
\[
 m_z=\sum_y\frac{f_{yz}l_+}{r|y|}\mathbf1_y\quad(\kappa_z<0),
 \qquad
 H_z=
 \begin{cases}
  (\theta/|z|)\mathbf1_z,& |z|\ge\theta,\\
  \theta m_z/m_z(V'),& |z|<\theta
 \end{cases}
 \quad(z\text{ heavy}).
\]
For a set $\mathcal D$ of light atoms put $d_z=\sum_{y\in\mathcal D}f_{yz}$
for negative $z$ and define
\[
 E_y=\frac12\sum_{\kappa_z<0}
             \frac{f_{yz}}{\max\{d_z,r\}}H_z
 \qquad(y\in\mathcal D).
\]
These are vertex measures on $V'$, with $\mu(X)=\sum_{v\in X}\mu(v)$.

A route is a simple directed path $(J_1,\ldots,J_k,t)$, $k\ge1$,
using positive-capacity arcs. Its $\mathcal W$-prefix is the longest
initial segment of atoms belonging to $\mathcal W$, possibly empty.
Let $N_{\mathcal D}$ count members of $\mathcal D$ in this prefix.
\end{defn}

\begin{prop}[Heavy mass and light stops]\label{atoms:prop:measures}
Each $H_z$ has mass $\theta$, is supported on $P_z$ and has values
at most one. The heavy atoms of size at least $\theta$ and those of
size less than $\theta$ each give a pointwise sum at most one.
Consequently $N$ distinct heavy atoms in an ideal $W$ give
$\frac12\sum_z H_z\le1$ supported in $W$, of mass $N\theta/2$, and
their principals have union of size at least $N\theta/2$.

Pointwise $\sum_{y\in\mathcal D}E_y\le1$. Let $W$ be any ideal with
$c(W)\le r$ and atom set $\mathcal W$. In
$\sum_{y\in\mathcal D\cap\mathcal W}E_y$ the terms indexed by
$z\notin\mathcal W$ have total at most $\theta/2$. The terms indexed
by $z\in\mathcal W$ are supported in $W$ and have total at least
\begin{equation}\label{atoms:eq:stops}
 \frac{\theta}{2C}\,\mathbb E_\Pi (N_{\mathcal D}-1)_+ ,
 \qquad (a)_+=\max\{a,0\},
\end{equation}
for every law $\Pi$ on finitely many routes satisfying
$\Pr_\Pi(y\to z\text{ used})\le C f_{yz}/r$ for $y\in\mathcal D$,
$\kappa_z<0$, with $C\ge1$. A probability at least $\eta$ of
$N_{\mathcal D}\ge N\ge1$ gives the lower bound
$\eta(N-1)\theta/(2C)$.

All these measures are computable in polynomial time, including the
bit length of the supplied allocation.
\end{prop}

\begin{proof}
A negative atom receives positive allocation, so $l_+$ exists whenever
needed. Let $J_+$ attain it and write $\kappa_+=\kappa_{J_+}$.
For every negative $z$ the cancellation of $\beta$ gives the positive
integer
\[
 |z|\kappa_++l_+|\kappa_z|
 =l_+\iota(z)-|z|\iota(J_+)\ge1 .
\]
A heavy atom smaller than $\theta$ is negative by
Lemma~\ref{atoms:lem:coefficients}. For such an atom
$|z|\kappa_+<\theta r\le1/2$, so
$m_z(V')=l_+|\kappa_z|/r>1/(2r)\ge\theta$.
Rescaling decreases the measure, whose support lies in the strict
predecessors. At a vertex of a positive atom $y$ the sum of all the
$m_z$ is at most $\kappa_y l_+/(r|y|)\le1$ by allocation. It vanishes
elsewhere. The large atoms have disjoint supports and density at most
one. This proves both overlap bounds and the assertion about the
union of principals.

Summing the light measures first over $y$ gives
$\frac12\sum_{\kappa_z<0}\min\{1,d_z/r\}H_z\le1$.
For $z\in\mathcal W$ every paying predecessor belongs to $\mathcal W$,
so the coefficient before the factor $1/2$ remains exactly
$d_z/\max\{d_z,r\}$ upon restriction to true $y$. The other terms
have total at most
\[
 \frac{\theta}{2r}
 \sum_{\substack{y\in\mathcal W\\z\notin\mathcal W}}f_{yz}
 \le \frac{\theta}{2r}g(\mathcal W)\le\theta/2 .
\]
For a true negative $z$, let $F_z$ be the event of entering $z$ from
$\mathcal D$. Its probability is at most $C\min\{1,d_z/r\}$.
Each light stop before the last atom of the true prefix must go to
a true negative atom. These successors are distinct because the route
is simple. Thus $\sum_{z\in\mathcal W,\,\kappa_z<0}\mathbf1_{F_z}
\ge(N_{\mathcal D}-1)_+$. Taking expectations proves \eqref{atoms:eq:stops}
and the probability bound. The formulas use polynomially many sums,
products and quotients of rationals of polynomial bit length.
\end{proof}

\begin{cor}[Scale specializations]\label{atoms:cor:measures}
At the upper threshold $t_0$ every small negative $z$ satisfies
$|\kappa_z|\ge7/(8l_+)$ and $m_z(V')\ge7/(8r)>t_0$.
The bounds of Proposition~\ref{atoms:prop:measures} hold with $\theta=t_0$.

At $L=L_i$, $1\le i\le\rho$, if $Lr\le8$ then $\theta=L/128$ is
admissible and every light atom has $\kappa_J\ge1/L\ge r/8$.
If $r<2/L$, then $\theta=L_{i-1}/8$ is admissible and all atoms are
heavy. In this case $N$ distinct atoms of an ideal give a measure
bounded by one on that ideal of mass $NL_{i-1}/16$.
\end{cor}

\begin{proof}
At the upper threshold $|z|\kappa_+<t_0r<1/8$ in the integer
calculation of Proposition~\ref{atoms:prop:measures}. At the two lower
thresholds $\theta r\le1/16$ and $\theta r<1/4$, respectively.
Apply Lemma~\ref{atoms:lem:coefficients} and the heavy mass bound.
\end{proof}

\subsection{Successor names and witnesses}

We use the upper threshold in this subsection. A route law $\Pi$ is
$C$-dominated if the probability of using any merged arc $e$ is at most
$C\operatorname{cap}(e)/r$. In particular an individual source flow
normalized by its value has this property with $C=r/\phi_z$.

\begin{defn}[Successor names]\label{atoms:defn:names}
For every light $y$ partition $[0,1)$ into consecutive half-open
intervals $I_{y,z}$ of lengths $f_{yz}/(2\kappa_y)$ for its positive
allocations in a fixed order, followed by $I_{y,y}$ of the remaining
length. For a common uniform $u\in[0,1)$, independent of the route,
give $y$ the name $\nu_u(y)=z$ on $I_{y,z}$ and its own name otherwise.
Heavy atoms retain their names. Read the names along the route, keeping
only first occurrences.

For an ideal $W$ of cost at most $r$ put
$\tau_y=\sum_{z\in\mathcal W}f_{yz}$ for light $y$ and
$T_0=\{y\in\mathcal W\mid y\text{ light},\ \tau_y<\kappa_y/2\}$.
At the last atom $y$ of a nonempty $\mathcal W$-prefix take the witness
to be $y$ if it is heavy, its new name if it is light outside $T_0$ and
that name belongs to $\mathcal W\setminus\{y\}$, and $y$ if it belongs
to $T_0$ and retains its own name. In all other cases, including the
empty prefix, take $\dxAtomsWit=\bot$.
\end{defn}

\begin{lem}[Domination after renaming]\label{atoms:lem:names}
The named-list law of an explicit rational route law is computable in
polynomial time. Always $J\subseteq P_{\nu_u(J)}$. For a $C$-dominated
law and $\mathcal Z\subseteq\mathcal A$, put
$I_{\mathcal Z}=\bigcup_{z\in\mathcal Z}P_z$. Then
\[
 \Pr(\text{a name lies in }\mathcal Z)
 \le\Pr_\Pi(\text{the route meets }I_{\mathcal Z})
 \le Cc(I_{\mathcal Z})/r .
\]
The number of false names first occurring in the true prefix has
expectation at most $Cc(W)/(2r)\le C/2$, even counting repetitions
before deletion.

A successful witness occurs in the named prefix and is heavy in
$\mathcal W$ or belongs to $T_0$, where $|T_0|<16K/7$.
Its success probability is at least $\Pr_\Pi(J_1\in\mathcal W)/4$.
There is a common nonnegative weight $w'$ of total at most one on the
atoms such that $\Pr(\dxAtomsWit=z)\le Cw'(z)$ for every $C$-dominated law.
\end{lem}

\begin{proof}
The own-name interval has length at least $1/2$. Every change is to a
negative strict successor. All interval endpoints together divide
$[0,1)$ into at most one plus the arc count many cells. On each cell
every name is fixed, so weighting the list of each route and cell by
the route probability times the cell length gives the explicit law.

A hit on $\mathcal Z$ requires a visit to $I_{\mathcal Z}$, and the
last such visit uses an outgoing arc of this ideal. The cut formula
and domination prove the hit bound. If $s$ is the prefix length, put
$F=|\{j\le s\mid\nu_u(J_j)\notin\mathcal W\}|$. Deletion only
decreases the count. Visiting light $y$ has probability at most
$C\kappa_y/r$, by its total outgoing capacity. Independence gives
\[
 \mathbb EF\le
 \sum_{\substack{y\in\mathcal W\\y\ {\rm light}}}
 \frac{C\kappa_y}{r}\sum_{z\notin\mathcal W}\frac{f_{yz}}{2\kappa_y}
 \le\frac C{2r}\sum_{\substack{y\in\mathcal W\\z\notin\mathcal W}}f_{yz}
 \le\frac{Cc(W)}{2r}.
\]

A successful witness equals $\nu_u(J_s)$, so its first occurrence
survives in the prefix. For $y\in T_0$, the capacity leaving the ideal
at $y$ is $\kappa_y-\tau_y>\kappa_y/2\ge7/(16B)$.
These contributions are disjoint, giving $|T_0|<16K/7$.
Conditional on a route starting inside, the success probabilities
for a heavy tail, a light tail outside $T_0$, and an exceptional tail
are respectively $1$, $\tau_y/(2\kappa_y)\ge1/4$, and
$|I_{y,y}|\ge1/2$.

Write $\pi_y^*$ for the witness law at tail $y$ under $u$ alone.
With $s_y$ the exit capacity at $y$, put
$w'(z)=\sum_{y\in\mathcal W}(s_y/r)\pi_y^*(z)$.
Its total is at most $g(\mathcal W)/r\le1$.
A first exit at $y$ has probability at most $Cs_y/r$. Conditioning
on this tail and using independence gives the asserted domination.
\end{proof}

\subsection{Short lists and changes of guide}

Let $\Omega$ be a nonempty finite source set, $n_s=|\Omega|$, with
an explicit rational route law $\Pi_x$ for each $x\in\Omega$.
Let $P$ be a strictly positive rational probability on $\Omega$ and put
$\Phi_{U_s}(P)=|U_s|^{-1}\sum_{x\in U_s}\log(1/P(x))$ for nonempty
$U_s\subseteq\Omega$. The notation $U_s$ allows the sources to be
different from the graph vertices.

We use the weighted list and guide lemmas of Section~\ref{sec:tech-rank} for arbitrary
explicit laws on lists of distinct labels. For label set $\mathcal A$,
let $H_*$ be the least positive integer with $2^{H_*}\ge|\mathcal A|$.
The lemmas compute lists $D_h$, $1\le h\le H_*$, with
$|D_h|\le258\cdot2^{10h}$ and $D_{H_*}=\mathcal A$.
Write $h(z)=\min\{h\mid z\in D_h\}$. For $z\notin D_h$ let
$q_{h,z}(x)$ be the probability that $z$ occurs with fewer than $2^h$
members of $D_h$ preceding it. Then
$\sum_xP(x)q_{h,z}(x)<2^{-8h}$. At level $h=h(z)\ge2$, if
$Z=\sum_xP(x)q_{h-1,z}(x)>0$, form
\[
 P'(x)=\tfrac13\bigl(P(x)+P(x)q_{h-1,z}(x)/Z+1/n_s\bigr).
\]
The update $\dxAtomsUpd(P,z)$ rounds down to multiples of $1/(16n_s)$
and adds the missing mass to a fixed first coordinate. It is a guide
at least $P'/2$ and at least $P/6$ pointwise.

Fix $C\ge1$, $K'=16K/7$ and integers $J,G_0$ with
\[
 J\ge512C,\quad G_0\ge96,\quad 2^{G_0-1}\ge256C,\quad
 2^{G_0}\ge4(K'+1),\quad
 4G_0\ge8+\log(3072C)+64C\log6 .
\]
Let $D_{\le G_0}$ be the union through $\min\{G_0,H_*\}$.
Define $\psi_x(v)$ as $1/J$ times the probability that $v$ is among
the first $J$ entries belonging to $D_{\le G_0}$. These subprobabilities,
the lists and updates are computable in deterministic polynomial time.
The union has size at most $516\cdot2^{10\min\{G_0,H_*\}}$.

\begin{prop}[Successor-list alternatives]\label{atoms:prop:alternatives}
Use the named-list laws of Definition~\ref{atoms:defn:names}.
Let $W$ be an ideal of cost at most $r$. Assume
$\mathcal B\subseteq U_s\subseteq\Omega$ with
$|\mathcal B|\ge|U_s|/4>0$, and for each $x\in\mathcal B$ assume
$C$-domination and $\Pr_{\Pi_x}(J_1\in\mathcal W)\ge3/4$.
At level $g$ use the heavy family $(H_z/2\mid z\in D_g\text{ heavy})$
and the light family $(E_y\mid y\in\mathcal D_g)$, where
$\mathcal D_g$ consists of the light atoms in $D_g$.
Both families are computable in polynomial time and each has pointwise
sum at most one. At least one of the following holds.
\begin{enumerate}
\item[\rm(S)] At least $|\mathcal B|/128$ sources in $\mathcal B$
have $\psi_x(\mathcal W)\ge3/(512J)$. For all $x\in\mathcal B$ and
$\mathcal Z\subseteq\mathcal A$,
$\psi_x(\mathcal Z)\le Cc(I_{\mathcal Z})/r$.
\item[\rm(H)] Some $G_0\le g\le H_*$ has at least $2^{g-2}$ true
heavy atoms in $D_g$. Their measures in the heavy family are supported
in $W$ and have total at least $2^{g-3}t_0$.
\item[\rm(L)] At some $G_0\le g\le H_*$ the true members of the
light family have total at least
$2^{-g/8}(2^{g-2}-1)t_0/(2C)$ from true successors, supported in $W$.
The terms from other successors have total at most $t_0/2$.
\item[\rm(U)] Some $z\in\mathcal W$ at level $G_0<h\le H_*$ has
$Z>0$ and $P''=\dxAtomsUpd(P,z)$ satisfying
\[
 \Phi_{U_s}(P'')\le\Phi_{U_s}(P)-h/(32C).
\]
At least $|\mathcal B|/(16C)$ sources in $\mathcal B$ satisfy
$P''(x)>P(x)2^{6h-8}/(3072C)$. There are at most
$258\cdot2^{10h}$ candidates at level $h$.
\end{enumerate}
\end{prop}

\begin{proof}
We use the weighted list dichotomy of Section~\ref{sec:tech-rank} with the following hidden-prefix
hypothesis. There are $T_0\subseteq T\subseteq\mathcal W$,
$|T_0|\le K'$, and a nonnegative rational weight $w$ on $T$ of total
at most one. For each $x\in\mathcal B$ a finite realization of the
list carries a prefix and a witness in $T\cup\{\bot\}$. A successful
witness occurs in the prefix, has success probability at least $3/16$
and takes each value $z$ with probability at most $Cw(z)$. The expected
number of prefix entries outside $\mathcal W$ is at most $C$.
The dichotomy gives the source count in \textup{(S)}, or
\textup{(U)} with $z\in T$ and $w(z)\ge2^{-2h}/(32C)$, or one of
two multiplicity conclusions. Some $G_0<h\le H_*$ has
$|D_h\cap(T\setminus T_0)|\ge2^{h-1}$, or for some
$G_0\le g\le H_*$ and $x\in\mathcal B$ the prefix contains at least
$2^{g-1}$ entries of $D_g\cap\mathcal W$ with probability at least
$2^{-g/8}$.

Use the finite cells of Lemma~\ref{atoms:lem:names} and retain the prefix
whose first occurrences come from the original true prefix. Take $T$
to consist of the true heavy atoms together with $T_0$, and restrict
$w'$ to $T$. The lemma gives success at least $(3/4)/4$, the required
domination and expected false count at most $C/2$. The extra bound in
\textup{(S)} follows since the fraction of the first $J$ selected
entries in $\mathcal Z$ is bounded by the indicator of a hit.

The first multiplicity conclusion gives \textup{(H)}. In the second,
either an outcome exhibits $2^{g-2}$ true heavy names, or the event
requires at least $2^{g-2}$ true light names. A light name can only
be the original atom retaining its name. Thus in the latter case
$\Pr_{\Pi_x}(N_{\mathcal D_g}\ge2^{g-2})\ge2^{-g/8}$.
Proposition~\ref{atoms:prop:measures} gives the two mass bounds and the
leakage bound. Its construction and the finite named-list computation
give the asserted running time.
\end{proof}

\subsection{Jumps from diffuse mass}

We finish by charging the number of sources needed for a jump at
either start scale. The trial measures are recomputed after each
volume gain, while the list of source measures is kept fixed.

We use the packet trial lemma of Section~\ref{sec:tech-flows} in its lower-endpoint
form. For $T=L_j$, $1\le j\le\rho+1$, use the comparison
$(p,q)=(p_{2j-1},B_{j-1})$. Thus $p\le2n$, $p/q>\beta$ and
$q\le T\le M_{j-1}\le2T$. Given the graph, table, anchor $A$ and
$N$ nonnegative rational vertex measures $\mathcal E$, the packet
trials give at most $N$ subprobabilities on $V\setminus A$ of
polynomial bit length in time polynomial in $n$ and the table and
measure encodings. Each satisfies $\pi(X)\le2|X|/T$. If $A\subseteq U$
is closed and passing and some subfamily sum $E$ is at most one on
$V\setminus A$ with $E(U\setminus A)>0$, some trial satisfies
\begin{equation}\label{atoms:eq:trial}
 1-\pi(U\setminus A)
 \le\frac{E(V\setminus U)+6T^2r_A}{E(U\setminus A)} .
\end{equation}
Here the packet disagreement term is $3qM_{j-1}r_A\le6T^2r_A$.

We use persistent observation of Section~\ref{sec:tech-flows} for a listed upper
$Y=B_{i_0}<T\le n$, rational $0<\sigma\le1/2$ and a supplied
subprobability $\pi$ on $V\setminus A$. Given the graph, table, scale
data, $A,d_0,i_0,T,\pi,\sigma$, it lists at most $4^{N_A}$ sets in
$(n+1)4^{N_A}$ times a fixed polynomial in $n$ and the input bit length,
where
\[
 N_A=2^{26}\lceil1/\sigma\rceil^2
       \bigl(2+\lceil\max\{0,Yr_A\}\rceil+\lceil\log(T/Y)\rceil\bigr).
\]
It keeps $\pi$ fixed. If $d_0=\delta(U)$, $A\subseteq U$ is closed
and passing, $\pi(U\setminus A)\ge1-Y/(200T)$ and
$\pi(X)\le2|X|/T$ for every residual $X$, the list contains a violation
or a closed passing $A\subseteq A'\subseteq U$ with
$p_\sigma(A')\ge h(T)$ or $|A'\setminus A|\ge T/100$.

\begin{thm}[Many-atom jump]\label{atoms:thm:jump}
Given $G$, the table, $A_0\subseteq V$, a rational guess $d_0$,
indices $i_0,j$, rational $0<\sigma\le1/2$, a rational cap
$K_{\rm cap}\ge0$ and a list $\mathcal E=(E_1,\ldots,E_N)$ of
nonnegative rational measures on $V$, there is a deterministic search
with the following guarantees.

Invalid indices or failure of $Y=B_{i_0}<T=L_j$, where
$0\le i_0\le\rho$ and $1\le j\le\rho+1$, give the empty list in
polynomial time. Otherwise put
\[
 \begin{split}
 N_*&=2^{26}\lceil1/\sigma\rceil^2
     \bigl(2+\lceil K_{\rm cap}\rceil+\lceil\log(T/Y)\rceil\bigr),\\
 \Gamma&=\max\{1,N4^{N_*}\}.
 \end{split}
\]
The output has at most $101\Gamma^{100}$ sets and the running time
is at most $\Gamma^{101}$ times a fixed polynomial in $n$ and the
total input bit length. The only access to $\gamma$ is through the table.

Assume $d_0=\delta(U)$ for an extremal violation $U$, and
$A_0\subseteq U$ is closed and passing. Put $W_0=U\setminus A_0$ and
$r_0=d_0-\delta(A_0)$. Assume $Yr_0\le K_{\rm cap}$ and that some
subfamily of $\mathcal E$ has sum $E\le1$ pointwise on $V\setminus A_0$
with
\begin{equation}\label{atoms:eq:jump}
 E(V\setminus U)+6T^2r_0
 \le\frac{Y}{200T}\bigl(E(W_0)-T\bigr).
\end{equation}
The output contains a violating set or a closed passing
$A_0\subseteq A\subseteq U$ with $p_\sigma(A)\ge h(T)$.

Let $g\ge64$ be an integer. The following two starts suffice for
\eqref{atoms:eq:jump} if $E\le1$ on $V\setminus A_0$ and, with the indicated
$X$, $E(W_0)\ge X2^{g/2}$ and $E(V\setminus U)\le X2^{g/8}$.
\begin{enumerate}
\item At a lower start take $X=L=L_i$, $1\le i\le\rho$,
$i_0=i-1$, $L\le L_{i-1}2^{g/16}$ and
$L\le T\le L2^{g/16}$. Assume $Lr_0\le8\le K_{\rm cap}$.
Then $Y<T$, $Yr_0\le K_{\rm cap}$ and
$\lceil\log(T/Y)\rceil\le\lceil g/8\rceil$.
\item At an upper start take $X=Y$, $Y<T\le Y2^{g/16}$ and
$K_0=Yr_0\le\min\{g,K_{\rm cap}\}$.
\end{enumerate}

For $0<r_0<1/2$ use the atoms at $A_0$ with $r=r_0$ and any fixed
allocation. Extend the measures by zero on $A_0$. The input may be
the list $(H_z/2\mid z\in\Lambda)$ for a list $\Lambda$ of heavy
atoms, or $(E_y\mid y\in\mathcal D)$ for a set of light atoms.
In the first case let $a$ count distinct members of $\Lambda$ contained
in $W_0$. In the second put
$a=C^{-1}\mathbb E_\Pi(N_{\mathcal D}-1)_+$, using the prefix of
the atoms of $W_0$ and a route law satisfying the arc bounds of
Proposition~\ref{atoms:prop:measures} for this same allocation.
The sufficient counts for the two starts are
\[
 \begin{array}{c|c|c}
  &\theta&\text{required lower bound on }a\\ \hline
  \text{lower}&L/128&256\cdot2^{g/2}\\
  \text{upper}&Y/(8K_0+8)&16(K_0+1)2^{g/2}.
 \end{array}
\]
The allocation and either measure list are computable in polynomial
time, including the encoding of any supplied allocation.
\end{thm}

\begin{proof}
Compute the scale data and check the indices before starting the
search. Set $\mathcal A_0=(A_0)$ and include $A_0$ in the output.
For $s=1,\ldots,100$, process each $A\in\mathcal A_{s-1}$ with
$Y(d_0-\delta(A))\le K_{\rm cap}$. Run the packet trials at $A$ on
the given list, using the upper immediately preceding $T$. For every
returned $\pi$ run persistent observation with start $Y$ and target
$T$. Append all returned sets to $\mathcal A_s$ and to the output.

\medskip
\noindent\textbf{Step 1.} We bound the search independently of the
guesses. Write $b_T,b_{\mathcal E}$ for the table and measure bit
lengths and set
\[
 b_{\rm in}=n+b_T+b_{\mathcal E}+\dxAtomsbitlen(d_0)+\dxAtomsbitlen(\sigma)
             +\dxAtomsbitlen(K_{\rm cap})+\dxAtomsbitlen(i_0)+\dxAtomsbitlen(j).
\]
The index comparisons and initial rejection cost a fixed polynomial
in $b_{\rm in}$. At each processed anchor $N_A\le N_*$, so
$|\mathcal A_s|\le\Gamma^s$. Summing gives $101\Gamma^{100}$ as an
output bound. There are at most $100\Gamma^{99}$ trial calls and at
most $N$ observation calls per trial call. The trial outputs have
polynomial bit length in $b_{\rm in}$ and each observation costs at
most $(n+1)4^{N_*}$ times a fixed polynomial in that length.
This gives the asserted time bound, also for the empty source list.

\medskip
\noindent\textbf{Step 2.} We show that the same subfamily suffices
after every volume gain. A closed passing $A_0\subseteq A\subseteq U$
has $0<r_A\le r_0$ by closedness. Until it reaches the required height
it has $|A|<T$, since otherwise passing gives $\delta(A)\ge h(T)$.
It passes the cap test, and the remaining mass satisfies
\[
 E(U\setminus A)=E(W_0)-E(A\setminus A_0)
                 \ge E(W_0)-|A\setminus A_0|>E(W_0)-T>0 .
\]
The last inequality follows from \eqref{atoms:eq:jump} and $r_0>0$.
The exterior mass is unchanged. Equations~\eqref{atoms:eq:jump} and
\eqref{atoms:eq:trial} give a trial of error at most $Y/(200T)$, and the
density requirement holds for every trial. Persistent observation
therefore finds a violation, reaches the target, or gives a true
closed passing extension gaining at least $T/100$ vertices.
Inductively, unless the output already succeeds, $\mathcal A_s$
contains such an anchor with at least $sT/100$ new vertices.
At $s=100$ passing forces the target height.

\medskip
\noindent\textbf{Step 3.} We compare the mass and the error for the
two starts. In the lower case the recurrence gives
$L_{i-1}\le Y<L\le T$ and $Yr_0<Lr_0\le8$.
Hence $T/Y\le2^{g/8}$. In the upper case $T/Y\le2^{g/16}$.
In both cases $T\le X2^{g/16}$, so the two sides of \eqref{atoms:eq:jump}
satisfy
\[
 \begin{split}
 E(V\setminus U)+6T^2r_0
    &\le X2^{g/8}(1+6Xr_0),\\
 \frac{Y}{200T}(E(W_0)-T)
    &\ge\frac{X2^{g/2}}{400}\frac YT .
 \end{split}
\]
For the lower case it suffices that $49\cdot400\le2^{g/4}$, which
holds at $64$ and thereafter. For the upper case it suffices that
$400(1+6g)\le2^{5g/16}$. At $64$ the right side is $2^{20}$ and
the left side is $400\cdot385$. The ratio of right to left increases
since its successive multiplier is at least
$2^{5/16}\cdot385/391>1$.

\medskip
\noindent\textbf{Step 4.} We convert the counts to mass at the
stated price. Proposition~\ref{atoms:prop:cuts} makes $W_0$ an ideal of
cost $r_0$. For the heavy list select one occurrence of each distinct
true atom. Proposition~\ref{atoms:prop:measures} gives a sum bounded by one,
of mass $a\theta/2$ inside $W_0$ and zero outside. For the light list
select all $y\in\mathcal D$ contained in $W_0$. The same proposition
gives a sum bounded by one, of mass at least $a\theta/2$ inside and
at most $\theta/2$ outside $U$. These conclusions hold at every
admissible threshold. The selected indices are needed only for the
proof.

At the lower start $\theta r_0\le1/16$ and $\theta/2=L/256$.
At the upper start $\theta<d$, $\theta r_0=K_0/(8K_0+8)<1/8$ and
$\theta/2=Y/(16(K_0+1))$. In both cases the required count is exactly
$2X2^{g/2}/\theta$, and $\theta/2\le X2^{g/8}$. This proves
\eqref{atoms:eq:jump} for both lists. Their construction uses only the
computed $r_0$, the allocation and the indicated atoms.

In particular, for fixed $\sigma$, $K_{\rm cap}=O(g)$ and a list of
size $2^{O(g)}$, both starts cost $2^{O(g)}$ outputs and
$2^{O(g)}$ times a fixed polynomial in the input length in deterministic
bit operations. Taking $\sigma=1/16$ gives the stopping height $p(A)$,
and $\sigma=1/2$ gives $\delta(A)+r_A/2$.
\end{proof}

\section{Harmonic steps at a prescribed upper denominator}\label{visible:sec:harmonic}\label{sec:tech-visible}

\subsection{The upper network}

We work with the record table of an irrational $1<\gamma<2$ and a simple graph $G$ on $V$, where $n=|V|\ge2$. The entry $r(j)$ is the largest rational below $\gamma$ of denominator at most $j$, and $S(s)=\sum_{j=1}^s r(j)$. A set $X$ passes if $e(X)\le S(|X|)$, where $e(X)$ counts its internal edges. Write
\[
 \beta=r(n)=p^*/d,\qquad
 \delta(X)=\beta|X|-e(X),\qquad h(s)=\beta s-S(s),
\]
with $\beta$ reduced and $d\ge2$. Thus $h$ is nondecreasing and $X$ violates precisely when $\delta(X)<h(|X|)$. All logarithms are binary unless marked otherwise. All running times count deterministic bit operations.

\begin{notation}\label{visible:notation:sector}
Let $C(R)$ be the largest minimizer of $\delta$ over supersets of $R$. A set $A$ is closed if $C(A)=A$. For $X\subseteq V'=V\setminus A$ write
\[
 E_A(X)=e(X)+e(A,X),\qquad
 \delta_A(X)=\beta|X|-E_A(X)=\delta(A\cup X)-\delta(A).
\]
Here $e(A,X)$ counts edges between $A$ and $X$. An extremal violation $U$ minimizes $\delta$ among violations and has largest size subject to this minimum. A search has guesses $m,d_0$ for $|U|,\delta(U)$ and puts $r_Y=d_0-\delta(Y)$. On a correct branch these guesses are exact and $A\subseteq U$ is closed and passing. Write $W=U\setminus A$ and $r=r_A$.
\end{notation}

We use the extremal closure and half-loss bounds of Section~\ref{sec:tech-base}. The map $C$ is monotone, idempotent and polynomial-time computable. Closedness of $A$ is equivalent to strict increase of $\delta$ on every proper superset of $A$. For $R\subseteq U$ we have $C(R)\subseteq U$, and every $Y\subsetneq U$ with $\delta(Y)<d_0$ has $|Y|\le m/2-1$. Thus on a correct branch $r>0$, $|W|\ge m/2+1$ and $d_0<h(m)$.

We use the final-slope record estimates of Section~\ref{sec:tech-base}. The listed lower denominators are $L_i=q_{2i}$ for $0\le i\le\rho$ and $L_{\rho+1}=d$, with intervening uppers $B_i=q_{2i+1}$. These scales and the required convergents $p_k/q_k$ are computable from the table in polynomial time, with $\rho<n$. At the prescribed index $0\le i\le\rho$ put
\[
 B=B_i,\quad p=p_{2i+1},\quad T=L_{i+1},\quad
 M=M_i=(p-B\beta)^{-1},\quad K=Br,\quad
 D_i=B\max(0,d_0-h(B)).
\]
Here $1\le B<d$, $p\le2n$, $p/B>\gamma$ and $T\le M\le2T$. For $B\le u<v\le n$ the windowed record estimate gives
\begin{equation}\label{visible:eq:window}
 B(h(v)-h(u))\le8(1+\log(v/u)).
\end{equation}
In fact the estimate bounds the sum of $\theta(j-1)(\beta-r(j))$ over $u<j\le v$ by the right side, where $\theta$ is the largest listed scale at most its argument. Each coefficient is at least $B$.

We use the upper residual allocation of Section~\ref{sec:tech-base} at $p/B$. For closed $A$, the capacities $\kappa(v)=p-B\deg_A(v)$ on $V'$ are positive and an integral allocation exists which splits $B$ units on each edge $e=uv$ of $G-A$ into $x_{u,e}+x_{v,e}=B$, with $\sum_{e\ni v}x_{v,e}\le\kappa(v)$. Here $\deg_A(v)=e(A,\{v\})$. Compute it by sending $B$ units from a source to each edge node, with capacity $B$ to either endpoint and capacity $\kappa(v)$ from each vertex to the sink. We use integral maximum flow and its polynomial-time computation \cite{FF62,EK72}. Reject negative capacities or a flow of value less than $B|E(G-A)|$.

The directed multigraph $D$ has vertices $V'\cup\{t\}$. For each ordered choice of ends of $e=uv$ put $x_{u,e}$ unit arcs from $u$ to $v$, and send the unused capacity at $v$ to $t$ in unit arcs. Call the arcs labels. Write $\partial X$ for the labels leaving $X$ and $k(X)=|\partial X|$. Put $b_D=d$, $c_D=pd-Bp^*$, so $M=b_D/c_D$. The crossing edges cancel in counting unused capacity and outgoing labels, while each internal edge uses $B$ units. Hence
\begin{equation}\label{visible:eq:allocation}
 k(X)=p|X|-BE_A(X),\qquad
 \mu(X)=|X|/M,\qquad
 \psi(X)=k(X)-\mu(X)=B\delta_A(X).
\end{equation}
Whenever the construction succeeds with $A$ closed, $\psi(X)\ge0$ for all $X$. We call this condition feasibility. The number of labels is $\sum_v\kappa(v)\le2n^2$, and $1\le c_D\le2n^2$.

\begin{defn}\label{visible:defn:target}
In a unit-arc network on $V'\cup\{t\}$ without loops or arcs leaving $t$, with $M=b_D/c_D$ for positive integers $b_D,c_D$, a \emph{target} is a nonempty $W\subseteq V'$ such that
\begin{enumerate}
\item $\psi(Y)>\psi(W)$ for every $Y\supsetneq W$ in $V'$,
\item $|X|<|W|/2$ whenever $X\subsetneq W$ and $\psi(X)<\psi(W)$.
\end{enumerate}
\end{defn}

On a correct branch $U$ is closed by extremality and monotonicity of $h$. Thus \eqref{visible:eq:allocation} and half loss applied to $A\cup X$ make $W$ a target with $\psi(W)=K$. The largest minimizer of $\psi$ over supersets of $R\subseteq V'$ is $C_D(R)=C(A\cup R)\setminus A$.

\subsection{Projection and visibility}

For an arc set $S$ write $T_S$ for the vertices of $V'$ from which $t$ is unreachable in $D-S$, and $R_y(D-S)$ for the vertices reachable from $y$, including $y$. Then $\partial T_S\subseteq S$ and $T_S$ increases with $S$. Feasibility implies that every vertex reaches $t$, since otherwise a nonempty reachable set would have no outgoing label.

We use the important cut theorem \cite[\S~8.5, Definition~8.34, Proposition~8.35 and Theorem~8.36, p.~272]{CFKLMPPS15}. An important cut between disjoint vertex sets is an inclusion-minimal separating arc set for which no cut of at most the same size strictly enlarges the reachable set from the sources. In a simple directed graph on $v$ vertices with $l$ arcs there are at most $4^q$ such cuts of size at most $q$, enumerable in time $O(4^q q^2(v+l))$ for $q\ge1$.

\begin{lem}[Projection of important cuts]\label{visible:lem:projection}
In a directed multigraph with positive integral arc capacities $w_e$, let $y$ reach $t$. For an integer $q\ge0$ one can list a family $\dxVisibleSep_D(y,q)$ of separating arc sets of weight at most $q$ in time $4^q\dxVisiblepoly(v+l+q+L_w)$, where $L_w$ is the capacity bit length. Each member $I$ equals $\partial R_y(D-I)$, and at most $4^s$ members have weight $s$. For every separating set $J$ of weight at most $q$, some member $I$ has
\[
 w(I)\le w(J),\qquad R_y(D-I)\supseteq R_y(D-J).
\]
\end{lem}

\begin{proof}
For any cut the outgoing arcs of its reachable set form a subcut with the same reachable set. Maximizing that set under inclusion at no greater cost gives an important cut. Indeed, restoring an unnecessary outgoing arc would reach its head and enlarge the set. This also proves that every minimal cut is the boundary of its reachable set.

Replace $e=uv$ by $\min(w_e,q+1)$ paths of length two from $u$ to $v$ through distinct new vertices. List the important cuts of size at most $q$ in the resulting graph, with the empty list for $q=0$. Project each reachable set onto the original vertices and take its outgoing arcs in $D$.

For a minimal cut upstairs, a path whose initial vertex is unreachable has unreachable middle vertex. If both ends are reachable, the middle vertex is reachable too, since restoring its incoming arc otherwise adds only a vertex leading back into the reachable set. Each path with reachable initial and unreachable final vertex contributes exactly one cut arc. Thus the cut size is the sum of the truncated capacities of the projected boundary. No term can be $q+1$, so this is its actual weight. Projecting paths gives precisely the reachable set after deleting this boundary. The size counts follow from the important cut theorem at each budget $s$.

For domination, take the boundary of $R_y(D-J)$ and cut the last arcs of all its replacement paths. This costs at most $w(J)$ and preserves the original reachable vertices. An important cut dominating this cut projects as required. The subdivision uses at most $(q+1)l$ new vertices.
\end{proof}

\begin{lem}[Visibility of a boundary]\label{visible:lem:visibility}
Let $W$ be a target, $Z=\partial W$, and for $y\in W$ put
\[
 R_y=R_y(D-Z),\qquad J_y=\partial R_y.
\]
Then $T_Z=W$, $R_y\subseteq W$ and $J_y\subseteq Z$. For $S\subseteq Z$,
\begin{equation}\label{visible:eq:visibility}
 T_S=\{y\in W\mid J_y\subseteq S\},\qquad
 \partial T_S=\bigcup_{y\in T_S}J_y\subseteq S.
\end{equation}
Every $J_y$ is minimal and belongs to $\dxVisibleSep_D(y,q)$ for $q\ge |J_y|$ if $y$ reaches $t$, and is empty otherwise. Each $e\in Z$ is visible from a set $L_e=\{y\in W\mid e\in J_y\}$ with
$\mu(L_e)\ge\min(1,\mu(W)/2)$.
\end{lem}

\begin{proof}
We have $W\subseteq T_Z$ and $k(T_Z)\le k(W)$, so the first target condition gives equality of the sets. Thus $R_y\subseteq W$ and every label leaving $R_y$ belongs to $Z$. Its tail is reachable from $y$ in $D-Z$ and its head reaches $t$ there, allowing the head $t$ itself. Restoring any one of these labels suffices to reach $t$. This proves minimality, the assertion for unreachable vertices and the first equality of \eqref{visible:eq:visibility}. For $y\in T_S$ also $R_y\subseteq T_S$. Every label of $\partial T_S$ belongs to $Z$ and is visible from its own tail, proving the second equality.

We record the cut comparison used also for several roots. If $F\subseteq W$, $\partial F\subseteq Z$, $F\subseteq Q\subseteq V'$ and $\partial Q\subseteq I$, then
\begin{equation}\label{visible:eq:replacement}
 \partial(W\cup Q)\subseteq (Z\setminus\partial F)\cup I.
\end{equation}
A label leaving $W\cup Q$ with tail in $Q$ belongs to $I$, and a tail in $W\setminus Q$ cannot lie in $F$. Thus $|I|\le|\partial F|$ forces $Q\subseteq W$ by the first target condition. Apply this with $F=R_y$ and $Q=R_y(D-I)$ for a cut dominating $J_y$. Strict enlargement would reach a head of $J_y$ outside $W$. Therefore $Q=R_y$, and Lemma~\ref{visible:lem:projection} lists $J_y$ itself.

Finally $X=T_{Z\setminus\{e\}}=W\setminus L_e$ has $k(X)\le k(W)-1$. If $\mu(L_e)<1$, then $\psi(X)<\psi(W)$, so $|X|<|W|/2$. This gives the asserted bound.
\end{proof}

\subsection{Recovering a weighted visible union}

A weighted list consists of a nonempty $\mathcal D\subseteq V'$ and nonnegative rational weights $\pi(y)$ of sum at most one. Write $\pi(X)=\sum_{y\in X\cap\mathcal D}\pi(y)$. We denote the rational mass threshold by $\tau\in(0,1]$ to distinguish it from the irrational defining the records.

\begin{prop}[Weighted visible union]\label{visible:prop:visible}
For an integer $q\ge1$, put
\[
 \xi=\tau2^{-q-8},\quad
 N=\left\lceil\frac{4^{q+1}}{3\xi^2}\right\rceil,\quad
 N_0=\lceil\sqrt N\rceil^2,\quad g=\frac{255\tau}{1024}.
\]
Let $\sigma$ be least with $(19/20)^\sigma\le g/16$ and put
$\Lambda_\tau=1+20\ln(65/\tau)$. There is a procedure $\dxVisibleVIS$ listing at most
\begin{equation}\label{visible:eq:vis-size}
 \Psi_V(q,\tau)=N_0\,16^{\sigma q}\left\lfloor4^{q+1}/3\right\rfloor
 \le 2^{6q+22}\tau^{-2}\exp(3q\Lambda_\tau)
\end{equation}
sets of at most $q$ labels, in time $2^{O(q\Lambda_\tau)}\dxVisiblepoly(\mathcal L+q)$, where $\mathcal L$ is the input bit length.

Assume feasibility and let $W$ be a target. If
\[
 Z'=\bigcup_{y\in\mathcal D\cap W}J_y,\qquad |Z'|\le q,\qquad \pi(W)\ge\tau,
\]
the list contains a nonempty $J\subseteq Z'$ with $\pi(T_J)>\tau/128$. More precisely, $J=\bigcup_{y\in R}J_y$ for some nonempty $R\subseteq\mathcal D\cap W$ of size at most $q+1$, and $R\subseteq T_J$.
\end{prop}

\begin{proof}
For $y\in\mathcal D$ take $\mathcal L_y=\dxVisibleSep_D(y,q)$ if $y$ reaches $t$, and $\mathcal L_y=\{\varnothing\}$ otherwise. For each distinct set $J$ in these lists form the class $Q_J$ of those $y$ listing $J$ for which $J$ separates $y$ and no proper subset of $J$ on its list separates $y$. Each vertex occurs in fewer than $b_q=4^{q+1}/3$ classes by Lemma~\ref{visible:lem:projection}.

For $y\in\mathcal D\cap W$, Lemma~\ref{visible:lem:visibility} gives $y\in Q_{J_y}$, since $|J_y|\le q$. Conversely, if $y\in Q_J$ and $J\subseteq Z'$, then $y\in T_J\subseteq W$ and $J_y\subseteq J$. Minimality on the list forces equality. Consequently
\begin{equation}\label{visible:eq:classes}
 T_S\cap\mathcal D=\coprod_{J\subseteq S}Q_J\quad(S\subseteq Z'),
 \qquad T_{Z'}\cap\mathcal D=W\cap\mathcal D,
\end{equation}
with the union taken over listed classes. The classes are computed without $W$.

\paragraph{Compression.}
Give a dummy symbol the remaining probability $1-\pi(\mathcal D)$ and membership in no class. Put $f_J=\pi(Q_J)$. Choose $N$ entries successively from the augmented list, allowing repetitions. With $a_J$ the class counts after $i$ choices, minimize at the next choice the new value of
\[
 F_i=\frac1{N^2}\sum_J\bigl((a_J-if_J)^2+(N-i)f_J(1-f_J)\bigr).
\]
A draw with the augmented probabilities adds to the centered count a variable of mean zero and variance $f_J(1-f_J)$. Hence the mean of $F_{i+1}$ equals $F_i$, and the minimum is at most $F_i$. Since $\sum_J f_J<b_q$, we have $F_N\le F_0<b_q/N\le\xi^2$. Thus every empirical class frequency differs from $f_J$ by less than $\xi$. Writing $\varphi$ for the empirical measure on vertices, \eqref{visible:eq:classes} gives
\begin{equation}\label{visible:eq:empirical}
 |\varphi(T_S)-\pi(T_S)|<2^q\xi=\tau/256\qquad(S\subseteq Z').
\end{equation}

\paragraph{Walks.}
Place the $N$ positions at distinct points of $(\mathbb Z/\lceil\sqrt N\rceil\mathbb Z)^2$, filling the remaining positions with dummies. We use the Gabber--Galil construction \cite[Construction~8.1 and Theorem~8.2]{HLW06}. The four maps
\[
 (x,y)\longmapsto(x+2y+\iota,y),\quad
 (x,y)\longmapsto(x,y+2x+\iota)\qquad(\iota=0,1)
\]
and their inverses give a symmetric adjacency matrix $A_0$ with nonconstant eigenvalues of absolute value at most $5\sqrt2$. Enumerate every starting point and every word of $\sigma q$ letters from the eight maps and eight stay letters. Read the positions at times $0,\sigma,\ldots,q\sigma$. For a uniform word and start the transition between readings is
$P_0=((8I+A_0)/16)^\sigma$. This matrix is positive semidefinite and differs from the averaging projection by operator norm $\lambda\le(19/20)^\sigma\le g/16$.

For a point set $E$ of density $\theta$, let $D_E$ be its diagonal projection. The probability of staying in $E$ at all readings is
\[
 p(E)=N_0^{-1}\mathbf1_E^{\,t}(D_EP_0D_E)^q\mathbf1_E.
\]
The restricted averaging projection has norm $\theta$, so $p(E)\le\theta(\theta+\lambda)^q$. For $\theta\ge\lambda$ and $E\ne\varnothing$, the Rayleigh quotient on $\mathbf1_E$ is at least $\theta-\lambda$. Expanding in an orthonormal eigenbasis and applying convexity of $u^q$ on $[0,\infty)$ gives $p(E)\ge\theta(\theta-\lambda)^q$.

The positions holding vertices of $W$ form a set $G_0$ of density at least $g$, by \eqref{visible:eq:classes}, \eqref{visible:eq:empirical} and $N_0\le4N$. For every $S\subseteq Z'$ with $\pi(T_S)\le\tau/128$, the positions $B_S$ holding vertices of $T_S$ have density less than $3\tau/256<g/16$. Hence
\[
 p(G_0)\ge g(15g/16)^q,\qquad
 p(G_0\cap B_S)\le(g/16)(g/8)^q\le 2^{-q}p(G_0)/16.
\]
There are at most $2^q$ such $S$. Some enumerated walk stays in $G_0$ and escapes every $B_S$. Its set $R$ of read vertices has size at most $q+1$. The union $J_R=\bigcup_{y\in R}J_y$ is nonempty by feasibility, lies in $Z'$ and traps $R$ by \eqref{visible:eq:visibility}. Thus $\pi(T_{J_R})>\tau/128$.

\paragraph{The common source.}
For each walk with no dummy at a reading, adjoin a source $y_0$ with $q+1$ parallel arcs to each vertex of its set $R$. If $y_0$ reaches $t$, list $\dxVisibleSep_{D_R}(y_0,q)$ in this augmented network $D_R$, retaining only sets of original labels.

For the walk just found put $F=\bigcup_{y\in R}R_y$. Every label of $J_R$ has head outside $W$, so $\partial F=J_R$. The reachable set from $y_0$ after deletion of $J_R$ is exactly $\{y_0\}\cup F$, since the paths inside the $R_y$ avoid $Z$. Let $I$ be a dominating cut given by Lemma~\ref{visible:lem:projection} and put $Q=R_{y_0}(D_R-I)\setminus\{y_0\}$. Then $F\subseteq Q$, and $\partial Q$ in $D$ is contained in the original labels of $I$. By \eqref{visible:eq:replacement}, $Q\subseteq W$. A path reaching a new vertex would first leave $F$ through $J_R$ and reach a vertex outside $W$. Thus $Q=F$. The projected cut is the full boundary of its reachable set, which is exactly $J_R$. In particular no auxiliary arc is needed.

There are $N_0 16^{\sigma q}$ walks. Each contributes at most $\lfloor4^{q+1}/3\rfloor$ sets. The choices give $N_0\le2^{4q+20}\tau^{-2}$ and
$\sigma\le1+20\ln(16/g)\le\Lambda_\tau$, proving \eqref{visible:eq:vis-size} since $\ln16<3$. Computing the classes takes at most $b_q^2$ reachability tests per vertex. Each of the $N$ compression rounds tries at most $|\mathcal D|+1$ choices and sums at most $|\mathcal D|b_q$ terms. A common denominator for the probabilities has bit length at most their total input length, so the squared expressions require polynomially many bits in $\mathcal L+q$. Each walk takes $O(\sigma q)$ moves and one separator enumeration with at most $(q+1)^2$ additional arcs. These bounds give the stated time.
\end{proof}

\subsection{Charging recovered sets}

A guide $P$ on $V$ is a probability distribution with positive values in $(16n)^{-1}\mathbb Z$. Fix the first vertex $x_0$ in the input order and put
\[
 \Phi_U(P)=\frac1m\sum_{x\in U}\log(1/P(x)),\qquad
 j_{\max}=\lceil\log(16n)\rceil.
\]
The following dictionary will serve both procedures. The price of an output is an integer. We reserve the word weight for the mass of a dictionary entry.

\begin{lem}[Dictionary coverage]\label{visible:lem:dictionary}
Let $\mathcal F_x$ be explicit families of at most $N_F$ label sets of size at most $q$, where $q,N_F\ge1$. For rational $0<a\le1$ there are lists $\dxVisibleCand_j^a$ of sets of size at most $q$ and guide updates $\dxVisibleUpd(P,\Xi)$, determined by these families and $P$, with
\begin{equation}\label{visible:eq:dictionary-size}
 |\dxVisibleCand_j^a|\le \mathrm e^q 2^{4q/a}(N_F2^{q+j})^{4/a}
 \qquad(j\ge0).
\end{equation}
Each list is computable in time $(|\dxVisibleCand_j^a|+1)\dxVisiblepoly(2^q N_{\rm in})$, where $N_{\rm in}$ is the explicit input length.

Assume that $X\subseteq U$ has $|X|\ge f m$ for $0<f\le1$, and that for each $x\in X$ there is $J_x\in\mathcal F_x$ with $J_x\subseteq Z_0$, $|J_x|\ge aq$, where $|Z_0|\le q$. Then some $0\le j_*\le j_{\max}$ and $\Xi\in\dxVisibleCand_{j_*}^a$ satisfy
\begin{equation}\label{visible:eq:dictionary-gain}
 \Xi\subseteq Z_0,\quad |\Xi|\ge aq/2,\qquad
 \Phi_U(P)-\Phi_U(\dxVisibleUpd(P,\Xi))
 \ge \frac{fa(j_*-1)}4-q-\log6.
\end{equation}
\end{lem}

\begin{proof}
Take the dictionary $\mathcal S$ of all subsets of members of the families. For $S\in\mathcal S$ let $I_S$ consist of the vertices listing a superset of $S$ and put $w(S)=P(I_S)$. Each vertex occurs in at most $N_F2^q$ such incidence sets. Exchanging the sums gives $\sum_S w(S)\le N_F2^q$, so $\mathcal S_j=\{S\mid w(S)\ge2^{-j}\}$ has size at most $N_F2^{q+j}$.

We use the guide entropy bound of Section~\ref{sec:tech-rank} in the following form. Given $l\ge1$ sets of size at most $q$, the sets of size at most $q$ covered pointwise with probability at least $\epsilon$ by some probability distribution on the given sets number at most $\mathrm e^q2^{q/\epsilon}l^{1/\epsilon}$. Take $\epsilon=a/4$ and the sets of $\mathcal S_j$ to define $\dxVisibleCand_j^a$, with empty output if $\mathcal S_j$ is empty. This gives \eqref{visible:eq:dictionary-size}. Enumerate the dictionary by taking subsets and sorting, then compute incidence sets and weights exactly. Coverage of a proposed set is feasibility of the rational inequalities on the probability vector \cite{Kha79}, \cite[\S~2.1, p.~15, and Theorem~13.4, p.~170]{Sch86}. The covered family is hereditary, so extending in increasing label order and pruning each infeasible extension uses at most the alphabet size many tests per listed set, including the empty root. Only labels in the union need be tested. This proves the running time, with thresholds beyond $j_{\max}$ replaced by $j_{\max}$.

Let $J_0$ be uniform on $V$ and $Q_S=P(\,\cdot\mid I_S)$ for dictionary entries, with $Q_S=J_0$ otherwise. Form
\[
 R_\Xi=\frac13\left(P+J_0+2^{-|\Xi|}\sum_{S\subseteq\Xi}Q_S\right).
\]
Round its coordinates down to multiples of $1/(16n)$ and put the remainder at $x_0$. Since $R_\Xi(x)\ge1/(3n)$, the resulting guide $P'=\dxVisibleUpd(P,\Xi)$ satisfies
\begin{equation}\label{visible:eq:update}
 P'(x)\ge R_\Xi(x)/2\ge P(x)/6,\qquad
 P'(x)\ge\frac{P(x)}{6\cdot2^{|\Xi|}w(S)}
 \quad(S\subseteq\Xi,\ x\in I_S).
\end{equation}
The update uses at most $2^q$ conditionings and polynomial time in $2^qN_{\rm in}$.

Put $\eta=a/2$ and let $\Xi$ consist of the labels occurring in at least $\eta|X|$ of the $J_x$. Counting incidences gives $aq\le|\Xi|+\eta q$. For $S_x=J_x\cap\Xi$ put $h_x=\log(1/w(S_x))$ and let $\bar h$ be their mean on $X$. These entries have $w(S_x)\ge P(x)$, so $0\le h_x\le j_{\max}$. Set $j_*=\min(\lceil2\bar h/\eta\rceil,j_{\max})$. At most $\eta|X|/2$ vertices have $h_x>j_*$, by summing $h_x$ if the cutoff is below $j_{\max}$. The uniform distribution on the remaining traces, counted with multiplicity, covers every label of $\Xi$ with probability at least $\eta/2$. Hence $\Xi\in\dxVisibleCand_{j_*}^a$.

Using the second bound of \eqref{visible:eq:update} on $X$ and the first elsewhere gives a potential drop of at least
$(|X|/m)\bar h-q-\log6$. Since $\bar h\ge\eta(j_*-1)/2$, this proves \eqref{visible:eq:dictionary-gain}. Neither the enumeration nor the update uses the witnesses $U,X,Z_0,J_x$.
\end{proof}

For a cutoff $j_0\ge2$ use the following price rule. At levels $0\le j<j_0$ up to $j_{\max}$, test
\[
 Y_\Xi=C(A\cup\dxVisibletails(\Xi)),\qquad
 \Xi\in\dxVisibleCand_j^a,\quad |\Xi|\ge aq/2,
\]
where $\dxVisibletails(\Xi)$ is the set of tails of the labels in $\Xi$. Keep passing closures with guide $P$ at price $j_0$. For $j_0\le j\le j_{\max}$ keep $(A,\dxVisibleUpd(P,\Xi),j)$ for every candidate. When $Z_0\subseteq Z$, the low-level witness of Lemma~\ref{visible:lem:dictionary} gives $A\subsetneq Y_\Xi\subseteq U$. Every recovered label still leaves $X'=Y_\Xi\setminus A$, since its head is outside $W$. Thus
\begin{equation}\label{visible:eq:exit}
 B\delta_A(X')+|X'|/M=k(X')\ge|\Xi|\ge aq/2.
\end{equation}

For the counts put $F=\log N_F+(2+a\log(\mathrm e)/4)q$. By \eqref{visible:eq:dictionary-size},
$\log|\dxVisibleCand_j^a|\le4(j+F)/a$ for nonempty lists. If $4F\le j_0$, this is at most $5\max(j,j_0)/a$. At price $j_0$ there are at most $(j_0+1)2^{5j_0/a}\le2^{7j_0/a}$ outputs, and at each higher price $j$ at most $2^{5j/a}$. This count includes repetitions.

\subsection{The small-volume step}

Fix rationals $C,C_0\ge1$. We allow either of the conditions
\begin{equation}\label{visible:eq:call}
 h(B)\le\delta(A)+r/2
 \qquad\text{or}\qquad K\le C_0(1+D_i).
\end{equation}
The normal call has $h(B)\le\delta(A)+r/4$ and $h(T)\ge\delta(A)+r/8$. The early call has $h(L_i)\le\delta(A)$, $h(B)>\delta(A)+r/4$ and the second bound of \eqref{visible:eq:call}. Its additional lower bounds on $L_i$ and $m/B$ are unnecessary here. A positive early constant smaller than one may be enlarged to one.

On a correct branch the first condition gives $d_0-h(B)\ge r/2$, whence $B<m$ and $K<16(1+\log n)$ by \eqref{visible:eq:window}. In the second case $D_i\le8(1+\log n)$ by \eqref{visible:eq:window} at $n$, so $K\le C_0(9+8\log n)$. The excess needed for an early call follows even when $h(B)>\delta(A)+r/2$. If $K\ge96C_0$, then
\[
 D_i\ge K/C_0-1\ge K/(2C_0)>0,
 \qquad d_0-h(B)\ge r/(2C_0).
\]
Together with the first case this gives
\begin{equation}\label{visible:eq:excess}
 h(m)-h(B)>r/(2C_0)\qquad(K\ge96C_0).
\end{equation}

Put
\[
 a=\frac1{1024(2+C)^2C_0^2},\qquad
 z_0=\lceil(1+C)K\rceil,\qquad
 j_0(z)=\lceil32(z+3)/a\rceil+1,\qquad e_H=\lceil7/a\rceil.
\]

\begin{thm}[Small-volume harmonic step]\label{visible:thm:small}
There is a procedure $\mathrm{HSMALL}$ on the graph, table, $m,d_0,A,P,i$ and a positive integer price cap. It returns tested sets and children. On every input its children are of the following kinds.
\begin{enumerate}
\item A closed passing proper extension $Y$ of $A$ with guide $P$ and price $j_0(z_0)$.
\item The set $A$ with an updated guide and price $j\ge j_0(z_0)$.
\end{enumerate}
All prices are between $2$ and the cap. At most $2^{e_Hj}$ children have price $j$. The time is at most $2^{c_1\mathsf{cap}}(n+2)^{c_1}$ for a constant $c_1$ depending only on $C,C_0$.

Assume a correct branch, with $d_0$ reduced, \eqref{visible:eq:call} and $m\le CMK$. If $\mathsf{cap}\ge\max(j_0(z_0),j_{\max})$, the output contains at least one of the following.
\begin{enumerate}
\item A tested violation.
\item A guide child $(A,P',j)$ with $\Phi_U(P)-\Phi_U(P')\ge aj/64$.
\item A child $(Y,P,j_0(z_0))$ with $A\subsetneq Y\subseteq U$ and $r_Y\le(1-a/2)r$.
\item A child of the same form with $|Y|\ge|A|+aM/4\ge|A|+aT/4$.
\end{enumerate}
The extension price is at most $130(1+C)(1+K)/a$.
\end{thm}

\begin{proof}
Use an adjacency matrix, self-delimiting binary integers of length at most $2\lceil\log(|x|+2)\rceil+2$, numerator-denominator pairs, length-prefixed lists and the integers $16nP(v)$ for a guide. Return empty lists if the table, $m,d_0,A,P,i$ together exceed $64(n+2)^4$ bits, stopping at the first excess bit. Check distinct vertices in $A$, the guide, the record computation, $d\ge2$, the index, $1\le B\le n$, $1\le p\le2n$ and $pd>Bp^*$. Require $A$ closed and passing, $r>0$ and $z_0\le\mathsf{cap}$. Return empty lists on failure of these checks or of the allocation.

On a correct branch the length check passes. The table numerators are less than $2n$, and the reduced numerator of $d_0=(p^*m-de(U))/d$ has absolute value at most $2n^2+n^3$. There are at most $4n+7$ encoded integers of absolute value at most $(n+2)^3$, hence at most $24(n+2)^2$ bits. The record and allocation hypotheses give the remaining checks under the stated cap.

Use $\mathcal F_x=\dxVisibleSep_D(x,z_0)$ for vertices of $V'$ reaching $t$ and empty families elsewhere. Apply the price rule with $q=z_0$, $N_F=\lfloor4^{z_0+1}/3\rfloor$ and cutoff $j_0(z_0)$. List every tested closure, retaining only children within the cap. On all inputs the tails in each tested closure form a nonempty subset of $V'$, so every retained extension is proper.

On a correct branch,
\begin{equation}\label{visible:eq:small-boundary}
 |Z|=K+|W|/M\le (1+C)K\le z_0.
\end{equation}
Thus every $x\in W$ lists its nonempty $J_x$. We show that more than $m/4$ of these vertices have $|J_x|\ge az_0$. If $K<96C_0$, then $z_0<96(2+C)C_0$ and $az_0<1$, which suffices.

Assume $K\ge96C_0$. Write $u_0=(2+C)C_0$. Then $z_0\le(2+C)K$ and $az_0\le K/(1024u_0C_0)\le K/4$. For $S\subseteq Z$ with $|S|\le az_0$ and $T_S\ne\varnothing$, \eqref{visible:eq:visibility} and \eqref{visible:eq:allocation} give $B\delta_A(T_S)\le |S|$. Thus $\delta(A\cup T_S)\le d_0-3r/4$. By minimality of $d_0$ among violations, $A\cup T_S$ passes. It follows that
\[
 h(|T_S|)\le h(|A\cup T_S|)\le d_0-3r/4<h(m)-3r/4.
\]
For $Y=\max(B,|T_S|)$, \eqref{visible:eq:excess} gives $h(Y)<h(m)-r/(2C_0)$. In particular $Y<m$. Applying \eqref{visible:eq:window} between $Y$ and $m$ gives
\begin{equation}\label{visible:eq:shrink}
 K/(2C_0)<8(1+\log(m/Y)),\qquad
 |T_S|<2m\,2^{-K/(16C_0)}.
\end{equation}

If $s=\lfloor az_0\rfloor=0$, all the separators are large enough. Otherwise there are at most $(\mathrm e/a)^{az_0}$ choices of $S$. To see this, multiply $\sum_{l\le s}\binom{z_0}{l}$ by $(s/z_0)^s$ and bound the result by $(1+s/z_0)^{z_0}\le\mathrm e^s$. The function $(\mathrm e z_0/u)^u$ increases up to $z_0$. Since $\log(\mathrm e/a)=\log(1024\mathrm e u_0^2)\le32u_0$, the number of choices is at most $2^{K/(32C_0)}$. By \eqref{visible:eq:shrink} their trapped sets cover fewer than $2m\,2^{-K/(32C_0)}\le m/4$ vertices. Every $x$ with $|J_x|<az_0$ belongs to $T_{J_x}$. As $|W|\ge m/2+1$, this proves the required count.

Apply Lemma~\ref{visible:lem:dictionary} with $f=1/4$ and $Z_0=Z$. If $j_*\ge j_0(z_0)$, then $a(j_*-1)/32\ge z_0+3$ and \eqref{visible:eq:dictionary-gain} gives a drop of at least $a(j_*-1)/32\ge aj_*/64$. Otherwise the witness closure $Y$ is tested. If it passes, put $X'=Y\setminus A$. By \eqref{visible:eq:exit}, either $B\delta_A(X')\ge az_0/4$ or $|X'|\ge az_0M/4$. In the first case $z_0\ge2K$ gives $\delta_A(X')\ge ar/2$. In the second $z_0\ge1$ gives the asserted volume.

For the counts, $F<5z_0+2$ in the price rule, so $4F\le j_0(z_0)$. The cutoff satisfies
\[
 j_0(z_0)\le\frac{32(1+C)K+130}{a}
 \le\frac{130(1+C)(1+K)}a.
\]
For the time bound, after the length check input arithmetic has polynomial bit length in $n$. Read the cap once and cache the comparisons and the truncated guide range. Listing the separators takes $4^{z_0}\dxVisiblepoly(n+z_0)$ time per vertex. The dictionary input has length at most $4^{z_0+1}\dxVisiblepoly(n+z_0)$ up to a constant depending on $a$. By \eqref{visible:eq:dictionary-size} and $j\le j_{\max}\le5+\log n$, each candidate list has size at most $2^{(18\mathsf{cap}+28)/a}n^{4/a}$. Lemma~\ref{visible:lem:dictionary}, the closure computations and the cap comparisons therefore give the claimed bound for some $c_1$.
\end{proof}

Under \eqref{visible:eq:call} we have $K<16C_0(1+\log n)$, so
\[
 1\le z_0\le j_0(z_0)\le
 \frac{642(1+C)C_0}{a}(1+\log n),\qquad
 j_{\max}\le5(1+\log n).
\]
Consequently every integer $c\ge c_1+\lceil(642(1+C)C_0+64)/a\rceil$ works for the harmonic step. On all inputs the time is at most $2^{c\mathsf{cap}}(n+2)^c$ and at most $2^{cj}$ children have price $j$. With $\mathsf{cap}\ge c(1+\log n)$, the hypotheses of Theorem~\ref{visible:thm:small} give a violation, a guide drop of at least $j/c$, or a closed passing child inside $U$ of price at most $c(1+K)$ with $r_Y\le(1-1/c)r$ or $|Y|\ge|A|+T/c$. This includes $C=1000$ for both calls.

\subsection{Root extension and the loss of slots}

The paired procedure also needs a way to retain labels when their visible union exceeds the separator budget.

\begin{lem}[Root extension]\label{visible:lem:extension}
For an integer $H\ge1$ and $R\subseteq V'$ there is a list $\dxVisibleEXT(R,H)$ of at most $2^{3H+5}$ entries. Its time is $2^{3H+5}$ times a polynomial in the network size and the bit lengths of $b_D,c_D,H$. Entries are sets $W'$ or pairs $(W',S)$ with $S=\partial W'$, accompanied by $T_S$.

Assume feasibility, $R\subseteq W$ and $\psi(W)<H$ for a target $W$. Some set entry lies in $W$ and has volume at least one, or some pair satisfies
\[
 \mu(W')<1,\quad R\subseteq W'\subseteq T_S\subseteq W,\qquad
 S=\partial W'=\partial T_S\subseteq Z,\quad |S|<\psi(W)+1.
\]
\end{lem}

\begin{proof}
The cut function is submodular. For each arc its outgoing indicator is submodular, by separating the cases in which its tail belongs to both sets, to just one or to neither. Subtracting the modular function $\mu$ preserves this inequality. The largest minimizer $C_D(R)$ is computable by giving each label capacity $b_D$ and adding a source with arcs of capacity $c_D$ to vertices outside $R$ and $b_D|E(D)|+1$ to vertices of $R$. A minimum source side contains $R$, since including all vertices costs at most $b_D|E(D)|$. Its cost on a side $\{s\}\cup X$ containing $R$ is $b_D\psi(X)+c_D|V'|$. The complement of the vertices reaching $t$ in the maximum-flow residual network is the largest minimum source side \cite{FF62,EK72}.

For $R\subseteq R'$, intersecting the two minimizers gives a competitor for $R$. Submodularity then makes their union a minimizer for $R'$, proving monotonicity. The largest-minimizer property gives idempotence. Intersecting with $W$ in place of the second minimizer gives $C_D(R)\subseteq W$ and $\psi(C_D(R))\le\psi(W)$ when $R\subseteq W$. Forcing a vertex outside $C_D(R)$ strictly raises the minimum, since equality contradicts maximality. If the size gain is $l<M/2$, the positive integer increase in $k$ is at least one, so the increase in $\psi$ exceeds $1/2$.

Start with roots $R$ and no marked labels. At each node take the closure $W'$ of the current roots. Output it if $\mu(W')\ge1$. Otherwise choose the first unmarked label of $\partial W'$ whose head is not $t$. If none exists, output $(W',\partial W')$ with its trapped set. At depth $3H+3$ stop any remaining branch. Else branch by marking the label or forcing its head into the roots.

Follow the branch which forces heads in $W$ and marks the others. The closures increase inside $W$ and every mark remains on their boundary. At a continuing node there are at most $H$ marks since $k(W')<H+1$. At most one force gained $M/2$ vertices or more. Fewer than $2H$ other forces occurred, since $\psi$ started nonnegative and stays below $H$. Thus this branch reaches an output before the depth cutoff. At a pair output all heads of $S=\partial W'$ lie outside $W$, so $S\subseteq Z$ and $W'\subseteq T_S\subseteq W$. Every label of $S$ still leaves $T_S$, giving equality of the boundaries by \eqref{visible:eq:visibility}. Also $|S|=\psi(W')+\mu(W')<\psi(W)+1$. The binary tree has fewer than $2^{3H+5}$ nodes.
\end{proof}

We use the upper allocation slot construction of Section~\ref{sec:tech-flows}. In a feasible network every label $e$ receives $b_D$ slots holding vertices or a blank. For each $W$ there are good slots on $\partial W$ holding vertices of $W$, exactly $c_D$ for each such vertex. The lists are computable in time polynomial in $|V'|+|E(D)|+b_D+c_D$. In the reversed network with source $t$, label capacities $b_D$ and arcs of capacity $c_D$ from every vertex to a new sink, the cut with vertex sink side $X$ costs $b_D\psi(X)+c_D|V'|$. Thus an integral flow saturates the sink arcs \cite[Chapter~I, Theorem~5.1 and Corollary~5.3]{FF62}. Decompose it into paths and cycles \cite[Theorem~3.5]{AMO93}, discard cycles and split into unit paths. Assign each passage to a distinct slot of the reversed label, recording the path's final vertex. The last entrance into $W$ of each path ending in $W$ specifies its good slot.

Let $s_e(v)$ count the slots of $e$ holding $v$, and let $g_e$ be the fraction of good slots on $e$ for $W$. Put $P_e(v)=\min(s_e(v),c_D)/b_D$. Then
\begin{equation}\label{visible:eq:slots}
 P_e(X)\le\min(1,|X|/M),\qquad
 P_e(W)\ge g_e,\qquad
 \sum_{e\in Z}(1-g_e)=K.
\end{equation}
The first inequality uses the number of slots and the coordinate cap. The second follows since no vertex contributes more than $c_D$ good slots in total. Good slots occur only on $Z$ and number $c_D|W|$, so the sum is $k(W)-|W|/M$ by \eqref{visible:eq:allocation}. Fewer than $4K$ labels of $Z$ have $g_e<3/4$.

\subsection{Paired visible exits}

We use the two-layer density estimate of Section~\ref{sec:tech-flows} in its packet form. If $A\cup X$ passes, $\delta_A(X)>0$ and $h(T)\ge\delta(A)+2\zeta$ for $\zeta>0$, then
\begin{equation}\label{visible:eq:packet}
 \delta_A(X)\ge\zeta\min(1,|X|/T),\qquad
 \delta_A(X)\ge2\zeta\quad\text{if }|X|\ge T.
\end{equation}
For the latter bound use monotonicity of $h$. For $l=|X|<T$, the rational $E_A(X)/l<\beta$ is available from index $l$ onwards. Thus $h(T)-h(l)\le(T-l)\delta_A(X)/l$, while $h(l)\le\delta(A)+\delta_A(X)$. These inequalities imply the first bound.

The input now consists of the graph and table, $d_0,A,P,i$, an integer budget $Q$, a nonempty list set $\mathcal D\subseteq V'$, a source set $\mathrm{Src}\subseteq V$ and rational weights $\pi_x$ on $\mathcal D$ for $x\in\mathrm{Src}$. Each is nonnegative of total mass at most one. The rational parameters are $0<\tau\le1$ and $C_\pi\ge1$. Put
\begin{equation}\label{visible:eq:paired-parameters}
 \begin{aligned}
 q&=\lceil16(1+K)\rceil,& H&=\lceil K\rceil+1,&
 \nu&=\frac{\tau}{4352C_\pi},& e_V&=\lceil7/\nu\rceil,\\
 j_V(q)&=\left\lceil\frac{32(q+9)}{\tau\nu}\right\rceil+1,&
 c_E&=\lceil\log((1+H)|\mathcal D|)\rceil+3H+6.
 \end{aligned}
\end{equation}
The last two quantities are the extension prices for dictionary recovery and root extension, respectively.

\paragraph{The procedure.}
Return the empty list for invalid parameters or weights, $Q<1$, an invalid index or guide, $\mathcal D\not\subseteq V'$, failure of closedness or passing of $A$, or $r\le0$. Compute the scale data and \eqref{visible:eq:paired-parameters}, reject $q>Q$, and construct the upper network and slots, returning the empty list on allocation failure.

For each $y\in\mathcal D$ compute $\mathcal E_y=\dxVisibleEXT(\{y\},H)$. For every set entry $W'$ test $A_{W'}=C(A\cup W')$. Save all labels in sets $S$ of size at most $H$ from the pair entries. Independently take
\[
 \mathcal F_x=\dxVisibleVIS(D,b_D,c_D,(\mathcal D,\pi_x),q,\tau)
 \quad(x\in\mathrm{Src}),
\]
with empty families elsewhere. Apply the dictionary price rule with $a=\nu$, $N_F=\Psi_V(q,\tau)$ and $j_0=j_V(q)$.

If any tested closure violates, return just the triple consisting of this closure, $P$ and price $1$. Otherwise return the dictionary extension and guide triples, the volume triples $(A_{W'},P,c_E)$ from all set entries and the slot starts $(A,P,c_E,P_e)$ for all saved labels $e$. Membership in $W$ and goodness of slots are used only in the proof.

\begin{thm}[Paired visible exits]\label{visible:thm:paired}
The procedure has the following bounds on every input. Whenever the network is built it is feasible and satisfies \eqref{visible:eq:allocation}. All triples carry a vertex set, a guide and a positive integer price. All slot starts have nonnegative weights. At each price $j\ge1$ there are at most $2^{e_Vj}+2^{j-1}$ outputs, with $e_V=1$ for invalid mass parameters. An output of price $1$ is a checked violation and is the sole output. The other prices satisfy
\begin{equation}\label{visible:eq:prices}
 \begin{aligned}
 j_0=j_V(q)&\le(512K+834)/(\tau\nu),&
 j_0&\le j\le j_{\max}\quad\text{for guides},\\
 c_E&\le\log|\mathcal D|+3K+\log(3+K)+13.
 \end{aligned}
\end{equation}
For valid parameters the time is at most $2^{c_X Q}(n+b_{\rm in})^{c_X}$, where $c_X$ depends only on $\tau,C_\pi$ and $b_{\rm in}$ is the total bit length of the table, $d_0$, the weights and the two rational parameters.

Assume a correct branch, valid input lists and parameters, and
\begin{equation}\label{visible:eq:paired-hypotheses}
 h(T)\ge\delta(A)+r/8,\qquad q\le Q.
\end{equation}
Then the network is built and $W$ is a target. Put $Z'=\bigcup_{y\in\mathcal D\cap W}J_y$.
\begin{enumerate}
\item If some $y\in\mathcal D\cap W$ has a set entry $W'\subseteq W$ with $|W'|\ge M$, or if $|Z'|>q$, the list contains a checked violation or one of the following outputs.
\begin{enumerate}
\item A volume triple $(Y,P,c_E)$ with $Y$ closed and passing, $A\subsetneq Y\subseteq U$, $|Y\setminus A|\ge M_i$, $r_Y\le7r/8$ and $\delta(Y)\ge h(T)$.
\item A slot start $(A,P,c_E,P_e)$ for $e\in Z$ with $g_e\ge3/4$. It satisfies $P_e(W)\ge3/4$ and $P_e(X)\le\min(1,|X|/M_i)$ for all $X\subseteq V'$.
\end{enumerate}
\item Otherwise assume that at least $\tau m$ vertices $x\in U\cap\mathrm{Src}$ satisfy
\begin{equation}\label{visible:eq:eligible}
 \pi_x(W)\ge\tau,\qquad
 \pi_x(X)\le C_\pi\delta_A(X)/r\quad(X\subseteq W).
\end{equation}
The list contains a checked violation, a guide triple $(A,P',j)$ with $\Phi_U(P)-\Phi_U(P')\ge\tau\nu j/128$, or an extension triple $(Y,P,j_0)$ with $Y$ closed and passing, $A\subsetneq Y\subseteq U$ and $r_Y\le(1-\nu/4)r$.
\end{enumerate}
Under \eqref{visible:eq:call}, the budget condition in \eqref{visible:eq:paired-hypotheses} holds for every $Q\ge\lceil400C_0\rceil(1+\lceil\log n\rceil)$, taking $C_0=1$ in the first case of \eqref{visible:eq:call}.
\end{thm}

\begin{proof}
The network assertions follow from \eqref{visible:eq:allocation} and the extremal bounds. For the budget, $q\le16K+17$. The two estimates preceding \eqref{visible:eq:excess} give respectively $q<273+256\log n$ and $q\le C_0(161+128\log n)$, as required. The rest of the validity proof uses no bound on $h(B)$.

Assume no violation was returned. For $y\in\mathcal D\cap W$, Lemma~\ref{visible:lem:extension} applies since $\psi(W)=K<H$. A set entry $W'\subseteq W$ of size at least $M$ gives a closed passing $Y=A_{W'}\subseteq U$ with $|Y\setminus A|\ge M\ge T$. Hence $\delta(Y)\ge h(T)\ge\delta(A)+r/8$, giving all the volume assertions.

In the absence of such an entry, each of these $y$ admits a pair with $y\in T_{S_y}\subseteq W$, $S_y\subseteq Z$ and $|S_y|<K+1\le H$. By \eqref{visible:eq:visibility}, $J_y\subseteq S_y$. Thus the saved labels contain $Z'$. If $|Z'|>q$, then $|Z'|>4K$ and \eqref{visible:eq:slots} gives a saved label in $Z'$ with $g_e\ge3/4$. Its slot start has the required bounds. This proves the first alternative without a hypothesis on the sources.

Suppose now that $|Z'|\le q$ and let $x$ satisfy \eqref{visible:eq:eligible}. By Proposition~\ref{visible:prop:visible}, $\mathcal F_x$ contains a nonempty $J'_x\subseteq Z'$ with $\pi_x(T_{J'_x})>\tau/128$. Since $T_{J'_x}\subseteq W$ and its boundary is contained in $J'_x$, we get
\[
 \frac{\tau}{128}
 <\frac{C_\pi\delta_A(T_{J'_x})}{r}
 \le\frac{C_\pi |J'_x|}{K}.
\]
If $K\ge128C_\pi/\tau$, then $q\le17K$ and $\nu q\le17\tau K/(4352C_\pi)<|J'_x|$. Otherwise $\nu q<(2048C_\pi+17\tau)/(4352C_\pi)<1$. Thus every eligible source lists a subset of $Z'$ of size at least $\nu q$.

Apply Lemma~\ref{visible:lem:dictionary} with $f=\tau$, $a=\nu$ and $Z_0=Z'$. At $j_*\ge j_0$ we have $\tau\nu(j_*-1)\ge32(q+9)$. The potential drop in \eqref{visible:eq:dictionary-gain} is therefore at least $\tau\nu j_*/128$. At $j_*<j_0$ the witness closure $Y$ is a proper extension inside $U$. For $X'=Y\setminus A$, \eqref{visible:eq:exit} gives
\[
 B\delta_A(X')+|X'|/M\ge\nu q/2\ge8\nu(1+K).
\]
If $B\delta_A(X')\ge4\nu(1+K)$, then $\delta_A(X')>4\nu r$. Otherwise $|X'|\ge4\nu M\ge4\nu T$. Apply \eqref{visible:eq:packet} with $\zeta=r/16$, using \eqref{visible:eq:paired-hypotheses} and closedness of $A$. Since $4\nu\le1$, we obtain $\delta_A(X')\ge\nu r/4$. Both cases give the rank assertion.

It remains to bound the complete list, including outputs from incorrect guesses. The ceiling bounds $q\le16K+17$ and $H\le K+2$ give \eqref{visible:eq:prices} directly from \eqref{visible:eq:paired-parameters}. In the dictionary count, \eqref{visible:eq:vis-size} gives
\[
 F\le31q+2\log(1/\tau)+3q\Lambda_\tau\log\mathrm e
 \le5\Lambda_\tau q.
\]
Here $\Lambda_\tau>84$ and $2\log(1/\tau)\le0.145\Lambda_\tau$. Also $\tau\Lambda_\tau\le1+20\ln65<85$, since $\tau(1+20\ln(65/\tau))$ increases on $(0,1]$. Thus $4F\le j_0$ by $\nu\le1/4352$. The price rule bounds the dictionary outputs by $2^{e_Vj}$ at price $j$. The set entries number at most $|\mathcal D|2^{3H+5}$ and the saved labels at most $H|\mathcal D|2^{3H+5}$. Together these contribute at most $2^{c_E-1}$ outputs of price $c_E$. The early return for a violation gives the remaining assertion at price one.

The preliminary checks, allocation and slots cost polynomial time in $n+b_{\rm in}$. Root extension costs $|\mathcal D|2^{3H+5}\dxVisiblepoly(n+Q)$, with $H\le q\le Q$. Each weighted union enumeration costs $2^{O(Q\Lambda_\tau)}\dxVisiblepoly(n+b_{\rm in}+Q)$ by Proposition~\ref{visible:prop:visible}. The explicit dictionary input has length polynomial in $n\Psi_V(q,\tau)Q+b_{\rm in}$. At each of the at most $6+\log n$ levels the candidate count is bounded by
\[
 2^{(4/\nu)(5+\log n+5\Lambda_\tau Q)}.
\]
The enumeration, updates and tests of Lemma~\ref{visible:lem:dictionary} therefore take at most $2^{c_XQ}(n+b_{\rm in})^{c_X}$ bit operations after increasing $c_X$ as a function of $\tau,C_\pi$ alone. The procedure uses only the supplied data. Under \eqref{visible:eq:paired-hypotheses} and \eqref{visible:eq:eligible} on at least $\tau m$ sources, the two alternatives exhaust all visible unions and give the claimed list at the two extension prices.
\end{proof}

\section{The priced move below a lower record}\label{pre:sec:pre}\label{sec:tech-pre}

\subsection{The call and the root tests}\label{pre:sec:pre-roots}

The input to $\mathrm{PRE}_c$ consists of $G$, the reduced record table,
the guesses $m,d_0$, the anchor $A$, a rational vector $P$ on $V$,
the index $i$ and an integer price bound $\mathrm{cap}\ge1$.
Write $b\ge n$ for the total input length in bits.
The output consists of a list $\mathcal S$ of tested sets and a list
of children $(X,P',j)$ of price $j$.
Throughout the construction we omit a child if its price exceeds
$\mathrm{cap}$, and omit a jump altogether if its price exceeds this bound.
Only the proof of success uses $U$.

We use the final-slope scale arithmetic and the closure results of Section~\ref{sec:tech-base}.
Throughout we assume, as established in the preceding constructions,
that every auxiliary procedure runs deterministically on every input
and reads $\gamma$ only through the reduced record table.
This includes the closure computations, the construction of the atoms,
allocation and networks, the plateau projection, the list and guide
procedures, the construction of the measure families and the
many-atom jump.
The scale list and the convergents through index $2\rho+1$ are
computable from the table in polynomial time.
For $1\le i\le\rho$ write
\[
 L_-=L_{i-1},\qquad Y=B_{i-1},\qquad L=L_i,\qquad
 B=B_i,\qquad \xi=\beta-p_{2i}/L .
\]
Then $L_-\le Y<L\le B<L_{i+1}\le d\le n$, with
$L_{\rho+1}=d$. The fraction $p_{2i}/L$ is reduced,
$r(j)=p_{2i}/L$ for $L\le j<L+B$, and
$1/(L(L+B))\le\xi\le1/(LB)$.
The function $h$ is nondecreasing and constant from $d-1$ onwards.
Closures are computable in polynomial time and preserve containment
in an extremal violation. For a closed $A$ the residual cost
$\delta_A(X)=\delta(A\cup X)-\delta(A)$ is positive for nonempty
$X\subseteq V\setminus A$.

Start with both lists empty. Return them unless $P$ is a guide,
$1\le i\le\rho$, $L\ge2$, $C(A)=A\ne V$ and
$r=r_A=d_0-\delta(A)$ satisfies $0<r<1/2$ and $Lr\le8$.
Here the guide test requires positive multiples of $1/(16n)$ with
sum one. Put
\[
 a'=\lceil\log(L/L_-)\rceil,\qquad
 a=\lceil\log(L/Y)\rceil,\qquad G_i=400+32a'.
\]
All logarithms are binary. In particular $1\le a\le a'$.

For the proof of success take the correct guesses
$m=|U|$, $d_0=\delta(U)$ and a closed passing $A\subseteq U$.
We shall use the weaker call conditions
\begin{equation}\label{pre:eq:pre-weak}
 0<r<\tfrac12,\qquad Lr\le8,\qquad
 h(B)\ge\delta(A)+r/8,\qquad
 h(L)\le\delta(A)+1/L,\qquad m\ge16r/\xi .
\end{equation}
Since $U$ violates, $A\subsetneq U$ and the test $A\ne V$ succeeds.
Write $W=U\setminus A$, so that $\delta_A(W)=r$.

Put $A_v=C(A\cup\{v\})$ in $\mathcal S$ for every $v\in V\setminus A$.
If any of these sets violates, the tested list already suffices.
Suppose henceforth in the success argument that all of them pass.

A single true root suffices to reach the lower record.
In fact, let $0<|X|<L$ with $X\subseteq V\setminus A$ and put
$E=E_A(X)=e(X)+e(A,X)$. Positivity of $\delta_A(X)$ gives
$E/|X|<\beta<\gamma$. Thus $E/|X|\le r(L-1)<p_{2i}/L$,
where the strict inequality follows from the reduced denominator $L$.
The integer $p_{2i}|X|-LE$ is at least one, whence
$\delta_A(X)=\xi|X|+(p_{2i}|X|-LE)/L\ge1/L$.
For $v\in W$ we have $A\subsetneq A_v\subseteq U$.
If $|A_v|\ge L$, passing gives $\delta(A_v)\ge h(L)$.
Otherwise the bound just proved applies to $A_v\setminus A$,
and \eqref{pre:eq:pre-weak} gives the same conclusion.
Since $U$ violates, we have proved
\begin{equation}\label{pre:eq:pre-root}
 v\in W\quad\Longrightarrow\quad
 A\subsetneq A_v\subsetneq U,\qquad
 A_v\text{ is closed and passing},\qquad \delta(A_v)\ge h(L).
\end{equation}
The remaining problem is to list a true root at an affordable price.

\subsection{Sources at the preceding upper scale}\label{pre:sec:pre-sources}

We use the atomic structure and allocation of Section~\ref{sec:tech-atoms} at the upper fraction
$p_{2i-1}/Y$. Put $\dxPrecl(v)=A_v\setminus A$.
The atoms $\mathcal A$ are the classes of vertices with
$\delta_A(\dxPrecl(v))\le r$ under equality of $\dxPrecl(v)$.
Write $F_z=\dxPrecl(v)$ for the principal of the atom $z$ containing $v$.
It is the union of $z$ and its strict predecessors in the order of
inclusion of principals. An ideal contains the principal of each of
its atoms. With
\[
 \kappa_z=\delta_A(F_z)-\delta_A(F_z\setminus z),
 \qquad K_Y=Yr,\qquad t_0=\frac{Y}{8K_Y+8},
\]
an atom is light at $Y$ if $\kappa_z>0$ and $|z|<t_0$, and heavy
otherwise. Every light atom satisfies $Y\kappa_z\ge7/8$.
The allocation $f_{yz}$ goes from positive atoms $y$ to negative
strict successors $z$, with column sums $-\kappa_z$ and row sums
at most $\kappa_y$.

We use the cut formula for the associated network at $Y$, with sink
$t$. A cut on a set $\mathcal X$ of atoms either breaks an implication
and costs more than $1+r$, or has capacity
\begin{equation}\label{pre:eq:pre-cut}
 \delta_A(I)+\sum_{y\in\mathcal E}\kappa_y,\qquad
 I=\bigcup_{\substack{z\in\mathcal X\\z\ {\rm heavy}}}F_z,\qquad
 \mathcal E=\{y\in\mathcal X\mid y\not\subseteq I\}.
\end{equation}
In the latter case $I$ is an ideal contained in $\bigcup\mathcal X$
and all members of $\mathcal E$ are light.
The atoms, allocation and network are computable in polynomial time.
The principal of $z$ minimizes $\delta_A$ among sets containing any
fixed $v\in z$. In particular, for $v\in W$ it costs at most
$\delta_A(W)=r$ and lies in $W$. Thus $W$ is an ideal.
Write $\mathcal W$ for its atoms and call these atoms true.

We use the plateau projection of Section~\ref{sec:tech-atoms} at $(p_{2i},L,B)$ with the same
allocation. An atom $y$ is neutral on the plateau if $|F_y|<B$ and
$\delta_A(F_y)=\xi|F_y|$. Write $\mathcal H$ for the remaining,
high atoms. Neutral atoms have only neutral predecessors and satisfy
$\kappa_y=\xi|y|\ge1/(L+B)$, with $L$ dividing $|y|$.
Consequently every negative atom is high.
For a high atom $z$ whose principal gives a passing extension, the
principal cost satisfies
\[
 \phi_z=\delta_A(F_z)\ge\min\{1/L,h(B)-\delta(A)\}.
\]
In the plateau network the boundary capacities $s_y$ of the true
ideal sum to $r$. For neutral $y\in\mathcal W$ they are
$s_y=\kappa_y-\sum_{z\in\mathcal W}f_{yz}$.
The first-exit weights $b_z(y)$ of a true high source flow of value
$\phi_z$ satisfy $0\le b_z(y)\le s_y$ and
$\sum_{y\in\mathcal W}(s_y-b_z(y))=r-\phi_z$.
The sharper bound by $\max(0,d_0-h(B))$ on this deficit applies
when $\delta(A)\ge h(L)$. Below that height we use the principal
cost bound and the total boundary capacity.

Assign to each vertex $x$ a law $\pi_x$ on $\mathcal H\cup\{\bot\}$.
A vertex in a high atom selects its own atom.
A vertex in a neutral atom $y$ selects $z$ with probability
$f_{yz}/\kappa_y$, assigning the remaining mass to $\bot$.
All other vertices select $\bot$.
The missing mass on true high atoms can be summed exactly.
For a true neutral atom $y$ it is $s_y/\kappa_y$ per vertex, so
\begin{equation}\label{pre:eq:pre-mass}
 \sum_{x\in W}\bigl(1-\pi_x(\mathcal W\cap\mathcal H)\bigr)
 =\sum_{\substack{y\in\mathcal W\\y\ {\rm neutral}}}
       \frac{|y|s_y}{\kappa_y}
 \le \frac r\xi .
\end{equation}

We use the half-loss bound $|A|\le m/2-1$, applicable since
$\delta(A)<d_0$. Let $Q$ consist of the vertices of $W$ with
$\pi_x(\mathcal W\cap\mathcal H)\ge3/4$.
Every vertex of $W\setminus Q$ contributes more than $1/4$ to
\eqref{pre:eq:pre-mass}. Hence
$|Q|\ge |W|-4r/\xi\ge m/2+1-m/4>m/4$ by
\eqref{pre:eq:pre-weak}. In particular a true high atom exists.

For each high atom $z$ compute its maximum flow value $v_z$ to $t$
in the network at $Y$. Return the current lists if there is no high
atom or if any $v_z$ is zero.
To see why the latter failure is excluded, first note that all the
root tests passed, so $\phi_z\ge r/8$ by \eqref{pre:eq:pre-weak}.
Consider a cut containing $z$. A broken implication costs more than
$r$. In \eqref{pre:eq:pre-cut}, if $z\subseteq I$, minimality of $F_z$
gives $\delta_A(I)\ge\phi_z$. Otherwise $z\in\mathcal E$ and the
cut costs at least $\kappa_z$, since $\delta_A(I)\ge0$.
In this case $\kappa_z\ge7/(8Y)\ge7/(8L)\ge7r/64$.
Max-flow min-cut \cite[Chapter~I, Theorem~5.1]{FF62} therefore gives
\begin{equation}\label{pre:eq:pre-flow}
 v_z\ge7r/64\qquad(z\in\mathcal H).
\end{equation}

We compute the maximum flows exactly on every input reaching this
step. The network at $Y$ has polynomial encoding length in $b$ by
its construction. Multiply its rational capacities by the product
$D$ of their positive denominators. The bit length of $D$ is at
most the sum of the denominator lengths, so the scaled capacities
and their sum $M$ have polynomial bit length.
For a high atom $z$ and an integer $s$ between $0$ and $M$, the
arc bounds, conservation away from $z,t$ and prescribed net outflows
$s,-s$ at $z,t$ form a rational linear system of polynomial encoding
length. Its feasibility is decidable in deterministic polynomial time
by \cite[\S~2.1, p.~15, and Theorem~13.4, p.~170]{Sch86}. Scaling down a feasible flow gives
every smaller nonnegative value. Since the scaled network admits an
integral maximum flow \cite[Chapter~I, Theorem~5.1 and Corollary~5.3]{FF62}, binary search gives its exact
maximum value $R_z$.

To recover a flow, visit the arcs in a fixed order. For each arc
use binary search to reduce its capacity to the least nonnegative
integer that still permits value $R_z$, retaining all earlier
reductions. The final network still has maximum value $R_z$ and
admits an integral maximum flow by \cite[Chapter~I, Theorem~5.1 and Corollary~5.3]{FF62}. This flow saturates
every arc. Otherwise an arc with at least one unit of slack could
have had its capacity reduced by one more unit when it was visited,
since the later reductions only decreased capacities.
Thus the final capacities themselves give a maximum flow.
Each search takes $O(\log(M+2))$ feasibility tests, and all
coefficients retain polynomial bit length. Dividing the flow by
$D$ gives a maximum flow of value $v_z=R_z/D$ in the original network.

Decompose each maximum flow into weighted simple paths to $t$,
discarding cycles \cite[Theorem~3.5]{AMO93}.
There are at most as many paths per source as arcs.
Perform the decomposition in the scaled network, resolving choices
in a fixed order. The integral decomposition gives integer path
weights $w\le M$, so the corresponding original weights are $w/D$
and the conditional path probabilities are $w/R_z$ when $R_z>0$.
Fix the first high atom $z_0$ in a prescribed order.
To form the route law $\Pi_x$, select $z$ according to $\pi_x$,
replace $\bot$ by $z_0$, and select a path of the flow from $z$
with probability equal to its weight divided by $v_z$.
These are explicit rational laws of polynomial encoding length.
For each arc $e$ the probability of using it is a convex combination
of quantities bounded by $\operatorname{cap}(e)/v_z$.
By \eqref{pre:eq:pre-flow} every law is therefore $C_0$-dominated, where
$C_0=64/7$, meaning that this probability is at most
$C_0\operatorname{cap}(e)/r$.
For $x\in Q$ the route starts in $\mathcal W$ with probability at
least $3/4$. This gives the required source bounds at $Y$.

\subsection{Successor names and listing}\label{pre:sec:pre-list}

We use the successor-name alternatives of Section~\ref{sec:tech-atoms} and the weighted list and
guide lemmas with source set $V$, label set $\mathcal A$ and the
laws $\Pi_x$. In the naming rule a light atom $y$ takes the name of
a successor $z$ on an interval of length $f_{yz}/(2\kappa_y)$.
These intervals are disjoint for fixed $y$. Elsewhere it keeps its
own name, as do all heavy atoms. A common uniform parameter is used
along a route, retaining only the first occurrence of each name.

Take $J=4682$, $K'=16K_Y/7$ and base level $G_i$.
The required inequalities are $J\ge512C_0$, $G_i\ge96$,
$2^{G_i-1}\ge256C_0$, $2^{G_i}\ge4(K'+1)$ and
\[
 4G_i\ge8+\log(3072C_0)+64C_0\log6 .
\]
Here $512C_0=32768/7<4682$, $K_Y<Lr\le8$ and $K'<19$.
Thus $4(K'+1)<80$ and both exponential bounds follow from
$G_i\ge400$. For the last inequality use $3072C_0<2^{15}$,
$64C_0<585.2$ and $\log6<2.6$, the latter since $3^5<2^8$.
The right side is less than $8+15+1522<1600$.

The list procedure computes the least positive $H$ with
$2^H\ge|\mathcal A|$, lists $\mathcal D_1,\ldots,\mathcal D_H$,
the level of each atom, the guide updates and two families of vertex
measures at each level. All these computations take polynomial time.
Write $\mathcal D_{\le k}=\bigcup_{s=1}^k\mathcal D_s$ for $k\le H$.
The bounds used below are
\begin{equation}\label{pre:eq:pre-sizes}
 H\le1+\log n,\qquad
 |\mathcal D_k|\le258\cdot2^{10k},\qquad
 |\mathcal D_{\le k}|\le516\cdot2^{10k}.
\end{equation}
The first follows from disjointness of the nonempty atoms.
Since $\mathcal D_H=\mathcal A$, the level of an atom $z$ is the
least $j$ with $z\in\mathcal D_j$, so at most $|\mathcal D_j|$
atoms have level $j$ and each contributes at most one guide update
of price $j$.
In the success argument assume $\mathrm{cap}\ge c(1+\log n)$.
Then even $cH$ is affordable.

The alternatives apply since $W$ is an ideal of cost $r$ and the
set $Q\subseteq U$ has the source bounds of
Section~\ref{pre:sec:pre-sources}. We describe the actions for all four
alternatives. The search executes them without knowing which
alternative holds.

\paragraph{The short list.}
Put $j_S=\min(G_i,H)$ and add $(A\cup F_y,P,j_S)$ for every
$y\in\mathcal D_{\le j_S}$.
The short-list alternative gives at least $|Q|/128$ sources for
which the subprobability $\psi_x$ on this list assigns mass at least
$3/(512J)$ to $\mathcal W$. Here $\psi_x(y)$ is $1/J$ times the
probability that $y$ is among the first $J$ names from the short
list. Positive mass gives a true $y$, and $A\cup F_y=A_v$ for
$v\in y$. Thus \eqref{pre:eq:pre-root} applies at price
$j_S\le400+32a'\le400I_i$.

\paragraph{Guide updates.}
For each $G_i<k\le H$ and each atom $z$ of level $k$, use the
preceding level event probabilities $q_{k-1,z}(x)$ supplied by
the list procedure. Whenever $\sum_xP(x)q_{k-1,z}(x)>0$, add
$(A,\dxPreUpd(P,z),k)$. The update is a guide on the same grid.
In the gain alternative one of these updates satisfies
\[
 \Phi_U(\dxPreUpd(P,z))\le\Phi_U(P)-\frac{k}{32C_0}
                    =\Phi_U(P)-\frac{7k}{2048}.
\]
This pays $k/c$ for $c\ge2^{22}$.

\paragraph{Many atoms.}
If neither of these alternatives holds, the successor-name bounds
give a level $G_i\le g\le H$ with one of the following two properties.
The heavy family consists of $H_z/2$ for heavy $z\in\mathcal D_g$.
The light family consists of the stop measures $E_y$ built for the
set of light atoms in $\mathcal D_g$.
Extend all measures by zero on $A$.
\begin{enumerate}
\item In the heavy case at least $2^{g-2}$ heavy atoms of
$\mathcal D_g$ are true. The family has pointwise sum at most one.
The true members are supported in $W$ and have total mass at least
$2^{g-3}t_0$.
\item In the light case the family has pointwise sum at most one.
For its members indexed by true $y$, the contribution from true
successors is supported in $W$ and has total mass at least
\[
 2^{-g/8}(2^{g-2}-1)\frac{t_0}{2C_0}.
\]
The contribution from other successors has total mass at most $t_0/2$.
\end{enumerate}
In either case $\mathcal D_g$ contains a true atom, since the lower
bound in the light case is positive. If $H<G_i$, neither many-atom
alternative nor a guide update is possible, and the short list
suffices. This includes $H=1$.

\subsection{The cutoff and the jump}\label{pre:sec:pre-jump}

For every $G_i\le g\le H$ compute
\begin{equation}\label{pre:eq:pre-cutoff}
 g'=\lfloor7g/4\rfloor-28,\qquad
 e_g=\lfloor g'/16\rfloor,\qquad
 \lambda_g=e_g-a .
\end{equation}
Let $T_g=L_{j_g}$ be the largest listed lower at most $Y2^{e_g}$.
The subtraction of $a$ reserves the distance from $Y$ to $L$.

The two roundings in \eqref{pre:eq:pre-cutoff} cost at most $3/4$
before division by $16$ and $15/16$ afterwards. Thus
$e_g\ge7g/64-175/64$. Since
$a\le a'\le g/32-25/2$, we obtain
\begin{equation}\label{pre:eq:pre-price}
 \lambda_g\ge\frac{5g+625}{64}>\frac{5g}{64}+9,\qquad
 g<13\lambda_g,\qquad \lambda_g>40+\tfrac52a'.
\end{equation}
The last inequality uses $g\ge400+32a'$.
In particular $\lambda_g\ge41$, $a\le a'<\lambda_g/2$ and
$e_g<3\lambda_g/2$.
Also $g'\ge700-28\ge64$, $16e_g\le g'$ and
$g'/2\le7g/8-14\le g-10$.
Since $L\le Y2^a\le Y2^{e_g}$, the lower $T_g$ exists and
$i\le j_g\le\rho+1$. We have
\begin{equation}\label{pre:eq:pre-target}
 Y<L\le T_g\le Y2^{e_g}\le Y2^{g'/16},\qquad
 \lceil\log(T_g/Y)\rceil\le e_g .
\end{equation}

\paragraph{Listing a level.}
If $L2^{\lambda_g}<L_{i+1}$, add $(A\cup F_y,P,g)$ for every
$y\in\mathcal D_g$. In this case
\[
 \lambda_g<\log(L_{i+1}/L)
 =\log(L_{i+1}/B)+\log(B/L)\le I_i-2 .
\]
Hence $g<13I_i$ by \eqref{pre:eq:pre-price}.
At a level supplied by either many-atom alternative a true member
therefore gives \eqref{pre:eq:pre-root} at price at most $400I_i$.

\paragraph{Jumping from the preceding upper.}
If $L2^{\lambda_g}\ge L_{i+1}$, the price is $c\lambda_g$.
It is affordable in the success argument since
$\lambda_g\le e_g\le g'/16\le7g/64\le H$.
Run the many-atom jump separately on the two families at level $g$,
in fixed orders, with anchor $A$, guess $d_0$, upper index $i-1$,
target index $j_g$, parameter $\sigma=1/16$ and budget $8$.
For each set $X$ returned, put $X$ in $\mathcal S$ and add
$(X,P,c\lambda_g)$.

We use the many-atom jump bound of Section~\ref{sec:tech-atoms} at an upper start in the following
form. For an integer $u\ge64$, $Yr\le\min(u,8)$ and a listed
lower $Y<T\le Y2^{u/16}$, it suffices that some subfamily have
sum $E$ satisfying
\begin{equation}\label{pre:eq:pre-jump-mass}
 E\le1\ \text{pointwise on }V\setminus A,\qquad
 E(W)\ge Y2^{u/2},\qquad E(V\setminus U)\le Y2^{u/8}.
\end{equation}
The output then contains a violating set or a closed passing
$A\subseteq X\subseteq U$ with
$p(X)=\delta(X)+(d_0-\delta(X))/16\ge h(T)$.
The subfamily need not be known to the search.

Take $u=g'$ and $T=T_g$. The scale requirements follow from
\eqref{pre:eq:pre-target} and $K_Y<8$.
In particular $Y/72<t_0\le Y/8$.
For the heavy family take its true members. They have no leakage
and their mass in $W$ is at least
$2^{g-3}t_0>Y2^{g-10}\ge Y2^{g'/2}$.
For the light family take the members indexed by true atoms.
Their leakage is at most $t_0/2\le Y/16$.
Using $2^{g-2}-1\ge2^{g-3}$ and
$t_0/(2C_0)>7Y/9216>Y/2^{11}$, their mass in $W$ is at least
\[
 2^{-g/8}(2^{g-2}-1)\frac{t_0}{2C_0}
 \ge Y2^{7g/8-14}\ge Y2^{g'/2}.
\]
The pointwise bounds hold for the entire respective families.
Thus the appropriate call satisfies \eqref{pre:eq:pre-jump-mass}.

If this call returns a violating set, it is tested.
Otherwise take the successful child and put $j=c\lambda_g$.
The scale paid for by this child satisfies
\[
 L_{i+1}\le L2^{j/c}=L2^{\lambda_g}
 \le Y2^{a+\lambda_g}=Y2^{e_g}.
\]
Consequently the largest listed lower $T\le L2^{j/c}$ satisfies
$T\le T_g$, and $h(T)\le h(T_g)\le p(X)$.
This also covers the last lower. If $T_g=d$, a closed passing
$X\subseteq U$ has $\delta(X)<d_0$ by closedness and $X\ne U$.
Hence $p(X)<d_0<h(m)\le h(d)$, so the successful jump must return
a violation.

\subsection{The priced guarantee}\label{pre:sec:pre-guarantee}

\begin{thm}[The pre-height move $\mathrm{PRE}$]\label{pre:thm:pre}
Under the preceding scale, closure, atomic, list and jump hypotheses,
there is an absolute integer $c_*\ge2^{22}$ such that for every
integer $c\ge c_*$ the procedure $\mathrm{PRE}_c$ has the following
properties.

On every input it reads $\gamma$ only through the record table and
halts within $2^{c\,\mathrm{cap}}b^c$ deterministic bit operations.
It returns a list of tested subsets of $V$ and children $(X,P',j)$
with $P'$ a guide and $1\le j\le\mathrm{cap}$.
At most $2^{cj}$ children have price $j$.

Let $U$ be an extremal violation, $m=|U|$, $d_0=\delta(U)$,
$A\subseteq U$ closed and passing, and $P$ a guide.
Assume $1\le i\le\rho$, $L=L_i\ge2$, \eqref{pre:eq:pre-weak} and
$\mathrm{cap}\ge c(1+\log n)$.
Call a child admissible if it has guide $P$ and its set is closed
and passing between $A$ and $U$.
At least one of the following holds.
\begin{enumerate}
\item[\textup{(V)}] A tested set violates.
\item[\textup{(Gd)}] A child $(A,P',j)$ satisfies
$\Phi_U(P')\le\Phi_U(P)-j/c$.
\item[\textup{(Jp)}] An admissible child $(X,P,j)$ satisfies
$L2^{j/c}\ge L_{i+1}$ and $h(T)\le p(X)$, where $T$ is the
largest listed lower at most $L2^{j/c}$.
\item[\textup{(Pre)}] An admissible child $(X,P,j)$ satisfies
$\delta(X)\ge h(L)$ and $j\le400I_i\le c(I_i+D_i)$.
\end{enumerate}
In particular the same guarantee holds under the priced call
conditions
\begin{equation}\label{pre:eq:pre-call}
 \delta(A)<h(L)<\delta(A)+r_A/8,\qquad
 h(B)>\delta(A)+r_A/4,\qquad L\ge16,\qquad m\ge256B .
\end{equation}
\end{thm}

\begin{proof}
We first bound the number of children on arbitrary inputs.
The initial tests and the update rule ensure that every output guide
is on the required grid. All prices are positive by construction
and \eqref{pre:eq:pre-price}, and the price test enforces the upper bound.
For fixed $j$, the short list contributes at most $2^{10j+10}$
children by \eqref{pre:eq:pre-sizes}. The updates and direct listing
of a level each contribute at most $2^{10j+9}$.

For a fixed value of $\lambda_g$, the integer $e_g=\lambda_g+a$
is fixed. Hence $g'$ lies in a block of sixteen consecutive integers,
so $g$ lies in a half-open interval of length $64/7<10$.
There are at most ten such levels.

We use the output and time bounds for the many-atom jump.
For a family of $N$ measures in the present call put
\[
 N_*=2^{26}16^2\bigl(2+8+\lceil\log(T_g/Y)\rceil\bigr),
 \qquad \Gamma=\max(1,N4^{N_*}).
\]
The call returns at most $101\Gamma^{100}$ sets and takes at most
$\Gamma^{101}$ times a fixed polynomial in its input length.
A rejected call takes polynomial time and returns no sets.
By \eqref{pre:eq:pre-sizes} and \eqref{pre:eq:pre-price},
$N\le258\cdot2^{10g}\le2^{9+130\lambda_g}$.
By \eqref{pre:eq:pre-target},
$N_*\le2^{34}(10+e_g)<2^{35}\lambda_g$, since
$10\le\lambda_g/2$ and $e_g<3\lambda_g/2$.
Thus $\Gamma\le2^{(2^{36}+139)\lambda_g}$.
Both $101\Gamma^{100}$ and $\Gamma^{101}$ are bounded by
$2^{2^{43}\lambda_g}$.

At price $j=c\lambda_g$ there are at most twenty calls.
For $c\ge2^{22}$ their total contribution is at most
$20\cdot2^{2^{43}j/c}\le2^{2^{21}j+5}$.
Adding the other contributions gives at most
$2^{10j+11}+2^{2^{21}j+5}\le2^{cj}$ children.

All computations up to the jumps take polynomial time in $b$,
including the rational flow decompositions and the construction of
the explicit route laws. There are at most $1+\log n$ levels.
Each jump input has length polynomial in $b$, and each executed
jump satisfies $2^{43}\lambda_g\le2^{43}\mathrm{cap}/c
\le2^{21}\mathrm{cap}$.
Including the time to write both lists, the total is at most
$b^{c_4}2^{2^{21}\mathrm{cap}}$ for an absolute integer $c_4$.
Take $c_*=\max(2^{22},c_4)$. All choices use fixed orders and
the scale computations and jumps use only the supplied table.

Under \eqref{pre:eq:pre-weak} the initial tests succeed.
Either the root tests give \textup{(V)}, or
\eqref{pre:eq:pre-mass} and \eqref{pre:eq:pre-flow} exclude both early
failures in the source construction.
The short list and the guide update in Section~\ref{pre:sec:pre-list}
give \textup{(Pre)} and \textup{(Gd)}, respectively.
For either remaining alternative,
Section~\ref{pre:sec:pre-jump} gives \textup{(Pre)} below the cutoff
and \textup{(V)} or \textup{(Jp)} above it.
Here $400I_i\le c(I_i+D_i)$ since $D_i\ge0$.

Finally assume \eqref{pre:eq:pre-call}. The plateau identity gives
\[
 \frac r8<h(B)-h(L)=(B-L)\xi
 \le\frac{B-L}{LB}<\frac1L .
\]
Thus $r>0$, $Lr<8$ and $r<8/L\le1/2$.
Also $h(L)<\delta(A)+1/L$ and $h(B)>\delta(A)+r/8$.
The lower bound on $\xi$ gives
$16r/\xi\le16rL(L+B)<128(L+B)\le256B\le m$.
This proves \eqref{pre:eq:pre-weak} and establishes
$\mathrm{PRE}(c,c,16,256)$ with the stated time and price bounds.
\end{proof}

\section{Neutral terminals on an expensive plateau}\label{endgame:sec:exp}\label{sec:tech-endgame}

\begin{notation}\label{endgame:notation:plateau}
Keep the record table $r(1),\ldots,r(n)$ for the irrational
$\gamma\in(1,2)$, its partial sums $S$, and the listed lowers $L_i$
and uppers $B_i$ of the final-slope arithmetic. Thus $r(j)$ is the
largest rational below $\gamma$ of denominator at most $j$.
For the simple graph $G$ on $V$, with $|V|=n\ge2$, write
$\beta=r(n)=p^*/d$ in lowest terms, $\delta(X)=\beta|X|-e(X)$ and
$h(s)=\beta s-S(s)$. We assume $d\ge2$. A nonempty set violates
the age inequality if $\delta(X)<h(|X|)$, and otherwise it passes.
Write $C(R)$ for the largest minimizer of $\delta$ over supersets
of $R$. A set fixed by $C$ is closed.

The inputs to the move are $G$, the table of reduced fractions,
integers $m,i,\mathrm{cap}$, a rational $d_0$, a set $A\subseteq V$
and a rational vector $P$ on $V$. Here $m,\mathrm{cap}\ge1$ and
the integers are in binary. Write $\ell$ for the total input length.
A guide is a probability vector with positive coordinates in
$(16n)^{-1}\mathbb Z$. In a correct call $U$ is a violation of
minimum $\delta$ and, subject to this, maximum size,
$m=|U|$, $d_0=\delta(U)$, $A\subseteq U$ is closed and passing,
and $P$ is a guide. Only $m,d_0$ are guessed. Put
\[
 r_X=d_0-\delta(X),\qquad p(X)=\delta(X)+r_X/16,\qquad
 \Phi_U(P)=\frac1m\sum_{x\in U}\log\frac1{P(x)}.
\]
All logarithms are binary unless marked otherwise. For
$1\le i\le\rho$ put
\[
 \begin{split}
 D_i&=B_i\max(0,d_0-h(B_i)),\\
 I_i&=2+\lceil\log(B_i/L_i)\rceil+
       \lceil\log(L_{i+1}/B_i)\rceil+
       \lceil\log(L_i/L_{i-1})\rceil .
 \end{split}
\]
A child $(X,P',j)$ has a guide $P'$ and an integer price
$1\le j\le\mathrm{cap}$. It is admissible if $P'=P$,
$A\subseteq X\subseteq U$ and $X$ is closed and passing.
\end{notation}

\begin{thm}[Expensive plateau]\label{endgame:thm:exp}
There is an absolute integer $c_*\ge2^{36}$ such that for every
integer $c\ge c_*$ there is a deterministic move $\mathrm{EXP}_c$
with the following properties. It reads $\gamma$ only through the
table and returns a list $\mathcal S$ of tested sets and a list of
children. On every input it takes at most $2^{c\,\mathrm{cap}}\ell^c$
bit operations and returns at most $2^{cj}$ children of each price $j$.

In a correct call let $1\le i\le\rho$, $L=L_i=q_{2i}\ge2$,
$B=B_i=q_{2i+1}$ and $\xi=\beta-p_{2i}/L$. Assume that
\begin{equation}\label{endgame:eq:weak}
 h(L)\le\delta(A),\qquad 0<r_A<1/2,\qquad
 Lr_A<2,\qquad m\ge8r_A/\xi
\end{equation}
and that $\mathrm{cap}\ge c(1+\log n)$. Then at least one of the
following holds, with $C_1=1460000074$.
\begin{enumerate}
\item[\textup{(V)}] Some member of $\mathcal S$ violates.
\item[\textup{(Gd)}] Some child $(A,P',j)$ satisfies
$\Phi_U(P')\le\Phi_U(P)-j/c$.
\item[\textup{(Jp)}] Some admissible child $(X,P,j)$ satisfies
$L2^{j/c}\ge L_{i+1}$ and $p(X)\ge h(T)$, where $T$ is the largest
listed lower at most $L2^{j/c}$.
\item[\textup{(Exp)}] Some admissible child $(X,P,j)$ satisfies
\[
 j\le2^{31}(I_i+D_i)\le c(I_i+D_i),\qquad
 \delta(X)\ge h(B)\quad\text{or}\quad Br_X\le C_1(1+D_i).
\]
\end{enumerate}
For every rational $C_0\ge2$, the hypotheses
\begin{equation}\label{endgame:eq:expensive}
 \begin{gathered}
 h(L_i)\le\delta(A),\qquad h(B_i)>\delta(A)+r_A/4,\qquad
 B_i r_A>C_0(1+D_i),\\
 L_i\ge4,\qquad m\ge32B_i
 \end{gathered}
\end{equation}
imply \eqref{endgame:eq:weak}. Consequently the move satisfies
$\mathrm{EXP}(c,c,C_0,L_{\min},\mu_T)$ for every rational
$C_0\ge C_1$ and all integers $L_{\min}\ge4$, $\mu_T\ge32$.
\end{thm}

\begin{proof}
We construct the lists and prove their guarantees together. A test
puts a set into $\mathcal S$. A proposal of price $j$ puts a child
into the output only if $j\le\mathrm{cap}$. A proposal of a set
keeps the guide $P$, and a proposal of a guide keeps the set $A$.
All the lists described below are constructed independently of the
truth of the alternatives used to analyse them.

\subsection{The plateau and its sources}

We use the final-slope scale properties of Section~\ref{sec:tech-base}. The table determines the
scale list, $\rho$ and the convergents through index $2\rho+1$ in
polynomial time. The listed lowers increase strictly. For the
indices in the theorem the reduced fraction $P_0/L=p_{2i}/q_{2i}$
satisfies
\begin{equation}\label{endgame:eq:plateau}
 L+B\le n,\qquad
 \frac1{L(L+B)}\le\xi\le\frac1{LB},\qquad
 r(s)=P_0/L\quad(L\le s<L+B).
\end{equation}
We also use $B(h(n)-h(B))\le8(\rho+1)+8\ln n<16(1+\log n)$.
The denominator recurrence \cite{Khi64} gives
$L_-:=q_{2i-2}\le Y:=q_{2i-1}<L$, since
$L=a_{2i}Y+L_-$ with $a_{2i}\ge1$.

Return empty lists unless $P$ is a guide, $1\le i\le\rho$, $L\ge2$,
$C(A)=A$, $A\ne V$, and $r:=r_A$ satisfies $0<r<1/2$ and $Lr<2$.
In particular an input with $i=0$ requires no move here. Put
\begin{equation}\label{endgame:eq:base}
 K=Br,\qquad D=D_i,\qquad
 a'=\lceil\log(L/L_-)\rceil,\qquad w=\lceil\log(B/L)\rceil,\qquad
 j_0=160+36a'+w .
\end{equation}
Then $L\le L_-2^{a'}$, $K<2B/L\le2^{w+1}$, $j_0\ge8$ and
$2^{j_0}\ge16K$. Test $C(A\cup\{v\})$ for every $v\in V\setminus A$.
In proving the guarantee we may henceforth assume that all these
sets pass.

We use the closure and extremal properties of Section~\ref{sec:tech-base}. The largest minimizing
closure is extensive, monotone and idempotent, and is computable by
one minimum cut by Lemma~\ref{base:lem:allocation}. A closed set has strictly smaller
$\delta$ than each of its proper supersets. The extremal violation
$U$ is closed, $C(R)\subseteq U$ for $R\subseteq U$, and every
proper subset of $U$ of smaller $\delta$ has size at most $m/2-1$.
On $V'=V\setminus A$ the residual cost and closure are
\[
 \delta_A(X)=\beta|X|-e(X)-e(A,X),\qquad
 C_A(R)=C(A\cup R)\setminus A .
\]
In fact $\delta(A\cup X)=\delta(A)+\delta_A(X)$, so $C_A$ is the
largest minimizing closure for $\delta_A$. The latter vanishes at
$\varnothing$, is positive on nonempty sets, and satisfies
\[
 \delta_A(X\cup Y)+\delta_A(X\cap Y)
 =\delta_A(X)+\delta_A(Y)-e(X\setminus Y,Y\setminus X).
\]
In a correct call $W=U\setminus A$ is closed for $C_A$, has cost
$r$, and every proper superset in $V'$ costs more than $r$.
Thus $C_A(R)\subseteq W$ for $R\subseteq W$, and every closed
$X\subseteq W$ costs at most $r$. Here and below closedness on
$V'$ refers to $C_A$.

We use the atomic structure and the principal and ideal formulae of Section~\ref{sec:tech-atoms}
at residual bound $r$. The atoms $\mathcal A$ are the classes of
\[
 R_0=\{v\in V'\mid \delta_A(C_A(\{v\}))\le r\}
\]
under equality of singleton closures. Write $\Pi(z)$ for the common
closure of the vertices of $z$. It lies in $R_0$ and is the disjoint
union of $z$ and the union $\operatorname{Pred}(z)$ of its strict
predecessors in the order by inclusion of principals. An ideal is a
union of atoms containing the principal of each of its atoms.
The principal of $z$ is an ideal and $C_A(z)=\Pi(z)$, by
$z\subseteq\Pi(z)$ and monotonicity in both directions. Every
closed subset of $R_0$ is an ideal, since it contains the singleton
closure of each of its vertices. For an ideal $I$ we have
\[
 \delta_A(I)=\sum_{z\subseteq I}\kappa_z,\qquad
 \kappa_z=\beta|z|-e(z)-e(z,A\cup\operatorname{Pred}(z))\le r ,
\]
where the sum is over atoms. In a correct call $W\subseteq R_0$
is an ideal. Write $\mathcal W$ for its atoms and call them true.
Every other atom is disjoint from $W$.

We use the direct allocation on the atoms of Section~\ref{sec:tech-atoms}. It gives nonnegative
rationals $f_{yz}$ from positive-coefficient strict predecessors $y$
to negative-coefficient atoms $z$, with
$\sum_y f_{yz}=-\kappa_z$ for $\kappa_z<0$ and
$\sum_z f_{yz}\le\kappa_y$ for $\kappa_y>0$. Missing entries are
zero. Fix one such allocation throughout. The atomic data and the
allocation are computable in polynomial time.

We use the neutral terminal and source flow properties of Section~\ref{sec:tech-atoms} for
\eqref{endgame:eq:plateau}. An atom $y$ is neutral if $|\Pi(y)|<B$ and
$\delta_A(\Pi(y))=\xi|\Pi(y)|$. The other atoms form the high
atoms $\mathcal H$. Every strict predecessor of a neutral atom is
neutral, $L$ divides its size, and
$\kappa_y=\xi|y|\ge1/(L+B)\ge1/(2B)$ for neutral $y$.
In particular all nonpositive coefficients belong to high atoms.

The network has allocation arcs of capacities $f_{yz}$ and arcs
from each positive $y$ to the sink of capacity
$\kappa_y-\sum_z f_{yz}$. Each high atom has an arc to every strict
predecessor of capacity $2+r+2\sum_z|\kappa_z|$. A neutral atom
has only its allocation and sink arcs, of total capacity $\kappa_y$.
A cut on the atom side which respects the high implications has
capacity equal to the sum of its coefficients. Equivalently its
capacity is the cost of the union of the principals of its high
members plus the coefficients of its remaining neutral members.
A cut breaking an implication costs more than $1+r$.
In particular an ideal has cut capacity equal to its cost.

For each $z\in\mathcal H$ the maximum source flow has value
$\varphi_z=\delta_A(\Pi(z))\in(0,r]$. Fix a decomposition into
weighted simple paths to the sink with at most as many paths as
arcs, respecting every arc capacity. These data are computable
in polynomial time, using flow decomposition
\cite[Theorem~3.5]{AMO93}. The principal cost of a high atom with
$A\cup\Pi(z)$ passing is at least
$\min(1/L,h(B)-\delta(A))$. By \eqref{endgame:eq:plateau},
$h(B)-h(L)=(B-L)\xi<1/L$. Hence under \eqref{endgame:eq:weak} every true
high atom gives a set
\begin{equation}\label{endgame:eq:high}
 X_z=A\cup\Pi(z),\qquad
 A\subseteq X_z\subseteq U,\qquad
 \delta(X_z)\ge h(B),\qquad r-\varphi_z\le D/B .
\end{equation}
It is closed and passing, since it is one of the singleton closures
already tested.

We use the vertex source assignment and first-exit deficit properties of Section~\ref{sec:tech-atoms}
of this same network. A vertex $x$ of a high atom chooses that atom
with probability one. A vertex of a neutral atom $y$ chooses $z$
with probability $f_{yz}/\kappa_y$. Give all unused probability to
$\bot$, including probability one at vertices outside $R_0$.
Denote these laws by $\pi_x$. If $\mathcal H=\varnothing$, stop
with the current lists.

For $y\in\mathcal W$ let $s_y$ be the capacity leaving
$\mathcal W$ at $y$. Then $\sum_{\mathcal W}s_y=r$ and
$s_y=\kappa_y-\sum_{z\in\mathcal W}f_{yz}$ for neutral $y$.
Every ideal $I\subseteq W$ satisfies
$\delta_A(I)\ge\sum_{y\subseteq I}s_y$, since its cut contains
these exits. For a true high source $z$ let $b_z(y)$ be the weight
of paths whose first exit from $\mathcal W$ has tail $y$. The path
up to and including that tail consists of true atoms. We have
\begin{equation}\label{endgame:eq:deficit}
 0\le b_z(y)\le s_y,\qquad
 \sum_{y\in\mathcal W}b_z(y)=\varphi_z,\qquad
 \sum_{y\in\mathcal W}(s_y-b_z(y))=r-\varphi_z\le D/B .
\end{equation}
On a true neutral atom the probability of choosing a true high source
is $1-s_y/\kappa_y$. Thus, using $|W|\ge m/2+1$ and
$\kappa_y=\xi|y|$ there, the mass of good pairs is
\begin{equation}\label{endgame:eq:good}
 g_0:=\sum_{x\in U}\pi_x(\mathcal W\cap\mathcal H)
 \ge |W|-r/\xi\ge3m/8 .
\end{equation}
Here a good pair is $(x,z)$ with $x\in U$, $z\in\mathcal W\cap
\mathcal H$ and $\pi_x(z)>0$, of mass $\pi_x(z)$. In particular the
stop for lack of high atoms cannot occur in this case.

\subsection{First visits and a nearby set of terminals}

We use the weighted list committee construction of Section~\ref{sec:tech-rank} in the following
form. The sources are the vertices with guide $P$. For a nonempty
finite alphabet $\mathcal L$, each vertex has an explicit rational
law on lists of distinct letters, allowing the empty list. Write
$H$ for the least integer at least one with $2^H\ge|\mathcal L|$.
At level $j$ the construction takes $2^j$ successive disjoint
committees at resolution $2^{9j}$, deleting letters already taken.
The list weights are $P(x)$ times the respective probabilities at
$x$. A round with at most $2^{9j}$ letters left takes all of them
and stops. In any other round the truncation takes at most
$258\cdot2^{9j}$ letters and leaves weight less than $2^{-9j}$
at each letter on lists reaching it before any selected letter.

Write $\mathsf D_j$ for the union at that level and
$\mathsf D_{\le j}=\bigcup_{t\le\min(j,H)}\mathsf D_t$.
For $y\notin\mathsf D_j$ let $q_{j,y}(x)$ be the probability of
seeing $y$ with fewer than $2^j$ members of $\mathsf D_j$ before
it. The construction gives
\begin{equation}\label{endgame:eq:committees}
 |\mathsf D_j|\le258\cdot2^{10j},\qquad
 \mathsf D_H=\mathcal L,\qquad
 \sum_xP(x)q_{j,y}(x)<2^{-8j}.
\end{equation}
For the last bound, a list counted by $q_{j,y}$ misses one of the
$2^j$ disjoint committees before $y$. All rounds ran since $y$
was omitted. Summing the surviving weights gives the asserted
bound. These sets and probabilities are computable in polynomial
time in the explicit data.

We use the rounded guide update of Section~\ref{sec:tech-rank} for any rational $q\colon V\to[0,1]$
with $Z=\sum_xP(x)q(x)>0$. Round
$P'(x)=(P(x)+P(x)q(x)/Z+1/n)/3$ down to the guide grid and give
the deficit to the first vertex. The resulting guide
$P''=\dxEndgameUpd(P,q)$ satisfies
\begin{equation}\label{endgame:eq:update}
 P''(x)\ge P'(x)/2,\qquad
 P''(x)\ge P(x)/6,\qquad P''(x)\ge P(x)q(x)/(6Z).
\end{equation}
The loss in rounding is less than $1/(16n)\le3P'(x)/16$.
At level $j\ge2$ the update for a letter outside $\mathsf D_{j-1}$
uses $q_{j-1,y}$ and is made only for positive normalization.

Apply \eqref{endgame:eq:committees} to $\mathcal L=\mathcal A$. At $x$ draw
$z$ with law $\pi_x$, taking the empty list at $\bot$. Otherwise
draw a source path with probability its weight divided by
$\varphi_z$ and list its atoms in order. The alphabet is nonempty,
the paths are simple, the normalized weights are rational and sum
to one, and the guide is positive. Thus the list hypotheses hold,
with polynomially many explicitly weighted paths. Write $H_a$ for
the last level and $\dxEndgamelev(y)$ for the first level containing $y$.
Set $\mathcal D=\mathsf D_{\le j_0}$ and let $\mathcal N$ be its
neutral members.

For $j\ge j_0$ form $E_j$ from the high members of
$\mathsf D_{\le j}$ and all $z$ with
$f_{yz}\ge2^{-4j}\kappa_y$ for some neutral
$y\in\mathsf D_{\le j}$. All these $z$ are high. By summing
\eqref{endgame:eq:committees} and using $\sum_z f_{yz}\le\kappa_y$,
\begin{equation}\label{endgame:eq:first-count}
 |\mathsf D_{\le j}|\le259\cdot2^{10j},\qquad
 |E_j|\le259\cdot2^{10j}(1+2^{4j})\le2^{14j+10}.
\end{equation}
Propose the sets $X_z$ for $z\in E_{j_0}$ at price $j_0$.
For $j_0<j\le H_a$ propose the updates for all letters of first
level $j$ at price $j$. There are at most $258\cdot2^{10j}$ such
letters. Retain the lists $E_j$ with $j\ge j_0$ and $2^j\le n^4$
for the volume alternatives below.

For a high source $z$ write $p_z(y)$ for the weight of paths first
meeting $\mathcal D$ at $y$. Compute
$S_z=\{y\in\mathcal N\mid p_z(y)\ge\kappa_y/2\}$ and put
$S_\bot=\varnothing$. The first visits will give one target for
all the good pairs.

\begin{claim}[Common first visits]\label{endgame:claim:profile}
Assume that $E_{j_0}$ contains no true atom and that none of the
proposed first-level updates at $j>j_0$ has gain at least $j/4$.
Assume further that for every $j\ge j_0$,
\begin{enumerate}
\item no true $z\in E_j$ has $|\Pi(z)|\ge L2^{j/4}$,
\item fewer than $2^{j/4}$ members of $E_j$ are true.
\end{enumerate}
Then $T=\mathcal D\cap\mathcal W$ consists of neutral atoms,
$|T|<2^{j_0}$ and $s_t\ge(1-2^{-3j_0})\kappa_t$ for $t\in T$.
Moreover
\begin{equation}\label{endgame:eq:profile}
 \begin{split}
 \sigma'&:=\sum_{y\in\mathcal W\setminus\mathcal D}s_y
       \le 4D/B+r2^{-j_0}\le(4D+1/16)/B,\\
 \sum_{y\in\mathcal D}|p_z(y)-\kappa_y\mathbf1_{\{y\in T\}}|
       &\le5D/B+r2^{1-j_0}\le(5D+1/8)/B
                 \quad(z\in\mathcal W\cap\mathcal H).
 \end{split}
\end{equation}
For every such $z$,
$\sum_{y\in S_z\triangle T}\kappa_y\le(10D+1/4)/B$ and
$|S_z\triangle T|\le20D+1/2$. The ideal
$I_T=C_A(\bigcup T)$ lies in $W$ and has cost between
$r-(4D+1/16)/B$ and $r$.
\end{claim}

\begin{proof}
First bound the allocation from a neutral $y\in\mathsf D_{\le j}$
to true $z$ outside $E_j$. For a positive such entry choose
$t\ge j$ with
$2^{-4(t+1)}\kappa_y\le f_{yz}<2^{-4t}\kappa_y$.
Then $z\in E_{t+1}$. The second volume assumption bounds the sum
of these entries by
\[
 \kappa_y\sum_{t\ge j}2^{(t+1)/4-4t}
 =\kappa_y\,\frac{2^{1/4-15j/4}}{1-2^{-15/4}}
 \le2^{-3j}\kappa_y .
\]
At $j_0$ no true high atom is in $\mathcal D$ and no true successor
is in $E_{j_0}$. The exit formula for neutral atoms gives the
assertion about $s_t$.

At any $j\ge j_0$ the true high members of $\mathsf D_{\le j}$
number fewer than $2^{j/4}$. True neutral members with
$s_y\ge\kappa_y/2$ number at most $4Br$, since each accounts for
at least $1/(4B)$ of the total exit capacity $r$. Every other true
neutral member sends more than $\kappa_y/2$ to true successors.
The allocation bound just proved places it in the principal of a
true $z\in E_j$. Each such principal has size less than $L2^{j/4}$
and contains fewer than $2^{j/4}$ disjoint neutral atoms of size
at least $L$. Hence
\begin{equation}\label{endgame:eq:sparse}
 |\mathsf D_{\le j}\cap\mathcal W|
 <2^{j/4}+2^{j/2}+4Br<2^j .
\end{equation}
The last inequality uses $j\ge8$ and $4Br\le2^{j_0}/4$.
This also bounds $|T|$.

Let $y\in\mathcal W\setminus\mathcal D$ have first level $j$.
A first exit at $y$ from a true source has only true letters before
$y$. By \eqref{endgame:eq:sparse} fewer than $2^{j-1}$ of them are in
$\mathsf D_{j-1}$. The source choices are disjoint and
$\varphi_z\le r$, so
\begin{equation}\label{endgame:eq:capture}
 q_{j-1,y}(x)\ge
 \frac1r\sum_{z\in\mathcal W\cap\mathcal H}\pi_x(z)b_z(y).
\end{equation}
The total $s_y$ of late atoms with $s_y<r2^{-2\dxEndgamelev(y)}$ is at
most $\sum_{j>j_0}2^jr2^{-2j}=r2^{-j_0}$.

Give good pairs probability $\pi_x(z)/g_0$, denoting this law
by $\mu$. For each remaining late atom we show that
$\mathbb E_\mu(s_y-b_z(y))\ge s_y/4$. Suppose it is smaller.
By nonnegativity in \eqref{endgame:eq:deficit}, more than half the mass
has $b_z(y)\ge s_y/2$. Let $\psi(x)$ be the sum of $\pi_x(z)$
over true high $z$ with this property. Then $0\le\psi(x)\le1$
and $\sum_{x\in U}\psi(x)>g_0/2\ge3m/16$.
The set $U_1=\{x\in U\mid\psi(x)\ge1/16\}$ satisfies
$3m/16<|U_1|+(m-|U_1|)/16$, whence $|U_1|>2m/15>m/8$.
On $U_1$, \eqref{endgame:eq:capture} gives
$q_{j-1,y}(x)\ge2^{-2j-5}$.

The normalization is positive and less than $2^{-8(j-1)}$ by
\eqref{endgame:eq:committees}. By \eqref{endgame:eq:update} the proposed update
multiplies $P$ on $U_1$ by more than $2^{6j-13}/6$ and elsewhere
by at least $1/6$. Therefore
\[
 \Phi_U(P'')-\Phi_U(P)
 \le\log6-\frac{|U_1|}{m}(6j-13)
 \le\log6-\frac{6j-13}{8}<4.21-3j/4\le-j/4 ,
\]
since $j\ge9$. This contradicts the gain assumption. Summing the
resulting deficit bound over the remaining late atoms and using
\eqref{endgame:eq:deficit} bounds their total exit capacity by
$4\mathbb E_\mu(r-\varphi_z)\le4D/B$. This proves the first line
of \eqref{endgame:eq:profile}, since $r2^{-j_0}\le1/(16B)$.

Fix a true high $z$. Each path contributes to at most one first
visit, and $p_z(t)\le\kappa_t$ for neutral $t$ by its outgoing
capacity. A path first leaving $\mathcal W$ at a member of $T$
must first meet $\mathcal D$ in $T$. Thus
$\sum_{t\in T}p_z(t)\ge\sum_{t\in T}b_z(t)\ge\varphi_z-\sigma'$,
and $\sum_{\mathcal D\setminus T}p_z(y)\le\sigma'$.
Put $a=\sum_{t\in T}(\kappa_t-s_t)$. Then
$\sum_T\kappa_t=r-\sigma'+a$ and
$a\le2^{-3j_0}(r+a)$, giving $a\le r2^{1-3j_0}$. Consequently
\[
 \begin{split}
 \sum_{t\in T}(\kappa_t-p_z(t))
       +\sum_{y\in\mathcal D\setminus T}p_z(y)
 &\le r-\varphi_z+a+\sigma'\\
 &\le5D/B+r2^{-j_0}+r2^{1-3j_0}
 \le5D/B+r2^{1-j_0}.
 \end{split}
\]
This is the absolute error in \eqref{endgame:eq:profile}. Each error in
thresholding at $\kappa_y/2$ costs at least $\kappa_y/2$ in
that sum. The two bounds on $S_z\triangle T$ follow using
$\kappa_y\ge1/(2B)$ for neutral $y$.
Finally $I_T$ is closed inside $W$ and hence an ideal. Its cut
contains all exits at $T$, giving
$r\ge\delta_A(I_T)\ge\sum_Ts_t=r-\sigma'$.
\end{proof}

The volume assumptions in Claim~\ref{endgame:claim:profile} require attention
only for $2^j\le n^4$, since there are at most $n$ atoms and
$|\Pi(z)|\le n$. We continue under the conclusions of the claim.
The following choices leave room to pay for selecting a centre and
a terminal even when $\log K$ is large compared with $1+D$.
Put
\begin{equation}\label{endgame:eq:levels}
 \begin{split}
 k&=\lceil72(1+D)\rceil,\qquad k_0=(2\cdot10^7+1)k,\qquad
 b=k_0+\lceil8D\rceil,\\
 G_e&=12j_0+\lceil\log k\rceil+40,\qquad p_e=G_e+b,\\
 J&=b+2G_e,\qquad j_1=2(k_0+b)+200+2G_e,\qquad
 j_{\rm top}=k_0+\lceil\log(256n)\rceil .
 \end{split}
\end{equation}
Skip the centre, scan and recovery constructions if
$p_e>\mathrm{cap}$. Their estimates below hold with any
$G_e\ge48$, $J\ge b$ and $j_1\ge2(k_0+b)+200$ before the
prices are compared.

We use the ball centre alternative of Section~\ref{sec:tech-rank} for disjoint finite row sets
$R_x$ with positive rational row laws $a(\cdot\mid x)$, a guide
on the grid, and subsets of an alphabet of size $N\ge1$ attached
to the rows. For integers $k\ge1$, $G_e\ge25$, let $Q$ be the
least power of two at least $\max(1000N,10^7k)$ and put
\[
 L_w=Q^4\,16^{100(100G_e-1)}2^{100G_e},
 \qquad \log L_w\le4\log Q+40100G_e .
\]
The algorithm lists at most $2^{2G_e}$ centre rows and $L_w$
rounded updates, in time $L_w$ times a fixed polynomial in the
input length, the number of rows, $N,Q,G_e$. Each update uses
$0<Z\le2^{1-2G_e}$. If rows over $U$ of total conditional mass
at least $m/4$ have symmetric difference at most $k$ from a
fixed hidden set, some centre has distance at most
$2\cdot10^7k+k$ from it, or a listed guide gains at least
$G_e/8-3$ and multiplies $P$ by at least $2^{2G_e}/192$ at
$m/16$ or more vertices of $U$. The walk in this input uses
the spectral bound of \cite[Construction~8.1 and Theorem~8.2]{HLW06}.

Take $R_x=\{(x,z)\mid\pi_x(z)>0\}$, including the dummy choice,
with row probabilities $\pi_x(z)$. These are disjoint row sets
with the required laws. Represent $y\in\mathcal N$ by its own
block of $b_y=\lceil B\kappa_y\rceil$ letters and a row $(x,z)$
by the union of the blocks for $S_z$. Use
$N=\max(1,\sum_{\mathcal N}b_y)$, with an unused letter if
$\mathcal N$ is empty. The hidden set is the representation of
$T$. Since $B\kappa_y\ge1/2$,
$B\kappa_y\le b_y\le3B\kappa_y$. Claim~\ref{endgame:claim:profile}
gives weighted error at most $(10D+1/4)/B\le24(1+D)/B$
on every good row. Its distance is therefore at most $k$,
also when there are no blocks. The mass condition follows from
\eqref{endgame:eq:good}, and \eqref{endgame:eq:levels} gives $G_e\ge48$.
Propose the centre updates at price $G_e$. Their gain alternative
is at least $G_e/16$.

Otherwise some centre $(x,\zeta)$ has a set $S=S_\zeta$ satisfying
\begin{equation}\label{endgame:eq:near}
 |S\triangle T|\le k_0,\qquad
 \sum_{y\in S\triangle T}\kappa_y\le k_0/B .
\end{equation}
Both inequalities follow by counting the differing blocks, each
of size at least one and at least $B\kappa_y$. Process every centre
in the following construction, fixing the one in \eqref{endgame:eq:near}
only for the analysis.

\subsection{Scanning and finding frequent flags}

Order $S$ by a fixed order of the neutral atoms. For each high $z$
and each word $\tau\in\{0,1\}^b$ start with $X=C_A(z)=\Pi(z)$,
all members of $S$ unprocessed and no discards. Find the first
unprocessed $y$ satisfying
\begin{equation}\label{endgame:eq:scan}
 \delta_A(C_A(X\cup y))-\delta_A(X)\ge1/(8B).
\end{equation}
If there is none, return the leaf consisting of $X$, the unprocessed
set and the discards. Otherwise use the next bit of $\tau$,
declaring the run invalid if there is no bit left. On a one replace
$X$ by $C_A(X\cup y)$, and on a zero discard $y$. Remove $y$
from consideration and invalidate the run if $\delta_A(X)>r$.
Repeat the test with the new $X$. There are at most $2^b$ leaves
per starting atom.

For the centre in \eqref{endgame:eq:near} let $F=S\setminus T$.
Then $|F|\le k_0$. For a true high $z$ the correct word accepts
exactly the processed true atoms, with unused bits set to zero.
Throughout this scan $\Pi(z)\subseteq X\subseteq W$ and $X$ is
closed. Acceptance preserves these assertions by monotonicity of
$C_A$, and a discard leaves $X$ unchanged. Thus $\delta_A(X)\le r$.
By \eqref{endgame:eq:high} the initial cost is at least $r-D/B$, so
\eqref{endgame:eq:scan} permits at most $\lfloor8D\rfloor$ acceptances.
There are at most $|F|$ discards. Since
$b\ge |F|+\lfloor8D\rfloor$, the correct word reaches a valid
leaf. Its processed true atoms lie in $X$, its discards are precisely
the processed false atoms, and every unprocessed extension costs
less than $1/(8B)$.

To detect false atoms with such cheap extensions, construct a
separate list law for each $y\in S$. At $x$ choose $z$ with law
$\pi_x$ and a uniform word of length $b$. Return the empty list
at $\bot$, on an invalid run or if $y$ is processed. At any other
leaf put $Y_y=C_A(X\cup y)$. Return the empty list if
$Y_y\not\subseteq R_0$, and otherwise list the high atoms of $Y_y$
in a fixed order. The alphabet $\mathcal H$ is nonempty and every
list has distinct entries. The probabilities are explicit rationals
obtained by mixing the $\pi_x(z)2^{-b}$, with total one.
Thus \eqref{endgame:eq:committees} applies with the same positive guide,
now with last level $H_h$ the least integer at least one for which
$2^{H_h}\ge|\mathcal H|$. Denote its data by
$\mathsf D_j(y)$ and $q^{(y)}_{j,u}$.

Collect the unions $\mathsf D_{\le J}(y)$ over all centres and
$y\in S$ into a list $\mathcal H_0$, proposing $X_u$ for its
members at price $p_e$. For $J\le j\le H_h$ retain the sets
$\mathsf D_j(y)$ in a list $\mathcal M_j$ of committees for the
volume alternative. For $J<j\le H_h$ propose at price $j$ each
update for $u\in\mathsf D_j(y)\setminus\mathsf D_{j-1}(y)$ with
positive normalization. This permits $J$ to exceed $H_h$, in
which case there are no late committees or updates.

At each valid leaf flag every discard and every unprocessed $y$
with $Y_y\not\subseteq R_0$. For the other unprocessed $y$, flag
it if the list of high atoms of $Y_y$ meets $\mathsf D_{\le J}(y)$
or contains at least $2^j$ members of $\mathsf D_j(y)$ for some
$J\le j\le H_h$. Write $\operatorname{Fl}(z,\tau)$ for the resulting
set. These flags are available for all words, with no information
about which word is correct.

\begin{claim}[Frequency of flags]\label{endgame:claim:flags}
Assume that $\mathcal H_0$ has no true member and that each
committee in $\mathcal M_j$ has fewer than $2^j$ true members.
Unless a proposed scan update at some $j>J$ has gain at least
$7j/32-3$, the correct flag sets $E^*(x,z)$ at the centre
in \eqref{endgame:eq:near} satisfy
\begin{equation}\label{endgame:eq:frequent}
 E^*(x,z)\subseteq F,\qquad
 \sum_{\substack{(x,z)\ {\rm good}\\y\in E^*(x,z)}}\pi_x(z)
 \ge g_0/2\quad(y\in F).
\end{equation}
The inclusion holds for every good pair.
\end{claim}

\begin{proof}
An unprocessed true $y$ at a correct leaf has $Y_y\subseteq W$
and hence a list consisting entirely of true high atoms. Neither
committee test can flag it under the assumptions. The processed
true atoms were accepted, proving the inclusion.

Suppose that some false $y$ escapes the flags on a set
$\mathcal G$ of good pairs of mass greater than $g_0/2$.
It was unprocessed at each of these correct leaves. Thus
$Y_y\subseteq R_0$, and $\delta_A(Y_y)-\delta_A(X)<1/(8B)$.
Give the pairs in $\mathcal G$ probability proportional to
$\pi_x(z)$ and consider the resulting law of $X$. We show that
a single high atom outside $W$ belongs to $Y_y$ with probability
at least $1/2$.

Write $Y'=C_A(X\cup y)$. Both $Y'$ and $W\cup Y'$ are ideals.
Since $X\subseteq W\cap Y'$ is closed, submodularity gives
\begin{equation}\label{endgame:eq:outside}
 \delta_A(W\cup Y')-\delta_A(W)
 \le\delta_A(Y')-\delta_A(W\cap Y')
 \le\delta_A(Y')-\delta_A(X)<1/(8B).
\end{equation}
For each atom $u$ let $p_u=\Pr(u\subseteq Y')$ and for
$0<t\le1$ let $Y_t$ be the union of atoms with $p_u\ge t$.
A predecessor of $u$ is present whenever $u$ is present, so
$Y_t$ is an ideal. The cost difference
$\phi(t)=\delta_A(W\cup Y_t)-\delta_A(W)$ is nonnegative by
closedness of $W$. Additivity on ideals gives the identity
\[
 \int_0^1\phi(t)\,dt
 =\sum_{u\notin\mathcal W}\kappa_u p_u
 =\mathbb E\bigl(\delta_A(W\cup Y')-\delta_A(W)\bigr)
 <1/(8B).
\]
Here the last inequality is \eqref{endgame:eq:outside}. Some
$t\in[1/2,1]$ therefore satisfies $\phi(t)<1/(4B)$.
The atom $y$ is outside $W$ and has $p_y=1$. If all outside
atoms of $Y_t$ were neutral, their coefficients would give
$\phi(t)\ge\kappa_y\ge1/(2B)$. Hence $Y_t$ contains a high
atom $u$ disjoint from $W$, with $p_u\ge1/2$.

The pairs in $\mathcal G$ whose $Y'$ contains this $u$ have mass
at least $g_0/4$. At each of their leaves the list for $y$ avoids
$\mathsf D_{\le J}(y)$, so the first level $j$ of $u$ exceeds $J$.
It exists since $\mathsf D_{H_h}(y)=\mathcal H$. The list has
fewer than $2^{j-1}$ members of $\mathsf D_{j-1}(y)$, by the
second flag test. It therefore contributes to $q^{(y)}_{j-1,u}$.
For fixed $x$ let $a_x$ be the sum of $\pi_x(z)$ over these pairs.
The correct word has probability $2^{-b}$ for each $z$, and the
choices of $z$ are disjoint. Consequently
\[
 q^{(y)}_{j-1,u}(x)\ge2^{-b}a_x,\qquad
 0\le a_x\le1,\qquad \sum_{x\in U}a_x\ge g_0/4\ge m/16 .
\]
At least $m/32$ vertices of $U$ have $a_x\ge1/32$, since the
others contribute at most $m/32$ in total. The normalization
satisfies $0<Z<2^{-8(j-1)}$ by \eqref{endgame:eq:committees}, and
\eqref{endgame:eq:update} multiplies $P$ on these vertices by at least
$2^{8j-8-b}/192$. On the rest the multiplier is at least $1/6$.

Here $J\ge b\ge2$ and $j>J$. Thus
$8j-8-b-\log192\ge7j-8-\log192>0$. Averaging the logarithms
of the multipliers gives
\[
 \Phi_U(P)-\Phi_U(P'')
 \ge\frac{7j-8-\log192}{32}-\frac{31}{32}\log6
 \ge7j/32-3 .
\]
The update was proposed for this $(y,j,u)$. If no such gain occurs,
each false $y$ escapes on mass at most $g_0/2$, proving
\eqref{endgame:eq:frequent}.
\end{proof}

In \eqref{endgame:eq:levels}, $J\ge b\ge k_0\ge32$, so the gain of
Claim~\ref{endgame:claim:flags} is at least $j/8$. The guesses of the word
cost $b$ bits in the probability estimate. Raising $J$ leaves this
estimate valid and accounts also for the choices of the centre
and the atom $y$ in the number of proposed guides.

\subsection{Recovering the false entries}

We use exact recovery from frequently flagged sets of Section~\ref{sec:tech-rank} in the following
form. With disjoint row sets and positive conditional laws as for
the ball centre alternative, give each row $\omega$ a family
$\mathcal E(\omega)$ of at most $N_E\ge1$ distinct subsets of a
finite alphabet, each of size at most an integer $k_0\ge0$.
For a set $E$ in the union of the families put
\[
 q_E(x)=\sum_{\substack{\omega\in R_x\\E\in\mathcal E(\omega)}}
              a(\omega\mid x),\qquad
 w_E=\sum_xP(x)q_E(x).
\]
The dictionary at level $j\ge0$ consists of the $E$ with
$w_E\ge2^{-j}$. Its size is at most $N_E2^j$, since
$\sum_Ew_E\le N_E$. Let $\dxEndgameCand_j$ consist of $\varnothing$ and
all sets of size at most $k_0$ for which a probability vector on
this dictionary gives each member inclusion probability at least
$1/4$. An empty dictionary gives just $\varnothing$. The recovery
input lists these sets deterministically with
\begin{equation}\label{endgame:eq:cand}
 |\dxEndgameCand_j|\le1+\mathrm e^{k_0}2^{4k_0}(N_E2^j)^4
\end{equation}
in time $(|\dxEndgameCand_j|+1)$ times a fixed polynomial in the input length
and $2^j$. For $j\ge1$ it uses the computable statistic
\[
 q_{F',j}(x)=\min\left(1,
          \sum_{\substack{E\subseteq F'\\w_E<2^{1-j}}}q_E(x)\right),
\]
where the sum ranges over the union of the families. Computation
of this statistic and its rounded update takes polynomial time in
the input length and $j$.

The hidden hypotheses of exact recovery are a good row mass
$g_0\ge m/4$ over $U$, a set $F$ of size at most $k_0$, and
members $E^*(\omega)\in\mathcal E(\omega)$ satisfying
\eqref{endgame:eq:frequent} with the respective row weights. Under the
normalized good row law let $j_*$ be the least $j\ge0$ for which
$\Pr(w_{E^*}<2^{-j})\le1/4$. Then
$j_*\le k_0+\lceil\log(256n)\rceil$ and $F\in\dxEndgameCand_{j_*}$.
If $j_*\ge k_0+9$, the statistic $q_{F,j_*}$ has normalization
strictly between $0$ and $2^{k_0+1-j_*}$. Its update multiplies
$P$ by at least $2^{j_*-k_0-1}/192$ at $m/32$ or more points of
$U$ and gains at least
\begin{equation}\label{endgame:eq:recovery-gain}
 \frac{j_*-k_0-1-\log192}{32}-\frac{31}{32}\log6 .
\end{equation}

Apply this input separately at each centre with alphabet
$\mathcal N$, the rows $(x,z)$ and laws $\pi_x$ already used,
and $N_E=2^b$. Give $(x,z)$ the distinct flag sets of size at
most $k_0$ from valid words at $z$, and give a dummy row the empty
family. The word count gives the required bound on family size.
The guide has the required grid and the row probabilities on their
supports are positive. All these data are explicit. For
$0\le j\le\min(j_1,j_{\rm top})$ and $F'\in\dxEndgameCand_j$ test and
propose at price $p_e$ the set
\begin{equation}\label{endgame:eq:trial}
 A\cup X'(F'),\qquad
 X'(F')=C_A\left(\bigcup_{y\in S\setminus F'}y\right).
\end{equation}
For $j_1<j\le j_{\rm top}$ propose the updates for $q_{F',j}$,
$F'\in\dxEndgameCand_j$, at price $j$ whenever the normalization is positive.

At the centre in \eqref{endgame:eq:near}, $|F|\le k_0$, and
\eqref{endgame:eq:good} supplies the mass condition. In the absence of the
high atom, volume and gain alternatives of Claim~\ref{endgame:claim:flags},
each correct word is valid and its flag set is a subset of $F$.
It survived the size restriction, and \eqref{endgame:eq:frequent} verifies
the remaining hypothesis. Thus $F\in\dxEndgameCand_{j_*}$ with
$j_*\le j_{\rm top}$. If $j_*>j_1$, then $j_*\ge k_0+9$ and
$k_0<j_*/2-100$. The gain in \eqref{endgame:eq:recovery-gain} exceeds
\[
 \frac{j_*/2+99-\log192}{32}-\frac{31}{32}\log6
 >j_*/64 ,
\]
using $\log192<7.6$ and $\log6<2.6$.

Otherwise \eqref{endgame:eq:trial} includes the trial for $F$. Its
generators are exactly the atoms in $S\cap T$. Hence
$X'=X'(F)$ is a closed ideal inside $W$. The exit bound on ideals
and \eqref{endgame:eq:profile} give
\begin{equation}\label{endgame:eq:remainder}
 \begin{split}
 \delta_A(X')&\ge\sum_{y\in S\cap T}s_y
 \ge r-\sigma'-\sum_{y\in T\setminus S}\kappa_y\\
 &\ge r-(4D+1+k_0)/B .
 \end{split}
\end{equation}
In the last inequality we used \eqref{endgame:eq:near} and $s_y\le\kappa_y$
on $T$. Thus $A'=A\cup X'$ is closed, lies between $A$ and $U$,
and satisfies $Br_{A'}\le4D+1+k_0$. If $A'=U$, the test finds a
violation. If $A'\subsetneq U$, closedness gives
$\delta(A')<\delta(U)$, so $A'$ passes by minimality of $\delta(U)$
among violations.

\subsection{Charging the volume alternatives}

We use the small-atom and heavy-measure properties of Section~\ref{sec:tech-atoms} at a lower
convergent. For $r<2/L$ every positive-coefficient atom has size
at least $L_-$. With $\theta=L_-/8$ we have $0<\theta\le d$
and $\theta r\le1/2$, and every atom is heavy, meaning that none
has positive coefficient and size less than $\theta$. For the
fixed allocation the heavy measures $H^\theta_z$ are computable
in polynomial time, supported in $\Pi(z)$ and of total $\theta$.
Their sum is at most two pointwise. Extend them by zero on $A$.
For $N_h$ distinct true atoms, the sum of their $H^\theta_z/2$
is at most one pointwise, vanishes off $U$ and has mass
$N_hL_-/16$ on $W$. These statements apply to all the atoms used
here, independently of their neutral or high designation.

We use the lower-start jump from source measures of Section~\ref{sec:tech-atoms} with starting
upper $Y=q_{2i-1}$, starting index $i-1$, target a listed lower
$T=L_t>Y$, fraction $1/16$ and cost bound $8$. For a list of
$N_s$ nonnegative rational vertex measures put
\begin{equation}\label{endgame:eq:jump-size}
 N_*=2^{34}\bigl(10+\lceil\log(T/Y)\rceil\bigr),\qquad
 \Gamma=\max(1,N_s4^{N_*}).
\end{equation}
The jump returns at most $101\Gamma^{100}$ sets in at most
$\Gamma^{101}$ times a fixed polynomial in its input length in bit
operations. In a correct call with $Yr\le8$ it suffices that an
unknown subfamily have sum $E\le1$ pointwise on $V\setminus A$
and satisfy
\[
 E(V\setminus U)+6T^2r
 \le\frac{Y}{200T}\bigl(E(W)-T\bigr).
\]
The output then contains a violation or a closed passing
$A\subseteq X\subseteq U$ with $p(X)\ge h(T)$.
The lower-start estimate supplies this inequality and $Yr\le8$
if $g\ge64$ is an integer, $L\le L_-2^{g/16}$,
$L\le T\le L2^{g/16}$, $Lr\le8$,
$E(W)\ge L2^{g/2}$ and $E(V\setminus U)\le L2^{g/8}$,
with the same pointwise bound.

There are two families of lists to charge. The first consists of
$E_j$ for $j\ge j_0$ with $2^j\le n^4$. The second consists of
the members of $\mathcal M_j$ for $J\le j\le H_h$ when the centre
construction was run. For each list $M$ at level $j$ choose
\begin{equation}\label{endgame:eq:jump-level}
 u=\begin{cases}
     \lfloor j/4\rfloor&\text{for }E_j,\\
     j&\text{for }M\in\mathcal M_j ,
    \end{cases}
 \qquad
 g=2(u-4-a'),\qquad \lambda=\lfloor g/16\rfloor .
\end{equation}
Take $T$ to be the largest listed lower at most $L2^\lambda$.
Call the level short if $L2^\lambda<L_{i+1}$ and long otherwise.

For the first family $\lfloor j/4\rfloor\ge40+9a'$, so
$g\ge72+16a'$ and $\lambda\ge4+a'$. We have
$\lambda\le j/32$ and
\begin{equation}\label{endgame:eq:lambda-a}
 j<32\lambda+52+4a'\le49\lambda .
\end{equation}
In fact $\lambda>g/16-1>(j/4-5-a')/8-1$, which gives the first
inequality, and $\lambda\ge4+a'$ gives the second. For fixed
$\lambda$, $\lfloor j/4\rfloor-4-a'$ has eight possible integer
values, hence there are at most $32$ such levels.

For the second family $j\ge J\ge2G_e\ge24j_0$, so
$j-4-a'\ge3836+863a'$. In particular
$g\ge\max(64,16a')$, $\lambda\ge4+a'$ and
$\lambda\le j/8$. This time
\begin{equation}\label{endgame:eq:lambda-b}
 j<8\lambda+12+a'\le12\lambda,\qquad G_e\le j/2\le6\lambda .
\end{equation}
There are at most eight levels for fixed $\lambda$.
In both families $T$ exists, $L\le T\le L2^{g/16}$, and its
index satisfies $1\le i\le t\le\rho+1$.

At a short level propose $X_z$ for every $z\in M$ at price $j$.
At a long level with $c\lambda\le\mathrm{cap}$ run the source
jump just specified on the list $(H^\theta_z/2\mid z\in M)$.
Test all its output sets and propose each at price $c\lambda$.
For a long first-family level also propose $X_z$ at price
$c\lambda$ for every $z\in E_j$ with
$|\Pi(z)|^4\ge L^4 2^j$. These are integer comparisons.

To check the jump guarantee, suppose that $E_j$ contains at least
$2^{j/4}$ true atoms or that a committee $M\in\mathcal M_j$
contains at least $2^j$ true atoms, respectively. Their distinctness
and \eqref{endgame:eq:jump-level} give in either case
\[
 N_h L_-/16\ge L_-2^{u-4}
             = L_-2^{a'+g/2}\ge L2^{g/2}.
\]
The heavy-measure input supplies the required subfamily with this
mass, pointwise bound one and zero leakage. We have $1\le i\le\rho$,
$Lr<2\le8$, $g\ge\max(64,16a')$ and
$L\le L_-2^{a'}\le L_-2^{g/16}$. The target satisfies the
lower-start bounds, and $Y<L\le T$. Thus the jump applies with
the specified starting index, fraction and cost bound. Its
successful output gives (V) or (Jp), since the price $c\lambda$
has $L2^{(c\lambda)/c}=L2^\lambda\ge L_{i+1}$.

The remaining volume alternative is a true $z\in E_j$ with
$|\Pi(z)|\ge L2^{j/4}$. On a long level
$T\le L2^\lambda\le L2^{j/32}\le|\Pi(z)|\le|X_z|$.
By \eqref{endgame:eq:high} this set passes, so
$\delta(X_z)\ge h(|X_z|)\ge h(T)$ by monotonicity of $h$.
Closedness in $U$ gives $r_{X_z}\ge0$, whence $p(X_z)\ge h(T)$.
This gives (Jp) directly. On a short level each of the three
volume alternatives supplies a true high atom whose proposed
set reaches $h(B)$ by \eqref{endgame:eq:high}.

\subsection{List sizes and bit complexity}

We first bound all the lists without assuming a correct call.
The choices of $D,k,k_0,b,G_e,J,j_1$ are computable from the
table and the input in polynomial time, since $B\le n$ and
$h(B)=B\beta-S(B)$. All closures, the allocation, source flows,
source assignment and first-visit lists have polynomial bit
complexity in $\ell$. For $2^j\le n^4$ the thresholds in $E_j$
have $4j\le16\log n$. If $2^{j_0}>n^4$, then $j_0>H_a$ and
$E_{j_0}=\mathcal H$, since $\mathsf D_{H_a}=\mathcal A$ and
every allocation successor used in $E_{j_0}$ is high. Thus the
base list also takes polynomial time.

The first lists have the counts in \eqref{endgame:eq:first-count}.
For the centre construction $\kappa_y\le r$ gives
$N\le1+|\mathcal D|(K+1)$. By \eqref{endgame:eq:base},
\eqref{endgame:eq:first-count} and \eqref{endgame:eq:levels},
\begin{equation}\label{endgame:eq:alphabet}
 |\mathcal D|\le2^{10j_0+9}\le2^{G_e},\qquad
 N\le2^{11j_0+11},\qquad
 Q\le2\max(1000N,10^7k)\le2^{G_e}.
\end{equation}
Hence $\log L_w\le40104G_e$.

For each centre, each of at most $|\mathcal H|2^b$ scans takes
at most $|S|$ decisions, with at most $|S|$ closure tests per
decision and a final check of the unprocessed list. The laws
for a fixed $y$ have at most $(|\mathcal H|+1)2^b$ outcomes per
vertex before merging equal lists. Thus all committees,
probabilities, updates and flags at a centre are computed in
time polynomial in $n,|\mathcal N|,2^b$ and the data length.
Only levels up to $H_h$ are used, regardless of $J$.
For fixed $y$, \eqref{endgame:eq:committees} bounds the early union by
$258\cdot2^{10J+1}$. Over all centres we obtain
\begin{equation}\label{endgame:eq:flag-counts}
 \begin{split}
 |\mathcal H_0|&\le2^{2G_e}|\mathcal N|\,258\cdot2^{10J+1},\\
 |\mathcal M_j|&\le2^{2G_e}|\mathcal N|,\qquad
 |M|\le258\cdot2^{10j}\quad(M\in\mathcal M_j),\\
 \#\{\text{scan updates at }j\}
      &\le2^{2G_e}|\mathcal N|\,258\cdot2^{10j}.
 \end{split}
\end{equation}
The committee lists are empty for $j>H_h$.

Write $\mathcal X$ for the list of sets in \eqref{endgame:eq:trial}.
By \eqref{endgame:eq:cand} with $N_E=2^b$,
\begin{equation}\label{endgame:eq:recovery-counts}
 \begin{split}
 |\mathcal X|
 &\le2^{2G_e}(j_1+1)
       \bigl(1+\mathrm e^{k_0}2^{4k_0+4(b+j_1)}\bigr),\\
 \#\{\text{recovery updates at }j\}
 &\le2^{2G_e}\bigl(1+\mathrm e^{k_0}2^{4k_0+4(b+j)}\bigr).
 \end{split}
\end{equation}
The recovery input has length polynomial in the explicit data and
$2^b$. Only $j\le j_{\rm top}$ are processed, and
$2^{j_{\rm top}}\le512n2^{k_0}$. Thus the enumeration time bound
in \eqref{endgame:eq:cand}, with $k_0\le b$, gives time
$2^{O(b)}$ times a fixed polynomial in $n$ and the data length
per centre. The centre, scan and recovery constructions together
take at most
\[
 2^{c_e(G_e+b)}\operatorname{poly}
       \bigl(n+|\mathcal D|(K+1)+\ell\bigr)
\]
bit operations for an absolute $c_e$. The estimates before
\eqref{endgame:eq:alphabet} use $Q\le2\max(1000N,10^7k)$ and $k\le b$,
so this time estimate holds also for the free levels $J,j_1$.
Their binary representations are used only for the comparisons
with the available levels. In the move this part runs only when
$G_e+b\le\mathrm{cap}$, and $|\mathcal D|\le n$,
$K+1\le2^{w+2}\le8n$.

For a long level in either family we have
$T\le L2^\lambda\le Y2^{a'+\lambda}$. Hence
$\lceil\log(T/Y)\rceil\le a'+\lambda\le2\lambda$ and
\[
 N_*\le2^{34}(10+2\lambda)<2^{37}\lambda .
\]
The first-family measure count is at most
$2^{14j+10}\le2^{686\lambda+10}$ by \eqref{endgame:eq:lambda-a}.
The second-family count is at most
$258\cdot2^{10j}\le2^{120\lambda+9}$ by \eqref{endgame:eq:lambda-b}.
In particular \eqref{endgame:eq:jump-size} gives
$\Gamma\le2^{(2^{38}+696)\lambda}$. Each call therefore returns
at most $2^{2^{45}\lambda}$ sets and costs at most
$2^{2^{45}\lambda}$ times a fixed polynomial in its input length.
The actual input to a call has polynomial length in $\ell$, since
its measure list is indexed by a subset of the atoms.

We collect the counts at a fixed price $p\ge1$. The proposals at
$j_0$, the first-visit updates and the short first-family levels
contribute respectively at most $2^{14p+10}$,
$258\cdot2^{10p}$ and $2^{14p+10}$ children. For long first-family
levels with $c\lambda=p$ there are at most $32$ choices of $j$.
Including the large principals with the jump outputs gives at
most $2^{2^{45}p/c+6}$ children in total.

At $p=p_e$, \eqref{endgame:eq:flag-counts} and \eqref{endgame:eq:alphabet} give
$|\mathcal H_0|\le2^{23G_e+10b+19}$. Using
$\mathrm e^{k_0}\le2^{2k_0}$ and $j_1+1\le2^{j_1}$ in
\eqref{endgame:eq:recovery-counts} gives
\[
 |\mathcal X|\le2^{2G_e+5j_1+6k_0+4b+1}
 \le2^{12G_e+30b+1001}\le2^{33p_e}.
\]
Here $j_1=2(k_0+b)+200+2G_e$ and $k_0\le b$.
Together these two lists give at most $2^{53p}$ children.
The centre updates at price $G_e$ number at most $2^{40104p}$.
For scan updates $p>J\ge2G_e$, so their number is at most
$2^{3G_e+18+10p}\le2^{12p+18}$. For recovery updates
$p>j_1\ge2G_e+2b+2k_0$ gives the bound
$2^{2G_e+6k_0+4b+4p+1}\le2^{10p+1}$.
These are the two places where the raised free levels pay for
the preceding choices.

The short second-family levels contribute at most $2^{12p+18}$
children by the committee count in \eqref{endgame:eq:flag-counts}.
For long second-family levels with $c\lambda=p$ there are at most
eight choices of $j$ and at most
$2^{2G_e}|\mathcal N|\le2^{18\lambda+9}$ jump calls per level,
using \eqref{endgame:eq:lambda-b}. Thus these levels contribute at most
$2^{(2^{45}+18)p/c+12}$ children.
For $c\ge2^{24}$ we have $2^{45}/c\le2^{21}$.
Summing the preceding bounds gives at most
$2^{2^{21}p+40104p+22}\le2^{2^{22}p}\le2^{cp}$ children.
All guide proposals satisfy \eqref{endgame:eq:update} or the rounded
guide conclusion of the centre input. The retained prices are
positive integers at most $\mathrm{cap}$.

There are at most $4\log n+1$ first-family volume levels and at
most $H_h\le1+\log n$ second-family levels. A jump is run only
when $\lambda\le\mathrm{cap}/c$. Thus the jump time bounds,
including the multiplicity $2^{18\lambda+9}$ in the second
family, and the centre time bound give total bit complexity at
most $2^{c_6\,\mathrm{cap}}\ell^{c_6}$ for an absolute $c_6$.
In comparing prices the fixed multiplier $c$ may be truncated
at $\mathrm{cap}+1$. All computations are deterministic rational
or integer computations on the table and the other inputs.
Taking $c_*=\max(2^{36},\lceil c_6\rceil)$ proves the asserted
bounds on every input.

\subsection{The prices in a correct call}

Assume \eqref{endgame:eq:weak} and put $\Lambda=1+\log n$. The initial
tests on the input succeed, since $A$ passes and is a proper
subset of $U$. We check that the cap permits all the proposals
needed in the proof. The violation gives $d_0<h(m)\le h(n)$.
By the scale estimate,
$D\le B(h(n)-h(B))<16\Lambda$. Also $a',w\le\Lambda$, so
\[
 j_0\le197\Lambda,\qquad k\le73+72D<1225\Lambda,\qquad
 b\le k_0+k<2^{35}\Lambda .
\]
It follows that $G_e\le12j_0+k+40\le3629\Lambda$ and
$p_e<2^{36}\Lambda\le\mathrm{cap}$. In particular the centre
construction runs. Both committee heights are at most $\Lambda$,
the first-family volume levels satisfy $j\le4\Lambda$, and
$j_{\rm top}\le k_0+9+\Lambda\le2^{36}\Lambda$.
The long prices satisfy $c\lambda\le cj/32\le c\Lambda$ in the
first family and $c\lambda\le cj/8\le c\Lambda$ in the second.
Hence none of the relevant proposals is removed by the cap.

For the progress prices, $j_0\le80(2+a'+w)\le80I_i$.
On a short level $\lambda<\log(L_{i+1}/L)\le I_i-2-a'$.
Substituting in \eqref{endgame:eq:lambda-a} gives $j\le32I_i$, and
\eqref{endgame:eq:lambda-b} gives $j\le8I_i$ in the second family.
Finally \eqref{endgame:eq:levels} and $k\le73+72D$ give
\begin{equation}\label{endgame:eq:final-price}
 \begin{split}
 p_e&\le960I_i+41+(2\cdot10^7+3)(73+72D)+8D
          \le2^{31}(I_i+D),\\
 4D+1+k_0&\le4D+1+(2\cdot10^7+1)(73+72D)
          \le1460000074(1+D).
 \end{split}
\end{equation}
The first estimate uses $I_i\ge2$.

If a tested set violates, we have (V). Every true high atom in
$E_{j_0}$ or $\mathcal H_0$ gives (Exp) by \eqref{endgame:eq:high} at
price $j_0$ or $p_e$. The volume alternatives of
Claim~\ref{endgame:claim:profile} and Claim~\ref{endgame:claim:flags} give (Exp)
on short levels and (V) or (Jp) on long levels by the two charges
above. The gains available at the first visits, the centres, the
scan and recovery are respectively $j/4$, $G_e/16$, $j/8$
and $j/64$ at prices $j,G_e,j,j$. Each gives (Gd).
In the absence of these alternatives, Claim~\ref{endgame:claim:profile}
and \eqref{endgame:eq:near} supply the centre to which
Claim~\ref{endgame:claim:flags} applies. Exact recovery then gives
\eqref{endgame:eq:remainder}. Its tested set passes, and its child of
price $p_e$ satisfies (Exp) by \eqref{endgame:eq:final-price}.
This proves the guarantee under \eqref{endgame:eq:weak}.

It remains to check the expensive plateau hypotheses. Under
\eqref{endgame:eq:expensive}, $r>0$ and $D/B<r/C_0\le r/2$.
By \eqref{endgame:eq:plateau} and $\delta(A)\ge h(L)$,
\[
 r\le d_0-h(B)+h(B)-h(L)<D/B+1/L<r/2+1/L .
\]
Thus $Lr<2$ and $r<2/L\le1/2$. Since
$\xi\ge1/(L(L+B))\ge1/(2LB)$, we get
$8r/\xi<32B\le m$. These are precisely the remaining conditions
of \eqref{endgame:eq:weak}.

Consequently, for every rational $C_0\ge1460000074$, all integers
$L_{\min}\ge4$, $\mu_T\ge32$ and $c\ge c_*$, the move has the
required bounds of $2^{c\,\mathrm{cap}}\ell^c$ bit operations
and $2^{cj}$ children of price $j$. In a correct call with
$\mathrm{cap}\ge c(1+\log n)$,
$h(L_i)\le\delta(A)$, $h(B_i)>\delta(A)+r_A/4$,
$B_i r_A>C_0(1+D_i)$, $L_i\ge L_{\min}$ and
$m\ge\mu_T B_i$, it gives (V), (Gd), (Jp) with starting scale
$L_i$, or an admissible child $(X,P,j)$ with
\[
 j\le c(I_i+D_i),\qquad
 \delta(X)\ge h(B_i)\quad\text{or}\quad
 B_i r_X\le C_0(1+D_i).
\]
This is $\mathrm{EXP}(c,c,C_0,L_{\min},\mu_T)$.
\end{proof}

\section{Harmonic steps and the uniform table search}\label{large:sec:harmonic}\label{sec:tech-large}

\subsection{Prices at an upper scale}

The harmonic call has two different price bounds. A proportional decrease
of the residual must be paid for at the current upper scale. A gain in
volume can also be charged for the distance to the next lower.

\begin{notation}\label{large:notation:harmonic}
Write \(V=V(G)\), \(n=|V|\), and take the record table of an irrational
\(1<\gamma<2\). For the local searches \(n\ge2\) and
\(\beta=r(n)=p^*/d\) with \(d\ge2\). We use the final-slope notation
\(\delta(X)=\beta|X|-e(X)\), \(h(s)=\beta s-S(s)\) and
\(C(R)\) for the largest minimizer of \(\delta\) over supersets of \(R\).
A set is closed if \(C(A)=A\), and passes if it does not violate its
inequality.

On a correct branch \(U\) is an extremal violation, minimizing \(\delta\)
and then maximizing cardinality. The guesses are \(m=|U|\) and
\(d_0=\delta(U)\), and \(A\subseteq U\) is nonempty, closed and passing.
Put \(W=U\setminus A\), \(V'=V\setminus A\) and
\[
 c(X)=\delta_A(X)=\beta|X|-e(X)-e(A,X),\qquad
 r_Y=d_0-\delta(Y),\qquad p(Y)=\delta(Y)+r_Y/16 .
\]
At index \(0\le i\le\rho\) write
\[
 B=B_i=q_{2i+1},\quad p^+=p_{2i+1},\quad L=L_{i+1},\quad
 M=M_i=(p^+-B\beta)^{-1},\quad r=r_A,\quad K=Br .
\]
All logarithms are binary. Put \(t=1+\log n\),
\(\lambda=\lambda_i^+=\lceil\log(L/B)\rceil\) and
\(D_i=B\max(0,d_0-h(B))\). The guide \(P\) is a probability on \(V\)
in positive multiples of \(1/(16n)\), with
\(\Phi_U(P)=m^{-1}\sum_{x\in U}\log(1/P(x))\).
Only the guesses, the anchor and the guide are supplied to the search.
\end{notation}

We use the final-slope arithmetic and extremal closure results of Section~\ref{sec:tech-base}. The
scales and convergents are computable from the table in polynomial time,
\(L_0=1\), \(L_{\rho+1}=d\le n\), and \(B<L\le M\).
For \(i<\rho\) the strict inequality follows from
\(q_{2i+2}=a_{2i+2}q_{2i+1}+q_{2i}\), the convergent recurrence
\cite{Khi64}. At the last upper it is the strict last inequality of the
scale list. The function \(h\) is nondecreasing, and a nonempty \(X\)
violates precisely when \(\delta(X)<h(|X|)\). Closure is monotone,
idempotent and polynomial-time computable. It preserves containment in
\(U\). Every proper extension of a closed set has strictly larger
predimension. Thus \(A\subsetneq U\), \(r>0\) and \(c(W)=r\).
The half-loss bound gives \(|W|\ge m/2+1\).

\begin{defn}[Weak move bounds]\label{large:defn:weak}
Write \(b\) for the integer price cap and \(\ell\) for the bit length
of the move input \((G,r(1..n),m,d_0,A,P,i,b)\).
A raw procedure lists tested sets and triples \((Y,P',j)\).
A pre-child has \(Y\subseteq V\), a guide \(P'\) and integer \(j\ge1\).
It is a child if \(j\le b\). It is admissible if \(P'=P\) and \(Y\)
is closed and passing with \(A\subseteq Y\subseteq U\).

For a positive integer \(s\) the weak bounds are time at most
\(2^{sb}(n+\ell+2)^s\) in deterministic bit operations and at most
\(2^{sj}\) children of each price \(j\). On each promised correct input
with \(b\ge st\), some member of a fixed finite collection of procedures
must meet both bounds and give a required outcome. The common outcomes,
with jump constant \(a>0\), are
\begin{enumerate}
\item a violation among the tested sets or the sets of pre-children,
\item a pre-child \((A,P',j)\) with
      \(\Phi_U(P')\le\Phi_U(P)-j/s\),
\item an admissible child \((Y,P,j)\) and \(X\in\{L_i,B_i\}\) with
      \(X2^{j/a}\ge L\) and \(h(T)\le p(Y)\), where \(T\) is the
      largest listed lower at most \(X2^{j/a}\).
\end{enumerate}
The harmonic call also allows an admissible pre-child satisfying either
\begin{align}
 r_Y&\le(1-1/s)r,\qquad j\le s(1+K),
                 \label{large:eq:rank}\\
 |Y|&\ge |A|+L/s\ \text{ or }\ h(L)<p(Y),\qquad
                 j\le s(1+K+\lambda).
                 \label{large:eq:volume}
\end{align}
We call these the rank and volume outcomes.
\end{defn}

For rational \(C_0>0\), the normal and early promises of
\(\mathrm{HARM}^{-}(s,a,C_0,L_{\min},\mu_T)\) are, respectively,
\begin{align}
 h(B)&\le\delta(A)+r/4,\qquad h(L)\ge\delta(A)+r/8,
                                                    \label{large:eq:normal}\\
 h(L_i)&\le\delta(A),\qquad h(B)>\delta(A)+r/4,\qquad
 K\le C_0(1+D_i),\qquad L_i\ge L_{\min},\quad m\ge\mu_T B .
                                                    \label{large:eq:early}
\end{align}
Both give \(h(L)\ge\delta(A)+r/8\). The routing argument will need only
half this margin.

\subsection{Routing a second origin}

A single packet system suffices for all sources. The network used to
route the second origin depends on whether the residual is below
\(1/2\).

We use the residual network results of Section~\ref{sec:tech-base} for a closed \(A\) with
\(V'\ne\varnothing\). The vertex network on \(V'\) with sink \(\ast\)
has outgoing cut capacity \(c(X)\) for every \(X\subseteq V'\).
For \(0<r<1/2\) put \(R(v)=C(A\cup\{v\})\setminus A\).
The atoms are the classes of equal \(R(v)\) on
\(R_0=\{v\in V'\mid c(R(v))\le r\}\).
The principal \(R_y\) of an atom \(y\) is its common closure difference.
An ideal contains the principal of each of its atoms and is a union of
atoms. On a correct branch \(W\) is an ideal. Write
\(\kappa_y=\beta|y|-e(y)-e(y,A\cup\operatorname{Pred}(y))\), where
\(\operatorname{Pred}(y)=R_y\setminus y\).
An atom is light if \(\kappa_y>0\) and
\(|y|<\theta=B/(8K+8)\), and heavy otherwise.

We use the direct allocation and atomic routing results of Section~\ref{sec:tech-atoms}. Fix one
polynomial-time allocation \(f_{yz}\) from positive atoms to negative
successors, exhausting each demand \(-\kappa_z\) and using at most
\(\kappa_y\) at \(y\). The atomic network has arcs of capacity \(f_{yz}\),
the unused positive capacity goes to \(\ast\), and each heavy atom has
an arc of capacity \(2+2\sum_y|\kappa_y|\) to each strict predecessor.
The cut of an ideal \(I\) has capacity \(c(I)\). A light atom has
\(B\kappa_y\ge7/8\) and outgoing capacity \(\kappa_y\).
If \(h(L)\ge\delta(A)+r/16\) and a supply \(\sigma\) satisfies
\[
 \sigma(\mathcal X)\le (r/16)\min(1,|\bigcup\mathcal X|/M)
 \quad\text{for every set of atoms }\mathcal X,
\]
the routing algorithm sends all the supply to \(\ast\) or returns an
ideal \(I\ne\varnothing\) with \(A\cup I\) violating.

\begin{lem}[Packet routes]\label{large:lem:packet}
For a closed anchor with \(V'\ne\varnothing\) and rational \(r>0\),
one can compute origin probabilities \(P_x\) on \(V'\cup\{\ast\}\),
\(x\in V'\), with \(P_x(X)\le\min(1,2|X|/M)\) for \(X\subseteq V'\).
Routing either returns a set for testing or gives each \(x\) a
sub-probability \(\Pi_x\) on simple routes to \(\ast\) in the atomic
network for \(r<1/2\) and in the vertex network for \(r\ge1/2\).
The mass starting at a node \(y\) is \(P_x(y)\), interpreting an atom
as a vertex set. For every arc \(e\),
\[
 \Pi_x(\text{route uses }e)\le 32\operatorname{cap}(e)/r .
 \tag{*}\label{large:eq:domination}
\]
The computation takes time polynomial in
\(n+p^++d+\operatorname{bitlen}(r)\).

On a correct branch with \(h(L)\ge\delta(A)+r/16\), every routing
failure returns a violation. Moreover
\[
 \sum_{x\in W}P_x((V'\setminus W)\cup\{\ast\})\le3MK .
 \tag{**}\label{large:eq:leakage}
\]
If \(m\ge48MK\), at least \(m/4\) sources \(x\in W\) have
\(P_x(W)\ge3/4\).
\end{lem}

\begin{proof}
Put \(k_v=p^+-B\deg_A(v)\). Closedness gives
\(\deg_A(v)<\beta\), so \(k_v\ge1\). Assign \(B\) units of each edge
of \(G-A\) to its ends, with capacity \(k_v\) at \(v\). The cut test
for this assignment is
\begin{equation}\label{large:eq:orientation}
 \sum_{v\in X}k_v-Be(X)
 =p^+|X|-B(e(A,X)+e(X))=Bc(X)+|X|/M\ge0 .
\end{equation}
In the bipartite flow network the source supplies \(B\) to each edge
node, which has capacity \(B\) to either end. Moving an edge node
with an end outside the source side to the sink side does not increase
the cut. Thus \eqref{large:eq:orientation} bounds every cut below by
\(B|E(G-A)|\). Integral maximum flow \cite[Chapter~I, Theorem~5.1 and Corollary~5.3]{FF62} gives shares
\(x_{u,e}+x_{v,e}=B\) for \(e=uv\).

Put \(x_{u,e}\) arcs from \(u\) to \(v\) for each ordered choice of
ends and \(k_v-\sum_e x_{v,e}\) arcs from \(v\) to \(\ast\).
In the outgoing cut of \(X\) the shares of crossing edges cancel
against the corresponding deductions at their tails. Each internal
edge deducts \(B\). Hence the cut size is the left side of
\eqref{large:eq:orientation}.

We use the packet theorem of Section~\ref{sec:tech-flows} with integers \(d\) and \(p^+d-Bp^*>0\),
whose ratio is \(M\). The cut excess over \(|X|/M\) is \(Bc(X)\).
The theorem gives centers \(z_j\), masses \(1/2\le h_j\le1\) and a
transport plan \(\tau(o,j)\) with column sums \(h_j\), row sums \(1/M\)
on \(V'\) and remaining row sum
\(\lceil|V'|/M\rceil-|V'|/M\) at \(\ast\).
The mass \(\operatorname{dis}(X)\) of pairs with exactly one of
\(o,z_j\) in \(X\) is at most \(3Bc(X)\).

Choose a packet from \(x\) and draw a fresh origin from its column.
Writing \(\tau(X,j)=\sum_{o\in X}\tau(o,j)\), this gives
\[
 P_x(o)=\sum_j M\tau(x,j)\frac{\tau(o,j)}{h_j}.
\]
The weights \(M\tau(x,j)\) sum to one. Each column gives \(X\)
probability at most \(2|X|/M\), since \(\tau(X,j)\le |X|/M\).
For \(Y=(V'\setminus W)\cup\{\ast\}\), summing over \(x\in W\) gives
\[
 \sum_{x\in W}P_x(Y)
 =M\sum_j\frac{\tau(W,j)\tau(Y,j)}{h_j}
 \le M\left(\sum_{z_j\notin W}\tau(W,j)
             +\sum_{z_j\in W}\tau(Y,j)\right).
\]
In each summand we bounded the factor on the side of the center by
\(h_j\). The parenthesis is \(\operatorname{dis}(W)\), proving
\eqref{large:eq:leakage}. Fewer than \(12MK\) sources in \(W\) lose more
than \(1/4\). The half-loss bound now gives the asserted \(m/4\).

For routing, supply \((r/32)P_x(y)\) at each node \(y\) of the chosen
network other than \(\ast\). In the atomic case the origin bound gives
the required supply inequality on every union of atoms. Use the fixed
allocation for every source.

For the vertex case we need a lower bound for every nonempty
\(X\subseteq V'\) with \(A\cup X\) passing. Write \(l=|X|\).
If \(c(X)<r/16\), then
\(h(l)\le\delta(A)+c(X)<h(L)\), so \(l<L\).
The integer \(e(X)+e(A,X)=\beta l-c(X)\) is strictly below
\(\gamma l\). Consequently \(\beta-r(l)\le c(X)/l\).
Monotonicity of the records gives
\[
 r/16-c(X)\le h(L)-h(l)
     =\sum_{j=l+1}^L(\beta-r(j))\le (L-l)c(X)/l .
\]
Together with the case \(c(X)\ge r/16\), this proves
\(c(X)\ge(r/16)\min(1,l/M)\).
Add a source with arcs of the prescribed supplies to the vertices.
A deficient minimum cut with vertex part \(X\) would give
\(c(X)<(r/32)P_x(X)\). Such an \(X\) is nonempty, and the lower bound
excludes \(A\cup X\) passing. In either network test the returned
set against the table.

On success the supply arcs are saturated. Cancel cycles and decompose
the remaining flow into simple source-to-sink paths
\cite[Theorem~3.5]{AMO93}. The source arcs retain their flows.
Removing the source and dividing path weights by \(r/32\) gives the
claimed starting masses and \eqref{large:eq:domination}. The total is
\(P_x(R_0)\) or \(P_x(V')\), respectively.
The multigraph has at most \(p^+n\) arcs and the packet parameters
sum to at most \(d+p^+d\). The rational flow computations
\cite{EK72} and the decompositions, with at most one path per arc
after cycle cancellation, have polynomial bit complexity in the
stated parameters.
\end{proof}

\subsection{The large-volume move}

The first exit from \(W\) gives a useful witness at a vertex. In the
atomic network a light atom may pay most of its capacity to successors
in \(W\). We use these payments to name the exit.

\begin{prop}[The large-volume move]\label{large:prop:large}
For each rational \(C_0>0\) there is an integer \(a_0\) such that,
for every integer \(a\ge a_0\), a deterministic procedure using only
the table has the following properties.
\begin{enumerate}
\item On the binary inputs with reduced \(d_0\) and integer guide
coordinates \(16nP(v)\), it runs within \(2^{ab}(n+2)^a\) bit
operations. Its children and slot outputs together number at most
\(2^{aj}\) at each price \(1\le j\le b\).
\item On a correct branch with \(m>1000MK\), \(b\ge at\), and
\eqref{large:eq:normal} or \eqref{large:eq:early}, it gives a common outcome of
Definition~\ref{large:defn:weak} with \(s=a\) and jump base \(B\), a rank
child as in \eqref{large:eq:rank}, or an admissible child with
\(|Y|\ge |A|+L\) at price at most \(a(1+K+\lambda)\).
The remaining possibility is a slot output \((A,P,j_E,P_e)\) with
\[
 j_E\le a(1+K+\lambda),\qquad P_e(W)\ge3/4,\qquad
 P_e(X)\le\min(1,|X|/M)\quad(X\subseteq V').
\]
The last two lower bounds on \(L_i,m\) in \eqref{large:eq:early} are
unnecessary here.
\end{enumerate}
\end{prop}

\begin{proof}
Put \(C'_0=\max(1,C_0)\) and fix
\[
 J=16384,\qquad \eta=\frac{3}{512J},\qquad
 C_\pi=32,\qquad \nu=\frac{\eta}{4352\cdot32},\qquad
 e_V=\lceil7/\nu\rceil .
\]
Let \(c_X\) be the time constant of the paired visible-exit lemma
for \(\eta,C_\pi\). Take \(a_0\) at least
\[
 \max\left\{2^{50},e_V+4,c_X+4,
       \frac{8192C'_0+834}{\eta\nu},
       2^{14}\cdot18C'_0,\,2000C'_0\right\},
\]
increasing it to absorb the fixed polynomial costs below.

\paragraph{The initial tests and the two cutoffs.}
Reject an invalid index, \(b=0\), \(m\notin[1,n]\), an invalid guide,
or an anchor which is not closed and passing, equals \(V\), or has
\(r\le0\). Require the denominator of \(d_0\) to divide \(d\) and
\(|d_0|\le4n^2\). Read at most
\(\lceil\log(4n^3+1)\rceil+1\) bits per numerator or denominator of
\(d_0\) and \(\lceil\log(16n+1)\rceil\) bits per guide coordinate,
rejecting longer entries. These tests retain the correct guesses since
\(d_0=\beta m-e(U)\) and the guide integers sum to \(16n\).
Put
\[
 Q=\lceil16(1+K)\rceil,\qquad
 g_0=1330+16\lambda+3\lceil K\rceil+
 \begin{cases}
 0&r<1/2,\\
 2\lceil\log B\rceil&r\ge1/2 .
 \end{cases}
\]
Stop if \(Q>b\) or \(g_0>b\). Throughout, retain only outputs of
positive price at most \(b\).

We use the paired visible-exit price estimates of Section~\ref{sec:tech-visible}. Under
\eqref{large:eq:normal}, \(K<16t\), and under \eqref{large:eq:early},
\(K\le C'_0(9+8\log n)\). Hence \(K\le16C'_0t\),
\(\lambda\le t\), \(Q\le17+256C'_0t\), and
\(g_0\le2000C'_0t\). Both cutoffs fit. Run
Lemma~\ref{large:lem:packet}, returning a tested violation upon failure and
stopping if the returned set passes. On a correct branch the latter
case is excluded. On success there is a set \(F\subseteq W\) of at
least \(m/4\) sources with \(P_x(W)\ge3/4\), since \(m>1000MK\).

\paragraph{Lists and witnesses.}
The labels are the atoms when \(r<1/2\) and the vertices of \(V'\)
otherwise. Stop if the label set is empty. On a correct branch it
contains the nonempty set \(\mathcal W\) of labels in \(W\).
Give sources in \(A\) the empty list. For all other sources put the
missing mass \(1-|\Pi_x|\) on the empty list. A vertex route lists its
vertices in order, omitting the sink.

We use successor renaming of Section~\ref{sec:tech-atoms} in the atomic network. For each light \(y\)
partition \([0,1)\) into successive intervals of lengths
\(f_{yz}/(2\kappa_y)\) for its positive payments and a final interval
of the remaining length. With the same uniform \(u\) throughout a
route, give \(y\) the name \(z\) on the corresponding interval and
its own name on the last interval. Heavy atoms keep their names.
Delete all occurrences of each name after its first. The common
refinement of the intervals has at most one more cell than there are
arcs. Taking the product of route weights with cell lengths computes
the finite rational laws exactly. A label \(z\) can be named only
from its principal \(R_z\).

For the analysis consider the initial segment of the route in
\(\mathcal W\). In the named list take the prefix of entries whose
first occurrence comes from this segment. An empty segment has no
witness. At a vertex the witness is the last vertex of a nonempty
segment. At an atom let \(y\) be its last member and put
\[
 \tau_y=\sum_{z\in\mathcal W}f_{yz},\qquad
 T_0=\{y\in\mathcal W\mid y\text{ light},\ \tau_y<\kappa_y/2\},
\]
where the sum is needed only for light \(y\). A heavy \(y\) witnesses
itself. A member of \(T_0\) witnesses itself if it keeps its name.
Any other light \(y\) gives a witness when its name is a successor
in \(\mathcal W\), in which case that successor is the witness.
In the remaining cases the witness is absent.

For a nonempty segment the success probability is at least \(1/4\).
A light atom keeps its name with probability at least \(1/2\), and
outside \(T_0\) it names a true successor with probability
\(\tau_y/(2\kappa_y)\ge1/4\). Every successful name occurs in the
specified prefix, including when it appeared earlier. The possible
witnesses form the set \(T\) of heavy atoms in \(\mathcal W\) together
with \(T_0\). In the vertex case take \(T=\mathcal W\) and
\(T_0=\varnothing\).

Let \(\omega(y)\) be the outgoing capacity at \(y\) across the cut of
\(\mathcal W\), divided by \(r\). The cut has capacity \(c(W)=r\),
so \(\sum_y\omega(y)=1\). Each \(y\in T_0\) contributes
\((\kappa_y-\tau_y)/r>7/(16K)\), giving \(|T_0|<16K/7\) in the
atomic case. Write \(w(z)\) for the sum over \(y\) of \(\omega(y)\)
times the probability that the witness rule at \(y\) gives \(z\).
Then \(\sum_{z\in T}w(z)\le1\). A route ending its initial segment at
\(y\) uses an arc leaving the cut there. By \eqref{large:eq:domination} and
independence of \(u\), the probability of witness \(z\) is at most
\(32w(z)\). For \(x\in F\) the total success probability is at least
\(P_x(W)/4\ge3/16\).

A false entry of the prefix requires a light atom to name an outside
successor. The mass of routes visiting \(y\) is at most
\(32\kappa_y/r\), by summing \eqref{large:eq:domination} over its outgoing
arcs. The expected number of false entries is therefore at most
\[
 \sum_{\substack{y\in\mathcal W\ \mathrm{light}\\z\notin\mathcal W}}
 \frac{32\kappa_y}{r}\frac{f_{yz}}{2\kappa_y}
 \le \frac{16c(W)}r=16 .
\]
It is zero for vertex lists. These estimates include the missing
mass, on which the prefix is empty and the witness absent.

\paragraph{Committees and the guide price.}
We use the committee lemma for lists with a hidden true prefix of Section~\ref{sec:tech-rank}.
For \(C=32\) it requires \(J\ge512C\), \(g_0\ge96\),
\(2^{g_0-1}\ge256C\), \(2^{g_0}\ge4(K'+1)\), and
\[
 4g_0\ge8+\log(3072C)+64C\log6 ,
\]
where \(K'=16K/7\) for atoms and zero for vertices.
The term \(3\lceil K\rceil+1330\) gives the exponential bounds.
Since \(3^{41}<2^{65}\), we have \(2048\log6<5295\), and
\(\log98304<17\), so \(4g_0\ge5320\) suffices.

Let \(H\) be the least positive integer with \(2^H\) at least the
number of labels. The lemma computes committees \(\mathcal D_g\),
\(1\le g\le H\), and first levels \(\operatorname{lev}(z)\), with
\[
 |\mathcal D_g|\le258\cdot2^{10g},\qquad
 |\mathcal D_{\le g_0}|\le516\cdot2^{10\min(g_0,H)} ,
\]
where \(\mathcal D_{\le g_0}\) is the union through \(\min(g_0,H)\).
Put \(\psi_x(z)\) equal to \(1/J\) times the probability that \(z\)
is among the first \(J\) members of this union in the list of \(x\).
These are sub-probabilities.

For a first level \(h>g_0\) of \(z\), let \(q_x\) be the probability
that \(z\) occurs with fewer than \(2^{h-1}\) members of
\(\mathcal D_{h-1}\) preceding it. If \(Z=\sum_xP(x)q_x>0\), form
\(\operatorname{Upd}(P,z)\) by rounding
\((P(x)+P(x)q_x/Z+1/n)/3\) down to multiples of \(1/(16n)\) and
adding the deficit at the first coordinate. List this guide at \(A\)
with price \(\lfloor ah/1024\rfloor\).
The lists, probabilities and updates are computed in polynomial time.

The prefix estimates just proved are the witness hypotheses of the
committee lemma on \(F\subseteq U\). Its alternatives give one of the
following.
\begin{enumerate}
\item At least \(|F|/128\ge m/512\) sources in \(F\) satisfy
      \(\psi_x(\mathcal W)\ge\eta\).
\item Some \(g_0\le g\le H\) and \(x\in F\) have probability at least
      \(2^{-g/8}\) of seeing \(2^{g-1}\) distinct members of
      \(\mathcal D_g\cap\mathcal W\) in the prefix.
\item Some \(g_0<g\le H\) has
      \(|\mathcal D_g\cap(T\setminus T_0)|\ge2^{g-1}\).
\item Some first level \(h>g_0\) has a witness label \(z\) with
      \(w(z)\ge2^{-2h}/1024\), \(Z>0\) and guide drop at least
      \(h/1024\). At least \(|F|/512\ge m/2048\) of the sources in
      \(F\) increase their guide weight by a factor exceeding
      \(2^{6h-8}/98304\).
\end{enumerate}
The fourth alternative pays the assigned guide price.
For the first alternative we will also need, for every source and
label set \(\mathcal Z\),
\begin{equation}\label{large:eq:short-domination}
 \psi_x(\mathcal Z)\le32c(I_{\mathcal Z})/r,\qquad
 I_{\mathcal Z}=
 \begin{cases}
 \bigcup_{z\in\mathcal Z}R_z&r<1/2,\\
 \mathcal Z&r\ge1/2 .
 \end{cases}
\end{equation}
The left side is at most the probability of meeting \(\mathcal Z\)
in the list. Such a route meets \(I_{\mathcal Z}\) and subsequently
leaves it. Summing \eqref{large:eq:domination} over this cut proves
\eqref{large:eq:short-domination}, since a union of principals is an ideal.

\paragraph{Mass from heavy names and light visits.}
For each level compute the heavy family \(H_z/2\) for heavy
\(z\in\mathcal D_g\) and the light-stop family \(E_y\) for the set
\(\mathcal D_g^{\,l}\) of light members of \(\mathcal D_g\), using
the same allocation as for routing. Extend the measures by zero on
\(A\). In the vertex case use the single family of unit masses at
the members of \(\mathcal D_g\).

We use the heavy-atom and light-stop measure estimates of Section~\ref{sec:tech-atoms} at threshold
\(\theta=B/(8K+8)\), for which \(\theta\le d\) and
\(\theta r<1/8\). Each family has pointwise sum at most one.
The measures \(H_z/2\) with \(z\subseteq W\) are supported in \(W\)
and have mass \(\theta/2\) each. For a route probability dominated
by \(C\operatorname{cap}(e)/r\), let \(N\) count visits to
\(\mathcal D_g^{\,l}\) in the initial \(\mathcal W\)-segment.
The measures \(E_y\) with \(y\subseteq W\) receive mass at least
\(\theta\mathbb E[(N-1)_+]/(2C)\) from atoms in \(W\), supported
there, and at most \(\theta/2\) from outside atoms.

In the third committee alternative all the unexceptional witnesses
are heavy, or are vertices. In the second alternative the vertex
case gives \(|\mathcal D_g\cap W|\ge2^{g-1}\).
For atoms, if there are at least \(2^{g-2}\) true heavy names in the
committee, their measures have total at least \(2^{g-3}\theta\).
Otherwise the event in the second alternative requires at least
\(2^{g-2}\) light names. A light name can only be the original name
of a light atom visited in the initial segment. Hence
\(\Pi_x(N\ge2^{g-2})\ge2^{-g/8}\).

Here the route law may have total \(\tau=|\Pi_x|<1\).
Since \(x\in F\), \(\tau\ge3/4\). Apply the light-stop estimate to
\(\Pi_x/\tau\) with \(C=32/\tau\). The normalization cancels, giving
true mass at least
\begin{equation}\label{large:eq:light-mass}
 \frac{\theta}{64}(2^{g-2}-1)\Pi_x(N\ge2^{g-2})
 \ \ge\ \frac{\theta}{64}(2^{g-2}-1)2^{-g/8}.
\end{equation}
Thus either of the two many-label alternatives supplies a family
with a large true subfamily. The construction lists all families and
does not select the true subfamily.

\paragraph{The jump and the largest lower.}
We use the source-measure jump of Section~\ref{sec:tech-atoms} at an upper start. For a listed lower
\(B<T\le B2^{g/16}\), \(g\ge64\) and \(K\le\min(g,K_{\rm cap})\),
it suffices that a subfamily have sum \(E\le1\) pointwise on \(V'\),
\(E(W)\ge B2^{g/2}\) and \(E(V\setminus U)\le B2^{g/8}\).
For \(0<\sigma\le1/2\) the search then lists a violation or a closed
passing \(Y\) between \(A\) and \(U\) with
\(\delta(Y)+\sigma r_Y\ge h(T)\). For \(N_g\) input measures its
list size is at most \(101\Gamma^{100}\) and its time is
\(\Gamma^{101}\) times a fixed polynomial in the input length, where
\[
 \Gamma=\max(1,N_g4^{N_*}),\qquad
 N_*=2^{26}\lceil1/\sigma\rceil^2
       (2+\lceil K_{\rm cap}\rceil+\lceil\log(T/B)\rceil).
\]

For each \(g_0\le g\le H\) we have
\(3g\ge8(12+\log(K+1))\), since
\(3g_0\ge3990+9\lceil K\rceil\).
In the heavy and light cases the respective true masses are at least
\[
 \frac{B\,2^g}{64(K+1)},\qquad
 \frac{B\,2^{7g/8}}{4096(K+1)} .
\]
The second bound uses \eqref{large:eq:light-mass} and
\(2^{g-2}-1\ge2^{g-3}\). Both dominate \(B2^{g/2}\), since
\(2^{3g/8}\ge4096(K+1)\). Leakage is zero for heavy atoms and at
most \(\theta/2\le B2^{g/8}\) for light stops. In the vertex case
\(g\ge2\lceil\log B\rceil+2\), so the true unit masses give
\(2^{g-1}\ge B2^{g/2}\) with no leakage.

These estimates give the jump criterion already at \(T=L\), and
also at every listed lower up to \(B2^{g/16}\). Use the largest such
lower \(T_g\), with \(K_{\rm cap}=K\) and \(\sigma=1/16\).
For each family run the jump search when \(j_g=\lfloor ag/16\rfloor
\le b\). List every returned set \(Y\) for testing and as
\((Y,P,j_g)\). We have \(g\ge K\) and
\(g/16\ge\lambda+1\), so \(B<T_g\) and the index of \(T_g\) lies
between \(1\) and \(\rho+1\). The comparison defining \(T_g\) can be
made by taking sixteenth powers.
The guaranteed passing output satisfies \(h(T_g)\le p(Y)\).
The price rounding gives
\[
 B2^{j_g/a}\ge B2^{g/16-1/a}\ge B2^\lambda\ge L,\qquad
 B2^{j_g/a}\le B2^{g/16}.
\]
The largest listed lower at the paid radius is therefore at most
\(T_g\). Monotonicity of \(h\) gives the required jump outcome.

\paragraph{The short list and the two local prices.}
Whenever \(\mathcal D_{\le g_0}\ne\varnothing\), choose the least
vertex of each atom in this union, or the vertex itself in the vertex
case. Let \(\mathcal R\) be the representative set and transfer
\(\psi_x\) to a measure \(\pi_x\) on \(\mathcal R\), for every
\(x\in V\). The first committee alternative gives
\(\pi_x(W)\ge\eta\) for at least \(m/512\ge\eta m\) sources in \(U\).
The representative of an atom belongs to \(W\) precisely when the
atom does.

For \(X\subseteq W\) we claim \(\pi_x(X)\le32c(X)/r\).
This follows from total mass at most one if \(c(X)\ge r\), and
directly from \eqref{large:eq:short-domination} for vertices.
For atoms with \(c(X)<r\) put \(X'=C(A\cup X)\setminus A\).
Closure gives \(X'\subseteq W\) and \(c(X')\le c(X)\).
For \(v\in X'\), monotonicity and minimality give
\(R(v)\subseteq X'\) and \(c(R(v))\le c(X')<r\).
Equal principals then put every member of the class of \(v\) in
\(X'\). Thus \(X'\) is an ideal containing the principals of all
labels represented in \(X\). Apply \eqref{large:eq:short-domination} to
all its atoms to obtain \(\pi_x(X)\le32c(X')/r\le32c(X)/r\).

We use the paired visible-exit lemma of Section~\ref{sec:tech-visible} with all vertices as sources,
the measures \(\pi_x\), parameters \(\eta,C_\pi\), and
\(Q=\lceil16(1+K)\rceil\). Its height hypothesis is
\(h(L)\ge\delta(A)+r/8\), and its source hypothesis is exactly the
mass and domination just established. Its list gives a checked
violation of charge one or one of the following outputs.
\begin{enumerate}
\item A guide update of charge \(j\le\lceil\log(16n)\rceil\)
      with drop at least \(\eta\nu j/128\).
\item A closed passing extension inside \(U\) with residual at most
      \((1-\nu/4)r\), at charge
      \(j_0=\lceil32(Q+9)/(\eta\nu)\rceil+1
          \le(512K+834)/(\eta\nu)\).
\item A closed passing extension inside \(U\) of gain at least \(M\),
      residual at most \(7r/8\) and predimension at least \(h(L)\),
      or a slot start for a boundary label with at least \(3/4\) of
      its slots good. The slot measure has the bounds in the
      proposition. Both charges are
      \(j_E\le\log|\mathcal R|+3K+\log(3+K)+13\).
\end{enumerate}
The lemma gives at most \(2^{e_Vj}+2^{j-1}\) outputs of charge \(j\)
and time \(2^{c_XQ}\) times a fixed polynomial in the input size.

List checked violations and the sets of rank and volume triples for
testing. Retain the latter triples and slot starts at their original
charges. Give guide triples price \(\lfloor a\eta\nu j/128\rfloor\).
Both kinds of guide update pay their price divided by \(a\).
Since \(a\ge4/\nu\), the rank decrease suffices, and
\(j_0\le a(1+K)\). For the dearer charge,
\[
 j_E\le26+10g_0+4K\le2^{14}(1+K+\lambda).
\]
Here \(\log|\mathcal R|\le10+10g_0\). The additional term
\(2\lceil\log B\rceil\) in \(g_0\) occurs only when \(K\ge B/2\),
so it is at most \(4K+4\). The volume gain is at least \(M\ge L\).

\paragraph{Truncation and running time.}
On the correct branch \(H\le t\), so the jump and committee update
prices are at most \(at\). The visible guide price is at most
\(a\eta\nu(\log n+5)/128\le at\).
The common estimate \(K\le16C'_0t\) bounds the rank charge by
\((8192C'_0+834)t/(\eta\nu)\) and the dearer charge by
\(2^{14}\cdot18C'_0t\). Our choice of \(a_0\) retains all the
required outputs.

For the time bound, after validation \(r\in d^{-1}\mathbb Z\) and
\(0<r\le4n^2\), since a passing anchor has \(\delta(A)\ge0\).
Thus \(K\le4n^3\) has \(O(\log n)\) bits. The table has denominators
at most \(n\) and \(p^+\le2n\). The routing, list and measure
computations are polynomial in \(n+b\), and the visible-exit search
has \(Q\le b\). Each retained jump level satisfies
\(j_g\ge ag/32\), hence \(g\le32b/a\). With the parameters used here,
\[
 N_*=2^{34}(2+\lceil K\rceil+\lceil\log(T_g/B)\rceil)
 \le2^{35}g,\qquad
 \log\Gamma\le9+10g+2^{36}g\le2^{37}g .
\]
We used \(N_g\le|\mathcal D_g|\) and \(g\ge g_0\).
Each jump search therefore costs at most \(2^{2^{44}g}\) times
a fixed polynomial, with \(2^{44}g\le b\).
There are at most \(32b/a+1\) retained levels and at most three
families per level. These bounds give the stated time after the
fixed enlargement of \(a_0\).

Distinct jump levels have distinct prices, with at most
\(3\cdot101\Gamma^{100}\le2^{2^{44}g+2}\le2^{aj_g}/5\)
children at a level. The committee update prices are distinct across
levels and at least \(16h-1\), so the \(258\cdot2^{10h}\) candidates
also fit within a fifth of the price bound. The visible guide
repricing is injective and never decreases a charge, since
\(a\eta\nu/128\ge1\). For each of the visible rank, guide and
volume or slot groups the bound \(2^{(e_V+1)j}\) at original charge
\(j\) fits within a fifth of the new price bound, as \(a\ge e_V+4\).
Summing proves the count. The committee rounding preserves guides,
the visible updates are guides, and all other children keep \(P\).
\end{proof}

\subsection{Resolving slot starts and the harmonic promise}

A slot start still requires a search. Its entire additional budget can
be fixed at the initial anchor, so all continuations of a given start
can be assigned the same price.

\begin{prop}[The weak harmonic premise]\label{large:prop:harmonic}
For each rational \(C_0>0\) there are positive integers \(a,s_0\)
such that \(\mathrm{HARM}^{-}(s,a,C_0,L_{\min},\mu_T)\) holds for
every integer \(s\ge s_0\), \(L_{\min}\ge2\) and \(\mu_T\ge1\).
Two raw procedures suffice, and both satisfy the weak time and count
bounds on every move input.
\end{prop}

\begin{proof}
Fix \(a=a_0\) from Proposition~\ref{large:prop:large}. Both procedures
first decode the move input, reduce \(d_0\) and check that the
coordinates \(16nP(v)\) are positive integers summing to \(16n\).
Reject invalid data. Use the integer coordinates internally and
write the output guides as rationals.

We use the small-volume harmonic move of Section~\ref{sec:tech-visible} with \(C=1000\) and
\(C'_0=\max(1,C_0)\). For a constant \(c_s\) depending only on
these parameters, its all-input time is at most
\(2^{c_sb}(n+2)^{c_s}\) and its count at price \(j\) at most
\(2^{c_sj}\). On a correct branch it requires
\[
 m\le1000MK,\qquad b\ge c_st,\qquad
 h(B)\le\delta(A)+r/2\ \text{ or }\ K\le C'_0(1+D_i).
\]
It gives a tested violation, a guide child with drop at least
\(j/c_s\), or an admissible child of price at most \(c_s(1+K)\)
with residual at most \((1-1/c_s)r\) or volume gain at least
\(L/c_s\). The first raw procedure returns its lists. The normal
promise gives the first height test and the early promise gives the
second test. Thus for \(m\le1000MK\) these outcomes suffice for
every \(s\ge c_s\).

The second procedure returns the sets and children of
Proposition~\ref{large:prop:large} and processes its slot starts as follows.
When there are starts, put \(Q_P=2^{28}(1+\lceil K\rceil)\).
For each start of charge \(j_E\) with \(j_E+Q_P\le b\), run the
persistent clean-slot search from \(A\) with \(d_0,i\), budget \(Q_P\)
and \(\pi(v)=\max(P_e(v),0)\) on \(V'\).
Test every violating and stopped leaf. For every stopped leaf \(Y\)
also return \((Y,P,j_E+Q_P)\).

We use clean-slot persistence of Section~\ref{sec:tech-flows} with its initial distribution fixed.
For a closed passing \(A\subsetneq U\) it requires
\(0\le\pi(v)\le1/M\), \(\sum_v\pi(v)\le1\),
\(\pi(W)\ge3/4\) and \(Q_P\ge2^{28}(1+K)\).
It returns a violation or a closed passing stopped leaf
\(A\subseteq Y\subsetneq U\) of total internal charge at most
\(2^{28}(1+K)\) with
\[
 |Y\setminus A|\ge M/100\qquad\text{or}\qquad h(L)<p(Y).
\]
The search has at most \(2^{2Q_P+3}\) nodes and runs within
\(2^{3Q_P+3}(n+b_{\rm in}+Q_P)^{c_{\rm ps}}\) bit operations,
where \(b_{\rm in}\) counts the table, \(d_0,\pi,i\) and
\(c_{\rm ps}\) is absolute.

For the promised slot, the singleton bounds give
\(\pi(v)\le1/M\), and applying the slot bound to the set of positive
coordinates gives \(\sum_v\pi(v)\le1\). Clipping preserves the lower
bound on \(W\). To check the additional price, put
\(b_0=21+15C_0\). We use the weak composition price estimates of Section~\ref{sec:tech-composition}
\(D_i<14t\), \(\lambda<t\), \(K<19t\) under \eqref{large:eq:normal}
and \(K<15C_0t\) under \eqref{large:eq:early}. They give
\begin{equation}\label{large:eq:slot-price}
 j_E+Q_P\le(a+2^{29})(1+K+\lambda)
          <(a+2^{29})b_0t .
\end{equation}
Thus \(s\ge\lceil(a+2^{29})b_0\rceil\) ensures that the promised
start is processed. Its stopped leaf gives \eqref{large:eq:volume} for
\(s\ge100\), since \(M\ge L\). All direct rank, volume and guide
outcomes of Proposition~\ref{large:prop:large} remain valid for \(s\ge a\).
The jump is already a child within the cap and retains its original
constant \(a\) in the radius \(B2^{j/a}\).

It remains to bound the cost of processing \emph{all} starts.
For fixed input the additional charge \(Q_P\) is the same at every
start. At a price \(j\ge Q_P+1\) the additional children number at
most
\[
 2^{a(j-Q_P)}2^{2Q_P+3}\le2^{aj+3}.
\]
Adding the direct children gives at most \(2^{(a+4)j}\).
At smaller prices there are only direct children.

For the bit bounds put \(Z=2^b(n+\ell+2)\). Choose an absolute
integer \(c_N\ge1\) such that decoding, reduction, arithmetic,
clipping and re-encoding data of length \(u\) cost at most
\((u+2)^{c_N}\). The small search and re-encoding cost at most
\(3Z^{c_N(c_s+1)}\). The large search has time and output length at
most \(Z^a\). There are at most \(Z^a\) slot calls, each with
\(Q_P\le b\) and \(b_{\rm in}\le2Z^a\). The time per call is at most
\(Z^{6+(a+2)c_{\rm ps}}\) before re-encoding. Including the
conversions and the scan of the original lists, both procedures
therefore run within \(Z^{e_T}\), where
\[
 e_T=a+3+c_N(a+c_s+8)(c_{\rm ps}+1).
\]
Take
\[
 s_0=\max\{c_s,a+4,100,e_T,\lceil(a+2^{29})b_0\rceil\}.
\]
The first procedure supplies the required outcome for
\(m\le1000MK\), and the second for \(m>1000MK\).
Neither argument used the extra lower bounds in the early promise.
\end{proof}

\subsection{Completion of the search}

The threshold in the expensive-plateau move fixes \(C_0\) before
the harmonic constants are chosen. The three jump constants can be
kept separate.

\begin{thm}[Uniform search from the record table]\label{large:thm:table}
There are a constant \(c\ge1\) and one deterministic algorithm with
the following property. For every irrational \(1<\gamma<2\), given
a finite simple graph \(G\) on \(n\ge1\) vertices and the reduced
fractions
\[
 r_\gamma(j)=
 \max\{x/y\mid x,y\in\mathbb Z,\ x\ge0,\ 1\le y\le j,\
                         x/y<\gamma\},\qquad 1\le j\le n ,
\]
the algorithm runs in at most \((n+2)^c\) bit operations.
It returns a nonempty \(X\subseteq V(G)\) with
\(e(X)>\sum_{j=1}^{|X|}r_\gamma(j)\) if such a set exists, and
returns \(\mathrm{none}\) otherwise.
\end{thm}

\begin{proof}
We use the weak conditional composition theorem of Theorem~\ref{composition:thm:conditional-recognition}. It suffices to
supply the three weak move promises with common \(C_0,L_{\min},\mu_T\)
where applicable, and fixed positive time, price and jump constants
for each move. The common outcomes are those of
Definition~\ref{large:defn:weak}. For the two plateau calls the additional
price bound is \(s(I_i+D_i)\), where
\[
 I_i=2+\lceil\log(B_i/L_i)\rceil+\lambda_i^+
           +\lceil\log(L_i/L_{i-1})\rceil
\]
with the last term omitted at \(i=0\).
The composition theorem includes uniform clocking, truncation and
the cases outside the local search. Its algorithm on any list
\(\varrho\) of \(n\) reduced fractions of bit length \(\ell_T\)
takes at most \((n+\ell_T+2)^{c_*}\) bit operations for a fixed
\(c_*\), and every returned set violates the inequality for that
list. On record tables it finds a violation whenever one exists.

Set
\[
 C_0=1460000074,\qquad L_{\min}=16,\qquad \mu_T=256 .
\]
Proposition~\ref{large:prop:harmonic} now fixes \(a,s_0\) and gives the
harmonic promise with these parameters. For both remaining promises
\(L_i\ge16\) implies \(i\ge1\), since \(L_0=1\). Write
\(\xi=\beta-p_{2i}/q_{2i}\).

We use the pre-height move of Theorem~\ref{pre:thm:pre} with its absolute constant \(c_P\ge2^{22}\).
Under
\[
 \delta(A)<h(L_i)<\delta(A)+r/8,\qquad
 h(B)>\delta(A)+r/4,\qquad L_i\ge16,\qquad m\ge256B ,
\]
its precondition estimate gives \(0<r<1/2\), \(L_ir<8\),
\(h(B)\ge\delta(A)+r/8\), \(h(L_i)\le\delta(A)+1/L_i\) and
\(m\ge16r/\xi\). These are the hypotheses of the move with
\(b\ge c_Pt\). It gives a violation, a guide drop of at least
\(j/c_P\), a jump with base \(L_i\) and constant \(c_P\), or an
admissible child with \(\delta(Y)\ge h(L_i)\) and
\(j\le400I_i\le c_P(I_i+D_i)\). Its time is at most
\(2^{c_Pb}\ell^{c_P}\), with at most \(2^{c_Pj}\) children of price
\(j\). This supplies \(\mathrm{PRE}^{-}(c_P,c_P,16,256)\).

We use the expensive-plateau move of Section~\ref{sec:tech-endgame} with its absolute constant
\(c_E\ge2^{36}\). Its precondition estimate applies when
\[
 h(L_i)\le\delta(A),\qquad h(B)>\delta(A)+r/4,\qquad
 K>C_0(1+D_i),\qquad L_i\ge4,\qquad m\ge32B .
\]
Our common lower bounds imply the last two inequalities, and
\(C_0\ge2\). The estimate gives \(0<r<1/2\), \(L_ir<2\) and
\(m\ge8r/\xi\). With \(b\ge c_Et\) the move gives a violation, a
guide drop of at least \(j/c_E\), a jump with base \(L_i\) and
constant \(c_E\), or an admissible child with
\[
 j\le2^{31}(I_i+D_i)\le c_E(I_i+D_i),\qquad
 \delta(Y)\ge h(B)\ \text{ or }\ Br_Y\le1460000074(1+D_i).
\]
Its time is at most \(2^{c_Eb}\ell^{c_E}\), with at most
\(2^{c_Ej}\) children of price \(j\). The residual threshold is
exactly \(C_0(1+D_i)\), giving
\(\mathrm{EXP}^{-}(c_E,c_E,C_0,16,256)\).

Both plateau searches return jumps within the cap, with \(h(T)\le p(Y)\)
for the largest listed lower at their respective paid radii.
Their time bounds are bounded by the weak clocks with the same
constants. We have therefore supplied all three weak promises, with
constant pairs \((s_0,a)\), \((c_P,c_P)\) and \((c_E,c_E)\).
The conditional composition theorem gives a single deterministic
search, independent of \(\gamma\). Each record in the stated input
has denominator at most \(n\) and numerator less than \(2n\), so
\(\ell_T=O(n\log(n+2))\). Increasing the absolute exponent gives
the bound \((n+2)^c\) and the asserted violating-set output.
\end{proof}

\section{Switches and the complexity of the lower cut}\label{sec:tech-switch}
\subsection{Local injectivity and spindles}

Graphs are simple and undirected. They are finite except that an
ambient graph $M_\alpha$ may be infinite. Its age
$\operatorname{Age}(M_\alpha)$ consists of its finite induced
subgraphs up to isomorphism.

For $u>1$ let $r_u(j)$ be the largest fraction $a/b<u$ with
$a\ge0$ and $1\le b\le j$ integers.
Put $S_u(n)=\sum_{j=1}^n r_u(j)$, $F_u(n)=un-S_u(n)$ and
$\delta_u(X)=u|X|-e(X)$, where $e(X)$ counts the edges spanned by $X$.
A graph belongs to $\mathcal C_u$ if every nonempty vertex set $X$
satisfies $e(X)\le S_u(|X|)$, equivalently
$\delta_u(X)\ge F_u(|X|)$. For rational $u$ the subscript $u+$
denotes the corresponding definitions with $a/b\le u$, keeping the
coefficient $u$ in $F_{u+}$. A \emph{switch at $u$} is a graph in
$\mathcal C_{u+}\setminus\mathcal C_u$. By inclusion of the sets of
fractions, it belongs to $\mathcal C_\alpha$ exactly when $\alpha>u$,
for $\alpha>1$.

\begin{lem}\label{switch:sw-layers}
Let $f\colon X\to Y$ be a homomorphism with $Y\in\mathcal C_u$.
If $f$ is injective on the neighbourhood of each vertex, then
$X\in\mathcal C_u$.
\end{lem}

\begin{proof}
For $U\subseteq V(X)$ put $k_y=|U\cap f^{-1}(y)|$ and
$T_i=\{y\mid k_y\ge i\}$. Each fibre is independent and the edges
between two fibres form a matching by local injectivity. Thus
\[
 e(U)\le\sum_{yy'\in E(Y)}\min(k_y,k_{y'})
 =\sum_{i\ge1}e_Y(T_i)
 \le\sum_{i\ge1}S_u(|T_i|)\le S_u(|U|).
\]
The last inequality follows from $\sum_i|T_i|=|U|$ and
superadditivity of $S_u$, since $r_u(b+j)\ge r_u(j)$ for $b\ge0$.
\end{proof}

\begin{defn}\label{switch:sw-decoration}
The Moser spindle $\mathrm{Mo}$ on $A,B,C,\allowbreak D,E,F,G$ consists of the
triangles $ABC,BCD,\allowbreak AEF,EFG$ and the edge $DG$. Its two vertex types
are the anchors $B,C,E,F$ and the non-anchors $A,D,G$.

For a host $P$ of maximum degree at most seven take disjoint vertex
spindles $B_x$ and connector spindles $B_e$ indexed by its vertices
and edges. At $x$ choose distinct ports $\pi_x(e)\in V(B_x)$ for the
incident edges. For $e=xy$ identify two distinct vertices of $B_e$
with $\pi_x(e),\pi_y(e)$ respectively, each of opposite type to its
port. Denote the resulting decoration by $D(P)$.
\end{defn}

\begin{lem}[Spindle lemma]\label{switch:sw-spindle}
The maximum edge counts on induced subgraphs of $\mathrm{Mo}$ of
orders $1,\ldots,7$ are respectively $0,1,3,5,6,8,11$. The extremal
four-sets are the diamonds $ABCD$ and $AEFG$.

Let $1<u\le2$ and $Y\in\mathcal C_u$. Every homomorphism
$\mathrm{Mo}\to Y$ is an induced embedding. Two distinct spindle
copies in $Y$ meet in at most one vertex or in a diamond. If a common
vertex has different types in the two copies, it is their only common
vertex.

Every $P$ as in Definition~\ref{switch:sw-decoration} admits the indicated
choices. The decoration has maximum degree at most seven, order
$7|V(P)|+5|E(P)|$ and size $11(|V(P)|+|E(P)|)$. Every homomorphism
$D(P)\to Y$ is locally injective and hence forces $D(P)\in\mathcal C_u$.
\end{lem}

\begin{proof}
The four listed triangles are all the triangles. No fourth vertex
completes any of them to a clique, and the pairs sharing an edge give
precisely the two diamonds. Only $A$ has degree four, all other
degrees being three. Deleting one vertex removes at least three edges.
Deleting two removes at least five, attained by two adjacent vertices
of degree three. This gives the counts.

In a three-colouring each diamond forces its non-anchors to have the
same colour, contradicting $DG$. Four colours suffice, with colour
classes $\{A,D\},\{B,E\},\{C,F\},\{G\}$. Thus a homomorphic image
cannot be three-colourable. Since $r_2(j)=2-1/j$, we have
$S_u(n)\le S_2(n)=2n-H_n$, where $H_n=\sum_{j=1}^n1/j$.
The integer parts of $S_2(n)$ for $n=4,5,6,7$ are $5,7,9,11$.

If the image has fewer than seven vertices, take a minimal subgraph
which is not three-colourable. Its minimum degree is at least three,
by extending a colouring after deleting a vertex of smaller degree.
The bounds exclude orders four and five and force a cubic graph at
order six. Its complement is a six-cycle or two triangles. The graph
itself is therefore a triangular prism or $K_{3,3}$, both
three-colourable by cyclically permuting the colours across the
matching of the prism, or by bipartiteness. This proves injectivity.
The bound at seven excludes any additional edge.

For intersection size $k=2,\ldots,6$ the union bound requires at least
$22-\lfloor S_2(14-k)\rfloor$ common edges, respectively
$2,4,5,7,9$. The induced counts leave only a diamond. Within a diamond
the anchors have degree three and the non-anchors degree two, so a
vertex of differing types excludes this possibility. Coincident copies
also preserve types since every automorphism fixes $A$ and preserves
its neighbourhood.

There are seven available ports and at least two vertices of each type
in a connector. Every identification class has at most two members,
and distinct pieces meet in at most one vertex. Thus every piece is
induced and every edge belongs to a unique piece, giving the asserted
counts. At a shared vertex the degrees add to at most $3+4$.
Under a homomorphism the two pieces there have induced images meeting
only at the image of that vertex, by the type condition. The map is
injective on their union. At an unshared vertex a single piece contains
the neighbourhood. Now apply Lemma~\ref{switch:sw-layers}.
\end{proof}

Consequently, whenever an ambient graph $M_\alpha$ has age
$\mathcal C_\alpha$ and $1<\alpha\le2$, we have
$D(P)\to M_\alpha$ exactly when $D(P)\in\mathcal C_\alpha$.
For necessity apply Lemma~\ref{switch:sw-spindle} to the finite induced
image, and for sufficiency take an embedding.

To realise this age, take the disjoint union of one representative
of each isomorphism class in $\mathcal C_\alpha$. Every member
occurs as an induced subgraph. Conversely, a finite vertex set
meeting the summands in parts of sizes $n_i$ spans at most
$\sum_i S_\alpha(n_i)\le S_\alpha(\sum_i n_i)$ edges by
superadditivity.

\subsection{Weighted paths}

An ordinary decoration of a host $Q$ consists of disjoint induced
copies $B_x$ of a fixed nonempty graph $B$, with one external edge
$\pi_x(e)\pi_y(e)$ for each $e=xy\in E(Q)$. Ports may repeat.
In either decoration we restrict to an induced subhost by retaining
its vertex pieces and the edges or connectors belonging to its edges.

Write $u=p/q$ in lowest terms. The weight $c$ of a vertex piece and
the cost $h$ of a host edge are
\[
 (c,h)=
 \begin{cases}
 (u|V(B)|-|E(B)|,1)&\text{for ordinary decorations},\\
 (7u-11,11-5u)&\text{for spindle decorations}.
 \end{cases}
\]
Thus the full predimension is $c|V(Q)|-h|E(Q)|$. Put
$C=qc$, $H=qh$ and $g=\gcd(C,H)$.

\begin{lem}[Paths with attachments]\label{switch:sw-comb}
Let $D\ge3$ and $C>H\ge2$ be integers with $g<H$ and
$DH-2C\ge2g$.
Let $b$ be the least positive solution of $H\mid((C-H)b+g)$.
Put $a_0=0$ and $a_j=\lfloor((C-H)j+g)/H\rfloor$ for $1\le j\le b$.

For any integers $G\ge3$ and $K\ge0$ there is an induced sequence
$P_0\subseteq\cdots\subseteq P_K$ of maximum degree at most $D$ and
girth at least $G$. Start with a path on $N_0=D^G+a_b$ vertices.
Each stage adds a comb consisting of a new path $v_1,\ldots,v_b$,
a root edge from $v_1$ to an old vertex and $a_j-a_{j-1}$ further
edges from each $v_j$ to old vertices. For $D=3,4$ the new vertices
have degree at most three at birth.

With weight $C$ per new vertex and $-H$ per added edge, a comb has
weight $-g$. Deleting any new vertices with their incident edges
leaves weight at least $-g$. The bipartite double covers give an
induced sequence with the same degree and girth bounds, starting with
two paths and adding two combs per stage with disjoint new vertex sets
and no edges between them.
\end{lem}

\begin{proof}
Dividing the congruence by $g$ gives $b\le H/g$ by coprimality.
Since $g<H$, the floor formula holds also at zero. Its increments
lie between zero and $\lceil C/H-1\rceil\le D-2$, since $C/H<D/2$.
For $D=3,4$ they are at most one.

A retained prefix of length $j$ has weight
$Cj-H(j+a_j)\ge-g$, with equality at $b$ by divisibility.
For a maximal retained run $i,\ldots,j$ with $i>1$ put
$\ell=j-i+1$. Subtracting the floors gives
$H(a_j-a_{i-1})<(C-H)\ell+H$. Hence its weight
$C\ell-H(\ell-1+a_j-a_{i-1})$ is positive. Summing over runs proves
the assertion. The change in the sum of unused degrees is
\[
 Db-2(b+a_b)=\frac{b(DH-2C)-2g}{H}\ge0.
\]

Initially the sum of unused degrees is $(D-2)N_0+2$. Choose an old
vertex of degree below $D$ for the root and add the path. Before any
further attachment at most $a_b$ units of old degree have been used
in this stage, leaving at least $D^G+2$. The ball of radius $G-2$
about $v_j$ contains at most $D\sum_{t=0}^{G-2}D^t<D^G$ units.
Choose an old endpoint of degree below $D$ outside this ball.
This preserves simplicity and girth. Each new vertex receives at most
two path and root edges together, besides its prescribed attachments.
Every added edge has a new endpoint, proving inducedness.

In the double cover replace $xy$ by $x_0y_1,x_1y_0$. Degrees and
inducedness are preserved. A cycle projects to a closed walk without
backtracking, which contains a cycle of no greater length by taking
a shortest segment between repeated vertices. The two lifts of the
new path alternate layers starting in layers zero and one. Their root
and attachment edges go to the opposite old layers, giving exactly
the two stated combs.
\end{proof}

Call a nonempty subset $T$ of a vertex piece \emph{light} if
$\delta_u(T)<c$.

\begin{thm}[Weighted path construction]\label{switch:sw-block}
Fix $m\in\{1,2\}$, $D\ge3$ and $0<\eta\le1/2$.
For ordinary decorations assume that $L\ge1$, $\theta\ge0$ and
\begin{itemize}
\item[\textup{(H1)}] every nonempty $T\subseteq V(B)$ satisfies
$\delta_u(T)\ge L+\theta|T|$ and $\delta_u(T)\ge1+2\eta$, and
$F_u(n)\le L+\theta n$ for every $n\ge1$,
\item[\textup{(H2)}] $c>1$, $g<q$ and $Dq-2C\ge2g$.
\end{itemize}
For spindle decorations take $D=7$, $q\ge44$, $L=11/6<u<2$,
$\theta=u-L$ and $\eta\le\theta$.

The stages in Lemma~\ref{switch:sw-comb} can be chosen so that the following
holds for $Q_i=P_i$ if $m=1$, and $Q_i$ the bipartite double cover of
$P_i$ if $m=2$. Choose the decoration on $Q_K$ and let $W_i$ be its
restriction to $Q_i$. In the ordinary case require only the following
condition on ports.
\begin{itemize}
\item[\textup{(H3)}] For $1\le i\le K$, $x\in V(Q_i)\setminus V(Q_{i-1})$
and every light $T\subseteq V(B_x)$, at most one edge $e$ of $Q_i$
at $x$ has $\pi_x(e)\in T$.
\end{itemize}
Then $W_0\in\mathcal C_u$ and $W_K\notin\mathcal C_u$. At the first
$i$ with $W_i\notin\mathcal C_u$, the graph $W_i$ is a switch at $u$.
All the $W_i$ have order bounded by a polynomial in $q$, uniformly
for fixed $D,\eta$ and fixed ordinary block $B$.
\end{thm}

\begin{proof}
In the ordinary case $H=q$ and $g=\gcd(|V(B)|,q)\le|V(B)|$.
For spindles, $C+H=2p$ and $5C+7H=22q$ give $g\mid22$ since
$\gcd(p,q)=1$. Here $1<h<2$, $C-H=12q\theta>0$ and
$H>q\ge44>g$. Moreover, $7H-2C=q(99-49u)>q\ge2g$.
Thus Lemma~\ref{switch:sw-comb} applies in both cases.

For a nonempty spindle subset $T$ of order $k$, the counts in
Lemma~\ref{switch:sw-spindle} give $e(T)\le L(k-1)$ and, for $k\ge2$,
$11-e(T)\ge2(7-k)$. Hence $\delta_u(T)\ge L+\theta k$ and
$\delta_u(T)\ge c$ for $k\ge2$. Also
$\delta_u(T)\ge u\ge h(1+2\eta)$ since $u-h=6\theta$.
Only singletons can be light, so distinct ports imply (H3).
For $j\le5$ we have $r_u(j)=2-1/j$, and for $j\ge6$ we have
$r_u(j)\ge L$. Consequently
$F_u(n)\le\theta n+H_5-5/6<L+\theta n$.

For either decoration the candidate $(\lceil uj\rceil-1)/j$ gives
$F_u(n)\le H_n\le1+\ln n$. If $r_u(j)=a/b$, then $pb-qa\ge1$,
so $u-r_u(j)\ge1/(qj)$. The records agree for $j<q$, and
$r_{u+}(j)=u$ thereafter. Thus $F_{u+}$ is constant from $q-1$
onwards and
\begin{equation}\label{switch:sw-gap}
 F_u(s)-F_{u+}(s)
 =\sum_{j=q}^s(u-r_u(j))
 \ge q^{-1}\ln((s+1)/q)\qquad(s\ge q).
\end{equation}

Since $b\le H/g=O(q)$ and $a_b\le(D-2)b$, each stage adds at most
$Jq$ decorated vertices for a fixed $J$, including both lifts and
all connector interiors. Fix $T_0>1$ with $\ln T_0>2g$ uniformly,
using the bounds on $g$. Put $N=(T_0+J)q$.
Choose $G=2R=O(\log q)$ sufficiently large that
$2(1+2\eta)^{R-1}>N$. Every host subgraph on $v\le N$ vertices
then has at most $(1+\eta)v$ edges. Otherwise retain a component
with positive excess $e-(1+\eta)v$ and delete vertices of degree at
most one, increasing the excess. The remaining graph has average
degree $d>2+2\eta$. By \cite[Theorem~1]{AHL02} its order is at least
$2\sum_{j=0}^{R-1}(d-1)^j>N$, a contradiction.

For $X\subseteq V(W_i)$ of order $n$ put $X_x=X\cap V(B_x)$.
Let $O$ be the occupied host vertices, those with $X_x\ne\varnothing$,
and $A$ the active host edges, those with both ports selected.
In computing $\delta_u(X)$ sum $\delta_u(X_x)$ over $O$ and add
one contribution per host edge. An ordinary edge contributes $-1$
if active and zero otherwise. For a connector write $T=X\cap V(B_e)$
and let $P$ be its two attachment vertices. Its contribution is
$\delta_u(T)-u|T\cap P|$, since the attachments were counted in the
vertex pieces. If active this is at least $c-2u=-h$ and also at least
$-L+\theta|T\setminus P|$. Otherwise it is at least
$\theta|T\setminus P|$, with an additional $L$ when $T$ is nonempty
and disjoint from $P$.

If $(O,A)$ is a forest and $O\ne\varnothing$, summation gives
$\delta_u(X)\ge L(|O|-|A|)+\theta n\ge F_u(n)$.
When $O$ is empty, every selected vertex lies in a connector
disjoint from the other selected pieces, giving the same last bound
for $n>0$. This proves $W_0\in\mathcal C_u$.

If $(O,A)$ contains a cycle and $n\le N$, then $n\ge|O|\ge G$.
Let $z$ count selected internal vertices of inactive connectors,
with $z=0$ in the ordinary case. Local sparsity gives
\[
 \delta_u(X)\ge h(1+2\eta)|O|-h|A|+\theta z
 \ge\eta h|O|+\theta z.
\]
We have $n\le |V(B)||O|$ in the ordinary case and
$n\le7|O|+5|A|+z$ for spindles. Thus the bound is at least
$\epsilon n$ for a fixed $\epsilon>0$. Increasing $G$ by a fixed
amount if necessary gives $\epsilon n\ge1+\ln n$ for $n\ge G$.
Hence every nonempty set of order at most $N$ passes the strict bound.

Each $W_{i-1}$ is induced in $W_i$, since every new host edge has a
new endpoint and a new connector has at most one old attachment.
Put $X'=X\cap V(W_{i-1})$. Subtracting the two contribution sums
leaves the new occupied pieces and the new edge contributions.
Each new light piece contributes at least $h$ and meets at most one
active edge by (H3). Discarding these pieces and the active edges
meeting them therefore only weakens the lower bound. Each remaining
occupied new piece contributes at least $c$. The remaining active
edges have all their new ends among these pieces. Counting every
such possible edge at cost $h$ gives the run estimate of
Lemma~\ref{switch:sw-comb} divided by $q$, once per comb. Thus
$\delta_u(X)-\delta_u(X')\ge-mg/q$.

For the whole graph equality holds at each stage. In fact
$\delta_u(V(W_i))=m((c-h)N_0+h-ig/q)$, since each comb adds $b$
vertices and $b+a_b$ edges to its host. Taking $K$ a sufficiently
large constant times $qN_0$ makes this negative, as $c<Dh/2$ and
$h<2$. Thus $W_K\notin\mathcal C_u$. The initial order is $O(N_0)$,
and $N_0=D^G+a_b$ is polynomial in $q$. The bound on each increment
gives the asserted uniform polynomial order.

At the first failure let $s=|X'|$. If $s<T_0q$, then $n\le N$ and
the strict bound already holds on $X$. Otherwise $W_{i-1}\in
\mathcal C_u$ and \eqref{switch:sw-gap} give
$\delta_u(X)\ge F_u(s)-mg/q\ge F_{u+}(s)=F_{u+}(n)$.
This proves the inclusive bound on every nonempty $X$.
\end{proof}

\begin{cor}\label{switch:sw-upper}
Let $I$ be a compact subinterval of $(11/6,2)$. For every reduced
rational $u=p/q\in I$ with $q\ge44$ there is a switch $D_u=D(P)$
with $\Delta(P)\le7$. Its order is bounded by a polynomial in $q$
depending only on $I$. Whenever
$1<\alpha<2$ and $\operatorname{Age}(M_\alpha)=\mathcal C_\alpha$,
we have $D_u\to M_\alpha$ exactly when $u<\alpha$.
\end{cor}

\begin{proof}
Take $D=7$, $m=1$ and $\eta=\min_{u\in I}(u-11/6)>0$.
Theorem~\ref{switch:sw-block} gives the switches and the uniform bound.
By Lemma~\ref{switch:sw-spindle} and the age hypothesis, $D_u\to M_\alpha$
exactly when $D_u\in\mathcal C_\alpha$, that is, when $u<\alpha$.
\end{proof}

\subsection{Local switches}\label{switch:swb-bands}

We join labelled copies of a fixed graph along the edges of a host.
The host determines the predimension of a union of whole copies.
The choice of vertices at which to join them determines whether a
homomorphism can identify two neighbours. These choices interact when
a proper part of a block has smaller predimension than the whole
block. For a block consisting of three spindles we shall need to
control just the edges present when the block is added.

\begin{thm}\label{switch:swb-local}
Let $\alpha$ be irrational, with $5/3<\alpha<11/6$.
There are a closed interval $I$ with rational endpoints containing
$\alpha$ in its interior, positive constants $M,t,q_0$ and a family
$\mathcal W$ of finite graphs with the following properties.
\begin{enumerate}
\item For every $u=p/q\in I$ in lowest terms with $q\ge q_0$ there
is a graph $W\in\mathcal W$ such that
\[
 W\in\mathcal C_{u+}\setminus\mathcal C_u,
 \qquad |V(W)|\le Mq^t .
\]
\item For every $X\in\mathcal W$ and $Y\in\mathcal C_\alpha$,
every homomorphism $X\to Y$ is injective on the neighbourhood of
each vertex of $X$. Consequently, the existence of such a
homomorphism implies $X\in\mathcal C_\alpha$.
\end{enumerate}
\end{thm}

\begin{proof}
Choose $I$ inside the component of
$(5/3,11/6)\setminus\{12/7,7/4,25/14,9/5\}$ containing $\alpha$.
For any fixed $v$ we can shrink $I$ to avoid all fractions of
denominator at most $v$, since only finitely many lie in the
original interval. For each rational $u\in I$ the tables of $r_u$
and $r_{u+}$ through $v$ then agree with that of $r_\alpha$.

In each case we shall have $1<c<D/2$ throughout $I$.
This suffices for H2 for all sufficiently large $q$. In fact,
$C=|V(B)|p-e(B)q$, so $g=\gcd(|V(B)|,q)\le |V(B)|$,
whereas $D-2c$ has positive minimum on $I$.
Likewise, a uniform lower bound greater than $1$ for the
predimensions of nonempty parts of $B$ gives a fixed $\eta$ in H1.
We choose ports on the final host and restrict them to the stages.
Theorem~\ref{switch:sw-block} then gives the first assertion once H1
and H3 hold and all these restrictions belong to $\mathcal W$.
For the second assertion it suffices by Lemma~\ref{switch:sw-layers} to prove
local injectivity.

Whenever an orientation is needed, adjoin a vertex adjacent to
all odd-degree vertices of the host. Their number is even by the
degree sum, so every degree in the enlarged graph is even.
In each component a maximal trail closes by parity. Removing its
edges leaves even degrees, so splicing in further closed trails
at vertices incident with unused edges gives an Euler circuit
by connectedness. Orient each circuit and delete the added vertex.
The indegree and outdegree at each vertex differ by at most one,
so both are at most two for hosts of maximum degree four.

\subsubsection{Diamond necklaces}

Assume $5/3<\alpha<7/4$. The graph $G_s$, for $s\ge2$, has
junctions $x_0,\ldots,x_s$ and pairs $a_i,b_i$ for $1\le i\le s$.
Join $a_i$ to $b_i$ and both to $x_{i-1},x_i$, and add $x_0x_s$.
Thus $G_s$ has $3s+1$ vertices and $5s+1$ edges.

Every nonempty proper subset $T$ of $G_s$ satisfies
$\delta_{5/3}(T)\ge5/3$. To see this, give each retained junction
weight $5/3$. If $b$ of the two junctions of a diamond are retained,
the charge against these weights for retaining zero, one or two
vertices of its pair is respectively $0,b-5/3,2b-7/3$.
The closing edge costs $1$ when present. With no junction retained,
each nonempty pair contributes at least $5/3$ to the predimension.
Otherwise the positive charges form edges of the cycle on the
junctions, each costing at most $5/3$. Unless the whole cycle
occurs, there are fewer such edges than retained junctions.
For the whole cycle the predimension is $2/3$ when all pairs
are full, and each incomplete pair raises it by $4/3$.
This proves the bound, including the value $2/3$ on the full graph.

For $u\in I$ put $\epsilon=u-5/3$ and
$\sigma(n)=\sum_{j=3}^n(r_u(j)-5/3)$. The first two records are
$1,3/2$ and every subsequent record is at least $5/3$.
Thus $S_u(n)=5n/3-5/6+\sigma(n)$ for $n\ge2$ and
$F_u(n)\le\epsilon n+5/6$ for all $n\ge1$.
The proper subsets therefore satisfy the required bound at $u$.
It follows that
\[
 G_s\in\mathcal C_u
 \quad\Longleftrightarrow\quad S_u(3s+1)\ge5s+1
 \quad\Longleftrightarrow\quad \sigma(3s+1)\ge1/6 .
\]
The sum is nondecreasing and tends to infinity, since any fraction
strictly between $5/3$ and $u$ gives a positive lower bound for
all sufficiently late summands. Let $k$ be the least feasible $s$
at $\alpha$. Fix the table through $v=3k+1$ on $I$, so that the
same $k$ works throughout. Put
\[
 c=vu-(5k+1)=2/3+v\epsilon,\qquad
 \mu=S_u(v)-(5k+1).
\]
We need the bound $c+\mu<5/3$ in both ranges.

We use the denominator bound for two reduced fractions $a/b<a'/b'$
with $a'b-ab'=1$. A fraction $p/d$ strictly between them satisfies
$d=b(a'd-b'p)+b'(bp-ad)\ge b+b'$.
For $12/7<u<7/4$, applying this to $5/3,7/4$ and to $12/7,7/4$
gives records $5/3$ at indices $3$ through $6$ and $12/7$ at
indices $7$ through $10$. Hence $S_u(7)=457/42<11$ and
$S_u(10)=673/42$. Thus $k=3$, $\mu=1/42$ and
$8/7<c<3/2$, giving the desired bound.

For $5/3<u<12/7$ the least denominator $b_0$ of a fraction in
$(5/3,u)$ is at least $10$. For denominators $10$ through $13$
the only possible fractions in $(5/3,12/7)$ are $17/10$ and
$22/13$, by taking the least numerator above $5b/3$ at each
denominator $b$. Hence $\sigma(13)\le4/30<1/6$ and $k\ge5$.
From index $b_0$ onwards each summand is at least $1/(3b_0)$.
Minimality gives
\[
 \frac{\max\{0,3k-1-b_0\}}{3b_0}
 \le \sigma(3k-2)<\frac16 ,
\]
so $b_0\ge2k$. Take the largest $b<2k$ congruent to $1$ modulo
$3$. Then $b\ge2k-3$ and $5/3+1/(3b)$ has denominator at most
$b$. Consequently $\epsilon\le1/(6k-9)$. The last three
summands give $0\le\mu<3\epsilon$, whence
\[
 c+\mu<\frac23+\frac{3k+4}{6k-9}<\frac53 .
\]
In both ranges $\mu<2/3$ and $F_u(v)=c-\mu$.

Write $\mathrm D(y,z)$ if $y\ne z$ have two adjacent common
neighbours, called witnesses. A $\mathrm D$-cycle of length $s$
is a sequence $y_0,\ldots,y_s$ with consecutive terms
$\mathrm D$-related and $y_0y_s$ an edge.
Consider a shortest such cycle in $Y\in\mathcal C_u$.
Its length is at least two since $S_u(4)\le71/12<6$.
The junctions $y_i$ are distinct, since a repetition allows
deletion of the intervening segment. The only edge among them
is $y_0y_s$, since any other would close a shorter segment.
No witness is a junction, as it has two junction neighbours.
The witness pairs are distinct as well. A pair used at steps
$i<j$ would give $\mathrm D(y_{i-1},y_j)$ and shorten the cycle.

Let $Z$ be the set of witnesses and put $\ell=2s-|Z|$.
A witness used at $h$ steps has at least $h+1$ junction neighbours,
since those steps are edges of a path. Counting also the $s$
pair edges and the closing edge gives at least $5s+1-\ell$
edges on $3s+1-\ell$ vertices. Thus
\[
 5s+1-\ell\le S_u(3s+1-\ell)
 \le S_u(3s+1)-5\ell/3 .
\]
It follows that $s\ge k$. At $s=k$ we get $2\ell/3\le\mu$,
so $\ell=0$ and the edge bound leaves no extra edge.

Under a homomorphism from $G_s$ each diamond either has coincident
junction images or supplies a witness pair. Deleting consecutive
repetitions leaves a $\mathrm D$-cycle of positive length at most
$s$. Thus no shorter necklace maps to $Y$, and at $s=k$ the
cycle is shortest. The count proves that the map is an isomorphism
onto an induced copy.

For two distinct such copies let $T$ be their intersection, $U$
their union and $b$ the number of edges between their differences.
Since $F_u$ is increasing, with increments $u-r_u(j)>0$, we get
\[
 c-\mu\le F_u(|U|)\le\delta_u(U)
       =2c-\delta_u(T)-b .
\]
A nonempty $T$ would have predimension at least $5/3$,
contrary to $c+\mu<5/3$. Thus the copies are disjoint and
$b\le1$.

For H1 put $a=r_u(v)$, $\theta=u-a$ and $L=va-(5k+1)$.
The positive sum $\sigma(v)$ gives $a>5/3$. Its denominator
is at most $v$, so $a\ge5/3+1/(3v)$ and $L\ge1$.
We have $c=L+v\theta>1$. On proper nonempty subsets both
$\delta_a$ and $\delta_u$ are at least $5/3>c>L$.
On the whole block they equal $L$ and $c$, respectively.
For any choice $a=r_u(v)$ the increments of $na-S_u(n)$
are nonnegative through $v$ and nonpositive thereafter. Hence
\begin{equation}\label{switch:swb-record}
 F_u(n)-(u-a)n=na-S_u(n)\le va-S_u(v).
\end{equation}
Here the right side is $L-\mu$. This gives H1, and H3 is vacuous.

For $k\ge5$ take $D=4$ and let $\mathcal W$ consist of all
$G_k$-decorations of hosts of maximum degree four with distinct
degree-four ports at each block. These ports are precisely
$x_1,\ldots,x_{k-1}$, so four are available and no two are adjacent.
For $k=3$ take $D=3$ and use oriented hosts of maximum degree
three with distinct ports, assigning tails to the risky ports
$x_0,x_3$ and heads to the safe ports $x_1,x_2$. The balanced
orientation permits this assignment. The safe ports have degree
four and the risky ports are precisely the degree-three vertices
with no degree-four neighbour. Both sets are invariant under
automorphisms, and a safe port has no neighbour in either set.
In each case $c<D/2$ and the port conditions persist at every stage.

Apply the rigidity argument at $u=\alpha$. If adjacent blocks had
the same image, their two induced isomorphisms would differ by an
automorphism of $G_k$. The joining edge would then give an edge
between two degree-four vertices, or between a risky and a safe
port, respectively. Both are impossible. Adjacent images are
therefore disjoint. Each vertex has at most one external neighbour,
whose image lies outside the image of its own block. This proves
local injectivity.

\subsubsection{Disjoint spindles}

Assume $7/4<\alpha<9/5$. The records at $9/5$ start with
$1,3/2,5/3$, followed by $7/4$ through index $8$, $16/9$
through index $13$ and $25/14$ at index $14$. The denominator
bound applies successively to $7/4,16/9,25/14$ paired with
$9/5$. Summing gives
\[
 S_{9/5}(10)=593/36<17,\quad
 S_{9/5}(13)=785/36<22,\quad
 S_{9/5}(14)=5945/252<24 .
\]
These are upper bounds for the corresponding sums at $\alpha$.
By Lemma~\ref{switch:sw-spindle} a diamond intersection would give
at least $17$ edges on ten vertices, and a singleton intersection
would give $22$ on thirteen. Two disjoint copies joined twice
would give $24$ on fourteen. Thus distinct spindle images are
disjoint and joined by at most one edge.

For spindle complexes we refine the two types used for gluing in
Definition~\ref{switch:sw-decoration}. The three types are the centre $A$,
the anchors $B,C,E,F$ and the endpoints $D,G$.

\begin{defn}\label{switch:swb-complex}
A spindle complex is a decoration of a simple host by labelled
copies of $\mathrm{Mo}$. An edge between spindles is \emph{safe}
if it joins two centres or a centre and an endpoint. An edge
between $\Sigma$ and $\Sigma'$ is \emph{certified} if it is safe
or if a third spindle has safe edges to both, with distinct ends
in the third spindle or with ends of different types in
$\Sigma,\Sigma'$. A complex is certified if every edge between
spindles is certified and any two neighbours of a vertex outside
its own spindle and in different spindles have different types.
\end{defn}

Take $\mathcal W$ in both ranges to be the family of certified
spindle complexes.

\begin{claim}\label{switch:swb-certified}
Every homomorphism from a certified spindle complex to a graph
in $\mathcal C_\alpha$ is injective on each neighbourhood.
\end{claim}

\begin{proof}
Each spindle maps isomorphically onto an induced copy, preserving
types. A safe edge cannot join two spindles with the same image,
since the centre has only anchors as neighbours. If the two
spindles of a certified edge have the same image, a third spindle
certifying it must therefore have a disjoint image. Its two safe
edges have distinct images by injectivity on the third spindle
or by the different types of the other ends. This contradicts
the bound of one joining edge.

Thus external neighbours map outside the image of the vertex's
own spindle. Two external neighbours in the same spindle have
distinct images. For neighbours in different spindles a common
image would force their spindle images to coincide, and hence
their types to agree. The type restriction excludes this.
\end{proof}

The induced edge maxima in Lemma~\ref{switch:sw-spindle} give lower
bounds $7/4,5/2,9/4,2,11/4,5/2,5/4$ for $\delta_{7/4}$
in increasing order of the size of a nonempty subset. In
particular, the bound is $7/4$ on proper subsets and the full
spindle has predimension $5/4$.

For $7/4<u<25/14$ take $B=\mathrm{Mo}$, $D=3$,
$\theta=u-7/4$ and $L=5/4$. The first three records give
$\sum_{j=1}^3(7/4-r_u(j))=13/12$ and later records are at
least $7/4$. Thus $F_u(n)\le13/12+\theta n$.
The subset bounds give $\delta_u(T)\ge L+\theta|T|$.
The full value $c=5/4+7\theta$ lies in $(5/4,3/2)$ and
proper subsets have value at least $7/4+\theta>c$.
Hence H1 holds and H3 is vacuous.

Use the bipartite double cover of the host in Theorem~\ref{switch:sw-block}. It admits a proper edge colouring with three colours
by \cite[Satz~C, p.~455]{Konig16}. Join the two centres on edges of colour one.
Orient edges of colour two from the first part to the second
and edges of colour three in the opposite direction. Use $A$
at the tail and $D$ at the head. All joining edges are safe.
At a centre there is at most one external centre and one external
endpoint, and at $D$ at most one external centre. No other
vertex has an external neighbour. These conditions persist under
restriction, so Claim~\ref{switch:swb-certified} applies at every stage.

For $25/14<u<9/5$ let $K$ consist of three disjoint labelled
spindles $\Sigma_1,\Sigma_2,\Sigma_3$ with the additional edges
$A_1A_2,A_1D_3,B_2B_3$. Take $B=K$ and $D=4$. Write
\[
 d=7u-11\in(3/2,8/5),\qquad
 c=21u-36=3d-3\in(3/2,9/5).
\]
At $a=25/14$ each nonempty part of a spindle has predimension
at least $3/2$, by adding $|T|/28$ to its value at $7/4$.
A set meeting one, two or three spindles of $K$ therefore has
$\delta_a$ at least $3/2,\,3-1,\,9/2-3$, respectively.
For $\theta=u-a$ this gives
$\delta_u(T)\ge3/2+\theta|T|$. The first thirteen records are
those computed at $9/5$, and subsequent ones are at least $a$.
Hence
\[
 F_u(n)\le 13a-785/36+\theta n
         =355/252+\theta n .
\]
This proves H1 with $L=3/2$.

For H3, a proper nonempty part of a spindle has predimension
at least $7/4+(u-7/4)>d$, since $u-7/4<1/20$.
A full spindle contributes $d$. A set meeting two spindles
therefore contributes at least $2d-1\ge3d-3$, and a set
meeting all three contributes at least $3d-3$. Thus every
set of predimension below $c$ lies in a single spindle.

Orient the host as above. Assign distinct ports at each block,
using $A_2,A_3$ for tails and $D_1,G_1,D_2,G_2,G_3$ for heads.
At birth there are at most three incident edges. With two
outgoing edges use $A_2,A_3$ and place the possible incoming
edge at $D_1$. With one outgoing edge use $A_2$ and place
incoming edges at $D_1,G_3$. With none use $D_1,D_2$ for the
incoming edges. Thus the birth edges occupy distinct spindles.
Assign later edges and the edges at initial vertices to unused
ports of the appropriate kind. The two degree bounds ensure
that these choices are possible. Only the birth edges need
occupy distinct spindles, which gives H3.

Every host edge is safe, as are $A_1A_2$ and $A_1D_3$.
The latter two certify $B_2B_3$ through $\Sigma_1$ because
their ends $A_2,D_3$ have different types. The external
neighbours of $A_1$ are a centre and an endpoint. At $A_2$
there is the centre $A_1$ and at most one further endpoint.
At $A_3$ there is at most one endpoint. Each of $B_2,B_3,D_3$
has just its indicated neighbour outside its spindle, and each
head port has at most one external centre. All remaining vertices
have no external neighbour. The host is simple, so no pair of
spindles is joined twice. These are certified complexes at every
stage, as required by Claim~\ref{switch:swb-certified}.

\subsubsection{Maximal chains}

Assume $9/5<\alpha<11/6$. Form $\mathrm{Ch}_s$ from $s$
labelled spindles by identifying $F_i$ with $D_{i+1}$ for
$1\le i<s$. Denote this vertex by $x_i$. The chain has $6s+1$
vertices and $11s$ edges, each edge in exactly one spindle.

Let $m$ be the largest $s$ with $S_\alpha(6s+1)\ge11s$.
The difference $S_\alpha(6s+1)-11s$ decreases by more than
$11-6\alpha>0$ at each step. Also
$S_\alpha(13)\ge71/12+9\cdot9/5=1327/60>22$, so $m$ exists
and $m\ge2$. Fix the table through $6(m+1)+1$ on $I$.
The same strict decrease gives the same maximum throughout $I$.

Put $B=\mathrm{Ch}_m$, $v=6m+1$, $a=r_u(v)$ and $\theta=u-a$.
Since $a\ge9/5$, the first four terms give
\[
 L=va-S_u(v)=\sum_{j\le v}(a-r_u(j))
 \ge4\cdot9/5-71/12=77/60 .
\]
Thus $\delta_a(B)=L+S_u(v)-11m\ge L$ and
$c=vu-11m=\delta_a(B)+v\theta>1$. Also
$c=u-m(11-6u)<u<2$.

For $b\le11/6$ the spindle edge maxima $e_j$ satisfy
$11-e_j\ge b(7-j)$ for $1\le j\le7$. Hence every nonempty
part of a spindle contributes at least $7b-11$ to $\delta_b$.
For a nonempty $T\subseteq V(B)$ split the spindles meeting
$T$ into runs, continuing from $i$ to $i+1$ exactly when
$x_i\in T$. A run of length $h$ counts $h-1$ retained glue
vertices twice and no edge twice. Its contribution is at least
\[
 h(7b-11)-(h-1)b=(6h+1)b-11h\ge vb-11m .
\]
The runs have disjoint retained vertices and no edges between
them in $B[T]$. For $b=a,u$ the last bound is positive.
Summing gives $\delta_a(T)\ge L$ and $\delta_u(T)\ge c$.
Together with \eqref{switch:swb-record} this proves H1 and also
$B\in\mathcal C_u$. H3 is vacuous. We take $D=4$.

It remains to identify the images of these blocks. Since
$5\cdot11-9\cdot6=1$, every fraction strictly between $9/5$ and
$11/6$ has denominator at least $5+6=11$. Thus
$S_\alpha(10)\le71/12+6\cdot9/5=1003/60<17$.
Lemma~\ref{switch:sw-spindle} therefore excludes diamond intersections
in $Y\in\mathcal C_\alpha$.

\begin{claim}\label{switch:swb-tree}
Let $s$ distinct induced spindles in $Y$ have connected
intersection graph. The incidence graph between the spindles
and the vertices belonging to at least two of them is a tree.
Their union has $6s+1$ vertices and $s\le m$.
\end{claim}

\begin{proof}
The incidence graph is connected. If it has $r$ edges in excess
of a tree, the sum of the multiplicities minus one over the
shared vertices is $s-1+r$. Thus the union has $6s+1-r$
vertices. Distinct spindles share no edge, so it spans at least
$11s$ edges. For $r\ge1$ this contradicts
$S_\alpha(6s)<6s\alpha<11s$. Hence $r=0$, and the edge
bound on the union gives $s\le m$.
\end{proof}

Under a homomorphism $h\colon\mathrm{Ch}_m\to Y$, write $P_i$ for
the image of the $i$th spindle. Consecutive images are distinct
and meet just at the image of $x_i$, since the glue is an anchor
in the first spindle and an endpoint in the second.
Apply Claim~\ref{switch:swb-tree} to the distinct images.
The walk through $P_1,h(x_1),P_2,\ldots,h(x_{m-1}),P_m$
in the incidence tree never backtracks. At an intermediate
spindle the entering and leaving vertices are images of its
distinct vertices $D,F$. At a glue vertex the incident
spindles are distinct. The walk is therefore a path.
Nonconsecutive spindles cannot meet, since a common vertex
would give a second path of length two between them.
Injectivity on each spindle now gives injectivity on the chain.

Maximality gives
$S_\alpha(v)<11m+11-6\cdot7/4=11m+1/2$,
by subtracting the next six records from $S_\alpha(v+6)$.
The image is consequently induced. If two such images meet,
their combined family of distinct spindles is connected and
has at most $m$ members by Claim~\ref{switch:swb-tree}. Each already
contains $m$ distinct spindles, so the two images coincide.
Thus distinct maximal chain images are disjoint.

The induced spindles of $B$ are exactly its constituent ones.
Any other would meet each constituent in at most one vertex,
although each of its edges belongs to a constituent.
An automorphism of $B$ therefore acts on their intersection
path. Reversal would send the anchor $F_1$ in the first
spindle to the endpoint $D_m$ in the last, contradicting
type preservation. Hence it fixes each spindle and each glue
vertex. Within a spindle the centre is fixed. Fixing $F$
fixes its endpoint neighbour $G$, and fixing $D$ fixes its
unique endpoint neighbour $G$. Applied at $F_1=D_2$, this
shows that $A_1,G_1,A_2,G_2$ are fixed individually.
The spindle edges and the glue identifications show that
these four vertices are pairwise nonadjacent.

Let $\mathcal W$ consist of the $\mathrm{Ch}_m$-decorations of
hosts of maximum degree four using these four ports injectively
at each block. Every stage has this form. If two adjacent
blocks had the same image, their induced isomorphisms would
differ by an automorphism fixing the ports. Their joining
edge would then map to a loop or to an edge between two of
the four ports. Thus adjacent images are disjoint, and the
unique possible external neighbour of a vertex maps outside
its own block image. This gives local injectivity.

In each range the block and the degree bound are fixed on $I$.
The subset bounds give a common positive choice of $\eta$ there,
and the bound for H2 gives a common $q_0$. The constants of
Theorem~\ref{switch:sw-block} therefore apply throughout the chosen
interval.
\end{proof}

\subsection{Certificates for the unary cut}\label{switch:swc-certificates}

A switch at a rational $u$ satisfies the inclusive edge bounds at $u$
and violates a strict bound on some vertex set. For the switches used
here, a homomorphism to $M_\alpha$ certifies membership in its age.
Together with the violating set this gives a certificate for $u<\alpha$.

For each irrational $\alpha\in(5/3,2)$ apply Theorem~\ref{switch:swb-local}
below $11/6$ and Corollary~\ref{switch:sw-upper} above $11/6$.
In either case we obtain a closed interval $J\subset(5/3,2)$ with
rational endpoints and $\alpha$ in its interior, positive constants
$M,t,q_0$ and a fixed labelled family $\mathcal W$. In the upper
range take $q_0=44$. Every reduced $u=p/q\in J$ with $q\ge q_0$
has a switch $W\in\mathcal W\cap(\mathcal C_{u+}\setminus\mathcal C_u)$
of order at most $Mq^t$. Rounding $M,t$ up to integers preserves
this bound since $q\ge1$, and rounding $q_0$ up leaves the eligible
denominators unchanged. For every $W\in\mathcal W$, a homomorphism
$W\to Y\in\mathcal C_\alpha$ implies $W\in\mathcal C_\alpha$.

The family on $J$ uses one of three decoration rules. Disjoint copies
of a fixed necklace $G_k$ or chain $\mathrm{Ch}_m$ use distinct ports
at each block, with the ports and orientations prescribed in the proof
of Theorem~\ref{switch:swb-local}. The host degree bound is three for $G_3$
and four for larger necklaces and chains. Certified complexes of
labelled spindles use the tests on at most three spindles in
Definition~\ref{switch:swb-complex}, with no further host degree bound.
For the vertex and connector spindles of Definition~\ref{switch:sw-decoration}
the host degree bound is seven, with distinct ports and opposite types
at each identification.

\begin{prop}\label{switch:swc-complete}
For admissible $\alpha<2$, the languages
$\operatorname{CSP}_{\mathrm c}(B_\alpha)$ and $\mathcal C_\alpha$
are polynomial-time many-one equivalent.
Both $\mathcal C_\alpha$ and $\operatorname{CSP}(M_\alpha)$
reduce by polynomial-time many-one maps to $\operatorname{CSP}(B_\alpha)$.
\end{prop}

\begin{proof}
For a complete instance $X$, let $G_X$ have adjacency relation
$E^X\cup(E^X)^{-1}$. Both target relations are irreflexive, so every
homomorphism $X\to B_\alpha$ is injective. By completeness and symmetry
of the target relations, these homomorphisms are precisely the induced
embeddings $G_X\to M_\alpha$. Thus $X$ is accepted exactly when
$G_X\in\mathcal C_\alpha$. Send every other string to $K_4$, which is
excluded since
$S_\alpha(4)\le 1+3/2+5/3+7/4=71/12<6$.

Conversely, append to a graph matrix its off-diagonal complement.
The resulting complete instance tests age membership in either signed
language. Appending a zero matrix instead preserves the graph
homomorphism question in the arbitrary signed language.
In both maps send malformed graph codes to $10$, the one-element
instance with an $E$-loop. All validity tests and matrix operations
take polynomial time.
\end{proof}

\begin{thm}\label{switch:swc-necessary}
Let $\alpha\in(5/3,2)$ be admissible. If any of
$\operatorname{CSP}(M_\alpha)$, $\operatorname{CSP}(B_\alpha)$,
$\operatorname{CSP}_{\mathrm c}(B_\alpha)$ or $\mathcal C_\alpha$
belongs to $\mathrm{NP}$, then $\mathrm{UC}_\alpha$ belongs to
$\mathrm{NP}$.
\end{thm}

\begin{proof}
Shrink $J$ once, retaining rational endpoints on either side of
$\alpha$, to exclude the finitely many rationals in $J$ of reduced
denominator less than $q_0$. For reduced $u=p/q\in J$ we have
\begin{equation}\label{switch:swc-test}
u<\alpha\quad\Longleftrightarrow\quad
\begin{aligned}
&\exists\,W\in\mathcal W,\quad
  \exists\,\varnothing\ne X\subseteq V(W)\text{ such that}\\
&|V(W)|\le Mq^t,\quad W\to M_\alpha,\quad
  e_W(X)>S_u(|X|).
\end{aligned}
\end{equation}
Equivalently, replace the two requirements $W\in\mathcal W$ and
$W\to M_\alpha$ by $W\in\mathcal C_\alpha$.
For $u<\alpha$ every fraction at most $u$ is below $\alpha$, so
$\mathcal C_{u+}\subseteq\mathcal C_\alpha$. The switch therefore
embeds in $M_\alpha$ and has a violating set $X$.
Conversely, the image of a homomorphism in \eqref{switch:swc-test} induces
a finite member of $\mathcal C_\alpha$, whence $W\in\mathcal C_\alpha$
by the property of $\mathcal W$. In either version $\alpha<u$ would
give $\mathcal C_\alpha\subseteq\mathcal C_u$ by comparison of the
records, contradicting the inequality on $X$. Equality is excluded
by irrationality.

By Proposition~\ref{switch:swc-complete} it suffices to have a polynomial-time
verifier with polynomially bounded certificates for the graph CSP or
the age. On a well-formed input $1^a0\,1^b$ reduce $a/b=p/q$ by
Euclid's algorithm. Accept below $J$ and reject above $J$.
Inside $J$ guess the matrix of $W$ of order $n\le Mq^t$, a nonempty
set $X$ and an accepting certificate for the corresponding verifier
on that matrix. For the graph CSP also guess the labels witnessing
$W\in\mathcal W$.

Check that the labels give injections of the fixed blocks into $V(W)$.
For necklaces, chains and certified complexes check that the blocks
partition $V(W)$ and have the prescribed internal adjacency matrices.
Recover the host from the remaining edges, allowing at most one edge
between any two blocks.

For necklaces and chains check that the incident host edges use
distinct ports at each block. For $G_3$ check host degree at most
three and an orientation using $x_0,x_3$ at tails and $x_1,x_2$ at
heads. For $G_k$ with $k\ge5$ and for chains check host degree at
most four, using $x_1,\ldots,x_{k-1}$ and $A_1,G_1,A_2,G_2$,
respectively.

For a spindle complex apply Definition~\ref{switch:swb-complex} without
an extra degree bound or a distinct-port requirement. In particular,
$A$ may have several external neighbours. Check that external
neighbours of each vertex in different spindles have different
types, distinguishing the centre $A$, anchors $B,C,E,F$ and
endpoints $D,G$. For each unsafe joining edge try all third
spindles for safe edges to both spindles, with distinct ends in
the third spindle or different types at the other ends.

For $D(P)$ check that the supplied host $P$ is simple of maximum
degree at most seven. Check disjointness within each of the vertex
and connector lists. The connector for $xy$ must meet exactly the
vertex spindles at $x,y$, once each. Check that its two ports are
distinct and that the ports at each host vertex are distinct.
Each identification must pair an anchor with a non-anchor.
Check coverage and equality of the edge set with the union of
the listed spindle edges. Here $n=7|V(P)|+5|E(P)|$.

These are precisely the defining conditions for the chosen
decorations, so $W$ admits such labels exactly when $W\in\mathcal W$.
The lists have polynomial length and all tests take polynomial
time in $n$.

For $s=|X|$ compute $r_u(j)$ up to $s$ by taking successive maxima
of $(\lceil pj/q\rceil-1)/j$, the largest fraction below $u$ with
denominator $j$. Every denominator divides $s!$, so the integer
$s!S_u(s)<2s\cdot s!$ has $O(s\log(s+1))$ bits. Compare it with
$s!e_W(X)$ by exact arithmetic. Since $q\le b<a+b+1$, even the
$n^2$-bit matrix and the certificate for it have polynomial length
in the unary input, and all checks take polynomial time.
Both completeness and soundness follow from \eqref{switch:swc-test} and
its age version. The verifier need neither construct a switch nor
test membership in $\mathcal C_{u+}$.
\end{proof}

\subsection{Dense families of cuts}\label{switch:swc-examples}

\begin{thm}\label{switch:swc-dense}
Every nonempty open interval $I\subseteq(5/3,2)$ contains an
admissible $\alpha$ with $\mathrm{UC}_\alpha\in\mathrm P$.
It also contains $2^{\aleph_0}$ admissible $\alpha$ for which
$\mathrm{UC}_\alpha$, $\operatorname{CSP}(M_\alpha)$ and
$\operatorname{CSP}(B_\alpha)$ are all undecidable.
\end{thm}

\begin{proof}
For positive continued fraction digits $a_i$ put
$v_{-1}=(1,0)$, $v_0=(a_0,1)$ and
$v_m=a_mv_{m-1}+v_{m-2}$ for $m\ge1$, writing $v_m=(p_m,q_m)$.
The determinant $p_mq_{m-1}-p_{m-1}q_m$ starts at $-1$ and changes
sign at each step. Since $q_1\ge q_0=1$ and $q_m\ge2q_{m-2}$ for
$m\ge2$, we have $q_m\ge2^{\lfloor m/2\rfloor}$.

Put $T_m(x)=(p_mx+p_{m-1})/(q_mx+q_{m-1})$.
The identities $T_0(x)=a_0+1/x$ and
$T_{m+1}(x)=T_m(a_{m+1}+1/x)$ give nested closed cylinders
$T_m([1,\infty])$ with endpoints $p_m/q_m$ and
$(p_m+p_{m-1})/(q_m+q_{m-1})$.
By the determinant their lengths are $1/(q_m(q_m+q_{m-1}))$,
so their intersection is a single point $\alpha$.
The next cylinder gives $\alpha=T_m(x_{m+1})$ with
$x_{m+1}\in[a_{m+1},a_{m+1}+1]$.
Injectivity gives $x_m=a_m+1/x_{m+1}$ with $x_0=\alpha$.
Thus every $x_{m+1}>1$ and $\lfloor x_m\rfloor=a_m$.
A rational $x_m=c/d$ in lowest terms would give
$x_{m+1}=d/(c-a_md)$ with $0<c-a_md<d$, forcing an infinite
descent of denominators. Hence $\alpha$ is irrational and has
precisely the prescribed expansion.

Conversely, starting with an irrational $x_0\in I$, put
$a_m=\lfloor x_m\rfloor$ and $x_{m+1}=1/(x_m-a_m)$.
The fractional part is irrational and lies in $(0,1)$, so its
reciprocal is again irrational and greater than one. Substitution
gives $x_0=T_m(x_{m+1})$ for every $m$.

Take this expansion through an odd index large enough that its
closed cylinder lies in $I$. Thereafter choose
\[
a_{2k}=2^{e_kq_{2k-1}^2},\qquad
e_k\in\{1,2\},\qquad a_{2k+1}=1.
\]

If $a/b<c/d$ and $bc-ad=1$, every intermediate fraction $h/j$
satisfies $j=d(bh-aj)+b(cj-dh)\ge b+d$.
Fix a new even digit $A=a_{2k}$ and write
$(p,d)=v_{2k-2}$, $(P,Q)=v_{2k-1}$ and $x=x_{2k}$.
Then $Pd-Qp=1$ and $\alpha=(p+xP)/(d+xQ)$ with $A<x<A+1$.
For $0\le t<A$ put $D_t=d+tQ$.
The fraction $(p+tP)/D_t$ lies below $\alpha$ and has determinant
one with $P/Q>\alpha$. Thus it equals $r_\alpha(j)$ throughout
$D_t\le j<D_{t+1}$, since an intermediate fraction would require
denominator at least $D_t+Q$. Subtraction gives
\[
\sum_{j=D_t}^{D_{t+1}-1}(\alpha-r_\alpha(j))
 =\frac{Q(x-t)}{D_t(d+Qx)}
 \ge\frac{1}{8tQ}\qquad(1\le t\le A/2),
\]
where $x-t>x/2$, $D_t\le2tQ$ and $d+Qx\le2Qx$.
Hence the block $[d,q_{2k})$ contributes at least
$\ln(1+A/2)/(8Q)\ge(Q^2-1)\ln 2/(8Q)$ to the sum of the deficits.
These blocks are disjoint and $Q$ tends to infinity, so
$F_\alpha(n)$ increases without bound.

Set every $e_k=1$. On input $1^a0\,1^b$ compute the convergents
through the first $m$ with $q_m+q_{m-1}>b$.
The cylinder is shorter than $1/(bq_m)$, whereas any nonzero
distance from $a/b$ to $p_m/q_m$ is at least $1/(bq_m)$.
Thus $a/b$ cannot lie in its interior. Accept exactly when $a/b$
is at most the smaller endpoint, comparing by cross multiplication.
There are $O(\log(b+1))$ steps. All earlier denominators are at most
$b$, so even a new even digit at the stopping step is written as
a one followed by at most $b^2$ zeros. The prefix is fixed, and the
recurrences therefore use integers of $O((b^2+1)\log(b+1))$ bits.
This gives a polynomial-time algorithm in the unary input length.

Finally, two choices first differing at $e_k$ have the same
$q_{2k-1}$ and different $a_{2k}$. They give distinct irrationals,
and a rational strictly between them distinguishes their unary cuts.
Finite machine descriptions form a countable set, so only countably
many languages are decidable. Hence continuum many of these cuts
are undecidable. For each fixed $\alpha$ a graph CSP decider would
decide its cut by enumerating the bounded graphs, labels and sets
in \eqref{switch:swc-test}, using the fixed interval and constants there.
An arbitrary signed CSP decider would do so as well by
Proposition~\ref{switch:swc-complete}.
\end{proof}

\section{Complete and arbitrary instances for the Pantano parameter}\label{sec:tech-pantano}
\subsection{Searching for a large part of a violation}\label{pantano:pa:tools}

An allocation of the edges of a graph expresses the predimension of a set as the capacity of its outgoing cut. From a vertex inside the set we see those arcs of the cut whose tails we can reach without leaving the set. We first give a search for the whole cut when each arc is seen from at least half the vertices. With two allocations we can also use the arcs of the cut to select vertices inside the set.

\subsubsection{Searching for a certificate}

Let \(N\) be a finite directed network on \(V\cup\{t\}\) with sink \(t\notin V\), without loops and possibly with parallel arcs. The capacities \(w_e\) are positive integers. Write \(w(Z)=\sum_{e\in Z}w_e\), let \(R_v(N-Z)\) be the set reachable from \(v\) after deleting \(Z\), and put
\[
 T_Z=\{v\in V\mid t\notin R_v(N-Z)\}.
\]
Write \(\partial X\) for the arcs leaving \(X\), including those going to \(t\).

Fix an integer \(J\ge1\) and a real \(c_0\). Let \(h\colon\{0,\ldots,|V|\}\to\mathbb R\) be nondecreasing. A certificate is a set of arcs \(Z\) with \(w(Z)\le J\) and \(h(|T_Z|)>c_0+w(Z)\). We have access to the comparisons \(h(s)>c_0+u\) for integers \(0\le s\le |V|\) and \(0\le u\le J\).

\begin{thm}[Certificate search]\label{pantano:pa:certificates}
Assume that for every nonempty certificate \(Z\) of minimum weight and every \(e\in Z\),
\[
 |T_Z\setminus T_{Z\setminus\{e\}}|\ge \tfrac12|T_Z|.
\]
There is a deterministic algorithm which finds a certificate if one exists and otherwise reports that none exists. With polynomial-time comparisons its running time is \(2^{O(J)}\) times a polynomial in the input length.
\end{thm}

Both searches use the following count. Given a list \(E_1,\ldots,E_m\) of subsets of a finite set, call \(X\) \(\eta\)-covered if there is a probability distribution on the indices such that a random member of the list contains each element of \(X\) with probability at least \(\eta\). The distribution may depend on \(X\).

\begin{lem}[Counting covered sets]\label{pantano:pa:t:covered}
Let \(m\ge1\), let \(|E_i|\le q\) for all \(i\), and let \(0<\eta\le1\) be rational. The number of \(\eta\)-covered sets of size at most \(q\) is at most \(\mathrm e^q(m2^q)^{1/\eta}\). They can be listed without repetitions in time polynomial in the input length per set, including the cost of unsuccessful extensions.
\end{lem}

\begin{proof}
Order the union of the list and identify subsets with their indicator vectors. Let \(X\) be uniform on the family being counted, which contains the empty set. Conditional on \(X\), choose an index \(I\) according to a witnessing distribution and put \(Y=X\cap E_I\). Write \(\mathcal H\) for entropy in bits. By the chain rule and the bound on entropy in terms of support size \cite[Theorems~2.2.1 and~2.6.4]{CT06},
\(\mathcal H(X)\le\mathcal H(Y)+\mathcal H(X\mid Y)\) and \(\mathcal H(Y)\le\log_2 m+q\).

Factor the probability of \(X\) into successive conditional bit probabilities given the preceding bits. Let \(A\) and \(B\) be the expected sums of their negative binary logarithms over the ones and the zeros, respectively. Thus \(\mathcal H(X)=A+B\). At a prefix with conditional probability \(p\) of a one, the contribution of a zero in conditional expectation is
\(-(1-p)\log_2(1-p)\le p\log_2\mathrm e\).
Summing gives \(B\le(\log_2\mathrm e)\mathbb E|X|\le q\log_2\mathrm e\).

Given \(Y=y\), use a reference distribution on bit strings which forces a one wherever \(y_i=1\) and otherwise uses the original conditional probabilities of \(X_i\) given the prefix of the string being generated. Use a fair bit at prefixes of probability zero. These successive distributions define a probability law \(Q(\cdot\mid y)\), positive on the conditional support of \(X\). The conditional entropy is at most the expected negative logarithm under this law, by applying \(\ln t\le t-1\) to the ratio of \(Q\) to the conditional law of \(X\). Every zero retains its contribution. Given \(X\), each one retains its contribution with probability at most \(1-\eta\). Hence
\[
 \mathcal H(X\mid Y)\le(1-\eta)A+B,\qquad
 \eta\mathcal H(X)\le\log_2 m+q+\eta B.
\]
Exponentiating gives the asserted count.

Coverage is hereditary, and a covered set lies in the union of the list. For \(\eta=a'/b'\), test coverage of \(X\) by the rational linear system
\(\lambda_i\ge0\), \(\sum_i\lambda_i=1\),
\(b'\sum_{i:x\in E_i}\lambda_i\ge a'\) for \(x\in X\).
Its encoding length is polynomial in the input length, so feasibility takes polynomial time \cite{Kha79}, \cite[\S~2.1, p.~15, and Theorem~13.4, p.~170]{Sch86}. Starting with the empty set, output each visited set and try adjoining each element later than its last element in the fixed order. Recurse only on sets passing the size and feasibility tests. Removing the last element gives the unique parent of every nonempty covered set. There are at most as many tests per visited set as elements of the union.
\end{proof}

\subsubsection{Cuts seen from a vertex}

An important \(v,t\)-cut is an inclusion-minimal set of arcs separating \(v\) from \(t\) for which no cut of at most the same size leaves a strictly larger set reachable from \(v\). In a simple directed graph with \(n'\) vertices and \(m'\) arcs, the important cuts of size at most \(q\) number at most \(4^q\) and can be listed in time \(O(4^q q^2(n'+m'))\) for \(q\ge1\) \cite[\S~8.5, Definition~8.34, Proposition~8.35 and Theorem~8.36, p.~272]{CFKLMPPS15}.

We use a list \(\mathcal F_q(N)\) of weighted cuts. Include the empty set. For each \(v\in V\) reaching \(t\), replace every arc \(e\) by \(\min(w_e,q+1)\) directed paths of length two with distinct new middle vertices. For each important \(v,t\)-cut of size at most \(q\) in this graph, let \(P\) consist of the original vertices reachable from \(v\) after the cut and include \(\partial P\) in the list.

The weight of \(\partial P\) equals the size of the cut upstairs. To see this, an inclusion-minimal cut consists precisely of the arcs leaving its reachable set, since these arcs alone separate. A path whose initial vertex is unreachable has unreachable middle vertex. If both ends are reachable, the middle vertex is reachable as well, since restoring the first arc to an omitted middle vertex would only lead back into the reachable set. Thus precisely the paths replacing arcs of \(\partial P\) contribute, each with one arc. None of these arcs of \(\partial P\) can have weight greater than \(q\). Projecting paths back to the original graph gives \(R_v(N-\partial P)=P\).

Moreover, if \(I\) separates \(v\) from \(t\) and \(w(I)\le q\), a listed cut for \(v\) of weight at most \(w(I)\) leaves at least \(R_v(N-I)\) reachable. In fact, for \(P'=R_v(N-I)\) we have \(\partial P'\subseteq I\). Cutting the last arc of each path replacing an arc of \(\partial P'\) costs at most \(w(I)\) and leaves precisely \(P'\) reachable among the original vertices. Among cuts upstairs of at most this cost preserving reachability of \(P'\), maximize the reachable set by inclusion and then minimize the cut by inclusion. This gives an important cut, whose projection has the required property. The list has length at most \(1+|V|4^q\), and its construction takes \(4^q\) times a polynomial in \(q\) and the input length, since each arc gives at most \(q+1\) paths.

\begin{proof}[Proof of Theorem~\ref{pantano:pa:certificates}]
Test the empty deletion first. If a certificate exists and this test fails, choose a certificate \(Z\) of minimum weight and, subject to this, with \(|T_Z|\) maximum. Put \(U=T_Z\). Restoring any \(e\in Z\) destroys the certificate and strictly decreases the isolated set, by positivity of the weights and monotonicity of \(h\). A simple path to \(t\) from a vertex thereby lost uses \(e\) exactly once. Its initial and final segments in \(N-Z\) show that \(e\) goes from \(U\) to its complement. Conversely every arc leaving \(U\) belongs to \(Z\). By the choice of \(Z\) and monotonicity of \(h\) we have
\begin{equation}\label{pantano:pa:t:extreme}
 Z=\partial U,\qquad
 U\subseteq T_I,\quad w(I)\le w(Z)\quad\Longrightarrow\quad T_I=U.
\end{equation}

We give the consequences of \eqref{pantano:pa:t:extreme} that will also be used for the two comparisons. For \(v\in U\) put \(P_v=R_v(N-Z)\) and \(J_v=\partial P_v\). Then \(P_v\subseteq U\) and \(J_v\subseteq Z\). Every arc of \(J_v\) goes to \(t\) or to a vertex reaching \(t\) in \(N-Z\). Thus \(R_v(N-J_v)=P_v\), and restoring any arc of \(J_v\) reconnects \(v\) to \(t\). More generally, for \(I\subseteq Z\),
\begin{equation}\label{pantano:pa:t:trace}
 T_I=\{v\in U\mid J_v\subseteq I\},\qquad
 \partial T_I=\bigcup_{v\in T_I}J_v\subseteq I.
\end{equation}
For the first equality, an uncut arc of \(J_v\) gives a path out through its tail in \(P_v\). For the second, \(P_v\subseteq T_I\) whenever \(v\in T_I\), and every arc leaving \(T_I\) belongs to \(I\subseteq Z\) and hence to the boundary seen from its own tail.

Suppose a cut \(F\) separating \(v\) from \(t\) has \(w(F)\le w(J_v)\) and \(Q=R_v(N-F)\supsetneq P_v\). Replace \(J_v\) in \(Z\) by \(F\), obtaining \(Z'=(Z\setminus J_v)\cup F\). The set \(Q\) is closed under the remaining arcs. Every remaining arc leaving \(U\) has tail in \(P_v\subseteq Q\), so \(U\cup Q\subseteq T_{Z'}\). A path in \(N-F\) from \(v\) to \(Q\setminus P_v\) first leaves \(P_v\) through an arc of \(J_v\), whose head lies outside \(U\). Thus \(T_{Z'}\) strictly contains \(U\), contrary to \eqref{pantano:pa:t:extreme}. The projection property now gives
\begin{equation}\label{pantano:pa:t:membership}
 J_v\in\mathcal F_q(N)\qquad\text{whenever }q\ge w(J_v).
\end{equation}
In fact the dominating projection must have reachable set \(P_v\) and hence boundary \(J_v\). If \(v\) cannot reach \(t\) even in \(N\), then \(J_v=\varnothing\).

For \(e\in Z\), \eqref{pantano:pa:t:trace} identifies the vertices seeing \(e\) with \(T_Z\setminus T_{Z\setminus\{e\}}\). Taking \(v\) uniformly in \(U\) therefore witnesses that \(Z\) is \(1/2\)-covered by \(\mathcal F_J(N)\), by \eqref{pantano:pa:t:membership} and the hypothesis. Also \(|Z|\le w(Z)\le J\).

List the \(1/2\)-covered sets of size at most \(J\) by Lemma~\ref{pantano:pa:t:covered}, treating parallel arcs as distinct elements. For each set of weight at most \(J\), compute its isolated set by reverse reachability from \(t\) and make the defining comparison. Return the first certificate found. The chosen \(Z\) occurs in the enumeration, and every output passes the test. The count in Lemma~\ref{pantano:pa:t:covered} and the length bound for \(\mathcal F_J(N)\) give the asserted running time.
\end{proof}

\subsubsection{Two comparisons}

Let \(\alpha>1\). Write \(r(j)\) for the largest rational \(p/d<\alpha\) with integers \(p\ge0\) and \(1\le d\le j\). The records \(r(j)\) are nondecreasing. Put \(S(s)=\sum_{j=1}^s r(j)\), with \(S(0)=0\). Let \(G\) be a finite simple graph on \(V\), where \(n=|V|\ge1\), and let \(e(X)\) count the edges induced by \(X\). A violation is a nonempty \(X\subseteq V\) with \(e(X)>S(|X|)\). Write \(\mathcal C_\alpha\) for the class of finite simple graphs without violations \cite[Definition~11, (1), (2), (4) and~(10)]{BBHS26}.

Fix positive integers \(A_0,B_0,a,b\) with \(A_0/B_0>a/b>\alpha\). A \((p,q)\)-allocation assigns nonnegative integers to the incidences of edges with vertices, with sum \(q\) on each edge and sum at most \(p\) at each vertex. Let \(x,x'\) be given allocations for \((A_0,B_0)\) and \((a,b)\), respectively.

Form a network \(D\) with \(x_{u,uv}\) unit arcs \(u\to v\) for each ordered pair of adjacent vertices and \(A_0-\sum_{e\ni u}x_{u,e}\) unit arcs \(u\to t\). Call its individual arcs labels and write \(dX\) for the labels leaving \(X\). Form \(N\) using \(x'\), with capacities \(x'_{u,uv}\) and \(a-\sum_{e\ni u}x'_{u,e}\), omitting zero capacities. For the remainder of this section \(T_I\) refers to deletions in \(D\). Summing at the vertices of \(X\) cancels the two contributions of each internal edge against the allocated total on that edge. Thus the two outgoing cuts have values
\[
 k(X)=|dX|=A_0|X|-B_0e(X),\qquad
 c(X)=a|X|-be(X).
\]
Put
\[
 M=\frac b{A_0b-aB_0},\qquad
 \mu(X)=\frac{|X|}{M},\qquad
 \psi(X)=\frac{B_0}{b}c(X)=k(X)-\mu(X).
\]
Write \(g_-(s)=A_0s-B_0S(s)\), \(g(s)=as-bS(s)\) and \(f(s)=(B_0/b)g(s)\). Since \(g(s)-g(s-1)=a-br(s)>0\), both \(g\) and \(f\) are strictly increasing. A violation is equivalently a set \(X\) with \(c(X)<g(|X|)\).

\begin{thm}[Finding a large subset of a violation]\label{pantano:pa:anchors}
Let \(K\ge1\) and \(H\ge10\) be integers. Assume the following conditions.
\begin{enumerate}
\item \(M\ge1\) and \(n\ge\lfloor M\rfloor+1\). For integers \(i,j\) with \(1\le j\le n-1\), the inequality \(i/j<a/b\) implies \(i/j<\alpha\).
\item There is no violation of size at most \(\lfloor M\rfloor\).
\item We have \(f(n)\le H\) and
\[
 \begin{aligned}
 f(j)&\le K+1
     &&\text{for }\lfloor M\rfloor<j\le\min(n,2HM),\\
 g_-(j)&\ge K-8\ln(M/j)-2
     &&\text{for }1\le j\le\lfloor M\rfloor .
 \end{aligned}
\]
\end{enumerate}
Given the graph, the two comparisons and their allocations, and \(K,H\), a deterministic algorithm lists vertex sets in time
\[
 2^{O(K+H)}
 \operatorname{poly}\bigl(n+A_0+B_0+a+b+
          \operatorname{bitlen}(K)+\operatorname{bitlen}(H)\bigr).
\]
For every violation \(U\) of minimum \(c\) and, among these, of maximum size, the list contains an \(R\subseteq U\) with \(|R|\ge M\).
\end{thm}

In particular the search takes polynomial time when the four comparison integers are polynomially bounded in \(n\) and \(K,H=O(\log n)\).

\subsubsection{Boundaries and closure}

For the analysis fix any \(U\) as in Theorem~\ref{pantano:pa:anchors} and put \(Z=dU\), \(s=\mu(U)\), \(z=|Z|\). The hypotheses give \(s>1\), \(\psi(U)<f(|U|)\le H\) and \(z=\psi(U)+s<H+s\). For every nonempty \(X\) with \(\mu(X)<1\), the absence of small violations gives
\begin{equation}\label{pantano:pa:t:lower}
 k(X)\ge g_-(|X|)\ge K-8\ln(1/\mu(X))-2.
\end{equation}

Every \(X\subsetneq U\) with \(c(X)<c(U)\) has size less than \(|U|/2\). Otherwise put \(j=|X|\), \(d=|U|-j\) and \(i=e(U)-e(X)\). Then \(1\le d\le j\le n-1\), and \(ad-bi>0\) gives \(i/d<a/b\), hence \(i/d<\alpha\). By minimality \(X\) is not a violation. Consequently
\(i>S(|U|)-S(j)\ge d r(j+1)\),
since the lower records are nondecreasing. This contradicts the definition of \(r(j+1)\), as \(d\le j\).

A superset \(Y\) of \(U\) with \(\psi(Y)\le\psi(U)\) is a violation by monotonicity of \(g\), so the two extremal choices force \(Y=U\). In particular \(T_Z=U\), since \(U\subseteq T_Z\) and \(dT_Z\subseteq Z\) give \(\psi(T_Z)\le\psi(U)\). More generally, \(U\subseteq T_I\) and \(|I|\le z\) give \(k(T_I)\le |I|\) and \(\mu(T_I)\ge s\), hence \(T_I=U\). This is precisely \eqref{pantano:pa:t:extreme} in \(D\). With \(P_v=R_v(D-Z)\) and \(J_v=dP_v\), the boundary exchange proving \eqref{pantano:pa:t:trace} and \eqref{pantano:pa:t:membership} applies in \(D\).

Each label of \(Z\) is seen from a set of normalized size at least \(1/4\). In fact, for \(e\in Z\) put \(X=T_{Z\setminus\{e\}}\). By \eqref{pantano:pa:t:trace}, \(U\setminus X=\{v\in U\mid e\in J_v\}\), and \(k(X)\le z-1\). If \(\mu(U\setminus X)<1/4\), then \(\psi(X)\le\psi(U)-1+\mu(U\setminus X)<\psi(U)\). The preceding half-size bound would give \(\mu(U\setminus X)>s/2\), a contradiction. Thus
\begin{equation}\label{pantano:pa:t:loss}
 \mu(\{v\in U\mid e\in J_v\})\ge1/4\qquad(e\in Z).
\end{equation}

For \(R\subseteq V\) let \(C(R)\) be the largest minimizer of \(c\) among supersets of \(R\). The cut function \(c\) is submodular, by summing the submodular indicators of individual outgoing arcs with their capacities. The minimizers are therefore closed under union and intersection. To compute the largest one, add a source with arcs of capacity \(na+1\) to the vertices of \(R\) in \(N\). Augment an integral flow along residual paths until no path to \(t\) remains. There are at most \(na\) augmentations by the cut containing all of \(V\) on the source side. The vertices not reaching \(t\) residually form the largest minimum source side, since no residual arc leaves this side and no residual arc can leave any minimum source side at maximum flow. Removing the source gives \(C(R)\).

For \(R\subseteq R'\), the intersection of \(C(R)\) and \(C(R')\) is a candidate for \(R\). Submodularity then makes their union a minimizer for \(R'\), so \(C(R)\subseteq C(R')\). Also \(C(C(R))=C(R)\), since any minimizer over supersets of \(C(R)\) minimizes over supersets of \(R\). If \(R\subseteq U\), intersecting \(C(R)\) with \(U\) gives \(c(C(R)\cup U)\le c(U)\), whence \(C(R)\subseteq U\) and \(\psi(C(R))\le\psi(U)\).

Forcing \(v\notin C(R)\) into the root set strictly increases the closure and its cost, since equality of costs would contradict maximality of \(C(R)\). The resulting increase in \(k=\psi+\mu\) is a positive integer. Thus a gain of less than \(M/2\) vertices raises \(\psi\) by more than \(1/2\).

\begin{lem}[Extending a set of vertices]\label{pantano:pa:t:extend}
Given \(R\subseteq V\), in time \(2^{O(H)}\) times a polynomial in the numerical input of Theorem~\ref{pantano:pa:anchors} we can list sets \(W\) and pairs \((W,I)\) with \(I=dW\), together with \(T_I\). If \(R\subseteq U\), some output is either a set \(W\subseteq U\) with \(\mu(W)\ge1\), or a pair with \(\mu(W)<1\) satisfying
\[
 \begin{gathered}
 R\subseteq W\subseteq T_I\subseteq U,\qquad
 I=dW=dT_I=\bigcup_{v\in W}J_v=\bigcup_{v\in T_I}J_v\subseteq Z,\\
 |I|<\psi(U)+1 .
 \end{gathered}
\]
\end{lem}

\begin{proof}
Start with roots \(R\) and no marked labels. At each node take the closure \(W\) of the current roots. If \(\mu(W)\ge1\), output \(W\). Otherwise choose the first unmarked label of \(dW\) with head in \(V\). If there is none, output \((W,dW)\) and \(T_{dW}\). For a chosen label branch on marking it or adding its head to the roots. Stop branching at depth \(3H+3\).

Follow the choices marking heads outside \(U\) and forcing heads inside \(U\). The closures increase by inclusion inside \(U\), so every mark persists on their boundary. While \(\mu(W)<1\) there are fewer than \(H+1\) marks, since \(k(W)=\psi(W)+\mu(W)<H+1\). At most two forces can gain at least \(M/2\) vertices before reaching normalized size one. Fewer than \(2H\) other forces are possible since \(0\le\psi(W)\le\psi(U)<H\). Thus the depth bound does not interrupt this branch.

At a small terminal closure every label of \(I=dW\) leaves \(U\), including the terminal labels. Hence \(W\subseteq T_I\subseteq U\) and \(I=dT_I\), since each label of \(I\) has tail in \(W\) and head outside \(U\). For \(v\in W\) we have \(P_v\subseteq W\) as \(dW\subseteq Z\). Every label of \(I\) is seen from its tail, giving the first union, and \eqref{pantano:pa:t:trace} gives the second. Finally \(k(W)=\psi(W)+\mu(W)<\psi(U)+1\). Each node costs a closure and reachability computations, and the tree is binary.
\end{proof}

\subsubsection{Selecting vertices from labels}

We give each label of \(D\) a list of \(b\) slots, holding vertices or the symbol \(\bot\). The lists are computed independently of \(U\). For the analysis certain slots will be called good. They lie on labels of \(Z\) and hold vertices of \(U\). Writing \(bd_e\) for the number of good slots on label \(e\), we require
\begin{equation}\label{pantano:pa:t:slots}
 \begin{gathered}
  0\le d_e\le1,\qquad \sum_{e\in Z}d_e=s,\\
  \#\{\text{good slots holding a vertex of }X\}\le b\mu(X)
  \quad(X\subseteq V).
 \end{gathered}
\end{equation}

For adjacent \(u,v\) write \(D_{uv}=x_{u,uv}\) and \(F_{uv}=B_0x'_{u,uv}/b\). Let \(D_{ut}\) be the number of terminal labels at \(u\) and \(F_{ut}=(B_0/b)(a-\sum_{e\ni u}x'_{u,e})\). Since both allocations in these units sum to \(B_0\) on each edge, the transport \(\phi_{uv}=\max(F_{uv}-D_{uv},0)\) satisfies \(\phi_{vu}\le D_{uv}\). Moreover
\[
 \sum_v(\phi_{uv}-\phi_{vu})
 =\sum_v(F_{uv}-D_{uv})
 =D_{ut}-F_{ut}-1/M,
\]
where the sums range over the neighbors of \(u\). Multiplying by \(b\) gives an integral flow with input \(bD_{ut}\) from a new source at \(u\), transport \(b\phi_{uv}\) along the edges, and two outputs at \(u\) to a new sink, of sizes \(bF_{ut}\) and \(b/M=A_0b-aB_0\). Distinguish the second output.

Decompose this flow into unit paths and cycles by integral flow decomposition \cite[Theorem~3.5]{AMO93}, and discard the cycles. Exactly \(b/M\) paths end through the distinguished output at each vertex. Assign the paths starting at \(u\) to the slots of its terminal labels, \(b\) per label. Assign each passage from \(v\) to \(u\) to a separate slot of a label \(u\to v\), possible since \(b\phi_{vu}\le bD_{uv}\). A slot assigned to a path ending through a distinguished output holds its end vertex. All other slots hold \(\bot\). These lists take polynomial time to construct, since the total flow value is at most \(bnA_0\) and the unit paths can be taken simple.

For each distinguished path ending in \(U\), choose the slot of its last passage into \(U\), or its starting slot if all its vertices in \(V\) lie in \(U\). The reversed passage label in the first case and the terminal label in the second both leave \(U\). These are the good slots. They are distinct, and counting the distinguished paths by their ends gives \eqref{pantano:pa:t:slots}.

We shall select several slots at once. The following walk construction allows the sets to be avoided to depend on \(U\).

\begin{lem}[Selecting walks]\label{pantano:pa:t:walks}
Let \(\Omega\) be a list of \(N_1\ge1\) positions, padded with dummies to \(N_0=\lceil\sqrt{N_1}\rceil^2\) positions. Given rational \(0<\gamma\le1\) and an integer \(\ell\ge1\), a list of walks of \(\ell+1\) positions can be constructed in time
\[
 2^{O(\ell\log(2/\gamma))}
 \operatorname{poly}(N_0+\operatorname{bitlen}(\gamma)).
\]
Let \(A\subseteq\Omega\) have size at least \(\gamma N_0\), and let \(B_1,\ldots,B_r\subseteq\Omega\), with \(r\le2^\ell\), satisfy \(|A\cap B_i|\le\gamma N_0/16\). Some listed walk stays in \(A\) and has a position outside each \(B_i\).
\end{lem}

\begin{proof}
Identify the padded list with \((\mathbb Z/m\mathbb Z)^2\), where \(m=\lceil\sqrt{N_1}\rceil\). Use the four permutations
\((x,y)\mapsto(x+2y+j,y)\) and \((x,y)\mapsto(x,y+2x+j)\) for \(j=0,1\), and their inverses. The sum of their permutation matrices has nonconstant eigenvalues of absolute value at most \(5\sqrt2\) \cite[Construction~8.1 and Theorem~8.2]{HLW06}. Adding eight identity moves and dividing by \(16\) gives a symmetric transition matrix \(P_0\) with nonconstant eigenvalues in \([0,19/20]\).

Take the least \(\sigma\ge0\) with \((19/20)^\sigma\le\gamma/16\). List every starting position and every string of \(\sigma\ell\) moves, recording positions at intervals of \(\sigma\) moves. Uniform choices give a stationary chain with transition matrix \(P=P_0^\sigma\). Its distance in operator norm from the projection onto constants is \(\lambda\le\gamma/16\).

For a set \(E\) of density \(\theta\), let \(P_E\) be the compression of \(P\) to \(E\). The probability \(p(E)\) that all recorded positions belong to \(E\) satisfies
\[
 \theta\max(\theta-\lambda,0)^\ell
 \ \le\ p(E)=N_0^{-1}\mathbf1_E^{\,T}P_E^\ell\mathbf1_E
 \ \le\ \theta(\theta+\lambda)^\ell .
\]
The compressed projection onto constants has norm \(\theta\), giving the upper bound. For \(E\ne\varnothing\) the Rayleigh quotient on \(\mathbf1_E\) is at least \(\theta-\lambda\). Since \(P_E\) is positive semidefinite, convexity of \(x^\ell\) on its spectrum gives the lower bound by averaging with the squared coordinates of \(\mathbf1_E/\sqrt{|E|}\) in an orthonormal eigenbasis.

Thus \(p(A)\ge\gamma(15\gamma/16)^\ell\), whereas \(p(A\cap B_i)\le(\gamma/16)(\gamma/8)^\ell\). The sum of the latter probabilities is strictly less than \(p(A)\). The list has \(N_0 16^{\sigma\ell}\) walks, and \(\sigma\le1+20\ln(16/\gamma)\), giving the time bound.
\end{proof}

\subsubsection{The two searches}

For a set of labels \(\Lambda\), let \(\Omega(\Lambda)\) be the concatenation of their slot lists. On running Lemma~\ref{pantano:pa:t:walks} we take for each walk the set \(Y\) of vertices held by its positions, ignoring dummies and \(\bot\). An extension of a set of roots means the procedure of Lemma~\ref{pantano:pa:t:extend}. Put every returned \(W\) and every returned \(T_I\) on the output list, retaining the pairs for subsequent searches. Set \(\tau=1/256\).

\begin{proof}[Proof of Theorem~\ref{pantano:pa:anchors}]
Run both searches described below. The choices involving \(U\), its boundary and the good slots serve only to show that at least one of the enumerated possibilities succeeds.

\medskip
\noindent\textit{Small normalized size.}
Run the first search for each integer \(1\le u\le2H\). For its analysis assume \(s\le2H\) and take \(u=\lfloor s\rfloor\), so \(u\le s<2u\). The arithmetic bound on \(f(|U|)\) gives \(\psi(U)<K+1\) and \(z<K+1+s\). Put \(q=K+1+2u\). List \(\mathcal F_q(D)\) and use Lemma~\ref{pantano:pa:t:covered} to enumerate its \(1/100\)-covered sets \(I\) of size at most \(q\). List \(T_I\) for each of them.

To see what this enumeration captures, maximize
\(32\ln\min(\mu(T_I),1)-|I|\)
over \(I\subseteq Z\) with \(T_I\ne\varnothing\). Let \(I_0\) be a maximizer and \(y=\mu(T_{I_0})\). Comparison with \(Z\) gives
\(|I_0|+32\max(\ln(1/y),0)\le z\).
Replacing \(I_0\) by \(dT_{I_0}\subseteq I_0\) preserves at least its isolated set, so maximality forces \(I_0=dT_{I_0}\). If some \(e\in I_0\) were seen from fewer than \(|T_{I_0}|/100\) vertices of \(T_{I_0}\), removing it would retain at least \(99/100\) of the normalized size by \eqref{pantano:pa:t:trace}. The objective would increase by at least \(1-32\ln(100/99)>0\). Thus a uniform vertex of \(T_{I_0}\) witnesses \(1/100\)-coverage by its \(J_v\), which belongs to \(\mathcal F_q(D)\) by \eqref{pantano:pa:t:membership}. The enumeration lists \(T_{I_0}\subseteq U\).

If \(y\ge1\) this suffices. Otherwise \eqref{pantano:pa:t:lower} gives \(|I_0|\ge K-8\ln(1/y)-2\). Combining the upper and lower bounds on \(|I_0|\) with \(z<K+1+2u\) gives
\begin{equation}\label{pantano:pa:t:remainder}
 24\ln(1/y)<2u+3,\qquad
 |Z\setminus I_0|<2u+3+8\ln(1/y)<\tfrac43(2u+3).
\end{equation}

For every enumerated \(I\) and every individual label \(e\), run the walk construction on \(\Omega(\{e\})\) with
\(p=u/(K+u+1)\), \(\gamma=p/4\) and \(\ell_1=\lceil(8u+12)/3\rceil\).
Extend \(T_I\cup Y\) for each walk.

By \eqref{pantano:pa:t:slots} some \(e\in Z\) has \(d_e\ge s/z>s/(K+1+s)\ge p\). Its good slots form a set \(A\) of size at least \(pb\ge\gamma N_0\), since \(b\le N_0\le4b\). For each \(I_0\subseteq F\subseteq Z\) with \(\mu(T_F)<p/64\), consider the positions holding a vertex of \(T_F\). At most \(b\mu(T_F)<bp/64\le\gamma N_0/16\) of them are good. There are at most \(2^{\ell_1}\) such sets by \eqref{pantano:pa:t:remainder}. Lemma~\ref{pantano:pa:t:walks} gives a walk entirely in \(A\) and contained in none of these sets of positions.

For this walk and \(I=I_0\) the roots lie in \(U\). Unless a required set has already been found, Lemma~\ref{pantano:pa:t:extend} gives a pair with \(T_{I_0}\cup Y\subseteq T_{I_1}\subseteq U\), \(I_1=dT_{I_1}\subseteq Z\), \(|I_1|<K+2\) and \(\mu(T_{I_1})<1\). The union formula \eqref{pantano:pa:t:trace} gives \(I_0\subseteq I_1\). The avoidance property forces \(\mu(T_{I_1})\ge p/64\), since \(Y\subseteq T_{I_1}\). Hence
\begin{equation}\label{pantano:pa:t:firstwalk}
 |I_1|\ge K-8\ln(64/p)-2
\end{equation}
by \eqref{pantano:pa:t:lower}.

For each pair from these extensions and each nonempty \(J'\in\mathcal F_q(D)\), run the walks on \(\Omega(J')\) with \(\gamma=1/(16|J'|)\) and
\[
 \ell_2=(8\lambda_p+5)\lambda_K,\qquad
 \lambda_p=\lceil\log_2(64/p)\rceil,\qquad
 \lambda_K=\lceil\log_2(K+2u+2)\rceil .
\]
For a pair with boundary \(I_1\), extend \(T_{I_1}\cup Y\) for every such walk.

The reason for using a whole separator here is that, for a uniform \(v\in U\), \eqref{pantano:pa:t:loss} and \eqref{pantano:pa:t:slots} give
\[
 \mathbb E\sum_{e\in J_v}d_e
 =\sum_{e\in Z}d_e\frac{|\{v\in U\mid e\in J_v\}|}{|U|}
 \ge\frac{M}{4|U|}\sum_{e\in Z}d_e=\tfrac14 .
\]
Choose \(J'=J_v\) attaining at least this value. It is nonempty and belongs to the list by \eqref{pantano:pa:t:membership}. Its good slots number at least \(b/4\ge\gamma N_0\). For \(I_1\subseteq F\subseteq Z\) with \(|F|<K+2\) and \(\mu(T_F)<\tau\), at most \(b\mu(T_F)<b/256\le\gamma N_0/16\) good slots hold vertices of \(T_F\). By \eqref{pantano:pa:t:firstwalk},
\(|F\setminus I_1|<8\ln(64/p)+4\le8\lambda_p+4\).
Encoding these extra labels in increasing order and padding with a blank gives at most
\((z+1)^{8\lambda_p+4}\le2^{\ell_2}\)
possibilities.

A walk supplied by Lemma~\ref{pantano:pa:t:walks} therefore has \(Y\subseteq U\) and avoids containment in every such \(T_F\). Unless the extension already succeeds, its guaranteed pair has \(I_2=dT_{I_2}\subseteq Z\), \(|I_2|<K+2\) and \(T_{I_1}\cup Y\subseteq T_{I_2}\subseteq U\). Again \eqref{pantano:pa:t:trace} gives \(I_1\subseteq I_2\), so \(\mu(T_{I_2})\ge\tau\).

For each pair from the second walks, list \(C(T_{I_2}\cup Y')\) for every set \(Y'\) of at most \(98\) vertices. To justify this bound, start with \(X_0=C(T_{I_2})\subseteq U\). If \(\mu(X_0)<1\), then \eqref{pantano:pa:t:lower} and \(\mu(X_0)\ge\tau\) give
\(\psi(X_0)>K-8\ln256-3\).
While the closure has normalized size less than one, force a vertex of \(U\) outside it and take the closure again. Each closure stays inside \(U\), with \(\psi\le\psi(U)<K+1\). Fewer than \(2(4+8\ln256)<97\) forces can gain less than \(M/2\) vertices, and at most two can gain at least \(M/2\) before reaching size \(M\). Monotonicity and idempotence give \(C(C(R)\cup\{v\})=C(R\cup\{v\})\). Thus the at most \(98\) forced vertices can be guessed together.

The first enumeration costs \(2^{O(K+H)}\) times a fixed polynomial by Lemma~\ref{pantano:pa:t:covered}, since \(q\le K+1+4H\) and the coverage fraction is constant. The first walks have exponent \(O(u\log(2/p))=O(K+u)\) by \(\ln(1+(K+1)/u)\le(K+1)/u\). For the second walks the exponent is \(O(\log^3(K+H+2))=O(K+H)\). There are at most \(nA_0\) labels, and the final guesses cost at most \((n+1)^{98}\) closure computations per pair. Together with Lemma~\ref{pantano:pa:t:extend} these bounds give the required time for this search.

\medskip
\noindent\textit{Large normalized size.}
For the second search build a tree starting at \(R=\varnothing\). At each node and for each label \(e\), repeat every slot of \(e\) exactly \(1024H\) times, giving \(N_1=1024Hb\) positions. Run the walks on these positions with \(\gamma=1/16\) and \(\ell_3=256H\). Extend \(R\cup Y\) for each walk. Each returned pair with \(\mu(T_I)<1\) gives a child carrying \(T_I\). Stop the tree at depth \(256\).

Assume \(s>2H\). We show that at a node with \(R\subseteq U\), \(\mu(R)<1\), either the search finds a required set or some child inside \(U\) gains normalized size at least \(\tau\). Call a good slot eligible if its vertex lies outside \(R\). By \eqref{pantano:pa:t:slots} more than \((s-1)b\) slots are eligible, spread over \(z<s+H\) labels. Some label has at least \(b/2\) eligible slots, since \(s\ge H+2\).

Fix this label. Make a bipartite graph with the copies of its eligible slots on the left and the labels of \(Z\) on the right. A copy holding \(v\) is adjacent to every label of \(J_v\). Give the left vertices capacity one and the right vertices capacity \(b\). Let \(\nu\) be the maximum size of a matching with these capacities. Equivalently, use a flow network with these capacities from the source and to the sink, and capacity \(N_1+1\) on the bipartite edges. Integral augmentation gives a maximum matching and a minimum cut as in the closure computation.

Suppose first that \(\nu\ge N_1/4\). The matched copies form a set \(A\) of size at least \(\gamma N_0\), since \(N_0\le4N_1\). Order the labels of positive matching load and group them into consecutive buckets, closing each bucket as soon as its load reaches \(b\). Every load per label is at most \(b\), so each bucket has load less than \(2b\), and all but possibly the last have load at least \(b\). There are at most \(1024H+1\) buckets.

For each choice of at most \(H\) buckets, take the positions matched to labels in those buckets. Their number is less than \(2bH=N_1/512\le\gamma N_0/16\). The number of choices is at most
\[
 \sum_{j=0}^{H}\binom{1024H+1}{j}
 \le\left(\frac{\mathrm e(1024H+1)}H\right)^H
 \le 2^{12H}\le2^{\ell_3},
\]
where the first inequality follows by expanding \((1+x)^{1024H+1}\) at \(x=H/(1024H+1)\). A walk in \(A\) avoiding containment in these sets has \(Y\subseteq U\setminus R\) and \(|\bigcup_{v\in Y}J_v|>H\). Otherwise the buckets meeting this union would contain the matches of every position of the walk. The small pair in Lemma~\ref{pantano:pa:t:extend} is impossible for these roots, since its boundary would contain the union and have integer size less than \(\psi(U)+1<H+1\). The extension therefore finds a required set.

Suppose next that \(\nu<N_1/4\). Let \(A\) be the left vertices and \(Z_0\) the labels on the source side of a minimum cut. No bipartite edge crosses this cut. The left vertices outside \(A\) together with \(Z_0\) form a vertex cover of cost \(\nu\), counting each label with cost \(b\). There are at least \(N_1/2\) left vertices, so \(|A|>N_1/4\ge\gamma N_0\) and \(|Z_0|<N_1/(4b)=256H\). Every copy in \(A\) holding \(v\) satisfies \(J_v\subseteq Z_0\).

For each \(F\subseteq Z_0\) with \(\mu(T_F\setminus R)<\tau\), take the positions holding vertices of \(T_F\). All copies in \(A\) are eligible. Hence by \eqref{pantano:pa:t:slots} the intersection of these positions with \(A\) has size at most
\(1024Hb\mu(T_F\setminus R)<N_1/256\le\gamma N_0/16\).
There are at most \(2^{\ell_3}\) such sets. Choose the guaranteed walk in \(A\) avoiding containment in all of them.

Unless a required set is listed, the extension gives a pair with \(R\cup Y\subseteq T_I\subseteq U\), \(I\subseteq Z\) and \(\mu(T_I)<1\). For each \(v\in Y\) we have both \(J_v\subseteq I\) by \eqref{pantano:pa:t:trace} and \(J_v\subseteq Z_0\) by the cut. Thus \(Y\subseteq T_{I\cap Z_0}\). Avoidance forces \(\mu(T_{I\cap Z_0}\setminus R)\ge\tau\). Since \(T_{I\cap Z_0}\subseteq T_I\) and \(R\subseteq T_I\), the child carrying \(T_I\) gains at least \(\tau\).

Starting at the empty set, \(256\) such gains reach normalized size one, so the depth bound suffices. The walks and extensions at each node cost \(2^{O(H)}\) times a fixed polynomial, which also bounds the number of children. The depth is an absolute constant.

Neither search needs the good slots, the optimizing subsets of \(Z\), or the matching as input. All walks are enumerated on the computed slot lists, and all extensions use only their specified roots and the two networks. Taking the union of the two output lists gives the asserted time bound. Since the analysis applies to each extremal \(U\), the list contains a subset of size at least \(M\) inside every such \(U\).
\end{proof}

\subsection{Recognition at Pantano's parameter}\label{pantano:pa:pantano}

We use the notation of Section~\ref{pantano:pa:tools} for the graph $G$ on $V$, its order $n$, the induced edge counts $e(X)$, the best lower rational approximations $r(j)$, their sums $S(s)$ and violations. To test the edge bound defining the age at Pantano's parameter, we use two successive upper approximations. The first comparison rules out small violations. At the second comparison, fixing a sufficiently large subset of a cheapest violation leaves a logarithmic budget for the remaining cut.

Put $d_1=1$, $d_{i+1}=d_i+10^{2d_i}+1$ and
$\alpha=\alpha_P=(\sum_{i\ge1}10^{-d_i})^{-1}$.
By \cite[Proposition~37]{BBHS26}, $\alpha$ is irrational and admissible, with $9<\alpha<10$. For this parameter $\mathcal C_\alpha$ is the age of the amalgamation limit $M_\alpha$, that is, the class of its finite induced subgraphs up to isomorphism \cite[Theorem~8, Definition~11, Lemma~13 and (10)]{BBHS26}.

In the discussion of signed constraints, $N$ denotes the relation of nonadjacency between distinct vertices of $M_\alpha$. Write $B=(M_\alpha,N)$ for the expansion and $E$ for the edge relation. A signed instance lists its variables and its ordered pairs of constraints of types $E$ and $N$. It is accepted if it admits a homomorphism to $B$. It is \emph{complete} if there are no loops and exactly one of the two symbols occurs on each unordered pair of distinct variables, allowing either direction or both. Write $\mathsf{CSP}_{\mathrm c}$ for the language of accepted complete instances and $\mathsf{CSP}_{\mathrm a}$ for that of all accepted instances.

\begin{thm}\label{pantano:pa:classification}
There are absolute constants $C_0,c_*$ and a deterministic algorithm deciding membership in $\mathcal C_{\alpha_P}$ in at most $C_0+n^{c_*}$ bit operations and returning a violation on every negative instance.

The language $\mathsf{CSP}_{\mathrm c}$ is in $\mathsf{P}$ and $\mathsf{CSP}_{\mathrm a}$ is $\mathsf{NP}$-complete under polynomial-time many-one reductions. Each of the following conditions is equivalent to $\mathsf{P}=\mathsf{NP}$.
\begin{enumerate}
\item $\mathsf{CSP}_{\mathrm a}$ is in $\mathsf{P}$.
\item $\mathsf{CSP}_{\mathrm a}$ reduces to $\mathsf{CSP}_{\mathrm c}$ by a polynomial-time Turing reduction.
\item $\mathsf{CSP}_{\mathrm a}$ reduces to $\mathsf{CSP}_{\mathrm c}$ by a polynomial-time many-one reduction.
\item $\mathsf{CSP}_{\mathrm c}$ is $\mathsf{NP}$-hard under polynomial-time many-one reductions.
\end{enumerate}
\end{thm}

\subsubsection{The two searches}

We apply Theorem~\ref{pantano:pa:certificates} first to rule out small violations and then to search the residual networks associated with the sets of size at least $M$ listed by Theorem~\ref{pantano:pa:anchors}.

\subsubsection{Lower records}

Write $Q_i=10^{d_i}$, $S_i=\sum_{\ell\le i}10^{d_i-d_\ell}$,
$\rho_i=Q_i/S_i$ and $W_i=10^{d_{i+1}-2d_i}=10^{Q_i^2+1-d_i}$.
The decimal digits give $S_i\equiv1\pmod {10}$ and $Q_i/10\le S_i<Q_i$. In particular $(Q_i,S_i)=1$. The successive partial sums of $1/\alpha$ give
\[
 Q_{i+1}=W_iQ_i^2,\qquad S_{i+1}=Q_iW_iS_i+1,\qquad
 \rho_i-\rho_{i+1}=\frac{Q_i}{S_iS_{i+1}},\qquad \rho_{i+1}>\alpha .
\]

For $0\le p<Q_i$ and $q\ge1$ we have $p/q<\alpha$ if and only if $pS_i<qQ_i$. In fact, the omitted part of $1/\alpha$ is positive and at most $10/(9Q_{i+1})$, by summing over all decimal positions from $d_{i+1}$ onwards. Its product with $p$ is less than $1/Q_i$, whereas $q-pS_i/Q_i$, if positive, is at least $1/Q_i$.

Only bounded comparisons are needed for the table, as in \cite[proof of Theorem~25, Corollary~26 and Proposition~37]{BBHS26}. For $n\ge1$ take the first $Q_\ell>10n$. Its exponent is at most $\log_{10}(10n)+(10n)^2+1$ by the recurrence. Computing the successive partial sums up to this index takes polynomial bit time in $n$. For each $q\le n$ test the numerators $0\le p<10q$ by the criterion at $\ell$ and take successive maxima over denominators. This gives all $r(j)$ through $n$. The partial sums $S(s)$ have denominators dividing $n!$ and lie in $[0,10n]$, so the entire table takes polynomial bit time.

Let $1\le v_i\le S_i$ be the unique representative satisfying $Q_iv_i\equiv1\pmod {S_i}$, taking $v_1=1$. Put $v_{i,t}=v_i+tS_i$, $u_{i,t}=(Q_iv_{i,t}-1)/S_i$ for integers $t\ge0$, and $V_i=v_i+W_iS_i-1$.

\begin{lem}\label{pantano:pa:a:records}
For $0\le t<W_i$ and $v_{i,t}\le j<v_{i,t+1}$,
\[
 r(j)=\frac{u_{i,t}}{v_{i,t}}=\rho_i-\frac1{S_iv_{i,t}}.
\]
The fraction at $t=W_i$ exceeds $\rho_{i+1}$. For integers $p,q$ with $1\le q\le V_i$, the inequality $p/q<\rho_i$ implies $p/q<\alpha$.
\end{lem}

\begin{proof}
Write $u=u_{i,t}$ and $v=v_{i,t}$. The determinant $Q_iv-S_iu=1$ gives the displayed difference from $\rho_i$. Thus $u/v<\rho_{i+1}$ exactly when $Q_iv<S_{i+1}$. For $t<W_i$ we have $v\le W_iS_i$ and $u<Q_iW_i<Q_{i+1}$. The small-numerator criterion at $i+1$ gives $u/v<\alpha$. At $t=W_i$ we have $v\ge W_iS_i+1$, reversing the strict comparison with $\rho_{i+1}$.

If $u/v<p/q<\rho_i$, both determinants in the identity
\[
 q=S_i(pv-qu)+v(qQ_i-pS_i)
\]
are positive integers. Hence $q\ge S_i+v=v_{i,t+1}$, proving the record formula. Applied to the last fraction below $\alpha$, this excludes every fraction in $[\alpha,\rho_i)$ with denominator at most $V_i$.
\end{proof}

For $2S_i\le j\le V_i$ the denominator of the record in Lemma~\ref{pantano:pa:a:records} is at least $j-S_i+1>j/2$. Consequently $S_i(\rho_i-r(j))<2/j$. For all $j$ the difference $\rho_i-r(j)$ is at most $1$, since $r(1)=9$ and $\rho_i\le10$.

\subsubsection{Choice of the comparisons}

Accept the empty graph. For $1\le n<Q_2$ test every nonempty vertex set using the table. This costs a fixed constant since $Q_2=10^{102}$. For larger graphs find $i\ge2$ with $Q_i\le n<Q_{i+1}$. Computing through $d_{i+1}$ uses at most $\log_{10}n+n^2+1$ decimal positions for the powers of ten. Extended Euclid gives $v_i$, so $W_i,V_i$ are computable in polynomial bit time.

We have $W_i\ge Q_i$ and $W_iS_i\le V_i<2W_iS_i<Q_{i+1}$. If $n>V_i$, add isolated vertices up to order $Q_{i+1}$. This order satisfies $Q_{i+1}=W_iQ_i^2\le V_iQ_i^2<n^3$.

Every original violation persists. Conversely, let $X$ be a violation in the enlarged graph and let $X'$ be its intersection with the original vertex set. Since the added vertices are isolated and $S$ is nondecreasing,
\[
 e(X')=e(X)>S(|X|)\ge S(|X'|)\ge0.
\]
Thus $X'$ is nonempty and is a violation in the original graph. Adding isolated vertices preserves membership in $\mathcal C_\alpha$. The cubic bound on the enlarged order ensures that both padding and restriction of a witness take polynomial time in the original order.

After padding, increase $i$ by one. The new order is $Q_i\le V_i$, and the same computation of the next exponent and inverse is polynomial in the new order. Thus in what follows $n$ denotes the possibly enlarged order and $Q_i\le n\le V_i$.

Take $(A_0,B_0)=(Q_{i-1},S_{i-1})$ and $(a,b)=(Q_i,S_i)$, so $A_0/B_0>a/b>\alpha$. As in Section~\ref{pantano:pa:tools}, put $M=b/(A_0b-aB_0)$. The determinant $A_0b-aB_0=A_0$ gives
\[
 M=\frac b{A_0}=W_{i-1}B_0+\frac1{A_0},\qquad
 C=\lfloor M\rfloor=W_{i-1}B_0\le V_{i-1}<Q_i.
\]
In particular $1\le C<n$. Lemma~\ref{pantano:pa:a:records} gives the denominator exclusion up to $C$ at the first comparison and up to $n$ at the second.

For these comparisons the cut values and thresholds of Section~\ref{pantano:pa:tools} are
\[
\begin{aligned}
 k(X)&=A_0|X|-B_0e(X),& g_-(s)&=A_0s-B_0S(s),\\
 c(X)&=a|X|-be(X),& g(s)&=as-bS(s).
\end{aligned}
\]
Both thresholds are increasing since $r(j)<\alpha$. The rescaled threshold satisfies
\[
 f(s)=\frac{B_0}{b}g(s)=g_-(s)-\frac{s}{M}.
\]

\begin{lem}\label{pantano:pa:a:budgets}
Put $K=\lceil g_-(C)\rceil$ and $H=10+\lceil f(n)\rceil$. The three threshold bounds of Theorem~\ref{pantano:pa:anchors} hold. Moreover,
\[
 1\le K<3\ln n+1,\qquad 10\le H<4\ln n+12,\qquad
 g(n)-g(\lceil M\rceil)\le4A_0^2+2\ln n.
\]
\end{lem}

\begin{proof}
We have $B_0<A_0<\sqrt{d_i}$, $d_i=\log_{10}Q_i\le\log_{10}n$ and $b\ge10^{d_i-1}$. The increments of $g_-$ are positive, at most $B_0$, and less than $2/j$ for $2B_0\le j\le C$ by Lemma~\ref{pantano:pa:a:records}. Summing gives $g_-(C)<2B_0^2+2\ln n<3\ln n$.

For $2B_0-1\le s\le C$ the same harmonic sum gives $g_-(C)-g_-(s)\le2\ln(M/s)$. For smaller positive $s$ the initial terms cost at most another $2B_0^2$. Here $\ln(M/s)\ge\ln(W_{i-1}/2)>B_0^2$, since $(A_0^2+1-d_{i-1})\ln10-\ln2>A_0^2$. Thus the difference is at most $4\ln(M/s)$ throughout. Since $g_-(C)>K-1$, this implies the required lower bound.

The last record at the preceding comparison has denominator $q=C-B_0+v_{i-1}$. We have $M/2\le q\le C$ and $0<M-q\le B_0$. Subtracting $\rho_{i-1}-\rho_i=1/(B_0M)$ from its gap at $\rho_{i-1}$ gives, for $j\ge q$,
\[
 0<\rho_i-r(j)\le \frac1{B_0q}-\frac1{B_0M}
 =\frac{M-q}{B_0qM}\le\frac2{M^2}.
\]
Between $C$ and $2b$ the increments of $g$ therefore sum to at most $4b^2/M^2=4A_0^2$. Beyond $2b$ they are less than $2/j$ through $n\le V_i$. Hence for $C\le s\le n$,
\[
 g(s)-g(C)\le4A_0^2+2\ln\max\{1,s/(2b)\}.
\]
This proves the remaining-budget estimate.

Since $f(C)=g_-(C)-C/M$, we obtain
$f(n)<3\ln n+4B_0A_0^2/b+(2B_0/b)\ln n<4\ln n+1$.
Here $4B_0A_0^2/b<40d_i^{3/2}/10^{d_i}<1$ and $2B_0/b<1$, using $d_i\ge102$. Thus $f(n)\le H<4\ln n+12$. Also $n<Q_{i+1}$ and $d_{i+1}\le2\cdot10^{2d_i}$ give $H<10^{2d_i+2}$, so $\ln H<5d_i$. For $C<s\le\min(n,2HM)$ we have $s/(2b)\le H/A_0$. The last display gives
$f(s)-f(C)\le(B_0/b)(4A_0^2+2\ln H)<140d_i^{3/2}/10^{d_i}<1$.
Since $f(C)\le K$, this proves the middle bound.
\end{proof}

\subsubsection{Allocations and residual cuts}

We seek allocations in the sense of Section~\ref{pantano:pa:tools}, writing $x$ for an allocation at $(A_0,B_0)$ and $x'$ for one at $(a,b)$.

For either comparison $(p,q)$, join a source to each edge node with capacity $q$, each edge node to its ends with capacity $p$, and each vertex to a sink with capacity $p$. In a minimum cut every edge node on the source side has both ends there. Moving a node with an end outside to the other side would save at least $p-q>0$. For fixed source-side vertices $X$, placing all internal edge nodes on that side minimizes the cut. Its minimum over $X$ is therefore $q|E(G)|+\min_X(p|X|-qe(X))$.

Starting from zero, augment by the integral bottleneck along residual paths until the sink is unreachable. The cut of the reachable vertices then has capacity equal to the flow value, since its forward arcs are saturated and its backward arcs carry no flow. There are at most $q|E(G)|$ augmentations. If the source arcs are saturated, the flows to the ends give the allocation. Otherwise the minimum cut gives $e(X)>(p/q)|X|>S(|X|)$, so we return $X$.

From an allocation give each vertex an arc to $t$ of capacity equal to its unused allowance, and for $e=uv$ give $u\to v$ capacity $x_{u,e}$ in each orientation. Omit zero capacities. In the cut arguments $D$ denotes the network from $x$, with capacities split into parallel unit arcs, and $N$ denotes the network from $x'$. Summing the allowances over $X$ cancels the contributions of crossing edges and subtracts $q$ per internal edge. Thus the outgoing capacities in $D,N$ are respectively $k(X),c(X)$.

In the network under consideration, write $\partial X$ for the arcs leaving $X$ and $w(Z)$ for the sum of the capacities of the arcs in $Z$. Let $T_Z$ consist of the vertices other than $t$ from which $t$ is unreachable after deleting $Z$ in that network.

For nonempty $R\subseteq V$, add to $N$ a source with arcs of capacity $na+1$ to the vertices of $R$. Compute an integral maximum flow $\varphi$ and let $N_R$ be its residual network after removing the source, arcs leaving $t$ and zero capacities. Let $A=A(R)$ consist of the vertices unable to reach $t$ in $N_R$. The flow value is at most $na$, so every source arc retains capacity and $R\subseteq A$. For $X\supseteq R$, flow conservation gives
\[
 w(\partial_{N_R}X)=c(X)-|\varphi|.
\]
In fact the net flow out of $X$ towards the rest of $N$ is $|\varphi|$. No residual arc leaves $A$, so $c(A)=|\varphi|$. Every minimizer of $c$ over supersets of $R$ has zero outgoing residual capacity and is contained in $A$. Thus $A$ is the largest such minimizer. In the notation of Section~\ref{pantano:pa:tools}, $A(R)=C(R)$.

\subsubsection{Restoring one arc}

The two uses of Theorem~\ref{pantano:pa:certificates} share a denominator argument. For $D$ take $(p,q,\ell)=(A_0,B_0,C)$, $X_0=\varnothing$ and $c_0=0$. For $N_R$ take $(p,q,\ell)=(a,b,n)$, $X_0=A(R)$ and $c_0=c(A(R))$. Write $d(X)=p|X|-qe(X)$ and $h(s)=p\min(s,\ell)-qS(\min(s,\ell))$. In either network $X_0\subseteq T_Z$ for every $Z$, and $w(\partial X)=d(X)-c_0$ for $X\supseteq X_0$.

\begin{lem}\label{pantano:pa:a:loss}
In both networks the half-loss hypothesis of Theorem~\ref{pantano:pa:certificates} holds for every budget $J\ge1$. Each certificate gives a violation $T_Z$. Conversely, $\partial X$ is a certificate whenever $X\supseteq X_0$, $d(X)<h(|X|)$ and $d(X)-c_0\le J$.
\end{lem}

\begin{proof}
The function $h$ is nondecreasing and $h(s)\le ps-qS(s)$. Every arc leaving $T_Z$ belongs to $Z$, since its head otherwise gives a path to $t$. Thus a certificate gives $d(T_Z)\le c_0+w(Z)<h(|T_Z|)$, which implies a violation. Conversely $X\subseteq T_{\partial X}$, giving the assertion about $\partial X$.

Let $Z$ be a nonempty cheapest certificate and put $T=T_Z$. Its boundary is a certificate of weight at most $w(Z)$, so $d(T)=c_0+w(Z)$. Restore $z\in Z$ and put $Y=T_{Z\setminus\{z\}}$. Then $X_0\subseteq Y\subseteq T$ and $d(Y)\le c_0+w(Z)-w(z)<d(T)$. We have $d(Y)\ge h(|Y|)$, since otherwise $\partial Y$ would be a cheaper certificate. Hence $|Y|<\ell$, as $h$ is constant from $\ell$ onwards. In particular $e(Y)\le S(|Y|)$.

Put $m=|T|-|Y|>0$ and $u=e(T)-e(Y)$. The strict cost difference gives $u/m<p/q$. The violation of $T$ gives
\[
 u>S(|T|)-S(|Y|)\ge m\,r(|Y|+1).
\]
If $m\le |Y|+1$, then $m\le\ell$ and Lemma~\ref{pantano:pa:a:records} at the corresponding comparison gives $u/m<\alpha$. This contradicts the definition of $r(|Y|+1)$. Thus $m>|Y|+1$, and restoring the arc loses more than half of $T$.
\end{proof}

\subsubsection{Recognition and signed constraints}

\begin{proof}[Proof of Theorem~\ref{pantano:pa:classification}]
After the initial size reduction, find both allocations, returning a violation if either fails. Apply Theorem~\ref{pantano:pa:certificates} to $D$ with $J=K$ and the capped threshold of Lemma~\ref{pantano:pa:a:loss}. Return $T_Z$ if a certificate is found. Every violation $X$ of size at most $C$ satisfies $k(X)<g_-(|X|)\le K$, so its boundary would be a certificate. Failure therefore rules out all such violations.

The denominator exclusion and Lemma~\ref{pantano:pa:a:budgets} now give the remaining hypotheses of Theorem~\ref{pantano:pa:anchors}. For each listed $R$ with $|R|\ge M$ compute $A=A(R)$ and return it if it is violating. Otherwise search $N_R$ by Theorem~\ref{pantano:pa:certificates} with $c_0=c(A)$, $h=g$ and
$J=\max\{1,\lceil g(n)-g(\lceil M\rceil)\rceil\}$.
Return $T_Z$ on success. Lemma~\ref{pantano:pa:a:loss} guarantees soundness.

Suppose that a violation exists and choose $U$ of minimum $c$ and, among these, of maximum size. The list contains $R\subseteq U$ with $|R|\ge M$. For this $R$ we have $A\subseteq U$. In fact $c$ is submodular, since each edge contributes a supermodular indicator to $e$. As $A\cap U\supseteq R$, minimality of $A$ gives
\[
 c(A\cup U)\le c(A)+c(U)-c(A\cap U)\le c(U).
\]
Since $g$ is increasing, $A\cup U$ is violating. The two choices of $U$ force $A\cup U=U$. If $A$ itself is not violating, then $c(A)\ge g(|A|)$ and $|A|\ge\lceil M\rceil$. Consequently
\[
 w(\partial_{N_R}U)=c(U)-c(A)
 <g(|U|)-g(|A|)\le g(n)-g(\lceil M\rceil).
\]
Lemma~\ref{pantano:pa:a:loss} makes this boundary a certificate. Hence failure of all the searches certifies membership in the age.

All numerical allocation data are at most $n$. The networks, including the unit arcs of $D$, have polynomial size, and the integral augmentations take polynomial time. The table answers the threshold queries by exact rational comparisons. Lemma~\ref{pantano:pa:a:budgets} gives $K,H,J=O(\log n)$, so both search theorems take polynomial bit time, including the length of the anchor list and the searches over that list. Padding increases the order by at most a cubic factor. Restricting the returned set to the original vertices and including the bounded initial range gives the asserted time bound.

For signed instances, check the encoding and completeness in polynomial time, rejecting incomplete inputs to $\mathsf{CSP}_{\mathrm c}$. By symmetry of both target relations, we may first include both directions of every constraint. On a complete instance form the graph of the $E$-pairs. Both target relations are symmetric, irreflexive and disjoint, so a homomorphism is precisely an induced embedding of this graph into $M_\alpha$ \cite[Lemma~21]{BBHS26}. Age recognition therefore decides $\mathsf{CSP}_{\mathrm c}$ in polynomial time.

On an arbitrary instance guess a partition of the variables. Require that no constrained pair lie in a class and that no two classes be joined by both signs. Form the graph on the classes with the forced $E$-edges and test it for membership in $\mathcal C_\alpha$. This is the quotient criterion of \cite[Lemma~23]{BBHS26}. The fibres of a homomorphism satisfy the two consistency conditions, and the forced graph is obtained from its induced image by deleting edges, which preserves every age inequality. Conversely an induced embedding of the forced graph, composed with the quotient map, respects both signs. The partition has polynomial size and its graph has at most as many vertices as the input has variables. This proves membership in $\mathsf{NP}$. The colouring reduction of \cite[Theorem~29]{BBHS26}, with empty $N$-relation, gives polynomial-time many-one $\mathsf{NP}$-hardness.

Finally a polynomial-time Turing reduction to $\mathsf{CSP}_{\mathrm c}$ can be simulated in polynomial time by answering its queries with the complete-instance algorithm. A many-one reduction suffices for such a simulation. By $\mathsf{NP}$-completeness, a polynomial-time algorithm for $\mathsf{CSP}_{\mathrm a}$ implies $\mathsf{P}=\mathsf{NP}$, as does $\mathsf{NP}$-hardness of $\mathsf{CSP}_{\mathrm c}$. Conversely, if $\mathsf{P}=\mathsf{NP}$, every language in $\mathsf{NP}$ reduces to $\mathsf{CSP}_{\mathrm c}$ by deciding the input and returning either a single unconstrained variable or a single variable with an $E$-loop, respectively a yes-instance and a no-instance. This gives all four equivalences. Thus allowing arbitrary instances strictly increases the complexity, even under polynomial-time Turing reductions, exactly when $\mathsf{P}\ne\mathsf{NP}$.
\end{proof}

\section{Proof of the classification}\label{sec:classification}

We first deduce Theorem~\ref{thm:transfer} from the uniform record table algorithm and then apply the local switch and dense example theorems to obtain Theorem~\ref{thm:graph}.

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
The record table theorem in Section~\ref{sec:tech-large} gives a single search algorithm for every irrational $\gamma\in(1,2)$. Its polynomial bit bound gives the asserted absolute exponent, since a reduced entry $x/y$ has $y\leq n$ and $x<2y\leq2n$. In particular, the total length of the fractions is at most $2n(\log_2 n+3)\leq6n^2$. No description of $\gamma$ beyond the table is needed.

\medskip
\noindent\textbf{Inclusive tables.}
Let $1\leq s<2$ be rational. The least member $s'$ of $\cF_n$ strictly above $s$ exists since $\cF_n\cap(s,2]$ is finite and contains $2$. Choose an irrational $\gamma$ with $s<\gamma<s'$. For every $j\leq n$ and $t\in\cF_j$ we have $t<\gamma$ exactly when $t\leq s$. Thus the lower and upper entries for $\gamma$ agree with those of the inclusive table through $n$.

The same comparison of candidate sets gives, for every real $\alpha>s$,
\begin{equation}\label{eq:comparison}
 r_{s+}(j)\leq r_\alpha(j)\quad(j\geq1),
 \qquad
 r_{s+}(j)=r_\alpha(j)\quad(j\leq n,\ s=r_\alpha(n)).
\end{equation}
For the equality, every member of $\cF_j$ below $\alpha$ is at most $r_\alpha(n)$ when $j\leq n$. Hence the two candidate sets coincide, as do their complements in $\cF_j$. This equality of finite tables holds for every real $\alpha>1$ with $s=r_\alpha(n)$.

Both sides of the inclusive table can be computed directly from $s$ by
\begin{equation}\label{eq:inclusive}
 r_{s+}(j)=\max_{1\leq y\leq j}\frac{\lfloor sy\rfloor}{y},
 \qquad
 u_{s+}(j)=\min_{1\leq y\leq j}\frac{\lfloor sy\rfloor+1}{y}.
\end{equation}
For each denominator the two numerators are consecutive integers separated by the inclusive comparison with $sy$. In particular, the upper entries require no negative cut certificates.

Computing and reducing the fractions takes $O(n^2)$ arithmetic operations on integers of $O(\bitlen(s)+\log(n+2))$ bits, where $\bitlen(s)$ is the total binary length of its numerator and denominator. The cumulative sums have polynomial bit length since a common denominator is bounded by the product of the entry denominators. Apply the record table algorithm to the lower entries in \eqref{eq:inclusive}. The perturbation to $\gamma$ shows that its violating sets are exactly those for $S_{s+}$. We may check any returned set by counting its edges and evaluating the corresponding sum. For $n=1$ the answer is always none, since $S_{s+}(1)=1$. This gives a uniform deterministic search in at most $(n+2+\bitlen(s))^{c'}$ bit operations for an absolute $c'$.

\medskip
\noindent\textbf{Certificates for age membership.}
Fix $\alpha\in\cA\cap(1,2)$. Accept the empty graph. For $n\geq1$, a sufficient certificate for $G\in\cC_\alpha$ consists of a fraction $s=a/b$ with
\[
  1\leq b\leq n,\qquad b\leq a\leq2b-1,
  \qquad 1^a0\,1^b\in\UC_\alpha,
\]
for which the inclusive search reports no violation. By \eqref{eq:comparison}, every nonempty $X$ then satisfies
$e_G(X)\leq S_{s+}(|X|)\leq S_\alpha(|X|)$.
Conversely, if $G\in\cC_\alpha$, take $a/b=r_\alpha(n)$ in lowest terms. This fraction lies in $[1,2)$ because $r_\alpha(1)=1$ and $r_\alpha(n)<\alpha$. Its denominator is at most $n$, and \eqref{eq:comparison} makes the search exact.

If $\UC_\alpha\in\NP$, guess $a,b$ and a witness for the indicated unary string. With a cut verifier of certificate bound $p_0$, require witness length at most $p_0(a+b+1)$ and check acceptance before running the inclusive search. The string has length at most $3n$. The two directions just proved give soundness and completeness without a certificate that the guessed fraction is maximal.

If $\UC_\alpha\in\PTIME$, find the largest qualifying fraction deterministically. For $1\leq y\leq n$ test all $0\leq x\leq2y-1$ against the cut and take the maximum of the accepted $x/y$. This includes every possible record and uses at most $2n^2$ queries of length at most $3n$. The endpoint comparisons $x\leq y$ and $x\geq2y$ have fixed answers since $1<\alpha<2$. The maximum is $r_\alpha(n)$, so \eqref{eq:inclusive} supplies the exact table. Both procedures have polynomial cost in the graph encoding.

\medskip
\noindent\textbf{The quotient test.}
For a signed instance $X$, let $\sim$ be an equivalence relation on its variables. Form the simple graph $G_\sim$ on the classes by joining two distinct classes whenever an $E^X$-pair runs between them in either direction. We claim that $X$ maps to $B_\alpha$ exactly when some $\sim$ satisfies the following three conditions.
\begin{enumerate}
\item[(a)] No pair in $E^X\cup N^X$ lies inside a class.
\item[(b)] No two classes are joined by both an $E^X$-pair and an $N^X$-pair, in either direction.
\item[(c)] $G_\sim\in\cC_\alpha$.
\end{enumerate}

Given a homomorphism $h$, take its fibres as classes. Irreflexivity gives (a), and symmetry and disjointness of the target relations give (b). The classes correspond bijectively to the image points. Under this correspondence $G_\sim$ is a spanning subgraph of the graph induced on the image in $M_\alpha$. That induced graph lies in $\cC_\alpha$ by \cite[Theorem~8]{BBHS26}. Deleting edges can only decrease the left side of \eqref{eq:age}, which proves (c).

Conversely, (c) gives an induced embedding $\iota$ of $G_\sim$ into $M_\alpha$. Set $h(x)=\iota([x])$. Each $E^X$-pair joins distinct adjacent classes by (a) and the definition of $G_\sim$. Each $N^X$-pair joins distinct classes by (a), and (b) excludes every edge between those classes in $G_\sim$. The induced embedding therefore sends the pair to distinct nonadjacent vertices. This proves the claim, including the case of unconstrained pairs.

For complete instances, (a) forces the identity partition and completeness gives (b). Thus after checking completeness we need only test the graph of the $E^X$-pairs for age membership. This proves the deterministic assertion in (i) and the complete-instance assertion in (ii). For arbitrary instances, guess the partition, check (a) and (b), and apply the age verifier to its quotient graph, which has at most as many vertices as $X$ has variables. The empty structure admits the empty homomorphism. All these checks and constructions take polynomial time apart from the age test, which already has the required bound.

Finally, sending $G$ to the structure with its edge relation and empty $N$-relation preserves precisely the homomorphisms to $M_\alpha$. This gives both the graph verifier and a polynomial-time many-one reduction from $\CSP(M_\alpha)$ to $\CSP(B_\alpha)$. The NP-hardness of $\CSP(M_\alpha)$ from \cite[Theorem~29]{BBHS26} now gives NP-completeness of both problems in (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:graph}]
For $\alpha\in\cA\cap(5/3,2)$ Theorem~\ref{switch:swc-necessary} gives $\UC_\alpha\in\NP$ from any one of the four graph language memberships in $\NP$. Theorem~\ref{thm:transfer}(ii) gives all four memberships from the cut and proves the two NP-completeness assertions.

Theorem~\ref{switch:swc-dense} supplies in every nonempty open $I\subseteq(5/3,2)$ an admissible parameter with polynomial-time unary cut. Apply both parts of Theorem~\ref{thm:transfer} to obtain (a). The same dense example theorem supplies the continuum of admissible parameters in (b) with undecidable cut and undecidable graph and signed problems. None of these three languages can belong to $\NP$, since a polynomially bounded witness search can be exhausted in finite time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pantano}]
The classification in Theorem~\ref{pantano:pa:classification} applies to the parameter in \eqref{eq:pantano}. It gives the deterministic age test with its violating set and the bound $C_0+n^{c_*}$, together with polynomial-time recognition of $L_{\mathrm c}$ and NP-completeness of $L_{\mathrm a}$. Its equivalence of the five conditions gives both the many-one and the Turing reduction assertions, including the stated criterion for strictness.
\end{proof}

\section*{Acknowledgements}
The original argument was obtained with the assistance of the Danus system, an automated proof-search and verification system. The revision of the manuscript was also assisted by AI.

\end{document}